%% file: main.tex
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,enumitem,titlesec,fancyhdr,xcolor}
\usepackage[left=27mm,right=27mm,top=26mm,bottom=26mm,headheight=15pt,headsep=6mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksnumbered,bookmarksopen=false]{hyperref}
\definecolor{inklink}{RGB}{0,0,0}
\hypersetup{colorlinks=true,linkcolor=inklink,citecolor=inklink,urlcolor=inklink,
 pdftitle={The homogenization index for continuous selections, f-algebra products and local compensation},pdfauthor={Zhennuo Xiang},
 pdfsubject={Continuous selections on real Banach spaces}}
\setlist{leftmargin=2.3em,labelsep=.55em,topsep=.35em,itemsep=.25em,parsep=0pt}
\setlist[enumerate,1]{label=\textup{(\roman*)}}
\titleformat{\section}{\large\bfseries}{\thesection}{.75em}{}
\titleformat{\subsection}{\normalsize\bfseries}{\thesubsection}{.7em}{}
\titlespacing*{\section}{0pt}{2.8ex plus .6ex minus .4ex}{1.2ex}
\titlespacing*{\subsection}{0pt}{2.2ex plus .4ex minus .3ex}{.85ex}
\newtheoremstyle{plainthm}{.65em}{.5em}{\normalfont}{}{\bfseries}{}{.7em}{}
\theoremstyle{plainthm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\id}{\operatorname{Id}}
\newcommand{\Comp}{\operatorname{Comp}}
\newcommand{\ot}{\widehat\otimes_{\varepsilon}}
\newcommand{\unit}{\mathbf 1}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\wk}{\xrightarrow{w^*}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}

\begin{document}
\thispagestyle{plain}
\begin{center}
  {\LARGE\bfseries The homogenization index for continuous selections,\\[.25em] $f$-algebra products and local compensation\par}
  \vspace{.9em}
  {\large Zhennuo Xiang\par}
  \vspace{.3em}
  {\small Central University of Finance and Economics\par}
\end{center}
\begin{abstract}
For a real Banach space $X$, the homogenization index $h(X)$ measures the optimal factor for imposing real homogeneity on weak-star continuous selections of extensions of functionals. We prove that its range on nonzero separable spaces is $[1,\Lambda]$, where $\log\Lambda=1+1/\Lambda$. We characterize real Grothendieck $G$-spaces by the projection constant of one evaluation embedding. For separable $G$-spaces we compute the index by finite linear programs on the rays through extreme points. For the $\ell_q$-sum of a countably infinite family of nonzero finite-dimensional spaces the index is $p^{1/p}q^{1/q}$, where $1<p,q<\infty$ and $1/p+1/q=1$. We obtain sharp bounds at fixed finite codimension and fixed distortion, compute the limit along injective tensor powers of separable AM-spaces, and characterize compactness by an extension test with one extra real coordinate. A real AM-space admits a nonzero $f$-algebra product exactly when some nonzero closed order ideal has its unit ball order bounded in the ambient space. Equivalently, after an arbitrarily small AM-renorming one can find a nonzero closed order ideal of index one. We prove that every infinite extremally disconnected compact Hausdorff space fails local compensation and determine the optimal uniform errors for three continuous approximation problems.
\end{abstract}
\begin{list}{}{\leftmargin=1em\rightmargin=1em\topsep=0pt}
\item\small
\end{list}
\begingroup\small
\let\contentsSpace\addvspace
\renewcommand{\addvspace}[1]{\contentsSpace{.52em plus .06em}}
\tableofcontents
\endgroup
\clearpage

\section{Introduction}

Let $i:X\to Y$ be a linear isometry. The Hahn--Banach theorem extends each continuous linear functional on $X$ to one on $Y$ of the same norm. Can one choose these extensions continuously as the functional varies in the weak-star dual unit ball? How much does the best uniform bound increase if the extensions must respect real scalar multiplication along each line? We study the second question and two existence problems for continuous selections subject to order constraints.

\subsection{From operator extension to an optimal multiplier}

Lindenstrauss's work on extending compact operators \cite{Lindenstrauss} relates extension phenomena to the geometry of the range. Extending an operator with range in $C(K)$ amounts to extending a family of functionals parametrized by the points of $K$. Zippin's global approach \cite{Zippin91,Zippin03} reduces the requirement for all compact $K$ to a single continuous selection on the dual unit ball. Kalton states this criterion in \cite[Proposition~2.4]{Kalton} and studies homogeneous selections in Section~4 of the same paper. As in that work, we use real scalars and equip dual balls with their weak-star topologies.

Write $z(i)$ for the infimum of the uniform norms of ordinary weak-star continuous selections and $p(i)$ for the corresponding infimum with real homogeneity imposed. For $X\ne0$, the author, Zhennuo Xiang, proposes to study the two quantities
\[
             \frac{p(i)}{z(i)}
             \quad\text{and}\quad
             h(X)=\sup_{i:\,z(i)<\infty}\frac{p(i)}{z(i)}
\]
as the \emph{homogenization indices} of the embedding and of the space, respectively. The denominator accounts for the norm required by continuity alone. The two infima range independently over the admissible selections, so the entire family of extensions may be chosen afresh. For the canonical embedding $j_X:X\to C(B_{X^*})$, for instance, point masses give a norm-one ordinary selection, whereas $p(j_X)$ can exceed three.

As Kalton reports in \cite[Theorem~4.6 and the ensuing remark]{Kalton}, Castillo and Suárez \cite{CS} proved that for separable $X$ the existence of an ordinary selection implies the existence of a bounded homogeneous one. Their argument uses Benyamini's isomorphism theorem for separable $G$-spaces \cite{Benyamini}. The resulting comparison factor may depend on $X$. Kalton's Theorem~4.7 gives existence for the canonical embedding. Together with contractive monotonicity in Proposition~\ref{prop:basic}, this already implies a uniform finite bound. Indeed, if $h(X_j)\to\infty$ for separable spaces $X_j$, each $X_j$ embeds isometrically with a contractive left inverse into the separable space $(\bigoplus_jX_j)_{c_0}$, forcing the latter to have infinite index.

At the end of his 1955 paper Grothendieck asked whether real $L_1$-preduals could be represented by proportionality relations between pairs of points \cite[p.~560]{Groth}. Such representations define the class now known as real $G$-spaces. They connect directly with homogeneous extension. Evaluating a homogeneous selection at the point functionals of the range preserves all the defining relations. Oikhberg, Taylor, Tradacete and Troitsky \cite[Remark~10.31]{OTTT} ask which embeddings admit a positively homogeneous weak-star continuous selection with a prescribed bound. Taking the odd part $\xi\mapsto(\Phi(\xi)-\Phi(-\xi))/2$ preserves both the extension identity and the bound and gives real homogeneity. Proposition~\ref{g:extension} gives an extension criterion with real $G$-spaces as targets. Theorem~\ref{g:inverse} characterizes real $G$-spaces by the projection constant of a single embedding.

Lindenstrauss and Wulbert \cite[Theorem~3(ii)]{LW} characterized real $G$-spaces as the ranges of contractive projections on real AM-spaces. In Theorem~\ref{g:inverse} the ambient space is fixed by $X$. The proof starts with left inverses whose norms tend to one and constructs a contractive left inverse by uniform approximation on the extreme boundary.

Determining the constant requires more information. Kalton \cite[Theorem~4.4 and Proposition~4.5]{Kalton} proved that the $\ell_1$-sum of a sequence of finite-dimensional spaces admits a canonical homogeneous selection of norm one and that for $1<q<\infty$ and $p=q/(q-1)$,
\[
                    h(\ell_q)\ge (1+(p-1)p^{-q})^{1/p}.
\]
For $q=2$ this lower bound is $\sqrt5/2$. We iterate a weak-star limit test along a tree, clipping a linear evaluation at each node to an interval determined by its parent. This gives $h(\ell_2)=2$ and an exact formula for block sums. The same clipping lemma yields the optimal uniform multiplier for nonzero separable real Banach spaces,
\begin{equation}\label{eq:lambda}
       \Lambda=\min_{b>1}\frac{1+b}{\log b}
             =3.5911214766\ldots,\qquad
       \log\Lambda=1+\Lambda^{-1}.
\end{equation}
All logarithms are natural.

Equation~\eqref{eq:lambda} also occurs in other problems. In online algorithms, the equation in Chrobak and Larmore \cite[Theorem~4.5]{CL} has solution $1+\Lambda$. In randomized search on two rays, Kao, Reif and Tate \cite[Theorem~4.1 and Table~1]{KRT} obtained $\Lambda$ as the optimal geometric factor, with competitive ratio $1+\Lambda$. Our upper bound uses differences of continuous retractions at distinct scales. The lower bound uses simultaneous approximation on trees of finite height. Section~\ref{sec:finite} reduces the finite-height problem to random partitions into consecutive integer intervals and applies the reduction to a family of injective tensor powers.

\subsection{Products and closed order ideals}

Kakutani's representation theorem \cite{Kakutani} connects abstract AM-spaces with lattices of continuous functions. Goullet de Rugy's homogeneous representation \cite[Corollary~1.31]{Rugy} uses lattice homomorphisms as parameters. Lacey \cite[proof of Theorem~5]{Lacey} describes how weak-star limits of positive extreme points lie on extreme rays. We use the norms of such limits. If a net of unit lattice homomorphisms converges weak-star to $t$ times a unit lattice homomorphism, $0<t<1$, one clipping step gives the sharp bound
\[
                        h(X)\ge\frac{1+t}{1-t+2t^2}.
\]
It follows that the AM-spaces with $h(X)=1$ are precisely the spaces lattice isometric to $C_0(S)$ for some locally compact Hausdorff space $S$.

Birkhoff and Pierce \cite{BP} introduced $f$-algebras. Wickstead \cite{Wickstead} studied multiplication and order on Banach lattices. Muñoz-Lahoz and Tradacete \cite{MT} considered representation in the presence of a positive approximate identity. Muñoz-Lahoz \cite[Theorems~2.4 and~3.7]{ML} represented $f$-algebra products on AM-spaces by weights on lattice homomorphisms and gave criteria for lattice isometry to $C_0(S)$. He showed that an AL-space admits only the zero product exactly when it is atomless. In a general vector lattice an atom suffices for a nonzero product \cite[Corollary~4.4 and Proposition~4.6]{ML}. Yet the atomless AM-space $C[0,1]$ admits pointwise multiplication. His Problem~4.7 asks for a criterion applicable to all AM-spaces.

Theorem~\ref{thm:product} supplies such a criterion. It suffices to find a nonzero closed order ideal whose unit ball is order bounded in the ambient space. The bound may lie outside the ideal. We express this condition in terms of an ideal of index one after an arbitrarily small equivalent AM-renorming of the entire space. Allowing the ideal to depend on the accuracy is essential.

\subsection{From continuous extension to compensation of measures}

Guirao and Kozhushkina \cite{GK} studied the Bishop--Phelps--Bollobás property for numerical radius on complex $\ell_1$. For real $C(K)$, Avilés, Guirao and Rodríguez \cite[Definition~2.1 and Theorems~2.2 and~3.2]{AGR} introduced local compensation of measures, proved that it implies this property and constructed a global compensation function for metrizable compact spaces. They asked about the converse in Section~4.3, question~(b). Kim, Lee, Martín and Roldán \cite[Corollary~4.8]{KLMR} proved the numerical radius property for real $\ell_\infty$ and asked in Question~4.9 whether the Stone--Čech compactification $\beta\N$ of the natural numbers has local compensation.

Every isometric embedding of $C(\beta\N)$ admits a norm-one linear left inverse by the theory of injective spaces due to Nachbin, Goodner and Kelley \cite{Nachbin,Goodner,Kelley}. The corresponding linear selection on the dual is weak-star continuous on each ball. Local compensation further requires domination by the positive part of the input measure, and taking positive parts need not commute with weak-star limits. We put the three-atom configurations of \cite[Lemma~4.4]{AGR} into one continuous family. Ramsey's theorem \cite{Ramsey} fixes a position where mass must be retained. Positive and negative atoms then cancel there in the limit. This gives negative answers to both questions.

Section~\ref{sec:comp} extends the obstruction to every infinite extremally disconnected compact Hausdorff space and computes the three optimal uniform errors obtained by varying the mass and positivity constraints. Amrutam, Dey, Liu and Monika \cite{ADLM} study approximation in operator norm for operators with values in such $C(K)$ spaces. Here the error measures distance to the pointwise compensation sets of a given family. For every nonempty compact $K$ all injective tensor powers of $C(K)$ have index one, whereas local compensation distinguishes metrizable compact spaces from $\beta\N$.

\subsection{Geometric bounds, attainment and compactness}

Three extremal problems yield different upper bounds. At each fixed positive finite codimension the sharp bound for the embedding index is $(5+4\sqrt2)/7$ (Theorem~\ref{fd:sharp}). If $X$ is separable of dimension at least two and $X^*$ is uniformly convex, two radii in a scale integral retain a common norming evaluation, giving a bound strictly below $\Lambda$ (Proposition~\ref{fd:smooth}). For a separable AM-space with supremum $r\in(0,1)$ of the strict shrinkage ratios of unit lattice homomorphisms,
\[
  H(r)\le h(X)\le U(r),\qquad h_\infty(X)=U(r).
\]
Both bounds are attained. See Corollary~\ref{cor:ht} and~\eqref{eq:U} for $H$ and $U$, respectively. Appendix~\ref{app:tensor} determines the range of $(h_n,h_\infty)$ for each fixed $n$ and characterizes the continuity points of $h_\infty$.

Fixing the isomorphism class and the allowable distortion yields another curve. For the $\ell_q$-sum of countably infinitely many nonzero finite-dimensional spaces let $1<p,q<\infty$, $1/p+1/q=1$, and put $D_p=p^{1/p}q^{1/q}$. The least distortion needed to raise the index to $a\in[D_p,\Lambda]$ is
\[
 \left((a/D_p)^q+\bigl(a(\log a-1)_+\bigr)^q\right)^{1/q},
             \qquad s_+=\max(s,0).
\]
The first term comes from the optimal constant in the original norm. The second contributes only above $a=\ee$. Appendix~\ref{app:bm} also treats simultaneous extrema for a space and its dual. Theorem~\ref{fd:strict} for spaces and Theorem~\ref{fd:daug} with its subsequent example for embeddings show that an index of one can coexist with failure of attainment.

For operators we distinguish extension of linear evaluation functions from extension of all continuous positively homogeneous functions. The latter leads to the free AM-space, see \cite{JSLTT,LT}. Appendix~\ref{app:compact} gives geometric criteria on direct sums for detecting compactness in both settings. For linear data one extra real coordinate in a Euclidean sum suffices to test a contraction $S$ for compactness. Precomposing with the canonical quotient and varying the target dual norm as in that appendix, the least parameter admitting a norm-one extension equals $\chi(S)$. For nonzero separable $X$, apply the Euclidean augmentation without the quotient to the identity on $c_0(X)$. The least parameter with $\alpha(V_c)=1$ is $h(X)$, as is the infimum of parameters admitting an actual norm-one extension (Corollary~\ref{cp:recover}). These identities all have Hausdorff measure of noncompactness one, yet their extension thresholds fill $[1,\Lambda]$.

Appendix~\ref{app:g} returns to real $G$-spaces. At index one, the extreme points of the dual ball together with zero are weak-star closed, and conversely. For a separable real $G$-space the whole index is determined by finite trees of changes in norm along the rays through extreme points. At a branching vertex all continuations must use the same preceding data. The same formula applies to operators with separable range satisfying~\eqref{ray:direction}. On free AM-spaces it shows why repeated lifting loses information about compactness. Even for a rank-two operator $S$, the second lift already has factorization constant $\Lambda\|S\|$.

\section{The homogenization index for selections}\label{sec:base}

Unless otherwise indicated, Banach spaces are real and nonzero. We denote the closed unit ball and unit sphere by $B_X$ and $S_X$, respectively, and write $K_X=B_{X^*}$ with the weak-star topology. Let $\N=\{1,2,\ldots\}$. For a compact Hausdorff space $K$, let $C(K)$ be the real continuous functions with the supremum norm. By the Riesz representation theorem we identify $M(K)=C(K)^*$ with the finite regular signed Borel measures in the total variation norm. We write $\delta_s$ for the unit point mass at $s$. A continuous map $A:K\to L$ induces the pushforward $(A_\#\mu)(F)=\mu(F\circ A)$, a weak-star continuous linear contraction.

\begin{definition}\label{def:h}
For a linear isometry $i:X\to Y$, a \emph{selection} for $i$ is a weak-star continuous map $\Phi:K_X\to Y^*$ satisfying $i^*\Phi(\xi)=\xi$. It is \emph{homogeneous} if $\Phi(r\xi)=r\Phi(\xi)$ whenever $\xi,r\xi\in K_X$ and $r\in\R$. Put
\[
 z(i)=\inf_{\Phi\ \text{selection}}\|\Phi\|_\infty,\qquad
 p(i)=\inf_{\Phi\ \text{homogeneous selection}}\|\Phi\|_\infty,\qquad
 \|\Phi\|_\infty=\sup_{\xi\in K_X}\|\Phi(\xi)\|.
\]
The infimum of the empty set is $+\infty$. If $z(i)<\infty$, set $h(i)=p(i)/z(i)$, and define
\[
                     h(X)=\sup_{i:\,z(i)<\infty} h(i).
\]
\end{definition}

A weak-star compact image is pointwise bounded, so every selection has finite uniform norm by uniform boundedness. Since $\|i^*\|=1$, we have $1\le z(i)\le p(i)$. A homogeneous selection extends uniquely by homogeneity to the whole dual. For $\xi\in X^*$ choose $R>0$ with $R\ge\|\xi\|$ and set the value equal to $R\Phi(\xi/R)$. Homogeneity on the ball makes this independent of $R$. One $R$ works on each bounded ball, so the extension is weak-star continuous there, with $\|\Phi(\xi)\|\le\|\Phi\|_\infty\|\xi\|$. We use this growth estimate only for homogeneous selections.

\begin{proposition}[Canonical embedding and monotonicity]\label{prop:basic}
Let $j_X:X\to C(K_X)$ be the evaluation embedding, $j_Xx(\xi)=\xi(x)$. Then
\begin{equation}\label{eq:canonical}
             z(j_X)=1,\qquad h(X)=p(j_X).
\end{equation}
If $A:E\to X$ and $B:X\to E$ are bounded linear maps with $BA=\id_E$, then
\begin{equation}\label{eq:mon}
                     h(E)\le\|A\|\|B\|h(X).
\end{equation}
\end{proposition}

\begin{proof}
Hahn--Banach makes $j_X$ isometric, and $\xi\mapsto\delta_\xi$ is an ordinary selection of norm one. For a selection $\Psi$ for $i$ put
\[
                 (Ty)(\xi)=\Psi(\xi)(y)\qquad(y\in Y).
\]
This defines a bounded linear operator $T:Y\to C(K_X)$ with $Ti=j_X$ and $\|T\|=\|\Psi\|_\infty$. Conversely, any such $T$ yields a selection of the same norm by $\xi\mapsto T^*\delta_\xi$. For a homogeneous selection $\Phi$ for $j_X$, the composition $T^*\Phi$ is a homogeneous selection for $i$. Taking the two infima yields $p(i)\le z(i)p(j_X)$. Taking $i=j_X$ now gives~\eqref{eq:canonical}.

A canonical selection takes values $\Phi(\xi)\in M(K_X)$ satisfying the barycenter identity
\begin{equation}\label{eq:bary}
                   \int_{K_X}\eta(x)\dd\Phi(\xi)(\eta)=\xi(x)
                   \qquad(x\in X).
\end{equation}
Put $\alpha=\|A\|,\ \beta=\|B\|$, both positive. For $\xi\in K_E$ set
\[
            \Psi(\xi)=\alpha\beta
                  (A^*/\alpha)_\#\Phi(B^*\xi/\beta).
\]
Since $A^*B^*=\id_{E^*}$, testing~\eqref{eq:bary} on $Ax$ for $x\in E$ gives barycenter $\xi$ for $\Psi(\xi)$. This construction preserves weak-star continuity and homogeneity and gives uniform norm at most $\alpha\beta\|\Phi\|_\infty$. Taking the infimum gives~\eqref{eq:mon}.
\end{proof}

This description also relates ordinary selections to operator extension. Given $\Psi$ as above and a contraction $D:X\to C(L)$ with $L$ compact Hausdorff, the formula
\[
           \widetilde D y(s)=\Psi(D^*\delta_s)(y)\quad(s\in L)
\]
extends $D$ along $i$ with $\|\widetilde D\|\le\|\Psi\|_\infty$. For nonzero $D$ of arbitrary norm, normalize first and multiply back by $\|D\|$. In the converse direction it suffices to extend $j_X$. This is the selection criterion in \cite[Proposition~2.4]{Kalton}.

By~\eqref{eq:mon}, $h$ is invariant under surjective linear isometries. An isomorphism $A$ gives the comparison factor $\|A\|\|A^{-1}\|$ in both directions. In finite dimensions $h(X)=1$. Indeed, write
\[
                   [\eta]=\tfrac12(\delta_\eta-\delta_{-\eta})
                        \qquad(\eta\in K_X).
\]
Then $\Phi(0)=0$ and $\Phi(\xi)=\|\xi\|[\xi/\|\xi\|]$ for $\xi\ne0$ give a norm-one homogeneous selection. Finite dimensionality gives continuity away from zero and the norm estimate gives continuity at zero.

\begin{proposition}[Direct sums]\label{prop:sum}
For any nonempty index set $I$ and family $(X_i)_{i\in I}$ of nonzero spaces, let $X=(\bigoplus_{i\in I} X_i)_{c_0}$ be the supremum-norm sum with coordinate norms vanishing at infinity. Then
\[
                          h(X)=\sup_{i\in I}h(X_i).
\]
Finite $I$ gives the formula for finite maximum sums.
\end{proposition}
\begin{proof}
Each coordinate embedding has a contractive left inverse, so only the upper bound remains. If the supremum is infinite we are done. Otherwise take a finite $M>\sup_i h(X_i)$ and choose canonical homogeneous selections $\Phi_i$ of uniform norm at most $M$. Replacing each measure $\mu$ by
$(\mu-(-\id)_\#\mu)/2$ preserves its barycenter, continuity and homogeneity, does not increase variation, and gives total mass zero.

Write $\xi=(\xi_i)$ in $X^*=(\bigoplus_i X_i^*)_{\ell_1}$, and let $J_i$ denote the dual coordinate embedding. Define
\[
                   \Phi(\xi)=\sum_{i\in I}(J_i)_\#\Phi_i(\xi_i).
\]
The sum of variations is at most $M\sum_i\|\xi_i\|$. The barycenter identity and homogeneity hold termwise. For $F\in C(K_X)$ and $\delta>0$ choose a basic weak-star neighborhood of zero on which $|F-F(0)|<\delta$. Since it is defined by finitely many vectors in $X$, it contains $J_i(K_{X_i})$ for all but finitely many $i$. Subtracting $F(0)$ in each integral bounds the absolute value of this tail by $M\delta$ uniformly on $K_X$. The finite part is weak-star continuous, and hence so is the sum. Let $M$ decrease to the supremum.
\end{proof}

\subsection{Real Grothendieck $G$-spaces and linear left inverses}\label{sec:g}
A real $G$-space is a Banach space linearly isometric to
\begin{equation}\label{g:relations}
 \{f\in C(L): f(s_\alpha)=a_\alpha f(t_\alpha)\quad(\alpha\in I)\},
 \qquad s_\alpha,t_\alpha\in L,\quad a_\alpha\in\R,
\end{equation}
where $L$ is compact Hausdorff \cite[p.~151]{Roy}. The representation includes every function satisfying the relations. A coefficient may be negative, and a zero coefficient prescribes a zero of the function. Write $\mathcal H(X)=C_h(K_X)$ for the closed subspace of continuous real homogeneous functions on $K_X$. Denote the evaluation embedding with this codomain by $j_X^h:X\to\mathcal H(X)$. The map $J_X$ in Appendix~\ref{app:compact} takes values in the larger space of positively homogeneous functions.

For a linear isometry $i:X\to Y$, put
\[
  \lambda(i)=\inf\{\|P\|:P:Y\to X\text{ is bounded and linear},\ Pi=\id_X\}.
\]
Since $\|iP\|=\|P\|$, this is the relative projection constant of the given copy in $Y$.

\begin{proposition}\label{g:extension}
For $M\ge0$ the following are equivalent.
\begin{enumerate}
\item The embedding $i$ admits a real homogeneous selection of uniform norm at most $M$.
\item The operator $j_X^h$ extends along $i$ to a bounded linear operator of norm at most $M$.
\item For every real $G$-space $V$, each bounded linear operator $T:X\to V$ admits an extension $\widetilde T:Y\to V$ with $\|\widetilde T\|\le M\|T\|$.
\end{enumerate}
If $X$ is a real $G$-space, these conditions are also equivalent to the existence of a bounded linear map $P:Y\to X$ with $Pi=\id_X$ and $\|P\|\le M$. In this case
\begin{equation}\label{g:proj}
      p(i)=\lambda(i),\qquad h(X)=\lambda(j_X)=\gamma_C(\id_X),
\end{equation}
where $\gamma_C$ is defined in Appendix~\ref{app:compact}. In each equality the finite infimum is attained on one side if and only if it is attained on the other. For $h(X)$, attainment here refers to a homogeneous selection realizing $p(j_X)$.
\end{proposition}
\begin{proof}
Given a selection $\Phi$ as in (i), send $y$ to the function $\xi\mapsto\Phi(\xi)(y)$ in $\mathcal H(X)$. This gives (ii). Evaluating an extension pointwise gives (i) back.

Suppose $\|T\|\le1$. Represent $V$ as in~\eqref{g:relations} and put $e_s=\delta_s|_V$. Set
\[
          (\widetilde Ty)(s)=\Phi(T^*e_s)(y).
\]
The right-hand side is continuous in $s$ since $\|T^*e_s\|\le1$ and $s\mapsto T^*e_s$ is weak-star continuous. Each relation $T^*e_{s_\alpha}=a_\alpha T^*e_{t_\alpha}$ passes to the output by real homogeneity. Thus $\widetilde Ty\in V$. The formula is linear in $y$, gives $\|\widetilde T\|\le M$ and yields $\widetilde Ti=T$. Scaling deals with every nonzero $T$, and the zero operator has the zero extension. This proves (iii). The space $\mathcal H(X)$ is itself defined by the real proportionality relations on $K_X$, so (iii) implies (ii).

When $X$ is a real $G$-space, take $T=\id_X$. Conversely, a left inverse $P$ gives the selection $\Phi(\xi)=P^*\xi$. Proposition~\ref{prop:basic} and~\eqref{cp:factor} give~\eqref{g:proj}. Each construction preserves the prescribed bound.
\end{proof}

\begin{theorem}\label{g:inverse}
For every nonzero real Banach space $X$,
\begin{equation}\label{g:ratio}
   \lambda(j_X^h)=
      \sup_{i:\,p(i)<\infty}\frac{\lambda(i)}{p(i)} .
\end{equation}
The following conditions are equivalent.
\begin{enumerate}
\item $X$ is a real $G$-space.
\item Every linear isometry $i$ with domain $X$ satisfies $p(i)=\lambda(i)$.
\item $\lambda(j_X^h)=1$.
\item $j_X^h$ admits a contractive linear left inverse.
\end{enumerate}
\end{theorem}
\begin{proof}
Evaluation $\xi\mapsto\delta_\xi|_{\mathcal H(X)}$ is a real homogeneous selection of norm one for $j_X^h$. Composing an extension in Proposition~\ref{g:extension}(ii) with a left inverse of $j_X^h$ gives $\lambda(i)\le\lambda(j_X^h)p(i)$. Take $i=j_X^h$ for equality in~\eqref{g:ratio}. Thus (i) implies (ii), and (ii) implies (iii). The same composition gives (ii) from (iv) at each prescribed bound.

Assume (iii). Write $K=K_X$, $E=\operatorname{ext}K$, $Z=\overline E^{\,w^*}$ and $J=j_X^h$. Choose $P_n:\mathcal H(X)\to X$ with $P_nJ=\id_X$ and $\|P_n\|\le1+\varepsilon_n$, where $0<\varepsilon_n\downarrow0$. First, for each $\theta\in E$ and $f\in\mathcal H(X)$,
\begin{equation}\label{g:point}
                \theta(P_n f)\longrightarrow f(\theta).
\end{equation}
Indeed, every weak-star cluster point of $(P_n^*\theta)$ has norm at most one and agrees with $\theta$ on $JX$. Extend this functional to $C(K)$ without increasing its norm, and let $\mu$ represent the extension. As $\|\theta\|=1$, the variation of $\mu$ is one. Adding the reflection of its negative part to its positive part gives a probability measure with barycentre $\theta$. This measure must be $\delta_\theta$. Otherwise regularity gives a second point in its support. A continuous linear evaluation separates the two points. Splitting the measure at an intermediate value of the evaluation gives two distinct conditional barycentres, contrary to extremality. Integration of odd functions now gives~\eqref{g:point} by weak-star compactness of bounded closed dual balls.

We next obtain uniform convergence on $E$. First let $x_1,\ldots,x_k\in B_X$ and
\[
       g(\xi)=\psi(\xi(x_1),\ldots,\xi(x_k)),
\]
where $\psi:\R^k\to\R$ is real homogeneous and $L$-Lipschitz in the maximum norm, $L>0$. Fix $\theta\in E$, choose $v\in2B_X$ with $\theta(v)=1$, and put
\[
  y_i=(x_i-\theta(x_i)v)/3,\quad
  m(\xi)=\max_i|\xi(y_i)|,\qquad D=g-g(\theta)Jv .
\]
Then $y_i\in B_X\cap\ker\theta$ and $|D(\xi)|\le 3L m(\xi)$. For $0<\delta<1$, choose $u\in B_X$ with $\theta(u)>1-\delta$. Set
\[
 f(\xi)=\operatorname{sgn}(\xi(u))\big(|\xi(u)|-m(\xi)\big)_+ .
\]
This continuous real homogeneous function satisfies $\|f\pm Jy_i\|\le1$. Applying $P_l$ for both signs gives
\[
  |\xi(P_lf)|+m(\xi)\le1+\varepsilon_l
       \qquad(\xi\in K).
\]
Thus $\|J(P_lf)\pm D/(3L)\|\le1+\varepsilon_l$. Applying $\theta P_n$ in turn yields
\[
 |\theta(P_l f)|+|\theta(P_nD)|/(3L)
            \le (1+\varepsilon_n)(1+\varepsilon_l).
\]
With $n$ fixed, let $l\to\infty$ in~\eqref{g:point} and then let $\delta\downarrow0$. We obtain
\begin{equation}\label{g:uniform}
       \sup_{\theta\in E}|\theta(P_ng)-g(\theta)|\le3L\varepsilon_n .
\end{equation}

For the density argument take $A=K$ or $A=Z$, and let $f$ be continuous on $A$ and respect all real proportionality relations there. At any pair $s,t\in A$ a linear evaluation interpolates $f$. For independent points this follows from surjectivity of the corresponding map $X\to\R^2$. For dependent points it follows from the relations, which also force the value at zero to vanish whenever zero belongs to $A$. Fix $\rho>0$ and $s\in A$. As $t$ varies, the open sets on which the interpolants exceed $f-\rho$ cover $A$. Take the maximum of the interpolants in a finite subcover. It agrees with $f$ at $s$ and exceeds $f-\rho$ throughout $A$. Now vary $s$ and take a finite subcover of the open sets on which these maxima are less than $f+\rho$. Take the minimum of the corresponding maxima. Since $A=-A$, passing to the odd part keeps the error at most $\rho$. All the operations can be carried out on $K$. They give functions of the Lipschitz form above, as each evaluation can be normalized and its coefficient absorbed in $\psi$.

Take $A=K$. The uniform bound on the $P_n$ and~\eqref{g:uniform} yield $\theta(P_nf)\to f(\theta)$ uniformly on $E$ for every $f\in\mathcal H(X)$. By Krein--Milman, $E$ is norming, so $(P_nf)$ is a Cauchy sequence in $X$. Its limit defines an operator $P$ with $\|P\|\le1$, $PJ=\id_X$ and
\[
                   \xi(Pf)=f(\xi)\qquad(\xi\in Z).
\]
This proves (iv). Taking $A=Z$ shows that evaluations by elements of $X$ are dense in the space of all continuous functions on $Z$ satisfying the real proportionality relations. Their image is closed by isometry. This gives a representation of the form~\eqref{g:relations} and proves (i).
\end{proof}

\subsection{Injective tensor powers}

For real Banach spaces $E,F$ the injective norm on the algebraic tensor product is
\[
 \left\|\sum_k x_k\otimes y_k\right\|_\varepsilon
    =\sup_{\xi\in K_E,\,\eta\in K_F}
          \left|\sum_k\xi(x_k)\eta(y_k)\right|.
\]
Write $E\ot F$ for the completion and $X^{\widehat\otimes_\varepsilon n}$ for the $n$th injective tensor power. Put
\[
                 h_n(X)=h(X^{\widehat\otimes_\varepsilon n})
                    \quad(n\ge1).
\]
Take $x\in S_X,\ \xi\in S_{X^*}$ with $\xi(x)=1$. Tensoring with $x$ and evaluating the last factor at $\xi$ give contractions whose composition is the identity. By~\eqref{eq:mon},
\begin{equation}\label{eq:powers}
        h_n(X)\le h_{n+1}(X),\qquad h_\infty(X)=\lim_{n\to\infty}h_n(X)
                   \ \text{exists in }[1,+\infty].
\end{equation}

Given a norming subset of each dual unit ball, one may take the supremum only over those subsets in the injective norm. For finite tensor sums, fixing the functionals on all other factors leaves the evaluation of a vector. Replace the balls one at a time and pass to the completion. In particular, injective tensor products distribute over finite maximum sums. The union of the coordinate dual balls is norming, so the natural map is isometric. Its image contains the algebraic tensors in each of finitely many summands, hence is dense and therefore onto.

\section{Optimal homogeneous extension constants}\label{sec:bounds}

\subsection{Differences at two scales}

\begin{theorem}\label{thm:univ}
If $X$ is separable, $j_X$ admits a homogeneous selection of uniform norm at most $\Lambda$. Given any ordinary selection $\Psi$ for $i$, there exists a homogeneous selection of uniform norm at most $\Lambda\|\Psi\|_\infty$. The constant $\Lambda$ is the smallest one valid for all separable spaces.
\end{theorem}
\begin{proof}[Proof of the upper bound]
Let $K=K_X$. Take a dense sequence $(x_n)_{n\ge1}$ in $B_X$ and put $L\xi=(2^{-n/2}\xi(x_n))_{n\ge1}$. Density gives injectivity. On each bounded ball the squared tails tend uniformly to zero, so $L$ is continuous from the weak-star topology to the norm topology of $\ell_2$. Thus $L|_K$ is a homeomorphism onto the compact convex set $LK$. Let $P_{LK}$ be nearest-point projection in the Hilbert space. Symmetry of $LK$ and uniqueness of nearest points make this projection odd. Set
\[
 R=(L|_K)^{-1}P_{LK}L,\qquad F_s(\xi)=sR(\xi/s)\quad(s>0).
\]
The map $R$ is odd, weak-star continuous on bounded balls and equal to the identity on $K$. Thus $\|F_s(\xi)\|\le s$, and $F_s(\xi)=\xi$ for $s\ge\|\xi\|$. For $b>1$ define
\[
 \Psi_b(\xi)=\frac{b+1}{\log b}\int_0^\infty
       \left[\frac{F_{bs}(\xi)-F_s(\xi)}{(b+1)s}\right]\dd s .
\]
The brackets denote the odd part of a point mass, and their argument belongs to $K$. For each test function the scalar integrand is continuous for $s>0$ and bounded in absolute value by the norm of the function. The integral therefore defines a measure by the Riesz representation theorem. The measure in the integrand vanishes for $s\ge\|\xi\|$, giving $\|\Psi_b(\xi)\|\le(b+1)\|\xi\|/\log b$. Since $F_{|r|s}(r\xi)=r F_s(\xi)$ for $r\ne0$, the substitution $s\mapsto |r|s$ and oddness give real homogeneity. Metrizability of $K$ permits the use of dominated convergence on each continuous test function to establish weak-star continuity.

For $\xi\in K$ and $0<\delta<1/b$, evaluation on each $x\in X$ and a change of variables give
\[
 \int_\delta^1 (F_{bs}(\xi)-F_s(\xi))\,\frac{\dd s}{s}
       =\xi\log b-\int_\delta^{b\delta}F_s(\xi)\,\frac{\dd s}{s}.
\]
The last term has norm at most $(b-1)\delta$, so taking $\delta\downarrow0$ gives the barycenter identity. Hence $h(X)\le\Lambda$. Indeed, the derivative of $(1+b)/\log b$ has the sign of $\log b-1-1/b$, which increases strictly from $-2$ to $+\infty$. The unique minimum occurs at $\log b=1+1/b$, where the value is $b$.

Take $b=\Lambda$ and use $T^*\Psi_b$ from Proposition~\ref{prop:basic} for the first two assertions. Corollary~\ref{cor:range} gives sharpness as part of the range calculation. Proposition~\ref{log:sharp} gives a direct proof.
\end{proof}

\subsection{Clipping along a tree}

Let $T_d=\bigcup_{j=0}^d\N^j$, rooted at the empty string, with countably infinitely many successors at each nonleaf. Write $|\sigma|$ for the depth of $\sigma$, $\sigma m$ for its extension by the integer $m\ge1$, and $\sigma\preceq w$ if $\sigma$ is a prefix of $w$.

\begin{lemma}\label{lem:clip}
Let $0<a_0\le\cdots\le a_d=1$ and $t_j=a_j/a_{j+1}$. Assign $\xi_\sigma\in K_X$ to each node of $T_d$ so that at depth $j<d$,
$\xi_{\sigma m}\wk t_j\xi_\sigma$.
On each path from the root to a leaf, write $\sigma_j$ for the node of depth $j$ and $\omega=\sigma_d$ for the leaf. Suppose each leaf carries $x_\omega\in X$ with $|\xi_\omega(x_\omega)|\ge L$. Suppose there are numbers
\[
 R_0\ge R_1\ge\cdots\ge R_{d+1}=0
\]
such that $\|x_\omega\|\le R_0$ and each node at depth $j$ admits a vector $y_{\sigma_j}\in X$ satisfying $\|x_\omega-y_{\sigma_j}\|\le R_{j+1}$ for every leaf below it.

Then every homogeneous selection $\Phi$ for $j_X$ of uniform norm $M$ satisfies
\begin{equation}\label{eq:clip}
 L\le M\sum_{j=0}^d a_j(R_j-R_{j+1})
   =M\left(a_0R_0+\sum_{j=1}^d(a_j-a_{j-1})R_j\right).
\end{equation}
\end{lemma}
\begin{proof} Write $b_j=R_j-R_{j+1}$. At $\sigma_j$ let $s$ be the continuous function assigned to its parent, taking zero at the root for the initial function. Clip each value of $j_X y_{\sigma_j}$ to the interval $[s-b_j,s+b_j]$. The resulting continuous function $s_{\sigma_j}$ depends only on this node and its ancestors.

Fix a leaf $\omega$ below the node and $\eta\in K_X$. The target value is $r=\eta(x_\omega)$. Suppose inductively that the old value differs from $r$ by at most $R_j$. Without clipping the new error is at most $R_{j+1}$. If clipping occurs, the new value lies between the old and proposed values. If it lies between the target and the proposed value, the error is at most that of the proposal. If it lies between the old value and the target, it has moved $b_j$ towards the target, leaving error at most $R_j-b_j=R_{j+1}$. Thus
\[
 \|s_{\sigma_j}-s\|_\infty\le b_j,\qquad
 \|s_{\sigma_j}-j_X x_\omega\|_\infty\le R_{j+1}.
\]
At the leaf we obtain $s_\omega=j_X x_\omega$.

Given $\delta>0$, choose successive nodes starting at the root. Since $s_{\sigma_j}$ is fixed, weak-star continuity and homogeneity allow the next node to be chosen so that
\[
 |\Phi(\xi_{\sigma_{j+1}})(s_{\sigma_j})
       -t_j\Phi(\xi_{\sigma_j})(s_{\sigma_j})|<\delta .
\]
Put $A_j=|\Phi(\xi_{\sigma_j})(s_{\sigma_j})|$. Then $A_0\le Mb_0$ and $A_{j+1}\le t_j A_j+M b_{j+1}+\delta$. At the leaf, $A_d=|\xi_\omega(x_\omega)|\ge L$. Since $\prod_{i=j}^{d-1}t_i=a_j$, iteration gives $L\le M\sum_j a_j b_j+d\delta$. Let $\delta\downarrow0$ and sum by parts.
\end{proof}

The same proof allows successors indexed by arbitrary convergent nets. It even suffices to find a successor with the stated error for the particular function already fixed at each step.

\subsection{Sums of finite-dimensional blocks}

\begin{theorem}\label{thm:blocks}
Let $1<p,q<\infty$ with $1/p+1/q=1$. For any infinite sequence of nonzero finite-dimensional spaces $E_i$,
\[
 X=\left(\bigoplus_{i\ge1}E_i\right)_{\ell_q}
    \quad\Longrightarrow\quad
 h(X)=D_p:=p^{1/p}q^{1/q}.
\]
The infimum for canonical homogeneous selections is attained. As $p$ varies, $D_p$ has maximum $2$, attained only at $p=q=2$.
\end{theorem}
\begin{proof}
Choose a unit vector $e_i$ in $E_i$ and a unit functional $e_i^*$ with $e_i^*(e_i)=1$, viewed in the corresponding coordinates. Fix $0<t<1$ and a height $d$. Form branches from strictly increasing coordinates, starting at $n_0=1$ and allowing every integer $n_j$ larger than its predecessor. Along each path put
\[
  \xi_0=e_{n_0}^*,\qquad
  \xi_j=t\xi_{j-1}+c e_{n_j}^*,\qquad c=(1-t^p)^{1/p}.
\]
Disjoint supports give each functional norm one, and coordinates tending to infinity give the weak-star convergence in the lemma. Put
\[
 x_\omega=\sum_{i=0}^d t^{i-d} e_{n_i},\qquad
 y_{\sigma_j}=\sum_{i=0}^j t^{i-d} e_{n_i},\qquad
 R_j=\left(\sum_{i=j}^d t^{q(i-d)}\right)^{1/q}.
\]
Empty sums are zero and the tail norm is exactly $R_{j+1}$. Direct evaluation gives $\xi_d(x_\omega)=1+dc$. Put $a_j=t^{d-j}$. Since $R_j\le t^{j-d}(1-t^q)^{-1/q}$, inequality~\eqref{eq:clip} yields
\[
 1+dc\le M(1-t^q)^{-1/q}\bigl(1+d(1-t)\bigr).
\]
Letting $d\to\infty$ and then $t\uparrow1$ gives
\[
 M\ge\frac{(1-t^p)^{1/p}(1-t^q)^{1/q}}{1-t}
 \ \longrightarrow\ p^{1/p}q^{1/q}.
\]

For the upper bound, let $K=K_X$. For $\xi=(\xi_i)\in K$ set $r_0=0$ and $r_i^p=\sum_{j\le i}\|\xi_j\|^p$. Define $k(s)=q s^{q-1}$ for $0<s\le1$ and zero elsewhere. For $u>0$ put
\[
 y_i(u,\xi)=\frac{\xi_i}{\|\xi_i\|^p}
       \int_{r_{i-1}}^{r_i}\frac{k(u/v)}{v}\,p v^{p-1}\dd v,
\]
Use zero on zero blocks and at the integration endpoint $v=0$. The measure $p v^{p-1}\dd v$ assigns mass $\|\xi_i\|^p$ to the $i$th interval. Jensen's inequality and the substitution $s=u/v$ give
\[
 \sum_i\|y_i(u,\xi)\|^p
 \le p\int_0^{\|\xi\|}|k(u/v)|^p\frac{\dd v}{v}
 \le p\int_0^1 |k(s)|^p\,\frac{\dd s}{s}
 =p q^{p-1}=D_p^p .
\]
For each $v>0$ the kernel $k(u/v)/v$ integrates to one in $u$. Applying Tonelli's theorem to the nonnegative kernel gives $\int_0^\infty y_i(u,\xi)\dd u=\xi_i$ in each coordinate. Put
\[
                  \Phi(\xi)=D_p\int_0^\infty [y(u,\xi)/D_p]\dd u .
\]
Integrate against each member of $C(K)$. The integrand vanishes for $u>\|\xi\|$, so $\|\Phi(\xi)\|\le D_p\|\xi\|$. The barycenter identity holds first on finitely supported vectors and then by density. For fixed $u>0$ the prefix norms are continuous. Integrals with moving endpoints give continuity at nonzero blocks, and $\|y_i(u,\xi)\|\le(q/u)\|\xi_i\|$ handles zero blocks. The common norm bound and finite dimensionality of the blocks now give weak-star continuity. Measurability in $u$ follows by taking the weak-star limit of the coordinate truncations, which are measurable by their integral formulas. The dual ball is weak-star metrizable by separability, so dominated convergence gives weak-star continuity of $\Phi$. A change of variables for nonzero real $a$ gives $y(|a|u,a\xi)=\operatorname{sgn}(a)y(u,\xi)$ and hence real homogeneity.
Finally, with $s=1/p$ one has $\log D_p=-s\log s-(1-s)\log(1-s)$. Its second derivative is $-1/(s(1-s))$ and its first derivative vanishes at $1/2$, so its maximum is $\log2$.
\end{proof}

\begin{proposition}\label{prop:nonsep}
The $\ell_1$-sum and the $c_0$-sum of any nonempty family of nonzero finite-dimensional spaces admit norm-one canonical homogeneous selections. If $\Gamma$ is uncountable and $1<q<\infty$, then $h(\ell_q(\Gamma))=+\infty$.
\end{proposition}
\begin{proof}
For $c_0$-sums use the construction in Proposition~\ref{prop:sum}. For the $\ell_1$-sum the dual unit ball is the product of the dual unit balls of the blocks. Given $\xi=(\xi_i)$ and $u>0$, set $z_i(u)=\xi_i/\|\xi_i\|$ if $\|\xi_i\|\ge u$ and zero otherwise. Let $\Phi(\xi)=\int_0^1[z(u)]\dd u$. For continuous cylinder functions the integral involves only finitely many jumps and depends continuously on the relevant coordinates by dominated convergence. Continuous cylinder functions are uniformly dense by Stone--Weierstrass. The integral therefore extends to all continuous functions and gives a weak-star continuous family of measures. Coordinatewise integration proves the barycenter identity, substitution of $|r|u$ for $u$ gives real homogeneity, and variation is at most $\|\xi\|$. See also \cite[Theorem~4.4]{Kalton} for the countable case.

Suppose instead that $X=\ell_q(\Gamma)$ has a canonical homogeneous selection $\Phi$ of norm $M$. Extend it as above to the full dual $\ell_p(\Gamma)$, where $1/p+1/q=1$. Put $\theta=1/(2M)$ and
\[
 f_\gamma(z)=\operatorname{sgn}(z_\gamma)(|z_\gamma|-\theta)_+
                  \qquad (z\in K_X).
\]
Here $r_+=\max(r,0)$. Since $f_\gamma$ differs from the coordinate function by at most $\theta$, we have $\Phi(e_\gamma)(f_\gamma)\ge1/2$, where $e_\gamma$ is the dual coordinate vector.

Fix an integer $n\ge1$. On the dual ball of radius $n^{1/p}$, the map $\eta\mapsto\Phi(\eta)(f_\gamma)$ is continuous in the weak-star topology, which is the coordinate topology there. By compactness and uniform continuity there is a finite set $D_\gamma$ containing $\gamma$ such that agreement on $D_\gamma$ forces the values to differ by less than $1/4$. Choose $n$ countably infinite sets successively, each avoiding the union of the $D_\gamma$ for all $\gamma$ in earlier sets. This is possible by uncountability of $\Gamma$. In reverse order choose one point $\gamma_i$ from each set, avoiding the finite sets corresponding to points already chosen. Then $\gamma_i\notin D_{\gamma_j}$ whenever $i\ne j$. Taking $\eta=\sum_{i=1}^n e_{\gamma_i}$ yields
\[
  n/4\le\Phi(\eta)\Bigl(\sum_{i=1}^nf_{\gamma_i}\Bigr)
       \le M n^{1/p}\theta^{1-p}.
\]
The last step uses $|f_\gamma(z)|\le \theta^{1-p}|z_\gamma|^p$. Letting $n\to\infty$ gives a contradiction.
\end{proof}

\section{Trees of finite height and injective tensor powers}\label{sec:finite}

\subsection{A finite minimax formula}

A real Banach lattice is a real Banach space with a lattice order compatible with addition and multiplication by nonnegative scalars, such that $|x|\le |y|$ implies $\|x\|\le\|y\|$. Here $|x|=x\vee(-x)$, with $\vee$ and $\wedge$ denoting supremum and infimum. It is an AM-space if $\|x\vee y\|=\max(\|x\|,\|y\|)$ for $x,y\ge0$.

Fix $A=(a_0,\ldots,a_d)$ with $0<a_0<\cdots<a_d=1$ and put $a_{-1}=0$. On $T_d$ define
\[
 u_\sigma(w)=\unit_{\{\sigma\preceq w\}}\,a_{|\sigma|}/a_{|w|},
 \qquad X_A=\overline{\operatorname{span}}\{u_\sigma:\sigma\in T_d\}
       \subset\ell_\infty(T_d).
\]
Let $S$ be any finite prefix-closed subtree containing the root. Adding multiples of generators in order of increasing depth interpolates arbitrary values on $S$. A linear combination of the generators indexed by $S$ takes at each point outside $S$ the value at the nearest ancestor in $S$ times the corresponding weight ratio. This completion commutes with absolute values and does not increase the norm. Thus $X_A$ is a separable AM-space. Each coordinate evaluation $\xi_\sigma$ has norm one, witnessed by $u_\sigma$. Checking on generators and passing by density gives
$\xi_{\sigma m}\wk(a_j/a_{j+1})\xi_\sigma$ for $j=|\sigma|<d$.

In fact $X_A^*$ is isometric to $\ell_1(T_d)$ in these coordinates. Finite interpolation gives the norm identity for finitely supported coefficients. From each nonroot coordinate subtract the parent coordinate times $a_{j-1}/a_j$, leaving the root unchanged. The resulting difference operator sends each generator to a coordinate unit vector and has norm at most $2$. Its inverse on finitely supported vectors sums along ancestor chains and has norm at most $d+1$. Thus it is an isomorphism onto $c_0(T_d)$. Its adjoint is onto, so the coordinate functionals have dense linear span in the dual.

Let $\tau$ partition $\{0,\ldots,d\}$ into consecutive integer intervals $[j,k]$. Put
\[
 C_i(\tau)=\sum_{\substack{[j,k]\in\tau\\ j\le i}}(a_{j-1}+a_k).
\]
Bid the amounts $a_k$ at successive right endpoints $k$. The cost $C_i$ is the first bid reaching $a_i$ plus twice the sum of all earlier bids. Let $\mathcal P$ consist of all probability distributions on the partitions, and let $\Delta_d$ be the probability simplex on $0,\ldots,d$.

\begin{theorem}\label{thm:finite}
The canonical embedding of $X_A$ admits a linear left inverse whose norm equals
\begin{equation}\label{eq:finite}
 h(X_A)=\min_{\pi\in\mathcal P}\max_{0\le i\le d}
                \frac{\mathbb E_\pi C_i(\tau)}{a_i}
       =\max_{\lambda\in\Delta_d}H_d(\lambda).
\end{equation}
The following finite recursion computes $H_d$. For $\lambda\in\Delta_d$ set
\begin{equation}\label{eq:dyn}
 \begin{aligned}
 R_j&=\sum_{i=j}^d\frac{\lambda_i}{a_i}\quad(0\le j\le d),
      &R_{d+1}&=0,\\
 H_k&=\min_{0\le j\le k}\{H_{j-1}+(a_{j-1}+a_k)R_j\}\quad(0\le k\le d),
      &H_{-1}&=0 .
 \end{aligned}
\end{equation}
\end{theorem}
\begin{proof}
Give the edge from $j-1$ to $k$ weight $(a_{j-1}+a_k)R_j$. Each directed path from $-1$ to $d$ determines a partition and conversely. Summing $\sum_i\lambda_i C_i(\tau)/a_i$ by intervals gives the length of the path, so $H_d$ is its minimum. The minimax theorem for finite zero-sum games equates the last two expressions in~\eqref{eq:finite}.

For the lower bound note that $0=H_{-1}\le H_0\le\cdots\le H_d$. Indeed, given a path to $k$, remove its last interval if it is a singleton. Otherwise reduce the final right endpoint to $k-1$. Neither operation increases the cost. Also, by~\eqref{eq:dyn},
\[
 H_l\le a_lR_0,\qquad
 0\le H_m-H_l\le(a_l+a_m)R_{l+1}\qquad(0\le l<m\le d).
\]
For each $j$ the intervals
\[
             [H_l-a_lR_{j+1},\,H_l+a_lR_{j+1}]\qquad(j\le l\le d)
\]
intersect pairwise since $R_{l+1}\le R_{j+1}$. A finite family of pairwise intersecting intervals on the real line has a common point, say $c_j$. In particular $c_d=H_d$.

Along each path put
\[
 x_\omega=\sum_{i=0}^d\frac{H_i-H_{i-1}}{a_i}u_{\sigma_i},\qquad
 y_{\sigma_j}=\sum_{i=0}^{j-1}\frac{H_i-H_{i-1}}{a_i}u_{\sigma_i}
                     +\frac{c_j-H_{j-1}}{a_j}u_{\sigma_j}.
\]
For a node $w$ of depth $k$, let $l$ be the depth of its longest common prefix with the leaf. Then $x_\omega(w)=H_l/a_k$, of modulus at most $R_0$. For $l<j$ the approximation is exact. For $l\ge j$ the error is $|H_l-c_j|/a_k\le R_{j+1}$. The target at the leaf is $H_d$. Lemma~\ref{lem:clip} yields
\[
 H_d\le M\sum_{j=0}^d a_j(R_j-R_{j+1})=M\sum_{j=0}^d\lambda_j=M.
\]
This holds for every $\lambda$, proving the lower bound.

For the upper bound put $K=B_{X_A^*}$ and $F_o(\eta)=(F(\eta)-F(-\eta))/2$. Define $P_\tau F$ for a partition $\tau$ as follows. At a node $\sigma_i$ of depth $i$, write $b_l=a_l\xi_{\sigma_l}$ along its ancestor chain, set $b_{-1}=0$, and put
\begin{equation}\label{eq:leftinv}
 (P_\tau F)(\sigma_i)
 =\frac{1}{a_i}\sum_{\substack{[j,k]\in\tau\\j\le i}}
       (a_{j-1}+a_k)\,
       F_o\left(\frac{b_{\min(i,k)}-b_{j-1}}{a_{j-1}+a_k}\right).
\end{equation}
All evaluation points belong to $K$ because $\|b_{\min(i,k)}\|\le a_k$. Thus this coordinate is bounded in modulus by $C_i(\tau)\|F\|_\infty/a_i$. For $F=j_{X_A}x$ the terms telescope to $x(\sigma_i)$.

We verify that the output belongs to $X_A$. For a finite prefix-closed subtree $S$ containing the root, let $B_S$ complete values from the nearest ancestor. If $\sigma_r$ is the nearest ancestor in $S$ of $\sigma_i$, the completed value is $a_r x(\sigma_r)/a_i$. This defines a contractive projection. As $S$ exhausts the tree, $B_S x\to x$ in norm since each generator is eventually fixed. Along this path $B_S^*b_l=b_{\min(l,r)}$. In~\eqref{eq:leftinv} applied to $F\circ B_S^*$ the terms with $j>r$ vanish since the odd part vanishes at zero. The remaining terms give
\[
 (P_\tau(F\circ B_S^*))(\sigma_i)=(a_r/a_i)(P_\tau F)(\sigma_r).
\]
The right side belongs to $X_A$ by finite subtree completion. We have $F\circ B_S^*\to F$ uniformly on $K$, first for polynomials in evaluation functions by strong convergence and then in general by Stone--Weierstrass. The uniform bound in~\eqref{eq:leftinv} now implies $P_\tau F\in X_A$.

Average these linear left inverses according to any $\pi$. The result is a left inverse of norm at most $\max_i\mathbb E_\pi C_i(\tau)/a_i$. Its adjoint restricted to $K$ is the desired homogeneous selection. The finite probability simplex is compact, so the minimum is attained. Together with the lower bound this proves~\eqref{eq:finite} and attainment.
\end{proof}

\begin{corollary}\label{cor:ht}
For $0<t<1$ put $E_t=X_{(t,1)}$. Then
\[
 h(E_t)=H(t):=\frac{1+t}{1-t+2t^2}.
\]
\end{corollary}
\begin{proof}There are two partitions. Assign probabilities $\theta$ and $1-\theta$ to two intervals and one interval, respectively. The worst ratio is $\max\{\theta+(1-\theta)/t,1+2t\theta\}$. The two expressions meet at $\theta=(1-t)/(1-t+2t^2)$, giving the result.
\end{proof}

\subsection{Geometric spacing and the optimal uniform bound}

Write $X_{t,d}=X_{(t^d,t^{d-1},\ldots,1)}$ for $0<t<1$. Define
\begin{equation}\label{eq:U}
 U(0)=1,\qquad U(1)=\Lambda,\qquad
 U(t)=\min_{m\ge1}\frac{t^{1-m}+t}{m(1-t)}
                       \qquad(0<t<1),
\end{equation}
where $m$ ranges over positive integers. For fixed $t$ the fraction tends to infinity as $m\to\infty$, so a minimum exists.

\begin{theorem}\label{thm:geo}
The function $U$ is a strictly increasing homeomorphism from $[0,1]$ onto $[1,\Lambda]$. For every $0<t<1$ and $d\ge1$,
\[
 U(t)-\frac{t(1+U(t))}{1+d(1-t)}
      \le h(X_{t,d})< h(X_{t,d+1})<U(t).
\]
\end{theorem}
\begin{proof}
Write $f_m(t)=(t^{1-m}+t)/(m(1-t))$. Taking a common denominator and differentiating give
\[
 \operatorname{sgn}(f_m-f_{m-1})=\operatorname{sgn}(m-1-mt-t^m)
       \quad(m\ge2),\qquad
 f'_m(t)=\frac{1-m+mt+t^m}{m t^m(1-t)^2}.
\]
Let $\alpha_m$ be the root of $mt+t^m=m-1$ in $(0,1)$ for $m\ge2$ and let $\alpha_1=0$. Substituting $\alpha_m$ into the next equation and subtracting the right side from the left gives $(\alpha_m-1)(1+\alpha_m^m)<0$. Thus $\alpha_m$ increases strictly and $1-\alpha_m=(1+\alpha_m^m)/m$ gives $\alpha_m\uparrow1$. Comparison of adjacent terms gives $U=f_m$ on $[\alpha_m,\alpha_{m+1}]$, strictly increasing in each interior. Use $f_1$ directly on the first interval. Writing $u=-\log t$, we get
\[
          U(t)=\frac{u}{\ee^u-1}\min_{m\ge1}\frac{\ee^{mu}+1}{mu}.
\]
As $u\downarrow0$, the discrete minimum tends to $\min_{v>0}(\ee^v+1)/v=\Lambda$. Allowing all positive real values gives the lower bound, and choosing integers with $mu\to\log\Lambda$ gives the upper bound. This proves continuity at the endpoint.

For $a_i=t^{d-i}$ fix $\lambda\in\Delta_d$ and a positive integer $m$, and put $H_k=H_d$ for $k>d$. The first $m$ terms satisfy $H_k\le t^{d-k}R_0$ for $0\le k<m$. For $1\le j\le d$ apply~\eqref{eq:dyn} at the right endpoint $\min\{j+m-1,d\}$ to get
\[
 H_{j+m-1}-H_{j-1}\le (t+t^{1-m})a_jR_j .
\]
Sum both families of inequalities and add. On the left the first $d$ terms cancel, leaving $mH_d$. Using $\sum_{k=0}^{m-1}t^{d-k}=a_0(t^{1-m}-t)/(1-t)$ and $a_0R_0+(1-t)\sum_{j=1}^da_jR_j=1$, we obtain
\[
 m(1-t)H_d\le t^{1-m}+t-2ta_0R_0\le t^{1-m}+t-2t^{d+1},
\]
where $R_0\ge1$ follows from $a_i\le1$. Maximize over $\lambda$ and then choose a minimizing $m$ in~\eqref{eq:U} to obtain the strict upper bound.

For the lower bound, write the successive right endpoints as $i_1,\ldots,i_k=d$ and put $i_0=-1$. Put $m_j=i_j-i_{j-1}$. Count $a_{i_j}$ once for each threshold in its interval and twice for each later threshold. Summing for one list gives
\[
 \begin{aligned}
 (1-t)\sum_{i=0}^d C_i/a_i
 &=\sum_j(t^{1-m_j}-t)+2\sum_j(t-t a_{i_j})\\
 &=\sum_j(t^{1-m_j}+t)-t(C_d+1).
 \end{aligned}
\]
The last step uses $C_d=2\sum_j a_{i_j}-1$. Take an optimal distribution and write $M=h(X_{t,d})$. Since $\sum m_j=d+1$, the expected left side is at most $(1-t)(d+1)M$ and the expected right side at least $(1-t)(d+1)U(t)-t(M+1)$. Rearrangement gives the lower bound.

We finish with a quantitative estimate for inserting a level. Given any scale $A=(a_0,\ldots,a_d)$ and $0<b<a_0$, put $A'=(b,a_0,\ldots,a_d)$. Then
\begin{equation}\label{eq:extra-level}
 h(X_A)\le\left(1-\frac{b(a_0-b)}{1+b}\right)h(X_{A'}).
\end{equation}
Choose an optimal $\lambda$ in~\eqref{eq:finite}, with tails $R_j$ and recursion values $H_j$. Summation by parts gives
\[
       1=\sum_{j=0}^d(a_j-a_{j-1})R_j,\qquad R_0\ge1 .
\]
Keep the old indices and set $a'_{-2}=0$, $a'_{-1}=b$ and $a'_j=a_j$ for $j\ge0$. With $r=R_0/(1+b)$, put
\[
\begin{aligned}
 R'_{-1}&=R_0, & R'_j&=\min\{R_j,r\} &&(0\le j\le d+1),\\
 H'_{-2}&=H'_{-1}=0, & H'_k&=H_k &&(0\le k\le d).
\end{aligned}
\]
For $-1\le j\le k\le d$ we have $H'_k-H'_{j-1}\le(a'_{j-1}+a'_k)R'_j$. For $j=-1$ use $H'_k\le a'_kR_0$. For $j\ge0$ and $R_j\le r$ use the original inequality. In the remaining case use $H'_{j-1}\ge0$ and $(b+a_k)r\ge a_kR_0$. The total mass of the new weights satisfies
\[
  0<D:=\sum_{j=-1}^d(a'_j-a'_{j-1})R'_j
  \le 1-(a_0-b)(R_0-r)\le 1-\frac{b(a_0-b)}{1+b}.
\]
Take $\lambda'_j=a'_j(R'_j-R'_{j+1})/D$. These numbers are nonnegative, sum to one and have tails $R'_j/D$. Induction in the recursion bounds the new terminal value below by $H_d/D$, proving~\eqref{eq:extra-level}. Taking $a_i=t^{d-i}$ and $b=t^{d+1}$ gives strict increase.
\end{proof}

\begin{corollary}\label{cor:range}
The homogenization indices of nonzero separable real Banach spaces fill $[1,\Lambda]$. Every value occurs on a separable real AM-space admitting an optimal canonical homogeneous selection.
\end{corollary}
\begin{proof}
For $1$ take $c_0$. Define $Z_t=(\bigoplus_{d\ge1}X_{t,d})_{c_0}$. Proposition~\ref{prop:sum} and Theorem~\ref{thm:geo} give $h(Z_t)=U(t)$. Combining the optimal selections of Theorem~\ref{thm:finite} as in Proposition~\ref{prop:sum} gives an optimal selection. In fact $Z_t$ is isomorphic to $c_0$, since the block difference operators have norm at most $1+t$ and their inverses have norm at most $1/(1-t)$ by geometric summation. Take $t_j\uparrow1$ and put $Z=(\bigoplus_j Z_{t_j})_{c_0}$. Then $h(Z)=\Lambda$, attained by the selection of Theorem~\ref{thm:univ}. Taking $i=j_Z$ proves sharpness in Theorem~\ref{thm:univ}.
\end{proof}

\subsection{Tensor powers of a tree of height one}

\begin{proposition}\label{prop:power-tree}
For $0<t<1$ and $n\ge1$, the space $E_t^{\widehat\otimes_\varepsilon n}$ is lattice isometric to $X_{t,n}$. In particular $h_n(E_t)$ increases strictly to $U(t)$.
\end{proposition}
\begin{proof}
Give $T_0$ the one-point topology. Recursively let $T_n$ be the one-point compactification of the topological sum of countably many disjoint copies of $T_{n-1}$, with the root as the added point. Each subtree rooted below the root is clopen. These sets separate points and any two are disjoint or nested. Their indicators and the constants therefore span a dense subspace of $C(T_n)$ by Stone--Weierstrass. Write $w(v)=t^{n-|v|}$. Multiplication by $w$ sends $u_\sigma$ to a constant multiple of a subtree indicator, and $t^n\le w\le1$. Thus $X_{t,n}$ is the supremum-norm lattice of functions $f/w$ for $f\in C(T_n)$, since the weight is bounded away from zero.

Let $D=\N\cup\{\infty\}$ be the one-point compactification of the discrete natural numbers. The space $E_t$ corresponds to the weight $w_1(\infty)=t$, $w_1(m)=1$ on $D$. Coordinate evaluations are norming. By the injective norm formula of Section~\ref{sec:base} and uniform density of sums of products, the $n$th tensor power consists of the continuous functions on $D^n$ divided by $\prod_{i=1}^n w_1(s_i)$.

Root $D^n$ at the point with all coordinates infinite. Group the remaining points according to their smallest finite entry $m$ and its first position $i$. The conditions
\[
          s_i=m,\qquad s_j>m\ (j<i),\qquad s_j\ge m\ (j>i)
\]
define clopen sets homeomorphic to $D^{n-1}$ by dropping coordinate $i$ and reindexing the remaining tails. Any compact subset missing the root is covered by finitely many such sets. Recursion gives $D^n\simeq T_n$ with depth equal to the number of finite coordinates. The product weight corresponds to $w$, yielding the asserted lattice isometry. The final claim follows from Theorem~\ref{thm:geo}.
\end{proof}

For example, $h(E_{1/3})=h(E_{1/2})=3/2$, whereas $U(1/3)=2$ and $U(1/2)=5/2$ by the terms $m=1,2$ of~\eqref{eq:U}, respectively. Thus the index alone does not determine the tensor limit.

\subsection{Two isometric copies of the same space}

The trees above also yield optimal linear projections. Let $L$ be the weak-star closure in $K_{X_A}$ of the node evaluations. For each nonroot node $\sigma$, denote its parent by $\sigma^-$ and the corresponding level ratio by $t_\sigma$. Convergence along the siblings gives $t_\sigma\xi_{\sigma^-}\in L$. The evaluation image consists precisely of the functions $g\in C(L)$ satisfying
\[
           g(t_\sigma\xi_{\sigma^-})=t_\sigma g(\xi_{\sigma^-}).
\]
To see sufficiency, let $\sigma$ leave every finite set of nodes. The difference isomorphism gives $\xi_\sigma-t_\sigma\xi_{\sigma^-}\to0$ in the weak-star topology. Thus $g(\xi_\sigma)-g(t_\sigma\xi_{\sigma^-})\to0$, since otherwise a convergent subnet in $L^2$ would have equal limiting coordinates with distinct limiting function values. The differences of the node values belong to $c_0$. Apply the inverse difference isomorphism and use density to recover $g$ on $L$. For a $c_0$-sum, take the one-point compactification of the disjoint topological sum of the representing compacta and impose a zero at infinity. This gives a real $G$-representation. Proposition~\ref{g:extension} therefore yields a linear left inverse of optimal norm for the canonical embedding in each construction of Corollary~\ref{cor:range}.

\begin{example}\label{g:ambient}
Let $c$ denote the space of convergent real sequences with the supremum norm. Numbering the root as coordinate $1$ gives
\[
 E_t=\{x\in c:\lim_n x_n=t x_1\},\qquad 0<t<1.
\]
The natural inclusion $i_0:E_t\hookrightarrow c$ and the linear isometry $i_1:E_t\to c$ constructed below satisfy
\[
      \lambda(i_0)=\frac{2}{1+t^2}>
        \frac{1+t}{1-t+2t^2}=\lambda(i_1)=h(E_t).
\]
Both minima are attained.
\end{example}
\begin{proof}
Put $\ell(x)=\lim_n x_n-tx_1$. The projections onto the natural copy are the maps $x\mapsto x-\ell(x)u$ with $\ell(u)=1$. The norm of the first row is $|1+tu_1|+|u_1|$, and that of row $n\ge2$ is $1+(1+t)|u_n|$. These identities follow from the $\ell_1$ norm of the coordinate and limit evaluations in $c^*$. Hence a projection of norm $M$ satisfies
\[
  1\le|\lim_n u_n|+t|u_1|
      \le (M-1)\left(\frac1{1+t}+\frac{t}{1-t}\right).
\]
Equality holds with $u_1=-(1+t)/(1+t^2)$ and $u_n=(1-t)/(1+t^2)$ for $n\ge2$. See also the general hyperplane formula in \cite[Proposition~2.3]{CMP}.

Set $\alpha=2t/(1+t)$ and $\beta=(1-t)/(1+t)$. Let $i_1x$ have first coordinate $x_1$, followed by the successive pairs
\[
                (x_n,\ \alpha x_1-\beta x_n),\qquad n\ge2 .
\]
Since $\alpha+\beta=1$ and $\alpha-\beta t=t$, this is a linear isometry into $c$. Write $y\in c$ correspondingly as $y_1,(y_n^+,y_n^-)_{n\ge2}$, and put $y_\infty=\lim y$. Set $d=(1-t)/(1-t+2t^2)$ and define
\[
 \begin{aligned}
 (Py)_1&=d y_1+\frac{1-d}{t}y_\infty,\\
 (Py)_n&=td y_1+\left(1-\frac{1-t}{2}d\right)y_n^+
                       -\frac{1+t}{2}d\,y_n^- \quad(n\ge2).
 \end{aligned}
\]
The tail converges to $td y_1+(1-d)y_\infty=t(Py)_1$. Substituting the two entries of each pair gives $Pi_1=\id_{E_t}$. The row norms are $d+(1-d)/t$ and $1+2td$, both equal to $H(t)$. Conversely, since $c$ is a $C(K)$-space, each such left inverse gives a factorization of $\id_{E_t}$. Hence $\lambda(i_1)\ge h(E_t)$ by~\eqref{g:proj}. The difference of the two constants is
\[
           \frac{(1-t)^3}{(1+t^2)(1-t+2t^2)}.
\]
\end{proof}

The same distinction appears on passing from the dual ball to the closure of its extreme points. For a symmetric compact set $A$, write $C_\sigma(A)$ for the continuous odd functions on $A$. Take $K=K_{E_t}$ and $Z=\overline{\operatorname{ext}K}^{\,w^*}$. In $C_\sigma(K)$ the relative projection constant of the evaluation copy is $\lambda(j_{E_t})=H(t)$. Restrict a left inverse in one direction and precompose with the contractive odd-part projection in the other. Write $e_n$ for coordinate evaluation. The dual $E_t^*$ is isometric to $\ell_1$ with unit vectors $(e_n)$. Indeed, extend a functional to $c$ by Hahn--Banach and replace the limit evaluation by $te_1$ to obtain an $\ell_1$ representation. Arbitrary values of modulus at most one on finitely many coordinates occur in $B_{E_t}$, by taking an unspecified first coordinate to be zero and the eventual tail to be $t$ times the first coordinate. This gives isometry on finite sums and hence on $\ell_1$. Thus
\[
             Z=\{\pm e_n:n\ge1\}\cup\{\pm t e_1\}.
\]
As $e_n\wk te_1$, restriction $F\mapsto(F(e_n))_n$ maps $C_\sigma(Z)$ isometrically onto $c$, with the evaluation copy corresponding precisely to $i_0$. For $t=1/2$ the relative projection constant increases from $3/2$ to $8/5$. In fact, suppose that a bounded linear operator $U:C_\sigma(Z)\to C_\sigma(K)$ carries the evaluation function of every $x\in E_{1/2}$ on $Z$ to its evaluation function on $K$. Composing $U$ with a left inverse of norm $3/2$ on $C_\sigma(K)$ gives $8/5\le(3/2)\|U\|$, whence $\|U\|\ge16/15$. These two natural evaluation copies contradict the norm comparison at the end of \cite[Lemma~6, pp.~C5-03--C5-04]{Fakhoury}. The embedding $i_1$ in Example~\ref{g:ambient} illustrates the role of the specified isometry in this comparison.

\subsection{An infinite tree attaining the universal bound}

The finite trees determine the entire range of the index. For a direct proof of sharpness alone, set $b_j=j+1$. The successive differences are all one, so the sum in the clipping estimate can be made harmonic. The corresponding values at the leaves come from
\begin{equation}\label{log:scalar}
                   \Lambda\log s\le 1+s\qquad(s>0).
\end{equation}
Indeed, use $\log u\le u-1$ with $u=s/\Lambda$ and substitute $\log\Lambda=1+1/\Lambda$.

\begin{proposition}\label{log:sharp}
Let $T=\bigcup_{j\ge0}\N^j$. In $\ell_\infty(T)$ put
\[
  v_\sigma(w)=\frac{\unit_{\{\sigma\preceq w\}}}{b_{|w|}},\qquad
  X=\overline{\operatorname{span}}\{v_\sigma:\sigma\in T\}.
\]
Then $X$ is a nonzero separable real Banach space, $h(X)=\Lambda$, and the optimal bound is attained.
\end{proposition}
\begin{proof}
The generating set is countable and the root vector is nonzero. Let $\xi_\sigma$ denote coordinate evaluation. If $|\sigma|=j$, then on each fixed generator $\xi_{\sigma m}=(b_j/b_{j+1})\xi_\sigma$ for all but at most one $m$. The evaluations have norm at most one, so density gives the corresponding weak-star convergence.

Fix a depth $d$. Write $L_j=\Lambda\log b_j$ and let $\sigma_i$ be the ancestor of $\sigma$ at depth $i$. Set
\[
 x_\sigma=\sum_{i=1}^{|\sigma|}(L_i-L_{i-1})v_{\sigma_i},\qquad
 y_\sigma=\begin{cases}
           x_\sigma+v_\sigma,&|\sigma|<d,\\
           x_\sigma,&|\sigma|=d .
          \end{cases}
\]
For a leaf $\omega$ at depth $d$ and $w\in T$, let $k$ be the length of their longest common prefix. Then $x_\omega(w)=L_k/b_{|w|}$. By~\eqref{log:scalar}, $0\le L_k\le1+b_k\le2b_{|w|}$. If $\sigma\preceq\omega$ and $j=|\sigma|<d$, then $x_\omega$ and $y_\sigma$ agree outside the subtree rooted at $\sigma$. Inside that subtree $k\ge j$, so
\[
 |x_\omega(w)-y_\sigma(w)|=\frac{|L_k-L_j-1|}{b_{|w|}}
       \le\frac{b_k}{b_j b_{|w|}}\le\frac1{b_j}.
\]
Here we used $0\le L_k-L_j\le1+b_k/b_j$ and $b_k/b_j\ge1$.

Apply Lemma~\ref{lem:clip} with $a_j=b_j/b_d$, $R_0=2$, $R_{j+1}=1/b_j$ for $j<d$, and $R_{d+1}=0$. Since $\xi_\omega(x_\omega)=L_d/b_d$, multiplication by $b_d$ gives
\[
 \Lambda\log(d+1)\le M\left(2+\sum_{j=1}^d\frac1j\right)
                    \le M(3+\log(d+1)).
\]
For the last inequality sum $1/(j+1)\le\log(j+1)-\log j$ over $1\le j<d$. Letting $d\to\infty$ gives $M\ge\Lambda$. The upper bound in Theorem~\ref{thm:univ} gives equality and attainment.
\end{proof}

\section{Index one and nonzero products on AM-spaces}\label{sec:am}

\subsection{Weak-star limits of lattice homomorphisms}

For a real AM-space $X$ put
\[
 K_X^\ell=\{\phi\in K_X:\phi(|x|)=|\phi(x)|\ (x\in X)\},
 \qquad S_X^\ell=\{\phi\in K_X^\ell:\|\phi\|=1\}.
\]
These are the weak-star compact ball of lattice homomorphisms and its set of unit lattice homomorphisms, respectively. A lattice homomorphism here is a continuous real linear functional preserving lattice operations.

\begin{lemma}\label{lem:representation}
The set $S_X^\ell$ determines both norm and order on $X$. Evaluation on $K_X^\ell$ identifies $X$ with the lattice of all continuous positively homogeneous real functions with the supremum norm.
\end{lemma}
\begin{proof}
The dual norm is additive on the positive cone, since one can take the join of positive unit vectors nearly norming two positive functionals. Given $x>0$, choose by Hahn--Banach a norm-one functional $\phi_0$ norming $x$. Its lattice modulus at $y\ge0$ is $\sup_{|z|\le y}|\phi_0(z)|$. Additivity of the modulus on the positive cone follows from the order interval identity $[-y-z,y+z]=[-y,y]+[-z,z]$ for $y,z\ge0$, obtained by clipping to $[-y,y]$ and taking the remainder. Thus the weak-star compact face of the positive dual ball norming $x$ is nonempty. An extreme point $\phi$ of this face is extreme in the positive dual ball. It is an atom, meaning that $0\le\psi\le\phi$ implies proportionality to $\phi$. Otherwise normalizing $\psi$ and $\phi-\psi$ with their norms as weights would give a nontrivial convex decomposition. If disjoint $a,b\ge0$ both have positive value under $\phi$, then on the positive cone the formula
\[
 \psi(y)=\lim_{n\to\infty}\phi(y\wedge n a)
\]
defines a dominated positive functional not proportional to $\phi$. Indeed, additivity follows from
$(y+z)\wedge n a\le(y\wedge n a)+(z\wedge n a)\le(y+z)\wedge2n a$,
and positive homogeneity follows by cofinality of the truncation parameters. Also $\psi(a)=\phi(a)$ and $\psi(b)=0$. Thus at most one of $x^+=x\vee0$ and $x^-=(-x)\vee0$ has positive value under $\phi$, giving $\phi(|x|)=|\phi(x)|$. Conversely, if $\phi\in S_X^\ell$, any $0\le\psi\le\phi$ vanishes on $\ker\phi$, so $\phi$ is an atom. Applying the norming property to $|x|$ and to the negative part gives the norm and order assertions.

Evaluations are continuous and positively homogeneous. Only nonnegative scalars are required here, and functions may take negative values. Given such a function and two nonproportional points, linear independence gives $x\in X$ interpolating both values. Proportional nonzero lattice homomorphisms are positive multiples of each other, so interpolation at one point suffices. If one point is zero, interpolate at the other. Fix the first point. By compactness, taking the join of finitely many interpolants as the second point varies gives exact agreement at the first and a value above the target minus $\delta$ everywhere. Varying the first point and taking a finite meet also gives a value below the target plus $\delta$ everywhere. Isometry and completeness give surjectivity.

\end{proof}

\begin{theorem}\label{thm:shrink}
Suppose a net $\phi_i\in S_X^\ell$ converges weak-star to $t\theta$ with $\theta\in S_X^\ell$ and $0<t<1$. Then
\begin{equation}\label{eq:shrink}
              h(X)\ge H(t)=\frac{1+t}{1-t+2t^2}>1.
\end{equation}
The bound is sharp for each $t$. Moreover $h(X)=1$ if and only if $X$ is lattice isometric to $C_0(S)$ for some locally compact Hausdorff space $S$. In this case a norm-one linear canonical selection exists.
\end{theorem}
\begin{proof}
Given a canonical homogeneous selection $\Phi$ of uniform norm $M$, put $R=(1-t)/(1+t)$ and $c=1+R$. For $0<\delta<1$ choose positive $x,y_i\in B_X$ with $\theta(x)>1-\delta$ and $\phi_i(y_i)>1-\delta$. Set
\[
        w_i=x\vee y_i,\qquad z_i=(cx+R y_i)\wedge w_i .
\]
We have $\|w_i\|\le1$, $0\le z_i\le w_i$ and $|z_i-cx|\le Rw_i$. The lower estimate in the last inequality follows from $w_i\ge x\ge cx-Rw_i$. By the lattice homomorphism property and $ct+R=1$,
\[
       \liminf_i \phi_i(z_i)
          \ge\min\{(ct+R)(1-\delta),\,1-\delta\}=1-\delta.
\]
Clip $j_X(cx)$ pointwise to $[-1+R,1-R]$ to obtain a fixed function $F$. Since $\|j_Xz_i\|\le1$ and $\|j_Xz_i-j_X(cx)\|\le R$, we have $\|j_Xz_i-F\|\le R$. The barycenter identity and weak-star continuity give
\[
  1-\delta\le t|\Phi(\theta)(F)|+MR\le M\bigl(t(1-R)+R\bigr).
\]
Let $\delta\downarrow0$ and take the infimum over $M$ to obtain~\eqref{eq:shrink}. The root and its immediate successors in $E_t$ from Corollary~\ref{cor:ht} realize equality.

If $h(X)=1$, then $S_X^\ell\cup\{0\}$ is weak-star closed. Indeed any nonzero point of norm below one in the closure would give a net as in~\eqref{eq:shrink}. Thus $S=S_X^\ell$ is locally compact and evaluations belong to $C_0(S)$. On the compact set $S\cup\{0\}$ apply the two-point interpolation of Lemma~\ref{lem:representation} to any continuous function vanishing at zero. Distinct nonzero points are nonproportional, so we obtain a surjective lattice isometry from $X$ to $C_0(S)$. Conversely for $X=C_0(S)$ define
\[
 (PF)(s)=\bigl(F(\delta_s)-F(-\delta_s)\bigr)/2,\qquad F\in C(K_X).
\]
The evaluations $\delta_s$ converge weak-star to zero as $s$ escapes compact sets, hence $PF\in C_0(S)$. Since $\|P\|\le1$ and $Pj_X=\id_X$, the restriction $P^*|_{K_X}$ is a norm-one homogeneous selection.
\end{proof}

\subsection{A closed order ideal criterion}

An order ideal $I$ is a real linear subspace satisfying $y\in I,\ |x|\le |y|\Rightarrow x\in I$. We allow $I=X$. An $f$-algebra product is a positive associative bilinear multiplication $P$ such that for $a,b,c\ge0$,
\[
 a\wedge b=0\ \Longrightarrow\ P(a,c)\wedge b=P(c,a)\wedge b=0.
\]
The zero space admits only the zero product and contains no nonzero order ideal.

\begin{theorem}\label{thm:product}
For a real AM-space $X$ the following four conditions are equivalent.
\begin{enumerate}

\item $X$ admits a nonzero $f$-algebra product.
\item There are a nonzero closed order ideal $J$ and $u\in X_+$ such that $|x|\le\|x\|u$ for every $x\in J$.
\item Some nonzero closed order ideal $I$ admits an equivalent AM-norm $N$ for the given lattice order with $h(I,N)=1$.
\item For every $\varepsilon>0$ there exist an AM-norm $N_X$ on all of $X$ for the given lattice order and a nonzero closed order ideal $I$, which may depend on $\varepsilon$, such that
\[
 \|x\|\le N_X(x)\le(1+\varepsilon)\|x\|\quad(x\in X),
 \qquad h(I,N_X|_I)=1.
\]
\end{enumerate}
In (iv), every nonzero closed order ideal of $I$ also has index one for the new norm and admits a norm-one linear optimal selection.
\end{theorem}

\begin{proof}
(i) implies (ii). Every everywhere-defined positive linear operator $T:X\to X$ is bounded. Otherwise we could choose $x_n\ge0$ with $\|x_n\|\le2^{-n}$ and $\|Tx_n\|\ge n$, contradicting $T(\sum x_n)\ge Tx_n$. Thus $P$ is continuous in each variable for fixed positive values of the other. Taking positive and negative parts and applying uniform boundedness gives joint boundedness. Write $C=\|P\|>0$.

For every $\phi\in S_X^\ell$ there is $0\le c_\phi\le C$ with
\begin{equation}\label{eq:coef}
             \phi(P(x,y))=c_\phi\phi(x)\phi(y).
\end{equation}
Indeed, let $x\ge0$ satisfy $\phi(x)=0$ and take $b\ge0$ with $\phi(b)>0$. The elements $(x-\delta b)^+$ and $(\delta b-x)^+$ are disjoint, and the second has positive value under $\phi$. By the $f$-algebra condition the product of the first with any positive element, in either order, has value zero under $\phi$. Letting $\delta\downarrow0$ and taking positive and negative parts shows that $\phi\circ P$ annihilates $\ker\phi$ in either variable, giving~\eqref{eq:coef}. Inserting a sequence of positive unit ball elements on which $\phi$ tends to $1$ in both variables gives the upper bound.

By positivity and nontriviality choose $x,y\ge0$ with $P(x,y)>0$. Then $a=x+y$ satisfies $P(a,a)>0$. Since $(P(a,a)-\delta a)^+\to P(a,a)$ in norm, take $\delta>0$ small enough that $v=(P(a,a)-\delta a)^+>0$. By~\eqref{eq:coef}, wherever $\phi(v)>0$ we have $\phi(a)>\delta/C$. Let $J$ be the norm closure of the principal ideal generated by $v$. For $x\in J$, $\phi(v)=0$ implies $\phi(x)=0$. Thus $|\phi(x)|\le \|x\|C\phi(a)/\delta$ for all $\phi\in S_X^\ell$. Since $S_X^\ell$ determines order, take $u=Ca/\delta$. The bound $u$ may lie outside $J$.

(ii) implies (iv). Equip the principal ideal $I_u=\{x:|x|\le r u\text{ for some }r\ge0\}$ with $\|x\|_u=\inf\{r\ge0:|x|\le ru\}$. This is a complete AM-space with unit $u$. Indeed, $\|x\|\le\|u\|\|x\|_u$ gives a limit in $X$ for each Cauchy sequence, and the order bounds on tail differences pass to the limit. By Kakutani's unital representation theorem~\cite{Kakutani}, $I_u$ is lattice isometric to $C(K_u)$ for a compact space $K_u$.

On $J$ we have $\|x\|_u\le\|x\|\le\|u\|\|x\|_u$. Hence $J$ is a closed order ideal in $C(K_u)$ and equals $C_0(U)$ for a nonempty open set $U$. Indeed let $U$ be the union of the cozero sets of members of the ideal. Any continuous function with compact support in $U$ is dominated in modulus by a multiple of the sum of the moduli of finitely many functions in the ideal, hence belongs to it. Uniform approximation by compactly supported functions proves the assertion.

Retain $\|\cdot\|$ for the original norm in this representation and let
\[
 c=\inf_{0\ne f\in J}\|f\|/\|f\|_\infty>0.
\]
Choose $f\in J$ with $\|f\|_\infty=1$ and $\|f\|<c(1+\varepsilon)$, then $0<\alpha<1$ with $\|f\|/\alpha\le c(1+\varepsilon)$. Put $V=\{|f|>\alpha\}$ and embed $I=C_0(V)$ in $J$ by extension by zero. This is a nonzero closed order ideal of $X$. For $g\in I$ we have $|g|\le\|g\|_\infty |f|/\alpha$, so
\[
 c\|g\|_\infty\le\|g\|\le(1+\varepsilon)c\|g\|_\infty.
\]
On $I$ put $N_I(g)=(1+\varepsilon)c\|g\|_\infty$. To extend this norm to the whole space set
\[
 q(x)=\sup\{N_I(y):y\in I,\ 0\le y\le |x|\},\qquad
 N_X(x)=\max\{\|x\|,q(x)\}.
\]
We have $q(x)\le(1+\varepsilon)\|x\|$ and $q|_I=N_I$. For $0\le y\le|x+z|$ in $I$, write $y=(y\wedge|x|)+(y-|x|)^+$. The second term is at most $|z|$ and both terms remain in $I$, proving subadditivity. If $x,z\ge0$ and $0\le y\le x\vee z$, then $y=(y\wedge x)\vee(y\wedge z)$. The AM property of $N_I$ and monotonicity give $q(x\vee z)=\max(q(x),q(z))$. Absolute homogeneity and lattice monotonicity follow by definition. Thus $N_X$ is the required equivalent AM-norm and restricts to $N_I$. A scalar multiple of the identity maps the renormed ideal isometrically onto the usual $C_0(V)$, where every nonzero closed order ideal is again a $C_0$-space on an open set. Apply Theorem~\ref{thm:shrink}.

(iv) implies (iii) by restriction for any one $\varepsilon>0$.

(iii) implies (i). By Theorem~\ref{thm:shrink} take a surjective lattice isomorphism $H:I\to C_0(U)$ with $\|Hy\|_\infty\le M\|y\|$. Choose $v\in I_+$ with $Hv$ nonzero and compactly supported. Take $a\in I_+$ with $Ha$ identically one on that support. For $x\ge0$, $x\wedge nv\in I$ and its image vanishes off the support, hence
\[
                  x\wedge nv\le M\|x\|a\qquad(n=1,2,\ldots).
\]
For $\eta\in K_X^\ell$ with $\eta(v)>0$, apply $\eta$ and let $n\to\infty$. Applying the resulting bound to $|x|$ gives $|\eta(x)|\le M\|x\|\eta(a)$ for every $x\in X$, in particular $\eta(a)>0$. Define on $K_X^\ell$
\[
 F_{x,y}(\eta)=
 \begin{cases}
  \eta(v)\eta(x)\eta(y)/\eta(a)^2,&\eta(v)>0,\\
  0,&\eta(v)=0.
 \end{cases}
\]
This is positively homogeneous, and $|F_{x,y}(\eta)|\le M^2\|x\|\|y\|\eta(v)$ gives continuity across the interface. Lemma~\ref{lem:representation} yields a unique $P(x,y)\in X$ representing $F_{x,y}$. Bilinearity, positivity, associativity and both disjointness identities follow pointwise. In particular both triple products have the same squared coefficient at each point. Finally $P(a,a)=v\ne0$.
\end{proof}

\subsection{Two limiting examples}

\begin{example}\label{ex:varideal}
Enumerate the distinct rationals $r_n$ in $[0,1]$, $n\ge1$. Equip $C[0,1]$ with the AM-norm
\[
 \|f\|_w=\max\{\|f\|_\infty,\sup_n(1+2^{-n})|f(r_n)|\}.
\]
Ordinary pointwise multiplication is nonzero. Every nonzero closed order ideal corresponds to a nonempty relatively open set $U$. Put $w(r_n)=1+2^{-n}$ and $w(s)=1$ elsewhere. On the ideal, $w(s)\delta_s$ is a unit lattice homomorphism for $s\in U$. The upper bound is immediate. For the lower bound use a continuous peak function of height one at $s$ supported inside $U$ and avoiding the first $m$ weighted points other than $s$. Let $m\to\infty$.

Take $r_n\in U$ and irrational $s_k\in U$ tending to $r_n$. Then $\delta_{s_k}\to w(r_n)^{-1}(w(r_n)\delta_{r_n})$ weak-star. By~\eqref{eq:shrink}, every nonzero closed order ideal has index strictly greater than one in the original norm.
If one ideal worked for all $\varepsilon$ in Theorem~\ref{thm:product}(iv), applying~\eqref{eq:mon} to the identity between the two norms and letting $\varepsilon\to0$ would contradict this strict inequality.
\end{example}

\begin{example}\label{ex:allpowers}
Take $0<t<1$ and let $T=\N^{<\omega}$ be the tree rooted at the empty string $o$. Write $v^-$ for the parent of $v$ and $vm$ for an immediate successor. Let
\[
 W_t=\{x\in\ell_\infty(T):(x_v-tx_{v^-})_{v\ne o}\in c_0(T\setminus\{o\})\}.
\]
This is a closed linear subspace. Since $\bigl||x_v|-t|x_{v^-}|\bigr|\le|x_v-tx_{v^-}|$, it is a closed sublattice and hence an AM-space in the supremum norm. Each coordinate $\phi_v$ is a unit lattice homomorphism. The witnessing vector $g_v$ takes value $t^{|w|-|v|}$ at $w$ in the subtree rooted at $v$ and zero elsewhere. Its only possible nonzero difference lies on the incoming edge at $v$. Also $\phi_{vm}\to t\phi_v$ weak-star.

Let $P$ be any $f$-algebra product. By~\eqref{eq:coef} its coordinate coefficients $c_v$ lie in $[0,\|P\|]$. The tree limit condition for $P(g_v,g_v)$ gives $t^2 c_{vm}\to t c_v$. Hence $c_v\le t\sup_w c_w$ for all $v$, and taking the supremum forces every coefficient to vanish. Coordinates separate points, so the product is zero.

Let $Y_t=W_t\oplus_\infty\R$. It admits the nonzero product $((x,a),(y,b))\mapsto(0,ab)$. Nevertheless,
\[
                          h_n(W_t)=h_n(Y_t)\quad(n\ge1).
\]
By distributivity in Section~\ref{sec:base}, the $n$th power of $Y_t$ is the finite maximum sum of powers of $W_t$ of orders zero through $n$, the $k$th occurring $\binom nk$ times for $0\le k\le n$. The zeroth power is $\R$. Proposition~\ref{prop:sum} and~\eqref{eq:powers} give the equality.

Take $t_k\downarrow0$ and $Z=(\bigoplus_k W_{t_k})_{c_0}$. Repeating the tree argument at every coordinate using~\eqref{eq:coef} shows that $Z$ admits only the zero product. The map $x\mapsto(x_o,(x_v-tx_{v^-})_{v\ne o})$ is an isomorphism of $W_t$ onto $c_0(T)$ of norm at most $1+t$. Tree recursion bounds the norm of its inverse by $1/(1-t)$. By~\eqref{eq:mon} and $h(c_0)=1$ we get $h(W_t)\le(1+t)/(1-t)$. Thus the condition
\[
 \inf_{\substack{0\ne I\subseteq Z\\ I\ \text{closed order ideal}}} h(I)=1
\]
does not suffice for a nonzero product. Theorem~\ref{thm:product}(iv) requires equality to one in the new norm.\end{example}

\section{Local compensation and optimal uniform errors}\label{sec:comp}

\subsection{Failure of local compensation}

Let $K$ be compact Hausdorff and $\mu=\mu^+-\mu^-$ the Jordan decomposition. Following \cite[Definition~2.1]{AGR}, put
\[
 \Comp(\mu)=
 \begin{cases}
  \{\nu:0\le\nu\le\mu^+,\ \nu(K)=\mu(K)\},&\mu(K)>0,\\
  \{0\},&\mu(K)\le0 .
 \end{cases}
\]
We say $K$ has local compensation if for every weak-star continuous $F:K\to B_{M(K)}$ there is a weak-star continuous $G:K\to B_{M(K)}$ with $G(t)\in\Comp(F(t))$. The entire family $G$ may depend on the entire family $F$.

Such maps $F$ correspond bijectively to linear contractions $T:C(K)\to C(K)$ by $TF_0(t)=F(t)(F_0)$, equivalently $F(t)=T^*\delta_t$. Thus a compensation exists precisely when there is a positive operator $S$ satisfying
\[
             S\unit=(T\unit)_+,\qquad
             S^*\delta_t\le (T^*\delta_t)^+\quad(t\in K).
\]
Indeed, a positive operator has norm $\|S\unit\|$, and when $(T\unit)(t)\le0$ the positive measure $S^*\delta_t$ has total mass zero. The two conditions express exactly the selection requirements.

\begin{theorem}\label{thm:beta}
The space $\beta\N$ does not have local compensation.
\end{theorem}
\begin{proof}
Write $K=\beta\N$. The closure of every $A\subseteq\N$ is clopen in $K$ since its indicator extends continuously. By density this correspondence preserves finite intersections and complements. Use the countable discrete set
$D=\{(i,j,k)\in\N^3:i<j<k\}$
and any bijection with $\N$ to replace the parameter space by $\beta D$. The Stone--Čech universal property gives continuous extensions of the coordinate maps $p_1,p_2,p_3:\beta D\to K$. Define
\[
             F(t)=\frac{\delta_{p_1(t)}+\delta_{p_2(t)}
                                    -\delta_{p_3(t)}}{3}.
\]
The triangle inequality gives $\|F(t)\|\le1$ and the integral of each continuous function varies continuously. Suppose $G$ is a continuous compensation. For $i<j<k$ there exists $a_{ijk}\in[0,1]$ such that
\[
               G(i,j,k)=\frac{a_{ijk}\delta_i+
                                  (1-a_{ijk})\delta_j}{3}.
\]
Color triples according to whether $a_{ijk}\ge1/2$. By the infinite Ramsey theorem~\cite{Ramsey}, there are an infinite set $H\subset\N$ and a fixed $s\in\{1,2\}$ such that for every increasing triple in $H$ its compensation has mass at least $1/6$ at position $s$.

Split $H$ into two infinite sets $A,B$ and take $p\in\overline A\setminus\N$ and $q\in\overline B\setminus\N$. Restrict to increasing triples with entries in $A$ at positions $s$ and $3$ and in $B$ at the remaining position. Their closure in $\beta D$ contains a point $t$ with
\[
                     p_s(t)=p_3(t)=p,\qquad p_{3-s}(t)=q .
\]
Indeed, arbitrary open neighborhoods of the three targets each contain infinitely many integers in the corresponding set, so we may choose three strictly increasing integers successively. Thus the target triple lies in the closure of the coordinate image. The continuous image of the parameter closure is compact and contains the target. Since $\unit_{\overline A}$ is continuous, $G(t)(\overline A)\ge1/6$. Yet $F(t)=\delta_q/3$ has unique compensation $\delta_q/3$, of mass zero on $\overline A$, a contradiction.
\end{proof}

For a real Banach space $X$, put $\Pi(X)=\{(x,\xi)\in S_X\times S_{X^*}:\xi(x)=1\}$. The numerical radius of $T:X\to X$ is $v(T)=\sup_{(x,\xi)\in\Pi(X)}|\xi(Tx)|$. The Bishop--Phelps--Bollobás property for numerical radius requires that for every $\varepsilon>0$ there is $\delta>0$ such that whenever $v(T)=1$, $(x,\xi)\in\Pi(X)$ and $|\xi(Tx)|>1-\delta$, there exist $S$ and $(y,\eta)\in\Pi(X)$ satisfying
\[
       v(S)=|\eta(Sy)|=1,\quad
       \max\{\|S-T\|,\|x-y\|,\|\xi-\eta\|\}<\varepsilon.
\]

We use the convention in \cite[Definition~1.4]{KLMR}. On real $C(K)$ one has $v(T)=\|T\|$, see \cite[after Definition~1.1]{AGR}. Hence \cite[Definition~1.1]{AGR} is equivalent. To derive the formulation above from theirs, use accuracy $\varepsilon/2$, changing $T$ to $-T$ if necessary and changing the sign of the resulting operator back. Conversely, for $0<\varepsilon<1$ apply the formulation above with $\varepsilon'=\min\{\varepsilon/2,1/8\}$ and corresponding threshold $\delta'$. If $\xi(Tx)\ge1-\min\{\delta'/2,1/4\}$, the resulting $\eta(Sy)$ differs from $\xi(Tx)$ by at most $\|S-T\|+\|T\|(\|y-x\|+\|\eta-\xi\|)<3\varepsilon'$. Therefore $\eta(Sy)>0$ and hence $\eta(Sy)=1$.

\begin{corollary}\label{cor:bp}
There exists a compact Hausdorff space $K$ for which real $C(K)$ has the above numerical radius property but $K$ fails local compensation.
\end{corollary}
\begin{proof}
Restriction to $\N$ identifies $C(\beta\N)$ isometrically with real $\ell_\infty$. Combine \cite[Corollary~4.8]{KLMR} with Theorem~\ref{thm:beta}. This answers \cite[Question~4.9]{KLMR} and \cite[Section~4.3, question~(b)]{AGR}.
\end{proof}

\subsection{Extremally disconnected compact spaces}

A compact Hausdorff space $K$ is extremally disconnected if the closure of every open set is open. One example is $\beta\N$, since each open set has the same closure as its intersection with $\N$.

\begin{lemma}\label{lem:ed}
If $K$ is extremally disconnected, every linear contraction into $C(K)$ from a subspace of a real normed space extends to a linear contraction on the whole space. If $K$ is also infinite, there exist continuous maps $j:\beta\N\to K$ and $\pi:K\to\beta\N$ with $\pi j=\id_{\beta\N}$.
\end{lemma}
\begin{proof}
We first prove injectivity \cite{Nachbin,Goodner,Kelley} in this case. For a nonempty uniformly bounded family in $C(K)$, its pointwise supremum $s$ is lower semicontinuous. Put
\[
           u(t)=\inf_{O\ni t}\sup_{v\in O}s(v),
\]
where $O$ runs over open neighborhoods. Then $u$ is upper semicontinuous, while
$\{u>a\}=\bigcup_{b>a}\overline{\{s>b\}}$ is open. Hence $u$ is continuous. It majorizes $s$ and is dominated by every continuous upper bound, so it is the order supremum of the family in $C(K)$.

Let $A:M\to C(K)$ be a linear contraction and $y$ a point outside the subspace $M$. Form the order supremum
\[
       a=\sup_{z\in M}\bigl((Az-\|z-y\|\unit)\vee(-\|y\|\unit)\bigr).
\]
The functions inside the supremum lie between $\pm\|y\|\unit$. For every $z,w\in M$,
$Az-Aw\le\|z-w\|\unit\le(\|z-y\|+\|w-y\|)\unit$ and $Aw+\|w-y\|\unit\ge-\|y\|\unit$. Hence
\[
                Aw-\|w-y\|\unit\le a\le Aw+\|w-y\|\unit .
\]
Defining $Ay=a$ gives by scaling a contractive extension to $M+\R y$. Unions of chains supply upper bounds and Zorn's lemma gives the extension.

Now assume $K$ is infinite. Regularity and extremal disconnectedness give a clopen base. Split an infinite clopen set into two nonempty clopen sets and keep an infinite piece for the next split. This yields pairwise disjoint nonempty clopen sets $U_n$. Put $W=\overline{\bigcup_nU_n}$ and $W_A=\overline{\bigcup_{n\in A}U_n}$ for $A\subseteq\N$. Disjoint open sets have disjoint closures since each closure is open. Thus $A\mapsto W_A$ preserves finite intersections and complements relative to $W$. For $t\in W$ the family $\{A:t\in W_A\}$ is an ultrafilter on $\N$, hence a point $\pi(t)$ of $\beta\N$. The formula $\pi^{-1}(\overline A)\cap W=W_A$ and the clopen base of $\beta\N$ give continuity. Set $\pi=1$ on $K\setminus W$. Choose $t_n\in U_n$ and extend $n\mapsto t_n$ continuously to $j:\beta\N\to K$. The map $\pi j$ is the identity on the dense set $\N$ and hence everywhere.
\end{proof}

Thus for every isometric embedding $i:C(K)\to Y$ with $K$ extremally disconnected, extending $i^{-1}$ from $i(C(K))$ gives a norm-one left inverse, so $p(i)=z(i)=1$. For any nonempty compact Hausdorff $K$, uniform density of sums of products gives
$C(K)^{\widehat\otimes_\varepsilon n}=C(K^n)$ isometrically, so Theorem~\ref{thm:shrink} gives $h_n(C(K))=1$.

\begin{proposition}\label{prop:retract}
Let $L,K$ be compact Hausdorff and $j:L\to K$, $\pi:K\to L$ continuous with $\pi j=\id_L$. For an input family $F$ on $L$, put $\widetilde F(t)=j_\#F(\pi(t))$. Given a weak-star continuous output $\widetilde G$ on $K$, put $G(s)=\pi_\#\widetilde G(j(s))$. Then
\[
 \operatorname{dist}(G(s),\Comp(F(s)))\le
 \operatorname{dist}(\widetilde G(j(s)),\Comp(\widetilde F(j(s)))).
\]
Positivity and the total mass condition are preserved. In particular every infinite extremally disconnected compact Hausdorff space fails local compensation.
\end{proposition}
\begin{proof}
The map $j$ is a homeomorphism onto a closed subset. Thus $(j_\#\mu)^+=j_\#\mu^+$, and $\pi_\#\Comp(j_\#\mu)=\Comp(\mu)$ follows from the definition. Contractivity of pushforward gives the distance bound. In particular an exact compensation pushes forward to an exact compensation. Combine Lemma~\ref{lem:ed} and Theorem~\ref{thm:beta} for the last assertion.
\end{proof}

\subsection{Exact values of three errors}

For weak-star continuous $F,G:K\to B_{M(K)}$ put
\[
      D(F,G)=\sup_{t\in K}\operatorname{dist}(G(t),\Comp(F(t))).
\]
Distance is in the total variation norm. For $0\le m\le1$ restrict the inputs to $F(t)(K)=m$. Put $d_i(K,m)=\sup_F\inf_G D(F,G)$. All outputs are weak-star continuous maps into $B_{M(K)}$. Class zero has no further constraint. Class one requires $G(t)(K)=(F(t)(K))_+$ and class two also requires $G(t)\ge0$. Removing the constant-mass assumption on the input while retaining the output constraints defines $d_i(K)$.

\begin{theorem}\label{thm:error}
For every infinite extremally disconnected compact Hausdorff space $K$,
\[
\begin{array}{c|c|c}
 i & d_i(K,m) & d_i(K)\\ \hline
 0 & m(1-m)/(1+m)   & 3-2\sqrt2\\
 1 & 2m(1-m)/(1+3m) & 2/9\\
 2 & 2m(1-m)/(1+m)  & 6-4\sqrt2
\end{array}
\]
For each fixed $m$ one input realizes the worst values in all three rows. With variable mass a single input also realizes all values in the final column.
\end{theorem}

\begin{proof}[Proof of the upper bounds]
By Lemma~\ref{lem:ed} extend the identity of $C(K)$ to a linear contraction $P:\ell_\infty(K)\to C(K)$. Since $P\unit=\unit$, for $0\le g\le\unit$ we have $\|\unit-Pg\|\le1$, so $P$ is positive. For $x\in C(K)$ put
\[
          Ux=P\bigl(t\mapsto F(t)^+(x)\bigr),\qquad
          Vx=P\bigl(t\mapsto F(t)^-(x)\bigr).
\]
Both operators are positive, $U-V=T$ and $U\unit+V\unit\le\unit$. Write $U_t=U^*\delta_t,\ V_t=V^*\delta_t$. These families are weak-star continuous. At a fixed point write $\mu=F(t)$. By minimality of the Jordan decomposition there is a positive measure $H_t$ such that
\[
             U_t=\mu^++H_t,\qquad V_t=\mu^-+H_t.
\]
If $m=\mu(K)\le0$, set all three outputs to zero. Now let $m>0$ and write
\[
 p=\mu^+(K),\quad n=\mu^-(K),\quad h_0=H_t(K),\quad
 P_0=(1+m)/2,\quad N=(1-m)/2,\quad f=N/P_0.
\]
Then $p-n=m$, $n+h_0\le N$ and $p+h_0\le P_0$. In each row we compare with the compensation $(m/p)\mu^+$.

Without additional constraints set $G_0(t)=(m/P_0)\mu$, whose norm is at most both $1$ and $2m$. As $p\le P_0$, the distance to the chosen compensation is
\[
                     m-(m/P_0)p+(m/P_0)n=mf .
\]
This bound holds for every compact Hausdorff space.

Under the mass constraint put
\[
  a=\frac m{m+V_t(K)/2},\qquad G_1(t)=a(U_t-V_t/2).
\]
Then $a\le1$, the total mass is $m$, and the norm is at most $1$. Also
$\|G_1(t)\|\le a(m+3V_t(K)/2)\le3m$. Expanding $U_t,V_t$, the distance to the chosen compensation is at most
\[
 |ap-m|+\tfrac a2(n+h_0)=a\max(n,h_0)
       \le\frac{mN}{m+N/2}=\frac{2m(1-m)}{1+3m}.
\]
Here $ap-m=a(n-h_0)/2$ and we used monotonicity of $r\mapsto mr/(m+r/2)$.

With positivity also imposed let $G_2(t)=mU_t/U_t(K)$. It has norm $m$ and distance to the chosen compensation at most
\[
                  \frac{2mh_0}{p+h_0}\le\frac{2mN}{m+N}=2mf .
\]
Each formula is weak-star continuous for $m>0$, since the denominators involve only continuous total masses. The bounds $2m,3m,m$ give continuity at the transition to zero. Thus the upper estimates also hold pointwise for variable mass.
\end{proof}

\begin{lemma}\label{lem:thin}
Put $K=\beta\N$. For a positive integer $d$ let $[\N]^d$ denote the collection of all $d$-element subsets. Assign to each $J\in[\N]^d$ a measure $\sigma_J$ on $K$ of variation at most one. For every $\epsilon>0$ there is an infinite set $H\subset\N$ such that
\begin{equation}\label{eq:thin}
        |\sigma_J|(\overline H\setminus J)\le\epsilon
                              \qquad(J\in[H]^d).
\end{equation}
\end{lemma}

\begin{proof}
Take an uncountable family of pairwise almost disjoint infinite subsets of the natural numbers, meaning that distinct sets have finite intersection. For instance, encode finite binary strings by natural numbers and take the prefixes of each infinite binary sequence. Their Stone--Čech remainders are pairwise disjoint since taking closures of subsets of the natural numbers preserves finite intersections. Each finite measure has positive variation on at most countably many remainders. There are only countably many $J$, so choose an infinite set $H_0$ such that all the measures have zero variation on $\overline{H_0}\setminus\N$.

Choose $h_1<h_2<\cdots$ recursively in $H_0$, retaining an infinite tail at each stage. At stage $s$, for each $A\subset\{h_1,\ldots,h_{s-1}\}$ with $|A|\le d$, color the $(1+d-|A|)$-element subsets of the candidate tail according to whether
\[
       |\sigma_{A\cup B}|(\{i\})\le\epsilon 2^{-s},
       \quad i=\text{least element},\quad B=\text{remaining elements}.
\]
Apply the infinite Ramsey theorem~\cite{Ramsey} successively to make all finitely many colorings constant on an infinite tail. The bad color cannot persist. Indeed, choose $B$ in this tail with more than $2^s/\epsilon$ distinct choices of $i$ preceding it, contradicting the variation bound on one measure. If $B$ is empty use arbitrarily many $i$ directly. Take the least element of the homogeneous set as $h_s$ and retain the rest for the next step.

Put $H=\{h_s:s\ge1\}$. For each $h_s\notin J$, use the earlier and later elements of $J$ as $A,B$ respectively to bound variation at that point by $\epsilon 2^{-s}$. Summing and using zero variation on the remainder gives~\eqref{eq:thin}.
\end{proof}

\begin{proof}[Lower bounds and attainment in Theorem~\ref{thm:error}]
By Proposition~\ref{prop:retract} and Lemma~\ref{lem:ed}, it suffices to construct inputs on $K=\beta\N$. Fix $0<m<1$ and put $P_0=(1+m)/2$, $N=(1-m)/2$, $f=N/P_0$ as before. For each integer $k\ge1$ put
\[
  l=\lfloor kf\rfloor,\quad \gamma=N-lP_0/k,\quad
  \theta=(k-l)/k,\quad d=k+l+\unit_{\{\gamma>0\}}.
\]
Regard the members of $[\N]^d$ as increasing tuples $J=(j_1,\ldots,j_d)$. Define
\[
 F(k,J)=\frac {P_0}k\sum_{a=1}^k\delta_{j_a}
       -\frac {P_0}k\sum_{a=k+1}^{k+l}\delta_{j_a}
       -\gamma\delta_{j_d}.
\]
The tagged pairs $(k,J)$ form a countable discrete parameter set. Fix a bijection with $\N$ and extend $F$ to $\beta\N$. The weak-star unit ball is compact and total mass is continuous, so the resulting input has mass $m$ everywhere.

Given any admissible output $G$, let $D=D(F,G)$. Fix $k$ and abbreviate $G_J=G(k,J)$ and $A_J=\sum_{a=1}^kG_J(\{j_a\})$, a signed sum. Among the first $k$ positions select $k-l$ of least total mass and call their index set $S_J$. Comparing averages gives
\[
                \sum_{a\in S_J}G_J(\{j_a\})\le\theta A_J .
\]
Given $\epsilon>0$, apply Lemma~\ref{lem:thin} first to $\sigma_J=G_J$. Then color by $S_J$ and use Ramsey's theorem to obtain an infinite set $H$ satisfying~\eqref{eq:thin} on which $S_J$ is constant, say $S$.

Split $H$ into two infinite sets $H_p,H_q$ and choose $p,q$ in their respective remainders. Take the entries at positions in $S$ from $H_q$ and all others from $H_p$. The parameter block for fixed $k$ has clopen closure, and the coordinate maps extend to this closure. By the compact image argument in Theorem~\ref{thm:beta}, the prescribed tuples have a limit parameter $t$ with all entries in $S$ equal to $q$ and the remaining entries equal to $p$. As $(k-l)P_0/k=m+\gamma$,
\[
                  F(t)=(m+\gamma)\delta_q-\gamma\delta_p,
                  \qquad \Comp(F(t))=\{m\delta_q\}.
\]
All subsequent passages to $t$ use indicators of fixed clopen sets.

For class zero use $g=\unit_{\overline{H_q}}-\unit_{\overline{H_p}}$. At a discrete parameter the compensation is supported on the first $k$ positive atoms and has mass $m$. Thus the variation of $G_J$ outside these atoms is at most $D-|A_J-m|$, by adding the variations on the two parts and taking the infimum over compensations. Consequently
\[
   G_J(g)\le (2\theta-1)A_J+D-|A_J-m|\le(2\theta-1)m+D .
\]
Pass to $t$ and use $G(t)(g)\ge m-D$ to get $D\ge m(1-\theta)$.

For class one the difference of the output and any compensation has total mass zero. The norm of a zero-mass measure is at least twice the absolute value of its mass on any set. Testing first on the union of the first $k$ atoms gives $A_J\le m+D/2$. By~\eqref{eq:thin},
\[
 G_J(\overline{H_q})\le\theta A_J+\epsilon
            \le\theta(m+D/2)+\epsilon .
\]
Testing on $\overline{H_q}$ at $t$ gives $m-D/2\le\theta(m+D/2)+\epsilon$. Letting $\epsilon\downarrow0$ yields $D\ge2m(1-\theta)/(1+\theta)$. For class two positivity gives $A_J\le m$ and the same argument gives $D\ge2m(1-\theta)$.

The same input contains all $k$. Letting $k\to\infty$ gives $\theta\to1-f$ and the three lower bounds. The endpoint cases $m=0,1$ follow from the upper bounds. The derivatives of $m(1-m)/(1+m)$ and $2m(1-m)/(1+3m)$ are, respectively,
\[
        \frac{1-2m-m^2}{(1+m)^2},\qquad
        \frac{2(1-2m-3m^2)}{(1+3m)^2}.
\]
Thus rows one and three have maxima at $\sqrt2-1$ and the middle row at $1/3$. Place the examples of these two masses on two infinite blocks of the parameter set and extend to the compactification to realize the final column simultaneously.
\end{proof}

\clearpage
\appendix
\input{ann-finite.tex}

\input{ann-bm.tex}

\input{ann-tensor.tex}

\input{ann-compact.tex}

\input{ann-gauge.tex}

\input{ann-boundary.tex}
\input{ann-g.tex}

\section*{Author contributions and use of artificial intelligence}
\phantomsection\addcontentsline{toc}{section}{Author contributions and use of artificial intelligence}
Zhennuo Xiang proposed treating the ratio of the optimal homogeneous and ordinary selection bounds and its supremum over embeddings as geometric quantities in their own right. He named the homogenization index and set the research questions and directions of comparison. Section~1 gives the sources for ordinary and homogeneous selections and the canonical embedding. OpenAI Codex assisted with the literature search, constructions, derivation and checking of proofs, finite computations, drafting and revision.

\section*{Formal verification}
\phantomsection\addcontentsline{toc}{section}{Formal verification}
Selected results have been formalized in Lean~4 with Mathlib. They include the projection criterion in Theorem~\ref{g:inverse}, the sharp universal bound in Theorem~\ref{thm:univ}, and the finite tree formula in Theorem~\ref{thm:finite}. The formal proofs use the dual of $C(K)$ to represent signed measures. The verification report lists the statements covered and specifies the hypotheses of each formalization.

\end{document}

%% file: ann-finite.tex
\section{Finite codimension, geometric bounds and attainment of infima}\label{app:finite}

\subsection{Two Minkowski functionals in the same direction}

For $i:X\to Y$, let $\mathcal B$ be the set of all weak-star continuous maps from $K_X$ to $B_{Y^*}$, and let $\mathcal B_h$ consist of those maps that are homogeneous. Put
\[
  A=\{i^*\circ F:F\in\mathcal B\},\quad
  A_h=\{i^*\circ F:F\in\mathcal B_h\},\quad J(\xi)=\xi .
\]
Both sets are absolutely convex in the vector space of continuous maps. For any set $D$ put
$\gamma_D(J)=\inf\{r>0:J\in rD\}$ and $r_D(J)=\sup\{s\ge0:sJ\in D\}$. By definition, $J\in rA$ is equivalent to the existence of an ordinary selection of norm at most $r$, and $J\in rA_h$ corresponds to a homogeneous selection with the same bound. Thus for $z(i)<\infty$,
\[
               h(i)=\frac{\gamma_{A_h}(J)}{\gamma_A(J)}
                    =\frac{r_A(J)}{r_{A_h}(J)} ,
\]
where a positive number divided by zero is interpreted as $+\infty$. The index of the space is the supremum of the ratios of these two functionals in the same direction. For $D=A,A_h$, if $\gamma_D(J)<\infty$, then $r_D(J)J\in D$ if and only if the corresponding infimum is attained.

\subsection{The optimal value in each positive finite codimension}

\begin{theorem}\label{fd:sharp}
For every integer $d\ge1$,
\[
       \max_{\operatorname{codim}_Y i(X)=d} h(i)
                          = C:=\frac{5+4\sqrt2}{7}.
\]
The maximum ranges over all isometric embeddings of real Banach spaces. For every $d$ there is a separable example with $z(i)=1$ and $p(i)=C$, both attained.
\end{theorem}
\begin{proof}
Let $H\subset X$ be a closed subspace of codimension $d$ and let $i$ be the inclusion. Fix $\tau=1/C=4\sqrt2-5$. Finite codimension ensures the existence of a bounded projection onto $H$, since we can choose lifts of a basis of the quotient and extend linearly. Take the adjoint of the projection as a weak-star continuous linear right inverse $L:H^*\to X^*$.

First let $F\ne0$ be a finite-dimensional subspace of $H$ and $g:B_{F^*}\to H^\perp$ a norm-continuous odd map. If
\[
         \Phi(\eta)=L\eta+g(\eta|_F),\qquad
                   \|\Phi(\eta)\|\le M\quad(\|\eta\|\le1),
\]
define
\[
 \Psi(\eta)=L\eta+
   \begin{cases}
       \displaystyle\frac{\|u\|}{\tau}\,
                   g\!\left(\frac{\tau u}{\|u\|}\right),&u=\eta|_F\ne0,\\[6pt]
       0,&u=0.
   \end{cases}
\]
The right-hand side is homogeneous over the reals. Finite dimensionality and boundedness of $g$ give continuity, including at $u=0$. Restriction to $H$ recovers $\eta$. We shall prove that $\|\Psi\|\le CM$.

Take $\|\eta\|\le1$ and write $s=\|u\|$. If $s=0$, the original selection already satisfies the required bound. If $s\ge\tau$, then
\[
                     \Psi(\eta)=(s/\tau)\Phi((\tau/s)\eta),
\]
which has norm at most $M/\tau$. In the remaining case $0<s<\tau$, choose $\zeta\in B_{H^*}$ with $\zeta|_F=u/s$ and put
\[
             v_0=\frac{\eta-s\zeta}{1+s},\qquad
             v_\tau=\frac{(1-\tau)\eta+(\tau-s)\zeta}{1-s}.
\]
Both lie in the unit ball, with restrictions to $F$ equal to $0,\tau u/s$, respectively. Since $g(0)=0$ and $L$ is linear, we obtain directly
\[
        \Psi(\eta)=
              \frac{s}{\tau}\Phi(v_\tau)
            +\frac{(\tau-s)(1+s)}{\tau(1-s)}\Phi(v_0).
\]
The coefficients of $\zeta$ cancel, those of $\eta$ add to one, and only $v_\tau$ contributes to the correction term. Both outer coefficients are nonnegative, so
\[
             \frac{\|\Psi(\eta)\|}{M}
             \le 1+\frac{2s(\tau-s)}{\tau(1-s)}.
\]

To explain the constant, temporarily allow any $0<\tau<1$. The right-hand side above is maximal at $s_0=1-\sqrt{1-\tau}$, with value $1+2s_0^2/\tau$. The bound on the other interval is $1/\tau$. The former increases with $\tau$ and the latter decreases. Equating them gives $\tau+2s_0^2=1$. Together with $\tau=2s_0-s_0^2$ this gives $s_0=\sqrt2-1$, so $C$ bounds both expressions.

We now use $\dim H^\perp<\infty$. Take an ordinary selection with $\|\Phi_0\|_\infty=M$ and put $\Phi(\eta)=(\Phi_0(\eta)-\Phi_0(-\eta))/2$, so $\|\Phi\|_\infty\le M$. Set $a(\eta)=\Phi(\eta)-L\eta$. It takes values in $H^\perp$. By weak-star continuity and finite dimensionality, it is continuous from the weak-star compact ball to this subspace with its norm topology.

Given $\epsilon>0$, cover $B_{H^*}$ by finitely many basic weak-star open sets on each of which the oscillation of $a$ is less than $\epsilon$. Let $F$ be the span of the finitely many test vectors, adding a nonzero vector if necessary. These sets are the inverse images of relatively open sets in $B_{F^*}$, which cover $B_{F^*}$ by Hahn--Banach. Choose one value of the map on each nonempty set of the original cover, form a convex combination using a continuous partition of unity subordinate to the corresponding cover of the finite-dimensional ball, and take the odd part. This gives a continuous odd map $g:B_{F^*}\to H^\perp$ satisfying
\[
            \sup_{\eta\in B_{H^*}}\|a(\eta)-g(\eta|_F)\|\le\epsilon .
\]
Thus the preceding construction gives a homogeneous selection of uniform norm at most $C(M+\epsilon)$. Let $\epsilon\downarrow0$ and then take the infimum over $M$ to get $p(i)\le Cz(i)$. In infinite codimension, suppose there is a weak-star continuous linear right inverse such that the difference between some ordinary selection and this inverse has relatively norm-compact image on the unit ball. The same argument bounds $p(i)$ by $C$ times the uniform norm of that selection. Indeed, the two topologies coincide on the norm-compact closure of the image of the difference.

To prove sharpness we first construct a hyperplane. Fix $0<t<1$.
Let
\[
      k=1/t,\qquad a=(k-1)/2,\qquad b=1+a=(k+1)/2,\qquad
                  \unit=(1,1,\ldots)\in\ell_\infty .
\]
On $\R\oplus\ell_\infty\oplus\R$ define
\[
 \begin{split}
      N_0(u,v)&=\max\{|u|,\ \|v\|_\infty/b,\
                         \|v-ku\unit\|_\infty/a\},\\
      N(u,v,s)&=\max\{N_0(u,v),\,|s|,\,\|v-s\unit\|_\infty/a\}.
 \end{split}
\]
These norms are equivalent to the usual product norms. The unit ball of $N$ is weak-star closed under the usual dual pairing, since each bound can be expressed by closed coordinate inequalities. Take $X=\R\oplus\ell_1\oplus\R$ with the polar of this ball as its unit ball. By the bipolar theorem the norm on $X^*$ is precisely $N$. Let $H$ be the hyperplane in the primal space on which the last coordinate vanishes. Restriction thus amounts to dropping $s$. On bounded dual balls the weak-star topology is exactly the topology of coordinatewise convergence, as seen by testing first on finitely supported vectors and then estimating the tails.

If $N_0(u,v)\le1$, then each $v_j$ differs from $ku$ by at most $a$, and $|v_j|\le b=1+a$. Put
\[
                      s=\max(-1,\min(1,ku)).
\]
When $ku>1$, we have $1-a\le v_j\le1+a$. The negative case is analogous. Hence $N(u,v,s)\le1$. This proves both that the quotient norm is $N_0$ and that $z=1$, since the selection is continuous.

Write $\xi=(1,b\unit)$, so $N_0(\xi)=1$. Given a homogeneous selection of uniform norm $M$, denote its last coordinate at $\xi$ by $c$, so $|c|\le M$. Take
\[
             \xi_n=(t,\,tb\unit+(1-t)b e_n).
\]
The $n$th coordinate is $b$, which differs from $kt=1$ by $a$. The other coordinates differ from $1$ by $ta$. Thus $N_0(\xi_n)=1$. We have $\xi_n\to t\xi$ in the weak-star topology. The selected last coordinates $c_n$ must tend to $tc$. Hence
\[
           b-c_n\le aM,\qquad b\le aM+tc\le(a+t)M ,
\]
giving $M\ge b/(a+t)=H(t)$.

Set $M=b/(a+t)$ and take $s=Mu$. Then $1\le M\le k$, the latter inequality following from $tb\le a+t$. Under the constraint $N_0(u,v)\le1$ it suffices by symmetry to consider $u\ge0$. We have
\[
          -a\le v_j-Mu\le \min\{(k-M)u+a,\ b-Mu\}.
\]
The right-hand side is maximal at $u=t$, with value $b-Mt=aM$. Thus $N(u,v,Mu)\le M$. This gives a weak-star continuous linear right inverse whose preadjoint is $(x,y,r)\mapsto(x+Mr,y,0)$, precisely the desired projection. Differentiating gives
\[
      \frac{d}{dt}\frac{1+t}{1-t+2t^2}
                   =\frac{2-4t-2t^2}{(1-t+2t^2)^2}
\]
so at $t=\sqrt2-1$ the maximum is $H(t)=C$.

Finally replace the ambient space in this example by $X\oplus_\infty\R^{d-1}$, embedding $H$ in the first summand. Appending zero coordinates to the output does not increase either uniform norm, and neither does restriction back to $X$ in the reverse direction. Thus the two infima and their attainment are unchanged.
\end{proof}

\subsection{A strict improvement for uniformly smooth norms}

Let $H$ be a separable real Banach space of dimension at least two, and let $Y=H^*$.
For $b>1$ write
\[
   D_b(Y)=
    \sup\{\|v-u\|:\ \|u\|\le1,\ \|v\|\le b,\ 
              \exists x\in S_H,\ u(x)=v(x)=\|u\|\}.
\]
We allow $u=0$.

\begin{proposition}\label{fd:smooth} If $Y$ is uniformly convex, then
\[
                  h(H)\le \inf_{b>1}\frac{D_b(Y)}{\log b}
                                  <\Lambda
\]
\end{proposition}

\begin{proof}

Take an increasing chain $0=E_0\subseteq E_1\subseteq \cdots$ of finite-dimensional subspaces with dense union, choosing $E_1$ one-dimensional and allowing the chain to stabilize later. Let $P_n:H^*\to H^*$ send $\eta$ to the norm-preserving extension of $\eta|_{E_n}$. Strict convexity gives uniqueness, and $P_0=0$. For fixed $n$ this map is weak-star continuous on bounded balls, since the restrictions to $E_n$ converge in norm and every weak-star cluster point is a norm-preserving extension by lower semicontinuity.

For $r>0$ put
\[
 n(r,\eta)=\sup\{n\in\{0\}\cup\N:\|\eta|_{E_n}\|<r\},
 \qquad G_r(\eta)=
 \begin{cases}
 P_{n(r,\eta)}\eta,&n(r,\eta)<\infty,\\
 \eta,&n(r,\eta)=\infty .
 \end{cases}
\]
Then $\|G_r(\eta)\|\le r$ and for $r>\|\eta\|$ we have $G_r(\eta)=\eta$. Also $G_{|c|r}(c\eta)=cG_r(\eta)$ for every nonzero real $c$. For fixed $\eta$, except at the at most countably many radii $r=\|\eta|_{E_n}\|$, the map $G_r$ is weak-star continuous at $\eta$ on bounded balls. For a finite stopping index the strict inequalities on both sides make the index locally constant. For an infinite stopping index and each given $n$, nearby inputs eventually retain all evaluations on $E_n$, so uniform boundedness and density suffice. Measurability in $r$ follows by partitioning according to the countably many possible stopping indices.

If $G_r\ne0$ and the stopping index is finite, take a unit vector in $E_{n(r,\eta)}$ at which the restriction attains its norm with positive sign. Since $G_{br}$ preserves the same value,
\[
                     \|G_{br}-G_r\|\le rD_b(Y).
\]
If $G_r=0$, the same inequality follows from $D_b(Y)\ge b$. Indeed, since $\dim H\ge2$ we may take $u=0$ and choose $x$ in the kernel of a functional of norm $b$. For an infinite stopping index the difference is zero.

In the proof of Theorem~\ref{thm:univ} replace $F_r$ by $G_r$ and the normalization factor $b+1$ by $D_b(Y)$ both in the denominator and in front of the integral. For each limiting input, the pointwise convergence needed for weak-star continuity excludes at most countably many exceptional radii for $r$ and $br$, so dominated convergence still applies. For $r>\|\eta\|$ we have $G_r(\eta)=\eta$. The possible exception at $r=\|\eta\|$ is a single point and does not affect the integral. For $\eta\in K_H$ and $0<\delta<1/b$, evaluating at each $x\in H$ and changing variables again gives
\[
\int_\delta^1 (G_{br}(\eta)-G_r(\eta))\,\frac{\dd r}{r}
=\eta\log b-\int_\delta^{b\delta}G_r(\eta)\,\frac{\dd r}{r}.
\]
The last term has norm at most $(b-1)\delta$, giving the barycenter identity. Thus $h(H)\le D_b(Y)/\log b$.

Define
\[
  \delta_Y(1)=\inf\{1-\|(u+w)/2\|:u,w\in B_Y,\ \|u-w\|\ge1\}>0 .
\]
If $\|u\|\le b/(b+1)$, then $\|v-u\|\le b+1-1/(b+1)$. If $\|u\|>b/(b+1)$, then
\[
           \|u+v/b\|\ge (1+1/b)\|u\|>1.
\]
Applying uniform convexity to $u,-v/b$ gives
\[
        \|u-v\|\le\|u-v/b\|+(1-1/b)\|v\|
                     \le b+1-2\delta_Y(1).
\]
Hence
\[
         D_b(Y)\le b+1-
            \min\{1/(b+1),\,2\delta_Y(1)\}.
\]
Taking $b=\Lambda$ gives the strict inequality.
\end{proof}

\subsection{A space of index one with no optimal homogeneous selection}

\begin{theorem}\label{fd:strict}
Given $\epsilon>0$, the space $c_0$ admits an equivalent norm $\|\cdot\|_X$ satisfying $\|x\|_\infty\le\|x\|_X\le(1+\epsilon)\|x\|_\infty$ for which the dual is strictly convex and $h(X)=1$, yet $j_X$ has no homogeneous selection of uniform norm one.
\end{theorem}
\begin{proof}
Choose $0<\delta_n<1\ (n\ge2)$ so that $P=\prod_{n\ge2}(1-\delta_n)>(1+\epsilon)^{-1}$. It suffices to make the sum less than $1-(1+\epsilon)^{-1}$. For $a\in\ell_1$ define recursively
\[
 \begin{split}
 R_1(a)&=|a_1|,\\
 F_n(s,t)&=(1-\delta_n)(s+t)+\delta_n\sqrt{s^2+t^2}
                      \quad(s,t\ge0),\\
 R_n(a)&=F_n(R_{n-1}(a),|a_n|),\qquad
 N(a)=\lim_{n\to\infty}R_n(a).
 \end{split}
\]
Each finite initial segment defines a norm on the corresponding coordinate space, since $F_n$ is the restriction of an absolute norm to the first quadrant and is increasing in each coordinate. Also $F_n(s,t)\ge s$. Write $P_m=\prod_{n>m}(1-\delta_n)$. Then
\[
 P_m\left(R_m(a)+\sum_{n>m}|a_n|\right)
   \le N(a)\le R_m(a)+\sum_{n>m}|a_n|.
\]
The lower bound follows by successive applications of $F_n(s,t)\ge(1-\delta_n)(s+t)$. Thus $P\|a\|_1\le N(a)\le\|a\|_1$. Since $N$ is the supremum of the norms of the finite initial segments, its unit ball is closed in $\sigma(\ell_1,c_0)$. By the bipolar theorem it is the dual unit ball of the space $c_0$ equipped with the norm $\|x\|_X=\sup_{N(a)\le1}|a(x)|$. Thus
\[
              \|x\|_\infty\le\|x\|_X\le P^{-1}\|x\|_\infty .
\]

The norms on finite initial segments are strictly convex. Consider equality in the triangle inequality at each step. The Euclidean term requires the two pairs of nonnegative numbers to have the same direction, and equality must also hold in both coordinate triangle inequalities. Induction shows that the entire vectors are positively proportional. If two nonzero vectors are not positively proportional, then for some common finite length their initial segments are already nonzero and fail to be positively proportional. The triangle inequality therefore has a strictly positive deficit at that stage. At each subsequent step the deficit is at least the preceding deficit times $1-\delta_n$, since
$F_n(s+d,t)-F_n(s,t)\ge(1-\delta_n)d$.
As $P_m>0$, this deficit persists in the limit.

Fix $m$. The predual corresponding to the norm $R_m(a)+\sum_{n>m}|a_n|$ is the maximum-norm sum of a finite-dimensional space and $c_0$, so it has index one. The two-sided estimate above and~\eqref{eq:mon} give $1\le h(X)\le P_m^{-1}$. Letting $m\to\infty$ yields $h(X)=1$.

In fact, no infinite-dimensional separable space with strictly convex dual admits a weak-star continuous barycentric selection satisfying $\|\mu_z\|\le\|z\|$. Fix a unit vector $u$ in the dual ball. If $j_X^*\mu=u$ and $\|\mu\|\le1$, reflecting $\mu^-$ through the origin and adding it to $\mu^+$ gives a probability measure whose barycenter is the extreme point $u$. This measure must be $\delta_u$. Otherwise some continuous linear evaluation would fail to be almost everywhere constant, and splitting the measure into two parts according to that evaluation would express $u$ as a nontrivial convex combination. A countable dense family of test vectors suffices to separate points. Thus the odd part of $\mu$ must equal $[u]$.

Take $0<\|z\|<1$. Using nonzero dual vectors annihilating the first $n$ terms of a dense sequence, move from $z$ along the corresponding lines to the sphere. This gives unit vectors $u_n\to z$ in the weak-star topology. For the norm above we may take $z=t e_1,\ u_n=t e_1+s_n e_n$ directly, where $0<t<1$ and $F_n(t,s_n)=1$. Thus for any such candidate the odd parts at these sphere points tend to $[z]$, whereas $\|[z]\|=1>\|z\|$. This contradicts $\|\mu_z\|\le\|z\|$.
\end{proof}

\subsection{Hyperplanes in Daugavet spaces}

A space $X$ has the Daugavet property if every rank-one operator $T:X\to X$ satisfies $\|\id+T\|=1+\|T\|$. For the relevant slice methods see \cite{KSSW}. Kania and Lewicki \cite[Corollary~3.3]{KL} gave an attainment criterion for linear projections onto hyperplanes. We extend the attainment criterion to homogeneous selections.

\begin{theorem}\label{fd:daug}
Suppose $X$ has the Daugavet property, $f\in S_{X^*}$, $H=\ker f$, $i:H\hookrightarrow X$ and $q=i^*$. Then $z(i)=p(i)=2$ and $h(i)=1$. The infimum over ordinary selections is always attained. The following three conditions are equivalent.
\begin{enumerate}
\item $i$ admits a homogeneous selection of uniform norm two.
\item There exists $x\in S_X$ with $f(x)=1$.
\item There is a projection of norm two from $X$ onto $H$.
\end{enumerate}
\end{theorem}
\begin{proof}
Fix $y\in X,\ f(y)=1$. For $\eta=qu$ define $L\eta=u-u(y)f$. This is independent of the representative and weak-star continuous, since its value at $x$ is $\eta(x-f(x)y)$.

On $K=B_{H^*}$ define
\[
 l(\eta)=\max\{u(y)-1:u\in B_{X^*},\ qu=\eta\},
 \qquad
 r(\eta)=\min\{u(y)+1:u\in B_{X^*},\ qu=\eta\}.
\]
Each fiber is nonempty and weak-star compact. The maximum is upper semicontinuous and the minimum lower semicontinuous because continuous images of compact sets are closed here. Two representatives in the same fiber differ by a multiple of $f$ of norm at most two, so $l\le r$.

We construct a continuous $c$ with $l\le c\le r$. Start with an error $\varepsilon>0$. At each point choose a value in its closed interval. This value remains in $[l-\varepsilon,r+\varepsilon]$ throughout some neighborhood. Averaging with a finite continuous partition of unity on the compact Hausdorff space yields an error of at most $\varepsilon$ for the resulting continuous approximate selection $c_0$. Intersect the original interval with $[c_0-\varepsilon,c_0+\varepsilon]$. The intersection remains nonempty and retains both semicontinuity properties. Repeat with error $\varepsilon/2$. Halve the error at each step. Since successive functions differ by at most the sum of the two errors, their uniform limit is the desired $c$.

Put $\phi(\eta)=L\eta+c(\eta)f$. For any representative $u$ in the unit ball we have $|c(\eta)-u(y)|\le1$, so $\|\phi(\eta)\|\le2$. On the other hand, choosing $x$ with $f(x)=1,\ \|x\|$ arbitrarily close to one gives a projection $I-f\otimes x$, so $p(i)\le2$.

The Daugavet property implies that in $B_{X^*}$ every nonempty relatively weak-star open set $U$ satisfies
\[
                         \sup_{u\in U}\|u-f\|=2.
\]
The same holds with any unit functional in place of $f$.

First we verify a finite-dimensional approximation. Given a finite-dimensional subspace $Z\subset X$ and $0<\delta<1$, there exists $v\in B_X$ with $f(v)>1-\delta$ and
\[
         \|z+sv\|\ge(1-\delta)(\|z\|+|s|)
                            \quad(z\in Z,\ s\in\R).
\]
Indeed, start with a slice $g(v)>1-\alpha$, where $\|g\|=1$. Given $z_0\in S_Z$, the Daugavet equation gives $v_0\in B_X$ with $\|v_0+g(v_0)z_0\|>2-\eta$. Changing the sign if necessary, we have $g(v_0)>1-\eta$. Choose a supporting functional for the sum so that $h(v_0),h(z_0)>1-\eta$ and $\|h\|=1$. The slice $(g+h)(v)>2-2\eta$ is nonempty and contained in the old slice when $2\eta<\alpha$, and $h(v)>1-2\eta$ throughout it. Start with $g=f,\alpha=\delta$ and normalize the defining functional of each new slice. On $S_Z$ choose a finite $\delta/4$-net and successively take smaller slices in this way for its points. At each step, with $\alpha$ the current normalized slice width, choose $2\eta<\min\{\alpha,\delta/4\}$. For any $v$ in the final slice and each unit vector $z$ in the subspace, there is some $h$ whose values at both $z$ and $v$ exceed $1-\delta$. Scaling and replacing $z$ by $-z$ gives the desired estimate. If $Z=0$, use the original slice directly.

Take $u_0\in U$ and a basic relative weak-star neighborhood of $u_0$ contained in $U$. Let $Z$ be the span of the finitely many test vectors defining it. On $Z+\R v$ assign the value
$(1-\delta)(u_0(z)-s)$ to $z+sv$. By the preceding estimate this functional has norm at most one. Extend it by Hahn--Banach to $u\in B_{X^*}$. For sufficiently small $\delta$ we have $u\in U$, and $\|u-f\|\ge |u(v)-f(v)|>2-2\delta$, so the required supremum is two.

For any ordinary selection $\phi$ write
\[
             u-\phi(qu)=a(u)f\qquad(u\in B_{X^*}).
\]
The coefficient can be recovered by evaluation at $y$, so it is weak-star continuous. For any $u_0\in B_{X^*}$ we have
\[
                 \sup_{u\in B_{X^*}}\|\phi(qu)\|\ge1+|a(u_0)|.
\]
If $a(u_0)\ne0$, choose a point in the relatively open set $|a(u)-a(u_0)|<\varepsilon$ such that $\|u-\operatorname{sgn}(a(u_0)) f\|>2-\varepsilon$. At some unit vector the first term has value greater than $1-\varepsilon$ and the term being subtracted has value less than $-1+\varepsilon$. Substituting into $u-a(u)f$ and letting the error tend to zero gives the required estimate. The zero case follows directly from contractivity of restriction. Since $a(f)-a(-f)=2$, we have $z(i)\ge2$. Together with the upper bounds this gives $z(i)=p(i)=2$.

If $\phi$ is a homogeneous selection attaining two, extend the identity to all of $X^*$. Then
\[
       a(u+sf)=a(u)+s,\qquad |a(u)|\le\|u\|,\qquad a(0)=0 .
\]
The second relation follows from the preceding lower bound on the norm and from homogeneity. We make no assumption that $a$ is additive.

There is a norm-compact absolutely convex set $C\subset X$ such that
\[
               |a(u)|\le \rho_C(u):=\sup_{x\in C}|u(x)| .
\]
To prove this, put $D=\{u:|a(u)|\ge1\}$. Its intersection with each closed bounded ball is weak-star compact. For $D\cap B_{X^*}$ choose finitely many vectors of norm at most two such that each $u$ in this set has absolute value greater than one on at least one of them. This is possible since every point of the set has norm at least one, and these strict conditions give an open cover. For $n\ge2$ retain only the points of $D\cap nB_{X^*}$ whose absolute values on all previously chosen vectors are at most one. The remaining set is weak-star compact and all its points have norm strictly greater than $n-1$. Thus finitely many vectors of norm at most $1/(n-1)$ suffice for the same exclusion. All chosen vectors together with zero form a norm-compact set. Its closed absolutely convex hull is still norm-compact, as one sees by approximating by finite nets and then arguing in finite dimensions. Denote this hull by $C$. For $a(u)\ne0$ divide $u$ by $|a(u)|$. One of the strict exclusions gives the claimed bound.

Define the seminorm
\[
                  N(v)=\inf_{u\in X^*}\{\|v-u\|+\rho_C(u)\}.
\]
The triangle inequality follows by adding near minimizers, and homogeneity by a change of variables. Since $a(u-f)=a(u)-1$ and $|a(u)|\le\|u\|$,
\[
   \|f-u\|+\rho_C(u)\ge |1-a(u)|+|a(u)|\ge1 ,
\]
where the first term uses $a(u-f)=a(u)-1$. Hence $N(f)=1$. By Hahn--Banach there exists $x^{**}$ with $x^{**}(f)=1,\ |x^{**}(v)|\le N(v)$. From $N\le\|\cdot\|$ we get $\|x^{**}\|\le1$. Since $N\le\rho_C$, the bipolar theorem for absolutely convex sets gives $x^{**}\in C$, as the norm-compact set $C$ remains weak-star compact under its canonical embedding in $X^{**}$. Thus we obtain $x\in S_X,\ f(x)=1$. Conversely, take $Pz=z-f(z)x$. Since $\|P\|\le2$ and $P^*$ gives a homogeneous selection on $H^*$, the lower bound forces its norm to be exactly two.\end{proof}

\begin{example}

Take $X=C[-1,1]$ and
\[
               f(x)=\frac12\int_{-1}^1\operatorname{sgn}(s)x(s)\,ds.
\]
This space has the Daugavet property. To verify it directly, for a norm-one functional $g$ and a unit function $z$, take $x\in B_X$ with $g(x)$ close to one. In a nonempty open interval where $|z|$ is close to one, choose a point that is not an atom of the variation measure $|g|$. Use a continuous cutoff supported in a neighborhood of that point of arbitrarily small measure to modify $x$ so that it takes the value $\operatorname{sgn}z$ there and still has supremum norm at most one. The change in $g(x)$ can be made arbitrarily small, and for every $c>0$ evaluation at the chosen point gives $\|I+cg\otimes z\|=1+c$.

We have $\|f\|=1$, as seen by approximating the sign function with a linear transition near zero. If some $x\in S_X$ satisfied $|f(x)|=1$, we could change its sign to have $f(x)=1$. Then $x$ would have to equal minus one throughout the negative half-interval and one throughout the positive half-interval, contradicting continuity at zero. Thus in this example $h(i)=1$, and only the ordinary infimum is attained.

Given $1\le s\le2$, we can also equip $X$ with an equivalent norm whose dual norm is
\[
        \|u\|'=\max\{\|u\|,(2/s)\|qu\|\}.
\]
This unit ball is absolutely convex and weak-star closed, and lies between two balls of positive radii in the original norm. Thus it is indeed the dual ball of an equivalent norm on the same vector space. The new quotient norm on $H^*$ is exactly $(2/s)\|\eta\|$, as seen by using a Hahn--Banach extension for the original norm. Let $\alpha=s/2$. The new unit ball of $H^*$ is $\alpha B_{H^*}$. For any selection in the original norm $\phi$ define $\phi'(\eta)=\alpha\phi(\eta/\alpha)$. The inverse transformation is $\phi(\xi)=\alpha^{-1}\phi'(\alpha\xi)$. Both transformations preserve weak-star continuity and the homogeneity condition. Since $q\phi(\xi)=\xi$,
\[\begin{aligned}
   \|\phi'\|_\infty'
     &=\sup_{\xi\in B_{H^*}}\max\{\alpha\|\phi(\xi)\|,\|\xi\|\}\\
     &=\max\{\alpha\|\phi\|_\infty,1\}
     =\alpha\|\phi\|_\infty ,
\end{aligned}\]
where the last step uses $\|\phi\|_\infty\ge z(i)=2$ and $s\ge1$. Thus both infima are multiplied by $\alpha$, and attainment is preserved in each case. In the new norm $z(i)=p(i)=s$, with the ordinary infimum attained and the homogeneous infimum unattained, including at the endpoint $s=1$.
\end{example}

%% file: ann-bm.tex
\section{Renormings and minimal distortion}\label{app:bm}

The Banach--Mazur distance $d_{\rm BM}(X,Y)$ is the infimum, over all surjective linear isomorphisms $T:X\to Y$, of the distortion $\|T\|\|T^{-1}\|$. We set it equal to $+\infty$ if the spaces are not isomorphic. By~\eqref{eq:mon}, isomorphic spaces satisfy $h(Y)\le d_{\rm BM}(X,Y)h(X)$. For the spaces in Theorem~\ref{thm:blocks}, this bound is sharp up to the target value $\ee$. Beyond $\ee$, an additional term enters, determined by a difference taken at two scales.

\subsection{The minimal distortion curve}

Let $1<p,q<\infty$ with $1/p+1/q=1$, and let the $E_i$ be nonzero finite-dimensional spaces. Write
\[
 X=\left(\bigoplus_{i\ge1}E_i\right)_{\ell_q},\qquad
 X^*=\left(\bigoplus_{i\ge1}E_i^*\right)_{\ell_p},\qquad
 D=D_p=D_q=p^{1/p}q^{1/q}.
\]
Denote the original norms by $|\cdot|_q,|\cdot|_p$, respectively. For $1\le a\le\Lambda$ put
$\beta(a)=a(\log a-1)_+$. By~\eqref{eq:lambda}, $0\le\beta(a)\le\beta(\Lambda)=1$. For $r=p,q$ put
\begin{equation}\label{bm:function}
 F_r(a)=\big((a/D)^r+\beta(a)^r\big)^{1/r}\quad(D\le a\le\Lambda),
 \qquad A_r(R)=F_r^{-1}\big(\min\{R,F_r(\Lambda)\}\big)\quad(R\ge1).
\end{equation}
Here $F_r$ is continuous and strictly increasing, with $F_r(D)=1$.

\begin{theorem}\label{bm:curve}
For $D\le a\le\Lambda$ and $R\ge1$,
\begin{equation}\label{bm:sharp}
 \min_{h(Y)\ge a}d_{\rm BM}(X,Y)=F_q(a),\qquad
 \max_{d_{\rm BM}(X,Y)\le R}h(Y)=A_q(R).
\end{equation}
On $X$ there is an equivalent norm $N_a$ attaining the first extremum. The identity isomorphism has distortion $F_q(a)$, and $h(X,N_a)=a$, with the infimum over canonical homogeneous selections attained. The space attaining the second extremum can also be chosen to admit an optimal canonical homogeneous selection.
\end{theorem}

On $\ell_2$ the minimal distortion is $a/2$ on $[2,\ee]$ and $a\sqrt{1/4+(\log a-1)^2}$ on $[\ee,\Lambda]$. In particular, the least distortion for $\Lambda$ is $\sqrt{1+\Lambda^2/4}=2.0552465460\ldots$.

\subsection{Blockwise integration and differences at two scales}

Given an isomorphism of distortion $C$, pull the norm back to $X$ and divide by the norm of the isomorphism. Then
\begin{equation}\label{bm:comparison}
 |x|_q/C\le N(x)\le |x|_q,\qquad
 |z|_p\le N^*(z)\le C|z|_p .
\end{equation}
Write $K=\{z:N^*(z)\le1\}$. For now, equip all of $X^*$ with the topology of blockwise convergence, using the metric
\[
 d(z,w)=\sum_{i\ge1}2^{-i}\min\{1,\|z_i-w_i\|\}.
\]
On bounded sets this is the weak-star topology, so $K$ is compact. We shall also use the next two lemmas when $q=1,\ p=\infty$, with the corresponding endpoint norms in~\eqref{bm:comparison}.

\begin{lemma}\label{bm:retract}
Let $U:X^*\to X^*$ be an odd map vanishing on $K$, and let $A,B\ge0$ satisfy $A|U(z)|_p\le L$. Suppose that for each $\xi\in K$ and each integer $k\ge2$ there is a point $\zeta\in K$ such that $\xi$ has an open neighborhood $W$ with $d(\xi,\zeta)<1/k$ and
\[
                       |AU(z)-B\zeta|_p\le L\qquad(z\in W).
\]
Then there is a blockwise continuous odd retraction $G:X^*\to K$ satisfying $|AU(z)-BG(z)|_p\le L$.
\end{lemma}
\begin{proof}
Shrink $W$ so that $d(z,\xi)<1/k$ throughout. For each fixed $k$, choose finitely many of these neighborhoods covering $K$. By compactness we can choose $\delta_k>0$ strictly decreasing to zero so that all points with $d(z,K)<\delta_k$ lie in the union of the neighborhoods at that level. On $X^*\setminus K$ the open sets
\[
 \{d(z,K)>\delta_3\},\qquad
 W\cap\{\delta_{k+2}<d(z,K)<\delta_k\}\quad(k\ge2)
\]
form a locally finite cover. Assign zero to the first set and the corresponding $\zeta$ to each of the others. Let $G_0$ be the convex average of the assigned vectors with weights given by the distances to the complements of the respective open sets, normalized by the sum of these distances. Convexity gives the required range and norm bound. As $z\to\xi_0\in K$, the indices of all levels still carrying positive weight tend uniformly to infinity, and the distance from $z$ to each contributing vector at a given level is less than $2/k$. On every fixed block these vectors converge uniformly to $(\xi_0)_i$, and so does their average. On $K$ set $G_0=\id$ to obtain a continuous retraction. Fix $\xi\in K$ and for each $k$ take $\zeta_k$ as in the hypothesis. Substituting $z=\xi$ in the neighborhood estimate gives $B|\zeta_k|_p\le L$. Since $\zeta_k$ converges blockwise to $\xi$ and $|\cdot|_p$ is the supremum of the norms of the finite initial segments, $B|\xi|_p\le L$, also when $p=\infty$. Set $G(z)=(G_0(z)-G_0(-z))/2$. Oddness of $U$ preserves the estimate.
\end{proof}

\begin{lemma}\label{bm:integral}
Let $U$ be an odd map with Borel measurable block components, vanishing on $K$ and satisfying
$\int_0^\infty U(z/u)\dd u=\kappa z$ blockwise, where $\kappa>0$. Suppose that for each fixed $z$ and almost every $u>0$, $U$ is blockwise continuous at $z/u$. Assume also that a retraction satisfying the estimate in Lemma~\ref{bm:retract} exists. For $A+B>0,\ b>1$ the quantity
\begin{equation}\label{bm:mixed}
                    \frac{bB+CL}{\kappa A+B\log b}
\end{equation}
is an upper bound for the uniform norm of some canonical homogeneous selection. When $B=0$, only the bound $A|U|_p\le L$ is needed in place of the retraction estimate.
\end{lemma}
\begin{proof}
Put $V(z)=AU(z)+B\big(bG(z/b)-G(z)\big)$, omitting the second term if $B=0$. Then $V|_K=0$ and
\[
              N^*(V(z))\le bB+C|AU(z)-BG(z)|_p\le bB+CL=:H.
\]
If $B>0$, write $F_u=uG(z/u)$. Then $N^*(F_u)\le u$ and for $u\ge N^*(z)$ we have $F_u=z$. A blockwise change of variables gives
\[
 \int_\epsilon^T (F_{bu}-F_u)\frac{\dd u}{u}
 =\int_T^{bT}F_v\frac{\dd v}{v}
  -\int_\epsilon^{b\epsilon}F_v\frac{\dd v}{v}
 \ \longrightarrow\ z\log b
\]
as $T\to\infty,\ \epsilon\downarrow0$, since the last term has norm at most $(b-1)\epsilon$. Thus the blockwise integral of $V(z/u)$ is $(\kappa A+B\log b)z$. Integrating against each continuous test function, set
\[
     \Phi(z)=\frac{H}{\kappa A+B\log b}\int_0^\infty
                                      [V(z/u)/H]\dd u .
\]
The brackets denote the odd part of a point mass. The integrand vanishes for $u\ge N^*(z)$, giving the stated bound on the variation. The barycenter identity holds first for finitely supported vectors and then by density for all vectors. Oddness and a change of variables give real homogeneity. Since the blockwise topology on $K$ has a countable base, measurability on each block suffices for integration against continuous functions. For a sequence in $K$ converging to $z$, blockwise continuity almost everywhere and dominated convergence give weak-star continuity of $\Phi$.
\end{proof}

\begin{proposition}\label{bm:estimate}
Assume~\eqref{bm:comparison} and $1<q<\infty$. For $A,B\ge0$, $A+B>0$ and $b>1$, the quantity
\begin{equation}\label{bm:bound}
                \frac{bB+C\big((AD)^p+B^p\big)^{1/p}}{A+B\log b}
\end{equation}
is an upper bound for the uniform norm of some canonical homogeneous selection.
\end{proposition}
\begin{proof}
Using the kernel from the proof of Theorem~\ref{thm:blocks}, put $U(z)=y(1,z)$. The same formula applies on the whole dual. Explicitly, let $r_i^p=\sum_{j\le i}\|z_j\|^p,\ r_0=0$ and put
\[
  U_i(z)=\frac{z_i}{\|z_i\|^p}
      \int_{r_{i-1}}^{r_i}qv^{-q}\unit_{\{v\ge1\}}p v^{p-1}\dd v
\]
with the value zero on a zero block. Continuity of the integral in its endpoints and the bound $\|U_i(z)\|\le q\|z_i\|$ give blockwise continuity. For $|z|_p\le1$ we have $U(z)=0$. This observation, the estimate obtained from Jensen's inequality in that theorem and the substitution $U(z/u)=y(u,z)$ give
\[
           U|_K=0,\qquad |U(z)|_p\le D,\qquad
           \int_0^\infty U(z/u)\dd u=z
\]
where the last identity is understood blockwise.

Take $L=((AD)^p+B^p)^{1/p}$. If $B>0$, given $\xi\in K$ and an integer $k\ge2$, choose $0<\rho<1$ so that $d(\rho\xi,\xi)<1/k$. Write $P_m$ for the projection onto the first $m$ blocks. For fixed $m$ we have
\[
 \limsup_{z\to\xi}|AU(z)-B\rho\xi|_p^p
 \le (B\rho|P_m\xi|_p)^p+
                  \big(AD+B\rho|(\id-P_m)\xi|_p\big)^p .
\]
Here we use blockwise convergence on the initial segment and only the triangle inequality on the tail. As $m\to\infty$, the right-hand side tends to $(B\rho|\xi|_p)^p+(AD)^p<L^p$. Thus in Lemma~\ref{bm:retract} we may take $\zeta=\rho\xi$. Applying Lemma~\ref{bm:integral} to the resulting retraction proves the claim. If $B=0$, the latter lemma applies directly.
\end{proof}

\begin{proof}[Lower bound in Theorem~\ref{bm:curve}]
Suppose that $h(X,N)\ge a$. By~\eqref{bm:bound},
\[
       aA+(a\log b-b)B\le C\big((AD)^p+B^p\big)^{1/p}.
\]
The coefficient $a\log b-b$ is largest at $b=a$, with value $a(\log a-1)$. If this maximum is nonpositive, taking $B=0$ gives $C\ge a/D$. If it is positive, optimize over nonnegative vectors $(AD,B)$. Duality between two-dimensional $\ell_p$ and $\ell_q$ gives $C\ge F_q(a)$. This explains the change in the curve at $\ee$. Since every isomorphism admits the normalization~\eqref{bm:comparison}, the bound persists on taking the infimum defining the distance.

We can also use the same estimate in reverse. If~\eqref{bm:comparison} holds with $C=F_q(a)$, take
\begin{equation}\label{bm:optimizer}
              AD=(a/D)^{q-1},\qquad B=\beta(a)^{q-1},\qquad b=a .
\end{equation}
Then $C((AD)^p+B^p)^{1/p}=C^q=aA+(a\log a-a)B$, so~\eqref{bm:bound} furnishes an actual selection of uniform norm at most $a$.
\end{proof}

\subsection{Norms attaining the minimal distortion}

We first isolate the part of the lower bound argument that is independent of the outer norm of the sum. For each $n\ge1$ take a tree $T_d$ with $d=n^2$. Precede the root by a fixed chain at levels $-m,\ldots,-1$, where $m=m(n)\ge1$. Take the trees to be pairwise disjoint. Along a path, use level numbers in place of node subscripts and write
\begin{equation}\label{bm:parameters}
 t=\ee^{-1/n},\qquad \lambda=at/n,\qquad
 \eta_k=\sum_{i=-m}^k t^{k-i}f_i\quad(-m\le k\le d).
\end{equation}
Each $\eta_k$ depends only on the path up to that node.

\begin{lemma}\label{bm:forest}
Let $1\le a\le\Lambda$ and $\beta=\beta(a)$. In a Banach space $Z$ and its dual, let $u_\sigma,f_\sigma$ be given for all the nodes above, with $f_\sigma(u_\tau)=\unit_{\{\sigma=\tau\}}$ and $f_{\sigma l}\wk0$ at every branching node. Suppose $\sup_\sigma\|\eta_\sigma\|<\infty$. For each $0\le j\le d$, use only the path through level $j-1$ to choose $w_j$ in the span of the vectors along that path so that
\[
      \eta_{j-1}(w_j)=1,\qquad
      |\eta_k(w_j)|\le1\quad(-m\le k<j).
\]
Suppose that for all $n$ and all complete paths we have
\begin{equation}\label{bm:remainder}
             Q_j=-\beta w_j+\lambda\sum_{i=j}^d t^{i-j}u_i,
             \qquad \|Q_j\|\le C\quad(0\le j\le d)
\end{equation}
with $C>0$. Then the equivalent norm
\begin{equation}\label{bm:norm}
                 N(x)=\max\{\|x\|/C,\ \sup_\sigma|\eta_\sigma(x)|\}
\end{equation}
satisfies $h(Z,N)\ge a$. The supremum runs over all nodes of all trees, including the chains preceding the roots.
\end{lemma}
\begin{proof}
Along a path, if $k<j$ then $|\eta_k(Q_j)|\le\beta$. If $k\ge j$, then
\begin{equation}\label{bm:reading}
 \eta_k(Q_j)=t^{k-j+1}\big(a(k-j+1)/n-\beta\big)
           =\ee^{-s}(as-\beta),\qquad s=(k-j+1)/n .
\end{equation}
This lies in $[-1,1]$ since $\beta\le1$ and $\max_{s\ge0}(as-\ee^s)=a\log a-a\le\beta$. By biorthogonality across all nodes, the functionals on the other trees vanish on $Q_j$. In the same tree, if a branch leaves the original path after level $l$, the value at level $k$ on that branch is $t^{k-l}\eta_l(Q_j)$. Hence $N(Q_j)\le1$.

All $\eta_\sigma$ belong to the new dual ball, and $\eta_{\sigma l}\wk t\eta_\sigma$. In Lemma~\ref{lem:clip} take $a_j=t^{d-j}$, $R_j=t^{j-d}$ for $0\le j\le d$, and $R_{d+1}=0$. For a leaf $\omega$ set
\begin{equation}\label{bm:common}
 x_\omega=t^{-d}Q_0,\qquad
 y_{\sigma_{j-1}}=x_\omega-t^{j-d}Q_j\quad(1\le j\le d),
 \qquad y_\omega=x_\omega .
\end{equation}
All terms from level $j$ onward cancel on the right, so $y_{\sigma_{j-1}}$ is the same for all leaves below that node. The error bounds follow from $N(Q_j)\le1$. The leaf functional takes the value $\lambda(d+1)-\beta t$, so~\eqref{eq:clip} gives
\begin{equation}\label{bm:limit}
 h(Z,N)\ge
 \frac{at(d+1)/n-\beta t}{1+d(1-t)}
 \ \longrightarrow\ a ,
\end{equation}
where we have used $d=n^2$ and $n(1-\ee^{-1/n})\to1$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{bm:curve}]
Take $m=1$ and put the nodes in one-to-one correspondence with the blocks of $X$. In each block choose $e_\sigma\in S_{E_\sigma}$ and $e_\sigma^*\in S_{E_\sigma^*}$ with $e_\sigma^*(e_\sigma)=1$, and regard them as coordinate vectors and functionals. Fix $n$ and let $c=(1-t^p)^{1/p}$. At level $-1$ take $u_{-1}=e_{-1},\ f_{-1}=e_{-1}^*$ and at all subsequent levels take
\[
                     u_i=e_i/c,\qquad f_i=ce_i^* .
\]
These vectors and functionals are biorthogonal, and the children correspond to distinct blocks, so $f_{\sigma l}\wk0$. From $\eta_i=t\eta_{i-1}+ce_i^*$ and $t^p+c^p=1$ we get $|\eta_i|_p=1$. On the span of the coordinate vectors through level $j-1$ the restriction of $\eta_{j-1}$ still has norm one, since its coefficients have $\ell_p$ norm one. Thus we can choose $|w_j|_q=1$ with $\eta_{j-1}(w_j)=1$.

For $x\ge0$, the inequality $2\sinh(x/2)\ge x$ gives $1-\ee^{-x}\ge x\ee^{-x/2}$. Substituting $p/n,q/n$ in turn gives
\[
      c(1-t^q)^{1/q}\ge Dt/n,\qquad
      |Q_j|_q^q\le\beta(a)^q+\frac{(at/n)^q}{c^q(1-t^q)}
                  \le F_q(a)^q .
\]
Here $w_j$ and the sum following it have disjoint supports. Taking $C=F_q(a)$ in~\eqref{bm:norm} thus gives a norm $N_a$ satisfying~\eqref{bm:comparison} and $h(X,N_a)\ge a$. By~\eqref{bm:optimizer} we already have a selection of uniform norm at most $a$, so the index equals $a$ and the selection is optimal. The identity isomorphism has distortion at most $F_q(a)$, and the lower bound on the distance proved above forces equality.

Suppose $d_{\rm BM}(X,Y)\le R$. If $h(Y)\ge D$, then $F_q(h(Y))\le R$, where we have used Theorem~\ref{thm:univ} to obtain $h(Y)\le\Lambda$. Hence $h(Y)\le A_q(R)$, which also holds automatically if $h(Y)<D$. For $a=A_q(R)$ the norm $N_a$ gives the second extremum. For an arbitrary given $Y$, the infimum defining the distance alone gives only the upper bound on the index. To obtain an optimal selection above, we used an actual isomorphism satisfying the prescribed distortion bound.
\end{proof}

In the construction above we can order all ancestors before their descendants. Indeed, first enumerate the countably many nodes. For each node in turn, consider the chain from its earliest ancestor through the node itself and append all as yet unlisted members in order of increasing depth. The initial segment projections in this order are contractions, since truncating $\eta_\sigma$ to an initial segment gives either the functional of the nearest retained ancestor multiplied by the corresponding power of $t$, or zero. We use this order throughout what follows. For all $a$ we can use the same family $\eta_\sigma$. In~\eqref{bm:norm} only $C=F_q(a)$ varies with $a$.

\subsection{Simultaneous extrema for a space and its dual}

\begin{theorem}\label{bm:joint}
For $X$ as in Theorem~\ref{bm:curve} and $D\le a,b\le\Lambda$,
\begin{equation}\label{bm:twosides}
 \min_{\substack{h(Y)\ge a\\ h(Y^*)\ge b}}
                   d_{\rm BM}(X,Y)=\max\{F_q(a),F_p(b)\}.
\end{equation}
If $F_q(a)=F_p(b)$, one can attain the two indices $a,b$ exactly at the minimal distance, with optimal canonical homogeneous selections on both sides. For each $R\ge1$ a single space at distance at most $R$ can attain both maxima $A_q(R),A_p(R)$ simultaneously, again with optimal canonical homogeneous selections on both sides.
\end{theorem}
\begin{proof}
An isomorphism and its adjoint have the same distortion, so $d_{\rm BM}(X^*,Y^*)\le d_{\rm BM}(X,Y)$. Applying Theorem~\ref{bm:curve} to $X$ and $X^*$ separately gives the lower bound.

Split the blocks into two infinite subsequences and write $X=X_0\oplus_q X_1$. These spaces are reflexive, since taking duals twice recovers the original block sums. Equip $X_0$ and $X_1^*$ with the norms of the preceding subsection and denote the resulting spaces by $U_a,V_b$, respectively. Let $C=F_q(a),\ L=F_p(b)$. On $X$ define the norm of $Y_{a,b}$ by
\[
        \|(x,y)\|_{a,b}
          =\big(\|x\|_{U_a}^q+L^{-q}\|y\|_{V_b^*}^q\big)^{1/q}.
\]
Since $|y|_q\le\|y\|_{V_b^*}\le L|y|_q$, the new norm lies between $1/\max(C,L)$ times the original norm and the original norm. The first summand is an isometric copy of $U_a$ with a contractive coordinate projection. In $Y_{a,b}^*$ the second summand has norm $L\|\cdot\|_{V_b}$, so $z\mapsto(0,z/L)$ gives an isometric copy of $V_b$, again with a contractive left inverse. By~\eqref{eq:mon} both lower bounds hold simultaneously, proving~\eqref{bm:twosides}.

If $C=L$, the reverse bounds on both indices follow from~\eqref{bm:sharp}, giving equality. Apply~\eqref{bm:optimizer} directly to the primal space, then divide the dual norm by $C$ and apply the same formula with $p,q$ interchanged to obtain both selections. Global rescaling leaves the conclusion unchanged because the corresponding spaces are related by a surjective linear isometry. Finally, take $a=A_q(R),\ b=A_p(R)$. The construction above has distortion at most $R$, and both indices attain their respective upper bounds. On any side where the index is strictly less than $\Lambda$, the corresponding value of $F$ equals $R$, so~\eqref{bm:optimizer} still applies. On any side attaining $\Lambda$, use Theorem~\ref{thm:univ}.
\end{proof}

When $q>2$ and $a>\ee$, the positive vector $(a/D,\beta(a))$ has strictly smaller $\ell_q^2$ norm than $\ell_p^2$ norm. Thus for $\ee/D<R\le F_q(\Lambda)$ we have
$A_q(R)>A_p(R)$, and Theorem~\ref{bm:joint} gives a reflexive example with $h(Y)>h(Y^*)$. Its dual gives the reverse inequality. For $X=\ell_2$ and $a=b$, we may take $V_a=U_a$, in which case $(x,y)\mapsto(y/C,x/C)$ is a surjective linear isometry from $Y_{a,a}$ onto its dual. Thus requiring isometric self-duality does not increase the minimal Hilbertian distortion for this target.

\subsection{Prescribing the two indices separately}

Even if $F_q(a)\ne F_p(b)$, in a rectangle near $(\Lambda,\Lambda)$ both indices can be realized exactly at the minimal distance in~\eqref{bm:twosides}. We first estimate how a single renorming as above affects the other side.

\begin{lemma}\label{bm:opposite}
On $X=X_0\oplus_q X_1$ let $Z=U_s\oplus_q X_1$, $D\le s\le\Lambda$, allowing $X_1$ to be omitted. Put $C_q=F_q(\Lambda)$. For $b_0>1,\ 0<\theta<1$ we have
\begin{equation}\label{bm:opposite-est}
 h(Z^*)\le
 \frac{\max\{b_0+\theta,\ b_0C_q(1-\theta^p)^{1/p}\}}{\log b_0}.
\end{equation}
\end{lemma}
\begin{proof}
Identify $Z$ with $(Z^*)^*$. Let $P_i$ be the projection truncating both summands to their first $i$ blocks, with ancestors preceding descendants in the first summand, and put $P_0=0,\ P_\infty=\id$. These projections are contractions, and $P_i$ and $P_i^*$ converge pointwise in norm to the identity on $Z$ and $Z^*$, respectively, since both spaces are equivalent renormings of the usual block sums.

Let $z=(x,y)$, $0\le i<j\le\infty$, and suppose $\|P_i z\|\le r,\ \|P_j z\|\le b_0r$. Write $w=P_jx,\ v=P_jy,\ B=\|w\|_{U_s}$, so $B^q+|v|_q^q\le(b_0r)^q$. For each of the functionals in~\eqref{bm:norm}, say $\eta_\sigma$, let $\rho=|P_i^*\eta_\sigma|_p$. The truncated functional is either zero or $\rho$ times the functional of an ancestor (possibly the node itself), so $|\eta_\sigma(P_i x)|\le\rho r$. The remaining part has original dual norm $(1-\rho^p)^{1/p}$. Thus
\[
 |\eta_\sigma(w-P_i x)|
     \le\min\{B+\rho r,\ C_q B(1-\rho^p)^{1/p}\}.
\]
The second term uses $|w-P_i x|_q\le |w|_q\le F_q(s)B$. For $\rho\le\theta$ use the first term and combine it with $|v-P_i y|_q$ in the $\ell_q^2$ norm. The triangle inequality gives an upper bound of $(b_0+\theta)r$. For $\rho>\theta$ use the second term, giving a combined bound of $b_0r\max\{1,C_q(1-\theta^p)^{1/p}\}$. Also $|w-P_i x|_q/F_q(s)\le B$. Taking the supremum yields
\[
 \|P_jz-P_i z\|\le Hr,\qquad
 H=\max\{b_0+\theta,\ b_0C_q(1-\theta^p)^{1/p}\}.
\]

For $r>0$ put $G_r(z)=P_k z$, where $k=\sup\{i\ge0:\|P_i z\|<r\}$ and $i$ ranges over finite integers. The initial segment norms increase to $\|z\|$. Thus $\|G_r(z)\|\le r$, and for $r>\|z\|$ we have $G_r(z)=z$. The preceding estimate gives $\|G_{b_0r}(z)-G_r(z)\|\le Hr$. Set
\[
 \Phi(z)=\frac{H}{\log b_0}\int_0^\infty
             \left[\frac{G_{b_0r}(z)-G_r(z)}{Hr}\right]\dd r .
\]
For fixed $z$ the stopping index is monotone in $r$, hence measurable. As in Lemma~\ref{bm:integral}, subtracting the integrals on finite intervals and then passing to the limit gives barycenter $z$. The identity $G_{|c|r}(cz)=cG_r(z)$ for $c\ne0$ and the vanishing of the integrand for $r>\|z\|$ give real homogeneity and the required bound on the variation.

For fixed $z$, outside the at most countable set of radii $\|P_i z\|$ and $\|z\|$, the map $G_r$ is weak-star continuous at $z$ on bounded balls. For a finite stopping index this follows because the finite-rank coordinate projections are continuous from the weak-star topology to the norm topology and the two inequalities determining the index are strict. For an infinite stopping index, the indices of nearby inputs eventually exceed any given integer, and for each $f\in Z^*$ it suffices to use $\|P_i^*f-f\|\to0$. Excluding also the above radii multiplied by $1/b_0$, dominated convergence gives weak-star continuity of $\Phi$.
\end{proof}

In~\eqref{bm:opposite-est} take $b_0=\Lambda$ and choose $\theta<1$ sufficiently close to one. Both terms are then strictly less than $\Lambda+1=\Lambda\log\Lambda$. Fix the resulting right-hand side $u_q<\Lambda$ and interchange $p,q$ to choose $u_p$ similarly. Both numbers exceed $D$ since $b_0/\log b_0\ge\ee$. When $p=q=2$ we may instead take $b_0=17/5,\ \theta=4/5$, obtaining
\begin{equation}\label{bm:hilbert}
                    u_2=\frac{21/5}{\log(17/5)}=3.43200222\ldots .
\end{equation}
Indeed, $C_2=\sqrt{1+\Lambda^2/4}<35/17$, so the second term is less than $21/5$. To verify the numerical bounds, it suffices to use
$\log x>2\sum_{k=0}^5((x-1)/(x+1))^{2k+1}/(2k+1)$ for $x>1$ at $x=3.595$ and $17/5$ to obtain $\Lambda<3.595$ and $u_2<7/2$. Also $\sum_{k=0}^4(9/7)^k/k!>7/2$ gives $\Lambda>7/2$.

\begin{theorem}\label{bm:rectangle}
If $u_p\le a\le\Lambda,\ u_q\le b\le\Lambda$, then $X$ has an equivalent renorming $Y$ such that
\[
              h(Y)=a,\quad h(Y^*)=b,\quad
              d_{\rm BM}(X,Y)=\max\{F_q(a),F_p(b)\}.
\]
In particular, on $\ell_2$ every point of $[u_2,\Lambda]^2$ can be realized in this way.
\end{theorem}
\begin{proof}
On the rectangle $[D,a]\times[D,b]$ take the spaces $Y_{s,t}$ from the proof of Theorem~\ref{bm:joint}. Set
\[
       g(s,t)=\big(h(Y_{s,t})-a,\ h(Y_{s,t}^*)-b\big).
\]
The relative changes in the two families of norms are controlled by those in $F_q(s)$ and $F_p(t)$. More precisely, if $D\le s\le s'$, then~\eqref{bm:norm} gives
$\|\cdot\|_{U_{s'}}\le\|\cdot\|_{U_s}\le (F_q(s')/F_q(s))\|\cdot\|_{U_{s'}}$. The same holds for the second family, with inequalities reversed on taking duals. If $t\le t'$, write $L=F_p(t)$ and $L'=F_p(t')$. Then
\[
   \frac{L}{L'}\frac{\|y\|_{V_t^*}}{L}
     \le \frac{\|y\|_{V_{t'}^*}}{L'}
     \le \frac{\|y\|_{V_t^*}}{L}.
\]
Thus as the parameters approach one another, the distortions of the identity isomorphism and its adjoint tend to one, so $g$ is continuous by~\eqref{eq:mon}.

Since $U_D=X_0,\ V_D=X_1^*$, on the edge $s=D$ the space $Y_{D,t}$ is isometric to $(V_t\oplus_p X_0^*)^*$, with the rescaling of the summand absorbed into the isometry. Lemma~\ref{bm:opposite} therefore gives $g_1\le u_p-a\le0$. On the edge $t=D$ the same argument for $Y_{s,D}^*$ gives $g_2\le u_q-b\le0$. On the edges $s=a$ and $t=b$, the coordinate embeddings with contractive left inverses give $g_1\ge0,\ g_2\ge0$, respectively.

Let $\pi$ denote coordinatewise clipping to the rectangle. By Brouwer's fixed point theorem, $v\mapsto\pi(v-g(v))$ has a fixed point. For an interior coordinate the fixed point equation gives the corresponding equality $g_i=0$ directly. For a boundary coordinate the fixed point condition together with the signs above also gives $g_i=0$. At the resulting $(s,t)$,
\[
 \max\{F_q(a),F_p(b)\}\le d_{\rm BM}(X,Y_{s,t})
 \le\max\{F_q(s),F_p(t)\}\le\max\{F_q(a),F_p(b)\}.
\]
The first step uses~\eqref{bm:twosides}. This proves simultaneous attainment of both indices and the minimal distortion.
\end{proof}

When the two distortions differ, this argument guarantees an optimal selection via~\eqref{bm:optimizer} only on the side determining the larger distortion.

\subsection{Endpoints and a prescribed predual}

Throughout this subsection the blocks are again a countably infinite family of nonzero finite-dimensional spaces. By Proposition~\ref{prop:nonsep}, their $c_0$-sum and their $\ell_1$-sum both have index one in the original norms. Write $W=(\bigoplus_i E_i)_{c_0}$. Then
\begin{equation}\label{bm:c0}
                   \min_{h(Y)\ge a}d_{\rm BM}(W,Y)=a
                         \qquad(1\le a\le\Lambda).
\end{equation}
The lower bound follows from~\eqref{eq:mon}. For the upper bound use the trees of Theorem~\ref{bm:curve}, taking $c=1-t$. Then $|\eta_k|_1=1$ and $|Q_j|_\infty\le\max\{\beta(a),at/(n(1-t))\}\le a$, where the last step uses $\ee^{1/n}-1\ge1/n$. Lemma~\ref{bm:forest} with $C=a$ gives the lower bound $h(W,N)\ge a$. Transporting the norm-one selection of the original space along the identity isomorphism by the construction of Proposition~\ref{prop:basic} gives an actual selection of uniform norm at most $a$, so equality is attained.

Now let $X=(\bigoplus_iE_i)_{\ell_1}$ and $X_*=(\bigoplus_iE_i^*)_{c_0}$, so $X=X_*^*$. In~\eqref{bm:comparison} take $q=1,\ p=\infty$. For a norm $N$ satisfying this comparison, again write $K$ for the new dual ball. Given $0\le\gamma\le1$, consider the condition
\begin{equation}\label{bm:tail}
      K=\overline{\{\xi\in K:\limsup_i\|\xi_i\|\le\gamma\}}^{\,w^*}.
\end{equation}
Here the weak-star topology is induced by $X$. For $\gamma=1$ the condition holds automatically. For $\gamma=0$ it is equivalent to $N$ being the dual norm of an equivalent norm on $X_*$ under the prescribed pairing. Indeed, in this case $K\cap X_*$ is norming, so on $X_*$ we may use the restriction of $N^*$. Conversely, the predual unit ball is norming and contained in $K\cap X_*$, so the bipolar theorem gives~\eqref{bm:tail}.

\begin{theorem}\label{bm:one}
For $1\le a\le\Lambda$, subject to~\eqref{bm:tail} and $h(X,N)\ge a$, the minimum value of $C$ in~\eqref{bm:comparison} is
\[
           C_\gamma(a)=a+(\beta(a)-a\gamma)_+
                      =a\max\{1,\log a-\gamma\}.
\]
There is a norm attaining this bound with index exactly $a$ and an optimal canonical homogeneous selection. In particular, with no prescribed predual, $\min_{h(Y)\ge a}d_{\rm BM}(X,Y)=a$, whereas for the predual prescribed above the minimum comparison constant is $a\max\{1,\log a\}$.
\end{theorem}
\begin{proof}
We already have $C\ge a$. To prove the other lower bound, suppose $\gamma<1,\ a>1$. Take $0<\delta<1-\gamma$. Let $\chi$ be zero on $[0,1]$, one on $[1+\delta,\infty)$ and linear in between. Set
\[
 U_i(z)=\chi(\|z_i\|)\frac{z_i}{\|z_i\|},\qquad
 \kappa_\delta=\int_0^1\chi(1/v)\dd v ,
\]
with value zero on a zero block. This map is blockwise continuous, satisfies $|U|_\infty\le1$, vanishes on $K$ and satisfies $\int_0^\infty U(z/u)\dd u=\kappa_\delta z$ blockwise, where $1/(1+\delta)\le\kappa_\delta\le1$.

In Lemma~\ref{bm:retract} take $A=1-\gamma-\delta,\ B=L=1$. Given $\xi,k$, by~\eqref{bm:tail} we can find at distance less than $1/k$ a point $\zeta\in K$ with $|\zeta|_\infty<1$ and $\|\zeta_i\|\le\gamma+\delta$ outside finitely many blocks. Choose a point close enough and shrink it slightly by multiplying by a positive scalar close to one. On the tail the triangle inequality gives $\|AU_i(z)-\zeta_i\|\le1$. On the finitely many initial blocks the inequality is strict at $z=\xi$, so the required bound holds in a neighborhood. Lemma~\ref{bm:integral} with $b=a$ gives
\[
           a\le\frac{a+C}{(1-\gamma-\delta)\kappa_\delta+\log a}.
\]
Letting $\delta\downarrow0$ yields $C\ge a(\log a-\gamma)$. If $\gamma=1$ or $a=1$, the bound $C\ge a$ suffices.

We now construct a norm attaining the bound. Take the trees of Lemma~\ref{bm:forest} with $m=1$ and append a single auxiliary node at level $d+1$ to each leaf. Enumerate the nodes with ancestors preceding descendants and match them in order with the blocks of the original sequence. Take $e_\tau,e_\tau^*$ as above. Write
\[
 \beta=\beta(a),\quad h_0=\min\{\beta,a\gamma\},\quad
 c=h_0/a,\quad b_n=\beta-h_0t,\quad \lambda=at(1-t).
\]
Here $t=\ee^{-1/n}$, and the present formula replaces the earlier definition of $\lambda$. Write $\ell(\sigma)$ for the level and $\sigma\wedge\tau$ for the last common ancestor. For each nonauxiliary node $\sigma$, define the component of $\eta_\sigma$ in block $\tau$ of the same tree by
\[
 (\eta_\sigma)_\tau=
 \begin{cases}
 t^{\ell(\sigma)-\ell(\tau)}e_\tau^*,&\tau\preceq\sigma,\\
 -c\,t^{\ell(\sigma)-\ell(\sigma\wedge\tau)}e_\tau^*,&\tau\not\preceq\sigma .
 \end{cases}
\]
Set it equal to zero on all other trees. Then $|\eta_\sigma|_\infty=1$. On each fixed block, the component of a child equals $t$ times that of the parent with at most one exception among the children. This gives the weak-star convergence required in Lemma~\ref{lem:clip}. In~\eqref{bm:norm} use $C=C_\gamma(a)$ and these functionals. By the bipolar theorem, $K$ is the weak-star closed convex hull of $\pm\eta_\sigma$ and $C^{-1}B_{X^*}$, where the latter ball uses the original norm. Outside finitely many ancestral blocks the components of each $\eta_\sigma$ have norm at most $c\le\gamma$. Points of the smaller ball can be approximated by truncation, so~\eqref{bm:tail} holds.

Along a path, denote its auxiliary vector by $e_{d+1}$ and put
\[
 Q_j=-b_ne_{j-1}+\lambda\sum_{i=j}^d t^{i-j}e_i
                +\frac{\lambda t^{d+1-j}}{1-t}e_{d+1}
                   \qquad(0\le j\le d).
\]
Then $|Q_j|_1=b_n+\lambda/(1-t)=\beta+(a-h_0)t\le C$. Since $b_n+c\lambda/(1-t)=\beta$, along the path we have
\[
 \eta_k(Q_j)=
 \begin{cases}
 c b_n-h_0t,&k<j-1,\\
 -\beta,&k=j-1,\\
 t^{k-j+1}\big(a(1-t)(k-j+1)-\beta\big),&j\le k\le d .
 \end{cases}
\]
In the last line all terms after $k$ sum to $-c\lambda t^{k+1-j}/(1-t)$, where the auxiliary vector is used. The first two lines have absolute value at most one. In the last line put $m=k-j+1$. By $1-t\le1/n$ and~\eqref{bm:reading} we have
\[
-1\le-\beta t^m\le t^m(a(1-t)m-\beta)\le \ee^{-m/n}(am/n-\beta)\le1 .
\]
On a side branch the components on the blocks of the path are all the same multiple of the corresponding components of the last common ancestor, with multiplier in $[0,1]$. Thus $N(Q_j)\le1$. With the approximants in~\eqref{bm:common}, the auxiliary terms also cancel completely. By~\eqref{eq:clip},
\[
 h(X,N)\ge
       \frac{t(a(1-t)(d+1)-\beta)}{1+d(1-t)}
                    \ \longrightarrow\ a.
\]

If $C=a$, transporting the norm-one selection of the original space gives the desired upper bound. Suppose $C>a$, so $\gamma<1$. Enumerate the blocks with ancestors preceding descendants. For each $\xi\in K$ and each $l$, there exists $\zeta\in K$ whose first $l$ blocks agree exactly with those of $\xi$ and whose subsequent blocks each have norm at most $\gamma$. For a single $\eta_\sigma$, take the functional of the nearest retained ancestor (possibly the node itself) multiplied by the corresponding power of $t$. If no node in its ancestral chain has appeared, take zero. By the component formula this preserves the initial segment, and all later blocks lie outside the ancestral chain of that ancestor. For elements of the smaller ball, simply truncate. The property passes to convex combinations. Since the set of $\zeta$ satisfying the tail bound is compact, its projection onto the first $l$ blocks is closed, so the property extends to all of $K$.

Now take $U_i(z)=\unit_{\{\|z_i\|>1\}}z_i/\|z_i\|$, again with value zero on a zero block, and let $A=1-\gamma,\ B=L=1$. In Lemma~\ref{bm:retract}, given $\xi,k$, choose $2^{-l}<1/k$ and take $\zeta$ as in the preceding paragraph. The triangle inequality again controls the tail. Among the first $l$ blocks, if $\|\xi_i\|<1$ then $U_i=0$ nearby. If $\|\xi_i\|=1$, then on the side $\|z_i\|>1$ we have $\|AU_i(z)-\zeta_i\|\to\gamma<1$, and this norm equals one on the other side. Thus the required neighborhood exists. Here $\kappa=1$, and for fixed $z$ we need only exclude the at most countably many values $u=\|z_i\|>0$. Lemma~\ref{bm:integral} with $b=a$ gives a selection of uniform norm at most $(a+C)/(1-\gamma+\log a)=a$. Together with the lower bound this proves both the asserted index and optimality of the selection.
\end{proof}

The intermediate parameter $\gamma$ depends on the given coordinates. For fixed $1<a\le\Lambda$, as the outer exponent $q\downarrow1$, we have $D\to1$ and hence $F_q(a)\to a+\beta(a)=C_0(a)$. When $a>\ee$, this limit exceeds the minimal distortion $a$ with no prescribed predual.

The endpoint with a prescribed predual also yields the minimal distance for simultaneous bounds on a $c_0$-sum and its dual. For $W$ as above and $1\le a,b\le\Lambda$,
\begin{equation}\label{bm:c0joint}
 \min_{\substack{h(Y)\ge a\\h(Y^*)\ge b}}d_{\rm BM}(W,Y)
                =\max\{a,b\max(1,\log b)\}.
\end{equation}
Indeed, pull the norm back by an isomorphism from $W$ onto $Y$. The dual norm still comes from the prescribed pairing with $W$. Normalize the dual norm by a global scalar and apply Theorem~\ref{bm:one} with $\gamma=0$ and~\eqref{bm:c0} to obtain the lower bound. Conversely, split the blocks of $W$ into two subsequences and use the norm from~\eqref{bm:c0} on the first. On the dual of the second, use Theorem~\ref{bm:one} to construct a norm of index $b$. The corresponding predual norm lies between the original norm and $C_0(b)$ times that norm. Divide it by $C_0(b)$ and take the maximum-norm sum with the first subsequence. Each side contains an isometric summand with a contractive left inverse, so both lower bounds on the indices hold simultaneously, with distortion at most the right-hand side.

\subsection{Approximation by compact operators and the transition point}

The constant $\ee$ can also be characterized by compact approximation of the identity. The two norms in the following formula must be considered along the same subsequence.

\begin{theorem}\label{bm:approx}
Let $Z$ be infinite-dimensional and let $T_n:Z\to Z$ be compact operators such that $T_nx\to x$ for every $x\in Z$. For $1\le u\le2$,
\begin{equation}\label{bm:approx-bound}
 h(Z)\le\ee\liminf_n\big(\|T_n\|\|\id-uT_n\|^{1/u}\big).
\end{equation}
In particular, if $\|T_n\|\to1$, then $\liminf_n\|\id-uT_n\|\ge\max\{1,(h(Z)/\ee)^u\}$.
\end{theorem}
\begin{proof}
Each compact operator has separable range and the union of the ranges is dense, so $Z$ is separable. The uniform boundedness principle gives $\sup_n\|T_n\|<\infty$. First take a subsequence along which the product tends to its lower limit, then a further subsequence along which the two norms tend to $A,K$, respectively. Pointwise approximation gives $A\ge1$. Also $\|\id-uT_n\|\ge1$, since otherwise $uT_n$ would be invertible, contradicting infinite dimensionality. Put $b_2=\ee K^{1/u}$. If $b_2\ge\Lambda$, Theorem~\ref{thm:univ} suffices. Otherwise put $b_1=b_2/K$. Since $b_2<\Lambda<\ee^2$ and $1\le u\le2$, we have
\[
  1<b_1=\ee^u/b_2^{u-1}\le b_2,\qquad
                  \log b_1+(u-1)\log b_2=u .
\]

Fix $\epsilon>0$. Choose a further subsequence $S_j$ such that
\[
 \|S_j\|\le A+\epsilon,\quad \|\id-uS_j\|\le K+\epsilon,\quad
          \|(\id-S_j)S_i\|\le\epsilon\quad(1\le i<j).
\]
The last inequality can be achieved successively, since pointwise convergence of uniformly bounded operators is uniform on the compact set $\overline{S_i B_Z}$. Put $S_0=0$. For $z\in Z^*$ let $s_0=0$ and write
\[
 s_j(z)=\max\left\{\max_{1\le k\le j}\|S_k^*z\|,\
    \max_{0\le i<k\le j}\epsilon^{-1}\|S_i^*(\id-S_k)^*z\|\right\}.
\]
Each $s_j$ is weak-star continuous on bounded balls because pointwise convergence of uniformly bounded functionals is uniform on compact sets. By $S_j^*z\wk z$ and the bounds on the chosen subsequence,
\[
            \|z\|\le s_\infty(z):=\sup_j s_j(z)\le(A+\epsilon)\|z\|.
\]
Given $r>0$, take $k=\sup\{j\ge0:s_j(z)<r\}$ and set $G_r(z)=S_k^*z$, where $S_\infty=\id$. Then $\|G_r(z)\|\le r$ and for $r>s_\infty(z)$ we have $G_r(z)=z$. Except at the radii $s_j(z)$ and $s_\infty(z)$, the map $G_r$ is weak-star continuous at $z$ on bounded balls. For a finite stopping index this follows from the strict inequalities. For an infinite stopping index it follows because the stopping indices of nearby inputs tend to infinity and for every $x$ we have $S_kx\to x$.

Let $i,j$ be the stopping indices for $r,b_1 r$, respectively. When $i<j<\infty$,
\[
 G_{b_1r}-uG_r=(\id-uS_i)^*S_j^*z-uS_i^*(\id-S_j)^*z .
\]
The second term has norm at most $u\epsilon b_1r$, which is precisely why the compositions were included in $s_j$. Hence the difference has norm at most $(K+(1+u)\epsilon)b_1r$. If $i<j=\infty$, the bound $\|z\|\le s_\infty(z)\le b_1r$ gives the same estimate. If $i=j$, use $(u-1)\|G_r\|\le r$ directly. Thus
\[
 \begin{aligned}
 V_r&=G_{b_1r}-uG_r+(u-1)G_{b_2r},\\
 \|V_r\|&\le L_\epsilon r,\qquad
 L_\epsilon=(K+(1+u)\epsilon)b_1+(u-1)b_2 .
 \end{aligned}
\]
Write $V_r$ as the sum of $G_{b_1r}-G_r$ and $(u-1)(G_{b_2r}-G_r)$. Changing variables on finite intervals as in Lemma~\ref{bm:integral} and evaluating at each $x\in Z$ gives $\int_0^\infty V_r\dd r/r=uz$. Hence
\[
               \Phi(z)=\frac{L_\epsilon}{u}\int_0^\infty
                                [V_r/(L_\epsilon r)]\dd r
\]
has barycenter $z$. The stopping index is monotone in the radius, so the integrand is measurable. A change of variables using $s_j(cz)=|c|s_j(z)$ gives real homogeneity. For fixed input, exclude the at most countably many exceptional radii corresponding to the three scales. On $B_{Z^*}$ dominated convergence now gives weak-star continuity, since for $r>s_\infty(z)$ we have $V_r=0$. The variation is at most $L_\epsilon(A+\epsilon)\|z\|/u$. Letting $\epsilon\downarrow0$ and using $Kb_1=b_2$ gives~\eqref{bm:approx-bound}.
\end{proof}

\begin{proposition}\label{bm:multipliers}
For $X$ as in Theorem~\ref{bm:curve} and $D\le a\le\Lambda$, one can choose a norm attaining the minimal distortion in that theorem such that the initial segment projections $P_j$ and, for arbitrary sets $S$ of blocks, the coordinate projections $P_S$ simultaneously satisfy
\[
 \|P_j\|=1,\qquad
 \lim_j\|\id-uP_j\|=\sup_{S\subset\N}\|\id-uP_S\|
                     =\max\{1,(a/\ee)^u\}\quad(1\le u\le2).
\]
\end{proposition}
\begin{proof}
Put $\delta=(\log a-1)_+$, $K_u=\ee^{u\delta}$, and let $M_\theta$ multiply block $i$ by the real number $\theta_i$. Using the node functionals and ordering of Theorem~\ref{bm:curve}, put
\[
 \widetilde N_a(x)=\max\left\{N_a(x),\
    \sup_{\substack{\sigma,\ 1\le u\le2\\1-u\le\theta_i\le1\ (\forall i)}}
        K_u^{-1}|\eta_\sigma(M_\theta x)|\right\}.
\]
This still satisfies~\eqref{bm:comparison} with $C=F_q(a)$. The initial segment projections are contractive for $N_a$, and in the additional terms we can set the corresponding tail multipliers to zero, so $\|P_j\|=1$. If $\theta_i\in[1-u,1],\ \psi_i\in[1-v,1]$, then $\theta_i\psi_i\in[1-\max(u,v),1]$ and $K_{\max(u,v)}\le K_uK_v$. Substituting into the new norm gives $\|M_\theta\|\le K_u$, since the original functional terms in $N_a$ are controlled by the terms with parameter $u$ in the new norm.

In~\eqref{bm:remainder} take $w_j$ to be a nonnegative linear combination of the unit vectors along the path. This is possible since the coefficients of $\eta_{j-1}$ are nonnegative and those of a norming vector can be taken to be the corresponding coefficients raised to the power $p-1$. For $k<j$ the absolute value of the weighted functional on $Q_j$ is at most $\beta(a)$. For $k\ge j$ write $s=(k-j+1)/n,\ v=u-1$. By~\eqref{bm:reading} the positive and negative contributions before weighting have magnitudes $as\ee^{-s}$ and $a\delta\ee^{-s}$, respectively. After weighting, the absolute value is at most
\[
                     a\ee^{-s}\max\{s+v\delta,\ \delta+vs\}.
\]
The first term has maximum $a\exp(-1+v\delta)\le K_u$. If $v\le\delta$, the second term has maximum $\beta(a)\le1$. If $v>\delta$, its maximum is $va\exp(-1+\delta/v)$. To show that this does not exceed $K_u$, it suffices to prove
$\log v+\delta(1/v-v)\le0$. For $v\le1/3$, use $\delta<v$ and $\log v+1<0$. For $1/3\le v\le1$, the claim follows from $\delta\le1/\Lambda<1/3$ and
\[
              -\log v\ge 2(1-v)/(1+v)\ge(1/v-v)/3
\]
where the first inequality follows by differentiation and the second is equivalent to $(1-v)(6v-(1+v)^2)\ge0$. On a side branch the weighted value at the common ancestor can again only decrease in magnitude. Thus $\widetilde N_a(Q_j)\le1$. Applying~\eqref{bm:common} and~\eqref{bm:limit} again gives the lower bound $a$ on the index, and~\eqref{bm:optimizer} gives equality and an optimal selection. The finite-rank projections $P_j$ converge pointwise to the identity, so Theorem~\ref{bm:approx} gives the matching lower limit for them, proving all the equalities.
\end{proof}

In particular, if $a\le\ee$ we can make every blockwise change of signs an isometry, since then $K_2=1$ and each sign change is its own inverse. If $a>\ee$, every sequence of compact operators converging pointwise to the identity with norms tending to one must satisfy $\liminf_n\|\id-T_n\|\ge a/\ee>1$.

\subsection{Renorming arbitrary infinite-dimensional separable spaces}

Finally we dispense with the block decomposition. To apply Lemma~\ref{bm:forest} it suffices to control the partial sums of both vectors and functionals on short segments of each path.

\begin{lemma}\label{bm:pairs}
Let $Z$ be an infinite-dimensional separable Banach space. In each tree of Lemma~\ref{bm:forest} take $m=n$. Starting at level $-n$, divide each path into segments of $n$ nodes, allowing the final segment to have fewer than $n$ nodes. There exist biorthogonal $u_\sigma\in Z,\ f_\sigma\in Z^*$ on all nodes such that $f_{\sigma l}\wk0$ and every contiguous subsegment $I$ of any one segment satisfies
\begin{equation}\label{bm:partial}
 \left\|\sum_{\sigma\in I}u_\sigma\right\|\le2\kappa^2 n,\qquad
 \left\|\sum_{\sigma\in I}f_\sigma\right\|\le2.01,\qquad \kappa=1.01 .
\end{equation}
\end{lemma}
\begin{proof}
On $S_Z$ take an ultrafilter $\mathcal U$ containing the intersection of $S_Z$ with every closed subspace of finite codimension. Infinite dimensionality gives this family the finite intersection property, so such an ultrafilter exists. Thus $x$ tends weakly to zero along $\mathcal U$, and we can simultaneously make any given finite family of functionals vanish exactly on $x$. For $a\in\R^n$ put
\[
  B_n(a)=\lim_{x_1\to\mathcal U}\cdots\lim_{x_n\to\mathcal U}
            \left\|\sum_{i=1}^n a_i x_i\right\|,\qquad
  \theta_n=B_n(1,\ldots,1).
\]
Take the limits starting with the last variable and working backward. We say that a set of $n$-tuples belongs to the iterated ultrafilter if its indicator has limit one in this order.

Setting any coefficient to zero cannot increase $B_n$. Indeed, for the $j$th term first take limits in the subsequent variables. The resulting function
\[
        H(y)=\lim_{x_{j+1}\to\mathcal U}\cdots
           \lim_{x_n\to\mathcal U}\left\|y+\sum_{i>j}a_i x_i\right\|
\]
is convex and $1$-Lipschitz, hence weakly lower semicontinuous. For fixed $y=\sum_{i<j}a_i x_i$ we have
$H(y)\le\lim_{x_j\to\mathcal U} H(y+a_jx_j)$. Taking the remaining limits proves the assertion. Thus
$\|a\|_\infty\le B_n(a)\le\|a\|_1$, which together with homogeneity and the triangle inequality shows that $B_n$ is a norm. Deleting zero entries leaves the value unchanged, since the corresponding variables do not enter the sum. Split the coefficient sequence into two segments and interchange them. Each segment taken separately has unchanged norm when moved, and each norm is at most $B_n(a)$. Thus every cyclic shift has norm at most $2B_n(a)$. Averaging all cyclic shifts gives
\begin{equation}\label{bm:cycle}
             \frac{\theta_n}{n}\left|\sum_i a_i\right|\le 2B_n(a).
\end{equation}

Let $\mathcal E_n$ be the set of all $n$-tuples satisfying
\[
       \kappa^{-1}B_n(a)\le\left\|\sum_i a_i x_i\right\|
                    \le\kappa B_n(a)\qquad(a\in\R^n).
\]
This set belongs to the iterated ultrafilter. Indeed, on the unit sphere of $B_n$ use the $\ell_1$ metric to choose a finite $\epsilon$-net, and at each net point require the actual norm to differ from one by less than $\epsilon$. The finite intersection still belongs to the iterated ultrafilter, and in the $\ell_1$ metric on coefficient vectors the actual norm is $1$-Lipschitz. It suffices to take $2\epsilon<1-\kappa^{-1}$. By~\eqref{bm:cycle}, for each tuple in $\mathcal E_n$ the assignment
\[
             \sum_i a_i x_i\ \longmapsto\ \alpha_n\sum_i a_i,
             \qquad \alpha_n=\theta_n/(2\kappa n)
\]
defines a functional of norm at most one. Extend it by Hahn--Banach to $g_{(x_1,\ldots,x_n)}\in B_{Z^*}$. Outside $\mathcal E_n$ set this functional equal to zero.

For any prefix $P$, take successive weak-star ultralimits in the remaining positions to obtain $g_P\in B_{Z^*}$, using weak-star compactness of the dual ball. Call $P$ extendible if, after fixing $P$, the set of suffixes completing it to a tuple in $\mathcal E_n$ belongs to the remaining iterated ultrafilter. At full length this means that the tuple belongs to $\mathcal E_n$. The empty prefix is extendible. For an extendible $P$, the functional $g_P$ takes the value $\alpha_n$ on each vector of $P$. For a shorter extendible prefix, $Px$ is extendible for a set of $x$ belonging to $\mathcal U$, and
\[
                  d(P,x)=g_{Px}-g_P\wk0\quad(x\to\mathcal U).
\]

Enumerate all nodes with ancestors preceding descendants. In $Z$ choose a dense sequence $(z_i)$. At node number $l$, let $n(l)$ be the parameter of its tree and write $\alpha^{(l)}=\alpha_{n(l)}$. Form $P$ from the $x_i$ of the strict ancestors in the same segment as the current node, in order of increasing level. At the start of a segment take the empty prefix. By induction $P$ is extendible. Write $x_i,f_i$ for the vectors and functionals already chosen, where $i<l$ ranges over all earlier nodes in the enumeration of the forest. Choose $x_l\in S_Z$ so that $Px_l$ is extendible and
\[
 \begin{aligned}
 g_P(x_l)&=0,\qquad f_i(x_l)=0\quad(i<l),\\
 |d_l(z_i)|&<2^{-l}\quad(i\le l),\qquad
 \sum_{i<l}|d_l(x_i)|\,\|f_i\|/\alpha^{(i)}\le0.01\,2^{-l},
 \end{aligned}
\]
where $d_l=d(P,x_l)$. At each step there are only finitely many conditions. The first line follows from the choice of ultrafilter and the second from the weak-star limit of $d(P,x)$. Put
\[
        f_l=d_l-\sum_{i<l}\frac{d_l(x_i)}{\alpha^{(i)}}f_i,\qquad
        u_l=x_l/\alpha^{(l)} .
\]
Since $d_l(x_l)=\alpha^{(l)}$, the vanishing conditions in the first line above give $f_i(u_j)=\unit_{\{i=j\}}$ on all nodes by induction. Moreover, $\|d_l\|\le2$ and $\|f_l-d_l\|\le0.01\,2^{-l}$, so density gives $f_l\wk0$. In particular the successors of every node satisfy the required limit.

If the prefixes along a contiguous subsegment run from $P_0$ to $P_1$, then $\sum d_l=g_{P_1}-g_{P_0}$ over that subsegment, even if other nodes intervene in the enumeration of the forest. This sum has norm at most two, and the sum of the norms of all corrections is at most $0.01$. Complete the chosen prefix of the segment to a tuple in $\mathcal E_n$ and set all coefficients outside the subsegment to zero. The sum of the $x_i$ over the subsegment then has norm at most $\kappa\theta_n$. Dividing by $\alpha_n$ gives~\eqref{bm:partial}.
\end{proof}

\begin{theorem}\label{bm:univ}
Every infinite-dimensional separable real Banach space $(Z,\|\cdot\|)$ admits an equivalent norm $N$ such that
\[
        \|x\|/26\le N(x)\le 5.2\|x\|,\qquad h(Z,N)=\Lambda .
\]
This norm admits an optimal canonical homogeneous selection. Every number in $[h(Z),\Lambda]$ is the index of some equivalent renorming of $Z$.
\end{theorem}
\begin{proof}
Take the vectors and functionals of Lemma~\ref{bm:pairs} and in~\eqref{bm:parameters} set $a=\Lambda$. If the sum over every contiguous subsegment of a segment has norm at most $B$, then for nonnegative monotone weights the weighted sum has norm at most $B$ times the largest weight. This follows by writing the weights as a nonnegative linear combination of indicators of initial or final segments. For weights decreasing from one end as $1,t,t^2,\ldots$, the sum of the largest weights on the successive segments of a path is at most
\[
                  H=1+(1-\ee^{-1})^{-1}.
\]
The first segment may be incomplete. Starting with the second, the largest weights are bounded successively by $1,t^n,t^{2n},\ldots$, and $t^n=\ee^{-1}$. The same applies in reverse order. Thus $\|\eta_k\|\le2.01 H<5.2$.

For $0\le j\le d$ take
\[
             w_j=\left(\sum_{r=0}^{n-1}t^r\right)^{-1}
                              \sum_{i=j-n}^{j-1}u_i .
\]
Biorthogonality gives $\eta_{j-1}(w_j)=1$. For $k<j$, the value of $\eta_k$ on the numerator is a geometric sum of at most $n$ terms, so $0\le\eta_k(w_j)\le1$. These $n$ terms meet at most two segments, and the denominator satisfies $(1-\ee^{-1})/(1-t)\ge n(1-\ee^{-1})$. Since $\beta(\Lambda)=1$, in~\eqref{bm:remainder} we have
\[
          \|Q_j\|\le2\kappa^2
             \left(\frac{2}{1-\ee^{-1}}+\Lambda H\right)<26 .
\]
The last two numerical bounds follow directly from $\ee>2.718,\ \Lambda<3.595$. Thus~\eqref{bm:norm} with $C=26$ gives the desired norm comparison, Lemma~\ref{bm:forest} gives the lower bound $\Lambda$, and Theorem~\ref{thm:univ} gives a selection attaining the upper bound.

Finally let $N_v=(1-v)\|\cdot\|+vN$, $0\le v\le1$. Since $N_v\ge\|\cdot\|/26$ and $|N_v(x)-N_w(x)|\le 5.2|v-w|\|x\|$, the distortion of the corresponding identity isomorphism tends to one as $v\to w$. By~\eqref{eq:mon} the index is continuous in $v$, and the intermediate value theorem gives the assertion about the interval. The uniform distortion bound $26\cdot5.2=135.2$ here is only a sufficient bound.
\end{proof}

%% file: ann-tensor.tex
\section{The tensor limit for AM-spaces and its continuity}\label{app:tensor}

Throughout this section, all AM-spaces are nonzero, real and separable. In the notation of Lemma~\ref{lem:representation}, put
\[
 R_X^\ell=\{t\in(0,1):t\theta\in\overline{S_X^\ell}^{\,w^*}
                     \text{ for some }\theta\in S_X^\ell\},
 \qquad r_X=\sup(R_X^\ell\cup\{0\}).
\]
We call the elements of $R_X^\ell$ strict shrinkage ratios. This definition excludes cluster points of norm one. Write
$X_n=X^{\widehat\otimes_\varepsilon n}$ and let $U$ be as in~\eqref{eq:U}.

\begin{theorem}\label{tp:limit}
For each $n\ge1$, $j_{X_n}$ has a bounded linear left inverse of norm at most $U(r_X)$, and
\begin{equation}\label{tp:lim}
 h_n(X)\uparrow h_\infty(X)=U(r_X).
\end{equation}
If $0<r_X<1$, then
\[
 0\le U(r_X)-h_n(X)\le \frac{r_X(1+U(r_X))}{1+n(1-r_X)} .
\]
Moreover,
\[
 h_\infty(X\ot Y)=h_\infty(X\oplus_\infty Y)
               =\max\{h_\infty(X),h_\infty(Y)\}.
\]
\end{theorem}

We first prove two geometric facts. The first expresses the shrinkage ratios of a tensor product in terms of those of its factors. The second uses a single shrinkage ratio to construct an embedding of a sequence space with a linear left inverse.

\subsection{Products of lattice homomorphisms and direct sums}

\begin{lemma}\label{tp:prod}
In its natural function representation, $Z=X\ot Y$ is an AM-space, and
\begin{align*}
 S_Z^\ell&=\{\theta\otimes\eta:\theta\in S_X^\ell,\ \eta\in S_Y^\ell\},\\
 R_Z^\ell\cup\{1\}&=(R_X^\ell\cup\{1\})(R_Y^\ell\cup\{1\}).
\end{align*}
The product on the right consists of all pairwise products. In particular, $r_Z=\max\{r_X,r_Y\}$. If $W=(\bigoplus_j W_j)_{c_0}$ is a finite or countable sum, then $R_W^\ell=\bigcup_jR_{W_j}^\ell$ and hence $r_W=\sup_j r_{W_j}$.
\end{lemma}
\begin{proof}
Represent $x\otimes y$ on $K_X^\ell\times K_Y^\ell$ by the function $(\phi,\psi)\mapsto\phi(x)\psi(y)$. By Lemma~\ref{lem:representation} and the norming set formula in Section~\ref{sec:base}, the uniform norm agrees with the injective norm. To show that the closed range is a sublattice, take $F=\sum_{i=1}^m x_i\otimes y_i$ and put $u=\sum_i|x_i|,\ v=\sum_i|y_i|$. Wherever $\phi(u)\psi(v)>0$, write
\[
 |F(\phi,\psi)|=\phi(u)\psi(v)\left|\sum_i p_i q_i\right|,\qquad
 p_i=\phi(x_i)/\phi(u),\quad q_i=\psi(y_i)/\psi(v).
\]
Approximate the absolute value on the right uniformly by polynomials on $[-1,1]^{2m}$. Factor each monomial into its $p$ and $q$ parts and multiply these by $\phi(u)$ and $\psi(v)$, respectively. Extending each factor by zero where its denominator vanishes gives a continuous positively homogeneous function of degree one, so the two factors come from the respective spaces $X,Y$. The error increases by a factor of at most $\|u\|\|v\|$, whence $|F|\in Z$. The general case follows by uniform approximation.

On any closed sublattice $G\subset C(K)$, every nonzero bounded lattice homomorphism $\lambda$ is a positive multiple of a point evaluation. Indeed, the sublinear bound $\|\lambda\|\|f^+\|_\infty$ allows us to extend $\lambda$ to a positive measure. Choose $u\in G_+$ with $\lambda(u)>0$ and a point $s$ in the support of the measure with $u(s)>0$. For each $f\in G$, the function $|\lambda(u)f-\lambda(f)u|$ has integral zero and thus vanishes on the entire support. Evaluating at the same $s$ proves the assertion.

On $Z$ the point evaluation $\phi\otimes\psi$ has norm $\|\phi\|\|\psi\|$, since simple tensors give the lower bound by approximation. Normalization gives the first identity. The product map $(\phi,\psi)\mapsto\phi\otimes\psi$ is weak-star continuous, since evaluations on finite sums of simple tensors are continuous and approximate all evaluations uniformly. By compactness, $\overline{S_Z^\ell}^{\,w^*}$ is precisely the image of the product of the two closures. Taking the norms of all nonzero points gives the second identity.

A nonzero lattice homomorphism on a direct sum can be nonzero on only one summand, for otherwise it would take positive values on two disjoint positive elements. The density of finitely supported vectors shows that this summand determines the homomorphism. As the summand index leaves every finite set, unit lattice homomorphisms converge weak-star to zero. Thus every nonzero cluster point comes from a fixed summand, as required.
\end{proof}

\subsection{Almost isometric embeddings of sequence spaces}

In the notation of Corollary~\ref{cor:ht}, write $E_t$ as
\[
 E_t=\{(x_0,x_1,\ldots)\in\ell_\infty:\lim_{j\to\infty}x_j=t x_0\},
                 \qquad 0\le t\le1 .
\]
This also defines the endpoint spaces $E_0$ and $E_1$, which are lattice isometric to $c_0$ and $c$, respectively. The unit lattice homomorphisms are precisely the coordinate evaluations. If a lattice homomorphism is nonzero on a tail unit vector $e_j$, disjointness forces it to annihilate every vector whose $j$th coordinate is zero. If it vanishes on all $e_j$, it annihilates the entire tail copy of $c_0$. Thus $R_{E_t}^\ell=\{t\}$ for $0<t<1$, and the set of strict shrinkage ratios is empty at both endpoints.

\begin{lemma}\label{tp:copy}
Suppose that distinct $\eta_j\in S_X^\ell$ satisfy $\eta_j\wk t\theta$, where $\theta\in S_X^\ell$ and $0<t\le1$. For every $\varepsilon>0$ there are linear operators
\[
 A:E_t\longrightarrow X,\qquad B:X\longrightarrow E_t,\qquad
 BA=\id_{E_t},\quad \|A\|\le1,\quad \|B\|\le1+\varepsilon .
\]
\end{lemma}
\begin{proof}
Choose $0<\delta<1/3$ so that $(1-3\delta)^{-1}<1+\varepsilon$. Take a positive element $y$ of the unit ball with $\theta(y)>1-\delta$. Since $\eta_j(y)\to t\theta(y)$, we may discard finitely many terms to ensure that
\[
 t(1-\delta)<\eta_j(y)<t+\delta,\qquad
 \eta_j(y)<t+(1-t)\delta/2\quad(t<1).
\]
Discard the term equal to $\theta$, if any. In the affine hyperplane $\{\xi:\xi(y)=1\}$, the points
$\zeta_j=\eta_j/\eta_j(y)$ are distinct and converge weak-star to $\zeta=\theta/\theta(y)$, which differs from all of them. Passing to a subsequence, we can find pairwise disjoint basic open sets avoiding $\zeta$, one around each $\zeta_j$. At each step, choose the next point in the neighborhood of $\zeta$ retained at the preceding step. Within it, separate the point and $\zeta$ by disjoint neighborhoods and retain the latter for the next step.

Shrink the $j$th open set to an intersection of finitely many conditions $|\xi(x_i)-\zeta_j(x_i)|<a$, where $a>0$ and the $x_i$ may depend on $j$. Put
\[
             v_j=\left(a y-\bigvee_i|x_i-\zeta_j(x_i)y|\right)^+ .
\]
Then $\eta_j(v_j)>0$. If $\phi\in S_X^\ell$ and $\phi(v_j)>0$, then $\phi(y)>0$ and $\phi/\phi(y)$ belongs to this open set. Thus the $v_j$ are pairwise disjoint, $\theta(v_j)=0$, and $\eta_i(v_j)=0$ for $i\ne j$.

For $t<1$, choose positive elements $g_j$ of the unit ball with $\eta_j(g_j)>1-(1-t)\delta/2$ and put
\[
 u_j=N_jv_j\wedge (y/t)\wedge\frac{(g_j\vee y)-y}{1-t}.
\]
For $t=1$, put $u_j=N_jv_j\wedge y$. The preceding inequalities give, for sufficiently large $N_j$,
\[
 \eta_j(u_j)>1-\delta,\qquad t u_j\le y,\qquad
 \|y+(1-t)u_j\|\le1 .
\]
In particular, $u_j\le y+(1-t)u_j$, so $\|u_j\|\le1$. Define
\[
 A x=x_0y+\sum_{j\ge1}(x_j-tx_0)u_j,\qquad
 Qz=(\theta(z),\eta_1(z),\eta_2(z),\ldots).
\]
By disjointness and the AM-space property, the norm of each tail of the series is bounded by the supremum of the absolute values of its coefficients, so the series converges. Each unit lattice homomorphism takes a positive value on at most one $u_j$. In that case its value on $Ax$ is its value on $x_0(y-tu_j)+x_ju_j$, so the norm bound on $y+(1-t)u_j$ makes $A$ a contraction. The map $Q$ is also a contraction and takes values in $E_t$. For $j\ge1$ we have
\[
 (QAx-x)_j=(\eta_j(u_j)-1)x_j+
                  (\eta_j(y)-t\eta_j(u_j))x_0 .
\]
Together with the estimate for the initial coordinate this gives $\|QA-\id\|\le3\delta$. Take $B=(QA)^{-1}Q$.
\end{proof}

Put $c_n(t)=h_n(E_t)=h(X_{t,n})$ for $0<t<1$, where the second equality follows from Proposition~\ref{prop:power-tree}. By~\eqref{eq:finite}, $c_n$ is continuous, since the terms corresponding to the finitely many partitions are continuous and the minimum is taken over a fixed compact probability simplex. For $t\in R_X^\ell$, metrizability supplies the sequence in Lemma~\ref{tp:copy}. Replacing $A,B$ by their $n$th tensor powers, applying~\eqref{eq:mon} and letting $\varepsilon\downarrow0$, we obtain
\begin{equation}\label{tp:low}
 h_n(X)\ge c_n(t)\quad(t\in R_X^\ell),\qquad
 h_n(X)\ge c_n(r_X)\quad(0<r_X<1).
\end{equation}
The second inequality uses only continuity and requires no monotonicity of $c_n$.

\subsection{Compatible measures indexed by finite sequences}

We turn to the upper bound. A single unit lattice homomorphism can be the starting point for many shrinkage ratios. We construct measures recursively so that the measure assigned to each prefix is compatible with every possible continuation.

Let $R\subset(0,1)$. Write $w=t_1\cdots t_i$ for a finite sequence of elements of $R$, allowing the empty sequence $\varnothing$, and write $wt$ for the sequence obtained by appending $t$. Put $L_i=B_{\ell_1^{i+1}}$, with coordinates numbered from $0$. The linear contraction
\[
 D_t:\ell_1^{i+2}\to\ell_1^{i+1},\qquad
 D_t(z_0,\ldots,z_{i+1})=(z_0,\ldots,z_{i-1},z_i+t z_{i+1})
\]
maps $L_{i+1}$ into $L_i$. This is how the coefficients combine when the last unit lattice homomorphism converges to $t$ times the preceding one.

\begin{lemma}\label{tp:transfer}
Let $\pi$ be a probability measure on a compact set $I\subset[1,\infty)$. For a positive measure $\lambda$, write $m(\lambda)=\int_I x\dd\lambda(x)$. Suppose that for each $b=1/t$ with $t\in R$ there is a positive linear contraction $T_b:M(I)\to M(I)$ satisfying
\begin{equation}\label{tp:Tb}
 T_b\pi\le\pi,\qquad
 \|\lambda\|-\|T_b\lambda\|+b\,m(T_b\lambda)\le m(\lambda)
                            \quad(\lambda\ge0).
\end{equation}
Put
\[
 J_b=\int_I(1+bx)\dd(\pi-T_b\pi)(x),\qquad
 A_\varnothing=m(\pi),\qquad A_{wt}=t(A_w+J_{1/t}).
\]
Then for all $w$ simultaneously we can choose on $L_i$ an odd measure $\nu_w$, where $i=|w|$, such that
\begin{equation}\label{tp:nu}
 \|\nu_w\|\le A_w,\qquad \int_{L_i} z\dd\nu_w(z)=e_i,\qquad
 (D_t)_\#\nu_{wt}=t\nu_w .
\end{equation}
\end{lemma}

\begin{proof}
Put $a_\varnothing=1,\ a_{wt}=a_w/t$. At $w$, write $a=a_w$ and construct positive measures $\lambda_j$, vectors $V_j\in\R^{i+1}$ and numbers $p_j\ge0$ for $0\le j\le i$ satisfying
\begin{align}
 &\sum_j\lambda_j=\pi,\qquad \sum_j V_j=a e_i,\qquad
             (V_j)_i=a\|\lambda_j\|,\notag\\
 &\sum_{l<i}|(V_j)_l|+a\,m(\lambda_j)\le p_j,\qquad
                \sum_jp_j=a A_w .\label{tp:row}
\end{align}
For the empty sequence take $\lambda_0=\pi,\ V_0=e_0,\ p_0=m(\pi)$. When appending $t=1/b$, replace each old term by
\[
 \lambda'_j=T_b\lambda_j,\qquad
 V'_j=(V_j-a\|\lambda'_j\|e_i,\ ab\|\lambda'_j\|),\qquad p'_j=p_j .
\]
By contractivity, the coordinate of $V'_j$ with index $i$ has absolute value $a(\|\lambda_j\|-\|\lambda'_j\|)$. After adding $ab\,m(\lambda'_j)$, we see from~\eqref{tp:Tb} that the sum is at most $a\,m(\lambda_j)$, so the inequality in~\eqref{tp:row} persists. For the new term take
\[
 \lambda'_{i+1}=\pi-T_b\pi,\quad d=\|\lambda'_{i+1}\|,\quad
 V'_{i+1}=(-ad e_i,ab d),\quad p'_{i+1}=aJ_b .
\]
The coordinates with index $i$ sum to zero, the last coordinates sum to $ab$, and $\sum_jp'_j=a(A_w+J_b)=ab A_{wt}$. This completes the recursion.

Since $x\ge1$ on $I$, we have $\|V_j\|_1\le p_j$. Using the notation of Section~\ref{sec:base} for the odd part of a point mass, put
\[
                   \nu_w=\frac1a\sum_{j:p_j>0}p_j[V_j/p_j].
\]
The norm bound and barycenter follow from~\eqref{tp:row}. The denominators of the old terms are unchanged, $D_t V'_j=V_j$, and $D_tV'_{i+1}=0$. The odd part of a point mass at zero vanishes, so division by $ab$ gives the last identity in~\eqref{tp:nu}.
\end{proof}

\subsection{Continuous selections on the ball of lattice homomorphisms}

\begin{lemma}\label{tp:cont}
Put $S=S_X^\ell,\ R=R_X^\ell$. Suppose that a family of odd measures satisfies~\eqref{tp:nu}. If all $A_w\le M$, then $j_X$ has a bounded linear left inverse of norm at most $M$.

More generally, for each $w$ one may specify a relatively weak-star open set $O_w\subset S$, with $O_\varnothing=S$. Only for $O_w\ne\varnothing$ do we require $A_w\le M$. In this case we assume that
\begin{equation}\label{tp:allow}
 \theta\in O_w,\quad \eta_j\in S,\quad\eta_j\wk t\theta,\quad 0<t<1
 \quad\Longrightarrow\quad
 \eta_j\in O_{wt}\ \text{eventually}.
\end{equation}
\end{lemma}
\begin{proof}
The choice $O_w=S$ gives the first assertion. In $B_X$ take a dense sequence $(x_j)$ and put
\[
 d(\xi,\eta)=\sum_{j\ge1}2^{-j}|(\xi-\eta)(x_j)|,\qquad p(\xi)=d(\xi,0).
\]
This metric induces the weak-star topology on each bounded ball. For $w=t_1\cdots t_i$, choose $\theta_0,\ldots,\theta_i\in S$ subject to $\theta_l\in O_{w|l}$, where $w|l$ is the prefix of length $l$, and
\begin{equation}\label{tp:strict}
 d(\theta_l,t_l\theta_{l-1})<2^{-l}p(\theta_l)\qquad(1\le l\le i).
\end{equation}
On $K_X$ these data define an odd measure $\mu$ by
\[
             \mu(f)=\int_{L_i} f\left(\sum_{l=0}^i z_l\theta_l\right)
                                  \dd\nu_w(z)\qquad(f\in C(K_X)).
\]
Since $\|z\|_1\le1$, all evaluation points belong to $K_X$. By~\eqref{tp:nu}, $\mu$ has barycenter $\theta_i$ and $\|\mu\|\le M$.

We first derive an estimate independent of the length of the sequence. If $f$ is Lipschitz with respect to $d$ with constant $C$, then
\begin{equation}\label{tp:zero}
                       |\mu(f)|\le 2\ee MCp(\theta_i).
\end{equation}
For $i=0$, oddness gives $\mu(\unit)=0$, so subtracting the constant $f(0)$ in the integral gives the bound $MCp(\theta_0)$. For $i\ge1$, let $\mu^-$ denote the measure obtained by deleting the last term. Replacing $\theta_i$ by $t_i\theta_{i-1}$ in the integral gives exactly $t_i\mu^-(f)$. Thus
\[
 \begin{aligned}
 |\mu(f)-t_i\mu^-(f)|&\le MC\,2^{-i}p(\theta_i),\\
 t_i p(\theta_{i-1})&\le(1+2^{-i})p(\theta_i).
 \end{aligned}
\]
Hence $|\mu(f)|\le C_i MC p(\theta_i)$, where $C_0=1$ and $C_i+1=(1+2^{-i})(C_{i-1}+1)\le2\ee$. This proves~\eqref{tp:zero}.

For $\theta\in S$, write $v=\theta/p(\theta)$ and $a(v)=p(\theta)$. The function $a$ is well defined since each ray contains a unique unit lattice homomorphism. Give the set of directions the weak-star topology and put
\[
 V_m=\{v:a(v)\ge1/m\}\qquad(m\ge1).
\]
This is the image of $K_X^\ell\cap\{p\ge1/m\}$ under $\xi\mapsto\xi/p(\xi)$, so it is compact and metrizable and is contained in $mK_X$. Let $\mathcal F(v)$ be the weak-star closed convex hull obtained by taking all the sequences with endpoint $\theta_i=a(v)v$ and dividing each resulting measure $\mu$ by $a(v)$. The empty sequence ensures nonemptiness. Every measure in this set has barycenter $v$ and norm at most $M/a(v)$.

On each $V_m$, $\mathcal F$ is a lower semicontinuous correspondence with compact convex values in the weak-star compact metrizable ball in $M(K_X)$ of radius $mM$. To prove lower semicontinuity, let $v_j\to v$ and suppose that an open set meeting $\mathcal F(v)$ misses $\mathcal F(v_j)$ along a subsequence. Pass to a further subsequence such that $a_j=a(v_j)\to b\ge1/m$. Since $bv\in K_X^\ell$, we have $b\le a(v)$. Thus
\[
 \theta'_j=a_jv_j\wk t\theta,\qquad
             \theta=a(v)v,\qquad t=b/a(v)\in(0,1].
\]
Consider any sequence with endpoint $\theta$. If $t=1$, replace the endpoint by $\theta'_j$. Since $O_w$ is relatively open and~\eqref{tp:strict} is strict, the replacement is eventually admissible, and the resulting measures converge to $\mu$. If $t<1$, then $t\in R$. Append the fixed ratio $t$ and the new endpoint $\theta'_j$ to the original sequence. Condition~\eqref{tp:allow} makes the endpoint admissible, and in the new inequality in~\eqref{tp:strict} the left side tends to zero while the right side tends to $2^{-i-1}b>0$. By~\eqref{tp:nu}, the resulting measures converge to $t\mu$. Both limits follow by bounded convergence for a fixed measure. After division by $a_j$, both sequences converge to $\mu/a(v)$. We can carry out this procedure simultaneously for the terms of a finite convex combination. Since the open set contains such a combination, we have a contradiction.

Put $V_0=\varnothing$. Since $X$ is separable, $K_X$ is compact and metrizable, so $C(K_X)$ is separable. On $V_m$ we can choose a continuous selection extending the one already defined on the closed subset $V_{m-1}$. To do so, replace the correspondence on the preceding subset by the singleton consisting of the previously selected value at each point. Since the subset is closed and the old selection is relatively continuous, the lower semicontinuity just proved carries over to the modified correspondence. On the common ball of measures, use a dense sequence in the unit ball of $C(K_X)$ to define a metric of the same form as $d$. This metric satisfies the convexity inequality for convex combinations. Given $\delta>0$, choose at each point a fixed element of the corresponding set. On some neighborhood of the point, its distance to the corresponding sets is less than $\delta$. Take a finite subcover and average with a subordinate partition of unity to obtain a continuous $\delta$-approximate selection. At each point choose a new fixed element of the corresponding set within $\delta$ of the approximate selection. Shrink the neighborhood so that this element is within $2\delta$ of the old approximate selection and within $\delta/2$ of the corresponding sets. Averaging again halves the approximation error. Iterating gives summable changes, and the uniform limit in the compact metric ball is a continuous selection. Extending successively, we obtain $\mu_v\in\mathcal F(v)$ continuous on each of these sets.

Put $\sigma(0)=0$ and, for nonzero $\xi\in K_X^\ell$, set
\[
                      \sigma(\xi)=p(\xi)\mu_{\xi/p(\xi)} .
\]
For $v=\xi/p(\xi)$, we have $\|\xi\|=p(\xi)/a(v)$. Thus $\sigma$ is positively homogeneous of degree one. The selected measure has barycenter $\xi$, and $\|\sigma(\xi)\|\le M\|\xi\|$. Near a nonzero point, $p$ is bounded below by a positive constant. Since $a(v)\ge p(\xi)$, continuity on one of the compact sets suffices. By~\eqref{tp:zero} and passage to the closed convex hull, $|\sigma(\xi)(f)|\le2\ee MCp(\xi)$. Lipschitz functions are uniformly dense in the continuous functions on a compact metric space, so the uniform norm bound gives weak-star continuity of $\sigma$ at zero as well.

For $f\in C(K_X)$, use Lemma~\ref{lem:representation} to define $Pf\in X$ by
$\xi(Pf)=\sigma(\xi)(f)$ for all $\xi\in K_X^\ell$. Then $P$ is linear, $\|P\|\le M$, and $Pj_X=\id_X$. In particular, $P^*|_{K_X}$ is a real-homogeneous selection on the entire dual ball.
\end{proof}

The same restriction and adjoint arguments show that for every nonzero real AM-space,
\[
 h(X)=\inf\{\|P\|:P:C(K_X)\to X\ \text{bounded linear},\ Pj_X=\id_X\}.
\]
Indeed, restricting any canonical homogeneous selection to $K_X^\ell$ defines $P$ as above. This identity itself requires no separability.

\subsection{The optimal upper bound in terms of shrinkage ratios}

\begin{proof}[Proof of Theorem~\ref{tp:limit}]
We first prove the norm bound for a left inverse of $j_X$. If $r_X=0$, Lemma~\ref{tp:cont} requires only the measure $[e_0]$ for the empty sequence. If $r_X=1$, restrict the selection of Theorem~\ref{thm:univ} to the ball of lattice homomorphisms. Suppose that $0<r_X<1$, put $\beta=1/r_X$, and choose a minimizer in~\eqref{eq:U}. Denote this positive integer by $k$. Then
\[
 M=U(r_X)=\frac{\beta^k+1}{k(\beta-1)},\qquad
 I=\{\beta^j:0\le j<k\},\qquad
 \pi=\frac1k\sum_{j=0}^{k-1}\delta_{\beta^j}.
\]
We have $m(\pi)=(\beta^k-1)/(k(\beta-1))<M$. For $t\in R_X^\ell$, write $b=1/t\ge\beta$. We shall verify~\eqref{tp:Tb} and arrange that
\begin{equation}\label{tp:J}
                           J_b\le M(b-1).
\end{equation}
The recursion then gives $A_w\le M$, so Lemmas~\ref{tp:transfer} and~\ref{tp:cont} apply.

If $\beta^m\le b<\beta^{m+1}$ and $1\le m<k$, put
\[
 \gamma=\frac{\beta(b-\beta^m)}{b(\beta-1)}\in[0,1),\qquad
 b\big((1-\gamma)\beta^{-m}+\gamma\beta^{-m-1}\big)=1 .
\]
Define a positive linear contraction by
\[
 T_b\delta_{\beta^j}=(1-\gamma)\delta_{\beta^{j-m}}
                          +\gamma\delta_{\beta^{j-m-1}},
\]
omitting all terms with negative exponents. For $j\ge m+1$, the second inequality in~\eqref{tp:Tb} is an equality. For $j=m$, the left side is $\gamma+(1-\gamma)b\le\beta^m$, since $\beta^m=(1-\gamma)b+\gamma b/\beta$. For $j<m$, the left side is one. Summing over the point masses gives the inequality. A direct calculation at each point yields
\[
 k(\pi-T_b\pi)=\sum_{j=k-m}^{k-1}\delta_{\beta^j}
                                +\gamma\delta_{\beta^{k-m-1}}\ge0 .
\]
Hence
\[
 \begin{aligned}
 kJ_b&=m+\gamma+
        b\left(\sum_{j=k-m}^{k-1}\beta^j+\gamma\beta^{k-m-1}\right)\\
     &=m+\gamma+(b-1)\frac{\beta^k}{\beta-1}.
 \end{aligned}
\]
Now $m(\beta-1)\le\beta^m-1$ and $\gamma(\beta-1)\le b-\beta^m$ give~\eqref{tp:J}. If $b\ge\beta^k$, take $T_b=0$. Then~\eqref{tp:Tb} is immediate and
\[
 kJ_b=k+b\frac{\beta^k-1}{\beta-1}
       \le(b-1)\frac{1+\beta^k}{\beta-1},
\]
since $k(\beta-1)\le\beta^k-1\le2b-\beta^k-1$. This also covers $k=1$ and proves the upper bound for the left inverse.

By Lemma~\ref{tp:prod}, $X_n$ is again a separable AM-space and $r_{X_n}=r_X$, so the same bound holds for the left inverse at every order. Together with~\eqref{eq:powers}, \eqref{tp:low} and Theorem~\ref{thm:geo}, this proves the limit and the error estimate for $0<r_X<1$. If $r_X=1$, first fix $t\in R_X^\ell$ and let $n\to\infty$ to obtain $h_\infty(X)\ge U(t)$, then, within $R_X^\ell$, let $t\to1$. If $r_X=0$, the index is one at every order. Finally, Lemma~\ref{tp:prod} and the monotonicity of $U$ give the two maximum formulas.
\end{proof}

Since $U$ is injective, $r_X$, though defined in terms of the lattice order, is invariant under surjective linear isometries. Moreover, Theorem~\ref{thm:shrink} and~\eqref{tp:lim} give
\[
                   h(X)=1\quad\Longleftrightarrow\quad
                   r_X=0\quad\Longleftrightarrow\quad h_\infty(X)=1 .
\]

\subsection{The joint range of a finite-order index and the limit}

We use the multiplicative convention for $d_{\rm BM}(X,Y)$, taking the infimum of the distortions $\|T\|\|T^{-1}\|$ over all surjective linear isomorphisms, with value infinity if none exist. The norms of the $n$th tensor power of a surjective isomorphism and of its inverse are bounded by the $n$th powers of the respective norms. By~\eqref{eq:mon}, even for arbitrary nonzero separable real Banach spaces we have
\begin{equation}\label{tp:BM}
           |\log h_n(X)-\log h_n(Y)|\le n\log d_{\rm BM}(X,Y).
\end{equation}

\begin{theorem}\label{tp:joint}
Fix $n\ge1$. As $X$ ranges over the nonzero separable real AM-spaces,
\begin{equation}\label{tp:range}
 \{h_n(X): h_\infty(X)=U(r)\}=
 \begin{cases}
     \{1\},&r=0,\\
     {[c_n(r),U(r)]},&0<r<1,\\
     (1,\Lambda],&r=1.
 \end{cases}
\end{equation}
The endpoints in the middle line are distinct, and every value in that line is attained by a space isomorphic to $c_0$. In particular, for fixed $r_X=r\in(0,1)$, the best lower and upper bounds on $h(X)$ are $H(r)$ and $U(r)$, respectively.
\end{theorem}
\begin{proof}
By Theorem~\ref{tp:limit}, the condition on the limit is equivalent to $r_X=r$. By~\eqref{tp:low} and Theorem~\ref{thm:geo}, the bounds in the middle line are necessary and $c_n(r)<U(r)$. Necessity at the two endpoints has also been proved. For $r=0$ we may take $c_0$.

For $0<s<1$, take the space of Corollary~\ref{cor:range}, $Z_s=(\bigoplus_{j\ge1}X_{s,j})_{c_0}$, and put $Z_0=(\bigoplus_{j\ge1}c_0(T_j))_{c_0}$. By Proposition~\ref{prop:power-tree} and Lemma~\ref{tp:prod},
\[
                 r_{Z_s}=s,\qquad h(Z_s)=h_\infty(Z_s)=U(s)
                    \quad(0\le s<1).
\]
We show that these spaces depend continuously on $s$ in the Banach--Mazur distance. On $\ell_\infty(T_j)$, define $B_j f$ by copying the value at the parent to each nonroot node and setting the root value to zero. Interpret $X_{0,j}$ as $c_0(T_j)$. By the difference representation in Section~\ref{sec:finite},
\[
          X_{s,j}=(\id-sB_j)^{-1}c_0(T_j),\qquad
          \|(\id-sB_j)^{-1}\|\le(1-s)^{-1}.
\]
Thus $(\id-uB_j)^{-1}(\id-sB_j)$ maps $X_{s,j}$ isomorphically onto $X_{u,j}$ and differs from the identity by an operator of norm at most $|u-s|/(1-u)$. Interchange $s,u$ for the inverse. The estimate is independent of $j$, so the distortion on the direct sum tends to one as $u\to s$. In particular, each $Z_s$ is isomorphic to $c_0$.

For a fixed nonzero separable real Banach space $F$, take the direct sum of the preceding isomorphism with the identity on $F$. By~\eqref{tp:BM}, the function $s\mapsto h_n(F\oplus_\infty Z_s)$ is continuous. Moreover,
\begin{equation}\label{tp:path}
 h_n(F\oplus_\infty Z_0)=h_n(F),\qquad
 h_n(F\oplus_\infty Z_s)\ge U(s).
\end{equation}
Indeed, $Z_0$ is isometric to $c_0$, and $G\ot c_0$ is isometric to a sum of countably many copies of $G$ with the $c_0$-norm. For the latter isometry, coordinate evaluations are norming on finitely supported vectors, and density gives the result upon completion. Expanding by the distributive law of Section~\ref{sec:base}, we see that the terms containing $Z_0$ are therefore sums of lower powers of $F$ with the $c_0$-norm, with the zeroth power taken to be $\R$. Proposition~\ref{prop:sum} and~\eqref{eq:powers} give the first identity. The second assertion follows since the coordinate embedding of $Z_s$ has a contractive left inverse.

For $0<r<1$, take $F=E_r$ and let $s$ vary from $0$ to $r$. Lemma~\ref{tp:prod} ensures that $r_{F\oplus_\infty Z_s}=r$ throughout. By~\eqref{tp:path} and Theorem~\ref{tp:limit}, the $n$th indices at the endpoints are exactly $c_n(r),U(r)$. The intermediate value theorem gives the entire interval. Here $E_r=X_{r,1}$ is also isomorphic to $c_0$.

For $r=1$, given $1<b<\Lambda$, choose $0<t_j\uparrow1$ with $t_j<1$ and $t_1^{-n}<b$. Put
\[
       F=\left(\bigoplus_j E_{t_j}\right)_{c_0},\qquad
       G=\left(\bigoplus_j E_1\right)_{c_0}.
\]
Then $r_F=1,\ r_G=0$. Multiplying only the initial coordinate in the $j$th summand by $t_j$ gives a surjective isomorphism from $F$ to $G$ of distortion at most $1/t_1$. Thus $h_n(F)\le t_1^{-n}<b$. In~\eqref{tp:path}, increase $s$ from zero until $U(s)>b$, which occurs for some $s<1$. This gives the desired value $b$. These spaces too are isomorphic to $c_0$, since taking the limit and subtracting it from each term identifies $E_1=c$ isomorphically with $\R\oplus_\infty c_0$, and the isomorphisms on the summands and their inverses are uniformly bounded.

Finally, choose $0<s_j\uparrow1$ with $s_j<1$. By Corollary~\ref{cor:range}, the first-order index of $(\bigoplus_j Z_{s_j})_{c_0}$ is already $\Lambda$, so all its indices equal $\Lambda$. This proves~\eqref{tp:range}. The last assertion follows from $c_1(r)=H(r)$.
\end{proof}

\subsection{The finite-order gap for spaces isomorphic to the space of null sequences}

\begin{proposition}\label{tp:gap}
If $X$ is a real AM-space isomorphic to $c_0$ and $D=d_{\rm BM}(X,c_0)$, then
\begin{equation}\label{tp:gapbound}
             h_n(X)\le \Lambda-\frac{1}{[2+n(D-1)]\log\Lambda}.
\end{equation}
Consequently, among such spaces with $r_X=1$, the range at any fixed order $n$ is exactly $(1,\Lambda)$.
\end{proposition}
\begin{proof}
Take a surjective isomorphism $T:c_0\to X$, normalize it so that $\|T\|=1$, and write $D_0=\|T^{-1}\|$. On $S_X^\ell$ put $q(\theta)=D_0\|T^*\theta\|_1$. This function is weak-star lower semicontinuous and $1\le q\le D_0$. We first prove that
\begin{equation}\label{tp:split}
 \theta_j\wk t\theta,\quad \theta_j,\theta\in S_X^\ell,\quad 0<t<1
 \quad\Longrightarrow\quad
 \liminf_j q(\theta_j)\ge t q(\theta)+1+t.
\end{equation}
If $\eta,\theta$ are distinct unit lattice homomorphisms, then $\|\eta-t\theta\|=1+t$. Indeed, take $u\ge0$ with $\theta(u)=0,\ \eta(u)>0$ by separating the functionals on $\ker\theta$ and taking the lattice modulus. Choose positive elements $x,y$ of the unit ball at which $\eta,\theta$, respectively, nearly attain their norms. Put $x'=x\wedge Nu,\ y'=(y-Nu)^+$. For sufficiently large $N$, we have $\eta(x')=\eta(x),\ \theta(y')=\theta(y)$ and $\eta(y')=\theta(x')=0$. Since $|x'-y'|\le x'\vee y'$, the difference lies in the unit ball, proving the norm identity. On the other hand, if $z_j\in\ell_1$ converges coordinatewise to $z\in\ell_1$, then
\[
                   \|z_j\|_1-\|z_j-z\|_1\longrightarrow\|z\|_1 ,
\]
since the difference in each coordinate is dominated by $|z_i|$. Take $z_j=T^*\theta_j,\ z=tT^*\theta$. Eventually $\theta_j\ne\theta$, and $D_0\|T^*(\theta_j-t\theta)\|_1\ge1+t$, giving~\eqref{tp:split}.

On $S_{X_n}^\ell$ define
\[
 q_n(\theta_1\otimes\cdots\otimes\theta_n)
       =1+\sum_{i=1}^n(q(\theta_i)-1),\qquad
 1\le q_n\le D_n:=1+n(D_0-1).
\]
The representation by unit factors in Lemma~\ref{tp:prod} is unique. Indeed, given two equal nonzero simple tensors, fix all but one variable so that the corresponding factors on both sides are nonzero. The remaining factors are then proportional, and positivity and unit norm force the ratio to be one. If $\Theta_j\wk t\Theta$ with $\Theta_j,\Theta\in S_{X_n}^\ell,\ 0<t\le1$, pass from a subsequence realizing $\liminf q_n(\Theta_j)$ to a further one along which each factor converges. By uniqueness, the limits must be $t_i\theta_i$, where $\Theta=\bigotimes_i\theta_i$, $0<t_i\le1$ and $\prod_i t_i=t$. If $t=1$, all $t_i=1$, so $q_n$ is lower semicontinuous. If $t<1$, in the coordinates with $t_i<1$ use~\eqref{tp:split} and in the others use lower semicontinuity to obtain
\begin{align*}
 \liminf_j q_n(\Theta_j)
 &\ge1+\sum_i t_i(q(\theta_i)-1)+2\sum_{t_i<1}t_i\\
 &\ge t q_n(\Theta)+1+t.
\end{align*}
The last step uses $t_i\ge t$ and the fact that at least one factor is strictly less than one.

For finite sequences in $R_{X_n}^\ell$, define
\[
 d_\varnothing=1,\quad d_{wt}=td_w+1+t,\qquad
 O_w=\{\Theta\in S_{X_n}^\ell:d_w<c q_n(\Theta)\},
\]
where $c>1$. These sets are relatively open and $O_\varnothing=S_{X_n}^\ell$. The preceding lower limit estimate gives~\eqref{tp:allow}, since $c(tq_n(\Theta)+1+t)>td_w+1+t$ whenever $\Theta\in O_w$. Thus only when $d_w<cD_n$ do we need to improve the norm bound in Lemma~\ref{tp:transfer}.

Put $L=\log\Lambda$ and on $I=[1,\Lambda]$ take the probability measure $\dd\pi(x)=\dd x/(Lx)$. For $b=1/t$, let $T_b$ first restrict a measure to $\{x\ge b\}$ and then push it forward under $x\mapsto x/b$. Thus $T_b\pi$ is the restriction of $\pi$ to $[1,\Lambda/b]$, with the empty interval giving zero. On the retained part we have $b(x/b)=x$, and on the discarded part $1\le x$. Integration gives~\eqref{tp:Tb}. Direct calculation yields
\[
 A_\varnothing=\frac{\Lambda-1}{L},\qquad
 J_b=\begin{cases}
       [\log b+\Lambda(b-1)]/L,&1<b\le\Lambda,\\
       1+b(\Lambda-1)/L,&b\ge\Lambda .
     \end{cases}
\]
Write $\Delta_w=\Lambda-A_w$. Since $\Lambda L=\Lambda+1$, we have
\[
 \Delta_\varnothing=G(0),\qquad \Delta_{wt}=t\Delta_w+G(t),\qquad
 G(t)=
 \begin{cases}
 [2-(1+\Lambda+L)t]/L,&0\le t\le1/\Lambda,\\
 {[1-t+t\log t]}/L,&1/\Lambda\le t<1 .
 \end{cases}
\]
The two formulas agree at the common endpoint, and $G(t)\ge(1-t)^2/(2L)$. On the second interval, the numerator and its first derivative vanish at $t=1$, and its second derivative is $1/t\ge1$. On the first interval, subtracting $(1-t)^2/2$ from the numerator gives a decreasing function, so it suffices to check the right endpoint.

For $w=t_1\cdots t_l$, set $t_0=0$ and let $p_i=\prod_{j=i+1}^l t_j$. The recurrence gives $\sum_{i=0}^l p_i(1-t_i)=1$ and $2\sum_{i=0}^l p_i-1=d_w$. The Cauchy--Schwarz inequality yields
\[
 \Delta_w=\sum_{i=0}^l p_iG(t_i)\ge
 \frac{1}{2L\sum_{i=0}^l p_i}=\frac{1}{L(1+d_w)} .
\]
Thus whenever $O_w\ne\varnothing$ we have $A_w\le \Lambda-1/[L(1+cD_n)]$. For $X_n$, apply Lemma~\ref{tp:cont}, let $c\downarrow1$ and take the infimum over $D_0$ to obtain~\eqref{tp:gapbound}. The spaces constructed in the proof of Theorem~\ref{tp:joint} realize $(1,\Lambda)$, proving the range assertion.
\end{proof}

\subsection{Embedding distortion and points of continuity of the tensor limit}

Let $(S_X^\ell)'$ be the set of weak-star cluster points of $S_X^\ell$ in $K_X^\ell$ and put
\[
           \rho_X=\sup\bigl(\{0\}\cup\{\|\xi\|:\xi\in(S_X^\ell)'\}\bigr).
\]
If $S_X^\ell$ is discrete in its relative weak-star topology, then $\rho_X=r_X$. Otherwise it has a cluster point of norm one, so $\rho_X=1$.

\begin{lemma}\label{tp:embed}
If $T:Y\to X$ is a bounded linear embedding that is bounded below and $D=\|T\|\|T^{-1}:T(Y)\to Y\|$, then
\begin{equation}\label{tp:rho}
                        2(1+\rho_Y)\le(1+D)(1+\rho_X).
\end{equation}
For every $0\le s\le t\le1$, equality can be attained with $Y=E_t,\ X=E_s$.
\end{lemma}
\begin{proof}
First suppose that $Y=E_t$, where $0<t\le1$, and rescale so that $\|z\|\le\|Tz\|\le D\|z\|$. Let $y=(1,t,t,\ldots)$ and let $e_j$ denote the tail unit vector with index $j\ge1$. Fix $\delta>0$ and put $L=D-t+\delta$. Since $\|y+Le_j\|=t+L$, we can choose $\xi_j\in\pm S_X^\ell$ such that
\[
                \xi_j(Ty)+L\xi_j(Te_j)=\|T(y+Le_j)\|\ge t+L.
\]
Here we use the fact that $K_X^\ell$ is compact and norming, so the absolute value of a unit lattice homomorphism attains the norm of any given nonzero vector. Since $\xi_j(Ty)\le D$, we have $\xi_j(Te_j)\ge\delta/L$. The sequence $e_j$ is weakly null in the tail copy of $c_0$, so no fixed $\xi_j$ can recur infinitely often. Pass to a subsequence of constant sign and then to a further one such that $\xi_j\wk\xi$ and $\xi_j(Te_j)\to b$. Then $\|\xi\|\le\rho_X$, whence $a=\xi(Ty)\le D\rho_X$. Also $\|y-(1+t)e_j\|=1$, so
\[
                   a+Lb\ge t+L,\qquad (1+t)b-a\le D .
\]
Eliminating $b$ gives $LD(1+\rho_X)\ge(1+t)(L+t-D\rho_X)$. Letting $\delta\downarrow0$, canceling $D$ and rearranging gives $2(1+t)\le(1+D)(1+\rho_X)$, including the case $D=t=1$.

For general $Y$, suppose that $t\theta\in(S_Y^\ell)'$ with $0<t\le1,\ \theta\in S_Y^\ell$. By metrizability and Lemma~\ref{tp:copy}, we can achieve distortion at most $1+\varepsilon$ with an embedding $E_t\to Y$. Compose it with $T$, let $\varepsilon\downarrow0$ in the preceding inequality and take the supremum over $t$ to obtain~\eqref{tp:rho}. If $\rho_Y=0$, the inequality is automatic.

Finally, $\rho_{E_u}=u$ for every $0\le u\le1$. Put $\lambda=(1+t)/(1+s)$ and $a=\lambda-1=t-s\lambda$. The surjective isomorphism
\[
         (x_0,x_1,\ldots)\longmapsto
         (\lambda x_0,x_1-a x_0,x_2-a x_0,\ldots)
                       \quad(E_t\to E_s)
\]
has norm at most $\lambda$, and its inverse has norm at most $1+a/\lambda$. Thus the distortion is at most $2\lambda-1$, and~\eqref{tp:rho} forces equality.
\end{proof}

\begin{theorem}\label{tp:continuity}
On the class of nonzero separable real AM-spaces, $h_\infty$ is everywhere lower semicontinuous in the Banach--Mazur distance, and
\begin{equation}\label{tp:env}
          \lim_{D\downarrow1}\ \sup_{d_{\rm BM}(X,Y)\le D}
                          h_\infty(Y)=U(\rho_X).
\end{equation}
It is continuous at $X$ if and only if $S_X^\ell$ is discrete in its relative weak-star topology or $r_X=1$. The conclusions remain valid if the distance is replaced by the infimum of the distortions of surjective lattice isomorphisms.
\end{theorem}
\begin{proof}
Lower semicontinuity follows from~\eqref{tp:BM} and $h_\infty=\sup_n h_n$. For surjective isomorphisms $Y\to X$, applying Lemma~\ref{tp:embed} and taking the infimum gives
\[
      d_{\rm BM}(X,Y)\le D\quad\Longrightarrow\quad
      r_Y\le\rho_Y\le\min\{1,(1+D)(1+\rho_X)/2-1\}.
\]
Theorem~\ref{tp:limit} and the continuity of $U$ give the upper bound in~\eqref{tp:env}. If $r_X=\rho_X$, take $Y=X$ for the lower bound.

In the remaining case we can find a point $\theta$ and a sequence of pairwise distinct $\theta_j\in S_X^\ell$, each different from that point, such that $\theta_j\wk\theta\in S_X^\ell$. Given $D>1$, choose $c_j\in[1,D)$ so that each term of some strictly increasing sequence converging to $D$ occurs infinitely often in $(c_j)$. Write $[0,\phi]=\{u\phi:0\le u\le1\}$ and put
\[
 K'=K_X^\ell\cup[0,D\theta]\cup\bigcup_j[0,c_j\theta_j],
 \qquad
 \|x\|'=\sup_{\phi\in K'}|\phi(x)|.
\]
If $j\to\infty$ and $\phi_j\in[0,c_j\theta_j]$, then all cluster points of $(\phi_j)$ lie in $[0,D\theta]$, so $K'$ is weak-star compact. Each $\phi$ preserves the lattice operations, so the new norm is an AM-norm satisfying $\|x\|\le\|x\|'\le D\|x\|$.

We show that $K'$ is precisely the unit ball of lattice homomorphisms on the new space $Y$. The two norms are equivalent, so the rays of continuous lattice homomorphisms are the same. On any such ray, let the outermost point of $K'$ be $\lambda$ and take $a\ge0$ with $\lambda(a)=1$. Given $\varepsilon>0$, the compact set
\[
                C=\{\phi\in K':\phi(a)\ge1+\varepsilon\}
\]
is disjoint from this ray. If $C$ is nonempty, every $\phi\in C$ is nonzero on $\ker\lambda$. By compactness, choose finitely many $x_i\in\ker\lambda$ such that $\sum_i|\phi(x_i)|$ has a positive lower bound on $C$. Thus, for sufficiently large $N$,
\[
       g=(a-N\sum_i|x_i|)^+,\qquad
       \lambda(g)=1,\qquad \|g\|'\le1+\varepsilon .
\]
If $C$ is empty, simply use $a$. Letting $\varepsilon\downarrow0$ shows that the new dual norm of $\lambda$ is one. Since $K'$ is closed under multiplication by scalars in $[0,1]$, the desired equality follows.

In particular, $D\theta$ and $c_j\theta_j$ are unit lattice homomorphisms for the new norm. Each recurring $c$ gives the weak-star limit $c\theta=(c/D)D\theta$, so $r_Y=1$. The identity lattice isomorphism between the two spaces has distortion at most $D$, and $h_\infty(Y)=\Lambda$. This gives the lower bound for both distances. By lower semicontinuity and~\eqref{tp:env}, continuity is equivalent to $U(r_X)=U(\rho_X)$. The criterion follows from the strict monotonicity of $U$ and the definition of $\rho_X$.
\end{proof}

\begin{example}
Take $X=c=E_1$. Then $r_X=0,\ \rho_X=1$. The preceding construction simply assigns weight $D$ to the limit coordinate and weights $c_j$ to the tail coordinates and takes the supremum. For the resulting space $Y_D$, \eqref{tp:BM} gives $1\le h_n(Y_D)\le D^n$, while $h_\infty(Y_D)=\Lambda$. Thus
\[
 \lim_{n\to\infty}\lim_{D\downarrow1}h_n(Y_D)=1,\qquad
 \lim_{D\downarrow1}\lim_{n\to\infty}h_n(Y_D)=\Lambda .
\]
\end{example}

%% file: ann-compact.tex
\section{The homogenization index and compactness of operators}\label{app:compact}

The space $c_0$ admits a norm-one canonical homogeneous selection, yet its identity operator is not compact. To detect compactness from extension norms, we must therefore specify which functions to extend and how the original operator enters the construction. We begin by extending only linear evaluations. Adjoining one real coordinate suffices to detect compactness, and varying the direct sum norm on this coordinate and the original space allows us to measure noncompactness. Keeping the original domain and precomposing with a contractive quotient can give different thresholds. The former threshold recovers the index of the space. Finally, we examine the geometric conditions that arise when all continuous positively homogeneous functions are extended simultaneously.

\subsection{Two factorization constants}

Let $\mathcal F(X)$ be the closed sublattice of $C(K_X)$ consisting of all positively homogeneous real-valued functions. Each such function extends by positive homogeneity to $X^*$ and is weak-star continuous on every bounded ball. Write $J_X:X\to\mathcal F(X)$ for the evaluation embedding. Given a bounded linear operator $S:X\to Y$, put
\[
  \widehat S:\mathcal F(X)\longrightarrow\mathcal F(Y),\qquad
  (\widehat S f)(\eta)=f(S^*\eta).
\]
The estimate $|f(\xi)|\le\|f\|\|\xi\|$ and the identity $\widehat S J_X=J_Y S$ give $\|\widehat S\|=\|S\|$.

Here $\mathcal F(X)$ is the free AM-space generated by $X$. Indeed, the sublattice generated by $J_X X$ is dense. Given $f\in\mathcal F(X)$, a single linear evaluation interpolates its values at any two linearly independent points. On a single ray it suffices to interpolate at one point, and on opposite rays one can interpolate separately using the positive and negative parts of a linear evaluation. Density follows by approximation with finite lattice joins and meets as in the proof of Lemma~\ref{lem:representation}. Given an AM-space $G$ and a bounded linear operator $T:X\to G$, consider the function on $K_G^\ell$ defined by $\phi\mapsto f(T^*\phi)$. By the same lemma, this assignment gives a lattice homomorphism from $\mathcal F(X)$ to $G$ of norm at most $\|T\|$ that acts on $J_X X$ as $T$. Density gives uniqueness.

For $R:U\to V$ define
\[
 \gamma_C(R)=\inf\{\|B\|\|A\|:R=BA,\ A:U\to C(L),\quad
               B:C(L)\to V\},
\]
where $L$ ranges over compact Hausdorff spaces and both factors need only be bounded linear operators. Put
\[
              \alpha(S)=\gamma_C(J_Y S),\qquad
              \Gamma(S)=\gamma_C(\widehat S).
\]
Both constants may take the value $+\infty$. For every $R$ we have
\begin{equation}\label{cp:factor}
             \gamma_C(R)=\inf\{\|P\|:P:C(K_U)\to V,\ Pj_U=R\}.
\end{equation}
Indeed, we can normalize any nonzero factorization so that $\|A\|=1$. The contraction $DF(t)=F(A^*\delta_t)$ satisfies $Dj_U=A$, so we may take $P=BD$. Conversely, take $A=j_U$, using the zero factorization for the zero operator. Thus the two formulations are equivalent even with any prescribed norm bound.

For $S$, an \emph{extension of the linear data} is a solution of $Pj_X=J_Y S$ among operators $P:C(K_X)\to\mathcal F(Y)$. By~\eqref{cp:factor}, the infimum of the norms of these extensions is $\alpha(S)$. Taking the odd part of each output preserves the identity without increasing the norm. Thus such an extension of norm at most $Q$ exists if and only if there is a real-homogeneous family, weak-star continuous on every bounded ball, satisfying
\begin{equation}\label{cp:measure}
     \mu_\eta\in M(K_X),\qquad
     j_X^*\mu_\eta=S^*\eta,\qquad
     \|\mu_\eta\|\le Q\|\eta\|\qquad(\eta\in Y^*).
\end{equation}
The correspondence is given by $(PF)(\eta)=\mu_\eta(F)$. For $z\in X^*$ let $\operatorname{ev}_z(f)=f(z)$, where $f\in\mathcal F(X)$. Evaluating on $J_X X$ gives $\|\operatorname{ev}_z\|=\|z\|$. Put $U=\mathcal F(X)$. For $\Gamma(S)$ we require an operator $P:C(K_U)\to\mathcal F(Y)$ satisfying $Pj_U=\widehat S$. The corresponding measures are defined on $K_U$ and have barycenters $\operatorname{ev}_{S^*\eta}\in U^*$. Only positive homogeneity in the parameter is required. An extension of $\widehat S$ along the natural inclusion $U\subset C(K_X)$ also gives an upper bound for $\Gamma(S)$. Indeed, the contraction $D:C(K_U)\to C(K_X)$ defined by $DF(z)=F(\operatorname{ev}_z)$ has the property that $Dj_U$ is the natural inclusion. In this setting, taking odd parts may change the values on even functions.

\begin{proposition}\label{cp:identity}
For $M=\|S\|>0$ we have
\[
 \begin{gathered}
 h(X)=\alpha(\id_X),\qquad h(\mathcal F(X))=\Gamma(\id_X),\\
 M\le\alpha(S)\le \Gamma(S),\qquad
 \alpha(S)\le M\min\{h(X),h(Y)\}.
 \end{gathered}
\]
If $S$ is compact, including the case $S=0$, then both constants equal $M$ and both infima are attained.
\end{proposition}
\begin{proof}
The first identity follows from~\eqref{cp:measure} and~\eqref{eq:canonical}. Write $U=\mathcal F(X)$. The map $g\mapsto(z\mapsto g(\operatorname{ev}_z))$ is a contractive left inverse of $J_U$, since $z\mapsto\operatorname{ev}_z$ is weak-star continuous and positively homogeneous on $K_X$. Hence $\gamma_C(J_U)=\gamma_C(\id_U)=\Gamma(\id_X)$. The inequalities follow by composing on either side of a factorization and using $J_Y S=\widehat S J_X$.

If $S$ is compact, finite nets in $\overline{S B_X}$ show that $S^*$ is continuous on bounded balls from the weak-star topology to the norm topology. Take the natural inclusion $\mathcal F(X)\hookrightarrow C(K_X)$ as the first factor and define the second by
\[
    (BF)(\eta)=\|S^*\eta\|\,F(S^*\eta/\|S^*\eta\|),
\]
with value zero when the denominator vanishes. The prefactor ensures continuity at these points. Thus $B$ gives both a factorization of $\widehat S$ and an extension of the linear data of $S$, attaining the lower bound in both cases.
\end{proof}

For contractions from $X$ to an AM-space $G$, the universal property of the free AM-space gives a factorization of each such $T$ as $J_X$ followed by a lattice contraction. Taking $T=J_X$ for the reverse inequality gives
\[
       h(X)=\sup\{\gamma_C(T): T:X\to G,\ \|T\|\le1,\quad
                                G\text{ is an AM-space}\}.
\]
If $G$ is itself an AM-space, taking $T=\id_G$ and using $J_G=J_G\id_G$ gives $h(G)=\gamma_C(\id_G)$. For general $S$, the existence of a contractive left inverse of $J_{\mathcal F(Y)}$ also gives
\[
           \Gamma(S)=\alpha(\widehat S)
                \le M\min\{h(\mathcal F(X)),h(\mathcal F(Y))\}
                       \qquad(M>0).
\]
Here compactness refers to the original operator. For instance, when $X=\R^2$, the operator $\id_X$ is compact, whereas $\widehat{\id_X}$ is the identity on the infinite-dimensional space $\mathcal F(X)\simeq C(S_{X^*})$.

For a finite-dimensional linear subspace $F\subseteq Y$, write $\pi_F:Y\to Y/F$ for the natural quotient map. If $Y$ is finite-dimensional, we allow $F=Y$. For the zero quotient we set $\mathcal F(\{0\})=\{0\}$. Both $\alpha$ and $\Gamma$ vanish for the corresponding zero operator, so there is no need to define $h(\{0\})$. Write the Hausdorff measure of noncompactness as
\begin{equation}\label{cp:chi}
 \chi(S)=\inf_{\dim F<\infty}\|\pi_F S\|
        =\inf_{\dim F<\infty}\|S^*|_{F^\perp}\|,\qquad F\subseteq Y .
\end{equation}
The last equality follows from the dual representation of a quotient space. The linear span of a finite net gives a finite-dimensional approximation. Conversely, one can take a finite net in a bounded ball of the approximating subspace. Thus $\chi(S)$ is the infimum of the common radii of finite families of balls covering $S B_X$, and $\chi(S)=0$ if and only if $S$ is compact. Ordering pairs by increasing finite-dimensional subspace and decreasing approximation tolerance, we can choose $\xi_\lambda\in K_Y$ such that
\begin{equation}\label{cp:net}
             \xi_\lambda\wk 0,\qquad
             \|S^*\xi_\lambda\|\longrightarrow\chi(S).
\end{equation}
Specifically, in the unit ball of $F^\perp$ choose a point at which the value is within the prescribed tolerance of the corresponding supremum. Conversely, every such weak-star null net satisfies $\limsup_\lambda\|S^*\xi_\lambda\|\le\chi(S)$, as one sees by passing to the limit at the centers of a finite net. We always have $\chi(S)\le\inf_{K\text{ compact}}\|S-K\|$. If $Y$ is a Hilbert space, composing the orthogonal projection onto $F$ with $S$ gives the reverse inequality.

\subsection{The threshold obtained by adjoining one real coordinate}

We now assume $\|S\|\le1$. Given a bound $\|S\|\le m$ with $m>0$, one can apply the results to $S/m$ and multiply the resulting measure of noncompactness by $m$. Let $D,G$ be absolute normalized norms on the plane, meaning that they depend only on the absolute values of the coordinates and assign norm one to the coordinate unit vectors. Such norms are coordinatewise monotone on the positive cone, since one can shrink a coordinate by a change of sign and a convex combination. Define
\[
 E(X)=\R\oplus_{D^*}X,\quad Z_c=\R\oplus Y,\quad
 \|(a,\eta)\|_{Z_c^*}=G(a,\|\eta\|)+c\|\eta\|\quad(c\ge0).
\]
Here $D^*$ denotes the dual norm, and the direct sum norm on $Z_c$ is dual to the planar norm $(a,t)\mapsto G(a,t)+c|t|$ displayed above. The duality formula for finite direct sums follows by choosing approximately norming vectors in each coordinate. Let $I=B_X$ and write $P_X:\ell_1(I)\to X$ for the contractive quotient defined by $P_X e_x=x$. Compare the operators
\[
 \begin{aligned}
 V_c:E(X)&\longrightarrow Z_c,& V_c(s,x)&=(s,Sx),\\
 T_c:E(\ell_1(I))&\longrightarrow Z_c,& T_c(s,v)&=(s,SP_Xv).
 \end{aligned}
\]
Since $P_X(B_{\ell_1(I)})=B_X$, we have $\chi(SP_X)=\chi(S)$. The two augmented operators have the same norm, which equals one if $D\le G$. Taking the pushforward under $(s,z)\mapsto(s,P_X^*z)$ of the measures in~\eqref{cp:measure} gives $\alpha(T_c)\le\alpha(V_c)$.

\begin{theorem}\label{cp:threshold}
Fix absolute normalized norms $D,G$. For all real Banach spaces $X,Y$, all contractions $S:X\to Y$, and all $c\ge0$, the equivalences
\begin{equation}\label{cp:exact}
 \chi(S)\le c\iff \alpha(T_c)=1
      \iff T_c\text{ admits a norm-one extension of its linear data}
\end{equation}
hold simultaneously if and only if
\begin{equation}\label{cp:geometry}
 D\le G,\qquad D(1,t)>1\ (t>0),\qquad
               \lim_{t\downarrow0}\frac{G(1,t)-1}{t}=0.
\end{equation}
Under~\eqref{cp:geometry}, even without precomposition with a contractive quotient, we have
\[
 S\text{ is compact}\iff \alpha(V_0)=1
       \iff V_0\text{ admits a norm-one extension of its linear data}.
\]
In particular, we may take $D=G=\ell_2^2$. In this case the section of the primal unit ball of $Z_c$ at first coordinate $s\in[-1,1]$ has radius $\sqrt{1-s^2}+c$.
\end{theorem}

The proof consists of a sharp necessary estimate and a construction at the threshold. The formula for the sections follows by taking the support function of the sum of the unit ball of the Euclidean direct sum and $\{0\}\times c B_Y$.

\begin{lemma}\label{cp:sharp}
Given $Q\ge1$, put
\[
 d_Q=\max\{u\ge0:D(1,u)\le Q\},\qquad
 H_Q(c)=Qc+\inf_{t>0}\frac{Q(G(1,t)-1)+d_Q}{t}.
\]
If $\alpha(T_c)\le Q$ or $\alpha(V_c)\le Q$, then $\chi(S)\le H_Q(c)$. Conversely, for $S=\rho\id_{c_0}$ with $0\le\rho\le1$, whenever $\rho\le H_Q(c)$, the linear data of both augmented operators admit extensions of norm at most $Q$.
\end{lemma}
\begin{proof}
Let $g(s)=\max\{v\ge0:D(s,v)\le1\}$ for $|s|\le1$. This upper semicontinuous concave function is continuous on the closed interval, since the chord inequality gives lower semicontinuity at the endpoints. For an extension of the linear data of $V_c$, denote the associated family by $\mu_{a,\eta}$. For $T_c$ simply replace $S$ by $SP_X$. Every point $(s,v)$ in the support satisfies $\|v\|\le g(s)$, and
\[
        H(\mu)=\|(1-g)\mu\|=\int(1-g(s))\dd|\mu|(s,v)
\]
is weak-star lower semicontinuous because multiplication by a fixed continuous function is weak-star continuous. Suppose that the extension has norm at most $Q$. Write $\mu=\mu_{1,0}$ and $m=\|\mu\|\le Q$. Integrating $(|s|,g(s))$ and using the fact that the first coordinate of the barycenter is one, we obtain by the triangle inequality
\[
 D\left(1,\int g\dd|\mu|\right)\le m,\qquad
 D\left(1,Q-m+\int g\dd|\mu|\right)\le Q.
\]
Thus $H(\mu)\ge Q-d_Q$. On the other hand, the second coordinate of the barycenter gives
$\|\mu_{1,\eta}\|\ge H(\mu_{1,\eta})+\|S^*\eta\|$. Using the net in~\eqref{cp:net}, take $\eta=t\xi_\lambda$ and pass to the limit to obtain
\begin{equation}\label{cp:root}
              Q-d_Q+t\chi(S)\le Q\bigl(G(1,t)+ct\bigr)\quad(t>0).
\end{equation}
If we only know that the infimum is at most $Q$, first apply the argument with $Q'>Q$ and then let $Q'\downarrow Q$. Compactness gives $d_{Q'}\downarrow d_Q$.

For $S=\rho\id_{c_0}$, formula~\eqref{cp:chi} gives $\chi(S)=\rho$. Given $\eta\in\ell_1$, take the initial segment of $\rho\eta$ in the natural order, truncating at total variation $d_Q|a|$. Explicitly, set
\[
 z_i=\operatorname{sgn}(\eta_i)
       \min\left\{\rho|\eta_i|,\left(d_Q|a|-\rho\sum_{j<i}|\eta_j|\right)_+\right\}.
\]
Take
\[
   \mu_{a,\eta}=Q|a|\left[\frac{(a,z)}{Q|a|}\right]
                   +\sum_i(\rho\eta_i-z_i)[(0,e_i)] .
\]
Here and below a term with zero denominator and zero prefactor is understood to be zero. The support points lie in the required ball, the barycenter is $(a,\rho\eta)$, and the homogeneous form of~\eqref{cp:root} gives
\[
 \|\mu_{a,\eta}\|\le Q|a|+(\rho\|\eta\|_1-d_Q|a|)_+
                     \le Q\bigl(G(a,\|\eta\|_1)+c\|\eta\|_1\bigr).
\]
Each $z_i$ depends on only finitely many coordinates. When $a\ne0$, coordinatewise continuity of the support point in the first term and the uniform norm bound give weak-star continuity. As $a\to0$, the variation of this term is at most $Q|a|$. Since $[(0,e_i)]\wk0$, the tails of the series evaluated at any fixed continuous function tend to zero uniformly on bounded parameter balls. The family is therefore weak-star continuous and real-homogeneous. Pushing it forward under the adjoint of the contractive quotient gives the other family.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cp:threshold}]
For necessity, take $X=Y=\R$, $S=\id_{\R}$, and $c=0$. Then $\|T_0\|\le1$ gives $D\le G$. If $d_1>0$, splitting the range of $t$ according to whether it exceeds $2$ and using $G(1,t)\ge t$ gives $H_1(0)\ge\min\{d_1/2,1/2\}>0$. If the right derivative of $G(1,t)$ at zero is positive, convexity likewise gives $H_1(0)>0$. In either case Lemma~\ref{cp:sharp} provides a noncompact counterexample.

Suppose that~\eqref{cp:geometry} holds. Then $H_1(c)=c$. Lemma~\ref{cp:sharp} and Proposition~\ref{cp:identity} give the equivalences for $V_0$. To prove~\eqref{cp:exact}, it suffices to construct a norm-one extension at $c=\chi(S)$, since the same family of measures works for larger $c$. If $c=0$, the operator is compact and Proposition~\ref{cp:identity} applies.

Now suppose that $0<c\le1$. Write $A=|a|$, $b=\|\eta\|$, and $r=\|S^*\eta\|$. We first construct an even, positively homogeneous function of $(a,\eta)$ with real values $u\ge0$ that is weak-star continuous on bounded balls and satisfies
\begin{equation}\label{cp:height}
   l=D(A,u),\qquad l+(r-u)_+\le G(A,b)+cb .
\end{equation}
Let $s_n=2^{-n}/c$ for $n=0,1,\ldots$, and put
\[
  \delta_n=\tfrac14\min_{s_n/2\le t\le s_n}
        \frac{D(1,t)-D(1,(1-c)t)}{t}.
\]
For $t>0$, convexity and $D(1,t)>1$ give $D(1,(1-c)t)\le c+(1-c)D(1,t)<D(1,t)$, so $\delta_n>0$. By~\eqref{cp:chi}, choose finite-dimensional subspaces $F_n\subset Y$ such that $\|S^*|_{F_n^\perp}\|\le c+\delta_n$. Put
\[
 d_n'=\|\eta|_{F_n}\|,\qquad
 u=(1+c)\sup_{n\ge0}\min\{d_n',s_n A\}.
\]
The terms in the supremum tend to zero uniformly on bounded balls, giving the required continuity, and $u\le(1+c)b$. Subtracting from $\eta$ a norm-preserving extension of $\eta|_{F_n}$ leaves an element of $F_n^\perp$, so
\[
             r\le d_n'+(c+\delta_n)(b+d_n').
\]
If $u\ge b$, then $r\le b$ and $l\le D(A,b)+cb$. If $(1-c)b\le u\le b$, then the remainder satisfies $(r-u)_+\le cb$. If $u<(1-c)b$ and $A\le cb$, the left-hand side is at most $A+b\le(1+c)b$. In the remaining case $0<b<A/c$, so we can choose $n$ with $s_n/2\le b/A\le s_n$. Then $d_n'\le b\le s_nA$, whence $u\ge(1+c)d_n'$. It follows that
\[
         r\le u+cb+2\delta_n b,\qquad
         D(A,b)-D(A,u)\ge4\delta_n b .
\]
Together with $D\le G$, this proves~\eqref{cp:height}.

Finally, let $z=P_X^*S^*\eta\in\ell_\infty(I)$ and clip each coordinate to $[-u,u]$ to obtain $z_0$. By Proposition~\ref{prop:nonsep}, $\ell_1(I)$ admits a norm-one canonical homogeneous selection $\Phi$ even when $I$ is uncountable. Write $\iota(v)=(0,v)$ and take
\[
       \mu_{a,\eta}=l[(a,z_0)/l]+\iota_\#\Phi(z-z_0).
\]
The norm estimate gives continuity of the first term at $l=0$. Continuity elsewhere follows from the coincidence of coordinatewise and weak-star convergence on bounded balls. The family is real-homogeneous with barycenter $(a,z)$, and $\|z-z_0\|_\infty=(r-u)_+$. The conclusion follows from~\eqref{cp:height}.
\end{proof}

In the Euclidean case $D=G=\ell_2^2$, we have $d_Q=\sqrt{Q^2-1}$. Homogenizing~\eqref{cp:root} and taking the supremum over the part of the unit circle in the first quadrant gives
\[
        (Q-\sqrt{Q^2-1})^2+(\chi(S)-Qc)_+^2\le Q^2.
\]
In particular, when $c=0$, put $\rho=\chi(S)$. Rearranging and squaring gives $3Q^4-2(1+\rho^2)Q^2-(1-\rho^2)^2\ge0$, whence
\begin{equation}\label{cp:euclidean}
 \begin{aligned}
 \alpha(V_0)\ge\alpha(T_0)&\ge
 \sqrt{\frac{1+\rho^2+2\sqrt{1-\rho^2+\rho^4}}3}\\
     &=1+\tfrac18\rho^4+O(\rho^6)\qquad(\rho\downarrow0).
 \end{aligned}
\end{equation}
By Lemma~\ref{cp:sharp}, the operator $S=\rho\id_{c_0}$ gives equality in both inequalities. Equivalently, if $Q=1+\epsilon$, the best upper bound for $\chi(S)$ in terms of the extension norm is asymptotic, as $\epsilon\downarrow0$, to $2^{3/4}\epsilon^{1/4}$.

\subsection{Norm-one canonical selections and truncation of measures}

The contractive quotient allows us to split $z$ into two parts so that the first has norm at most $u$ and the remainder has norm exactly $(\|z\|-u)_+$. If $X$ is separable, we can perform such a splitting continuously in $M(K_X)$.

\begin{lemma}\label{cp:split}
Let $K$ be a compact metrizable space. For $w\ge0$ and $\mu\in M(K)$ there is a choice of $P_w(\mu)$, jointly continuous in $w$ and the measure for the weak-star topology on bounded balls, such that
\[
 P_w(\mu)^\pm\le\mu^\pm,\quad
 \|P_w(\mu)\|=\min\{w,\|\mu\|\},\quad
 P_{|r|w}(r\mu)=rP_w(\mu)\quad(r\in\R).
\]
\end{lemma}
\begin{proof}
First take $w=1$ and let $C(\mu)$ denote the set of all candidates satisfying the first two conditions. This is a nonempty weak-star compact convex set. Indeed, take one positive measure from each of $[0,\mu^+]$ and $[0,\mu^-]$ with masses summing to $\min\{1,\|\mu\|\}$, and form their difference. The two measures are mutually singular. If $\|\mu\|\le1$, the only candidate is $\mu$.

We first show that on every bounded ball $C$ is lower semicontinuous, meaning that if $C(\mu)$ meets a weak-star open set, so do the candidate sets at all nearby points. Suppose that $\mu_j\wk\mu$ and $\sigma\in C(\mu)$. By metrizability, it suffices to show that every subsequence has a further subsequence along which we can choose $\sigma_j\in C(\mu_j)$ converging to $\sigma$. Pass to a subsequence such that $\mu_j^\pm\wk\mu^\pm+H$ with the same $H\ge0$ for both signs. Indeed, the two positive limits have difference $\mu$ and dominate the respective positive and negative parts of its Jordan decomposition.

If $\|\mu\|\ge1$, take the target positive measures to be $\nu^\pm=\sigma^\pm$. If $\|\mu\|<1$, take $\nu^\pm=\mu^\pm+\theta H$, choosing $\theta\in[0,1]$ so that the total mass is $\min\{1,\|\mu\|+2H(K)\}$. In both cases $\nu^+-\nu^-=\sigma$, the respective limits dominate the targets, and the sum of the target masses is $\lim_j\min\{1,\|\mu_j\|\}$.

Given positive measures $\lambda_j\wk\lambda$ and $0\le\nu\le\lambda$, we can always choose $0\le\nu_j\le\lambda_j$ with $\nu_j\wk\nu$. Indeed, approximate the density $\dd\nu/\dd\lambda$ in $L_1(\lambda)$ by continuous functions with values in $[0,1]$ and use a diagonal argument on a countable dense subset of $C(K)$. Apply this observation separately to the two targets. If the combined mass is too large, scale both measures down by the same factor. If it is too small, make up the deficit by adding equal proportions of the remaining positive and negative parts. The sum of the variations of the corrections tends to zero, so taking the difference gives the required $\sigma_j$.

We give the details of the continuous selection argument. Using a dense sequence in the unit ball of $C(K)$ as in the proof of Theorem~\ref{thm:univ}, embed the unit ball of $M(K)$ linearly into $\ell_2$ as a compact convex set. On each closed parameter ball, lower semicontinuity allows us to choose at each point a candidate whose distance to every candidate set in some neighborhood of that point is less than $\epsilon$. Taking convex combinations with a finite continuous partition of unity subordinate to these neighborhoods gives a continuous approximate selection with error less than $\epsilon$. Given a selection with error less than $2^{-n}$, at each point choose a candidate within $2^{-n}$ of the previous value. Shrink the neighborhoods so that the error is less than $2^{-n-1}$ and the distance to the previous function is less than $2^{1-n}$. Convex combinations preserve both bounds, so the successive selections converge uniformly to a continuous exact selection.

To extend the selection from one ball of integer radius to the next, replace each candidate set on the smaller closed ball by the singleton consisting of the value already selected. Lower semicontinuity is preserved. This gives a selection continuous on each ball, and its odd part is still a selection. Denote the latter by $P_1$. Set $P_w(\mu)=wP_1(\mu/w)$ for $w>0$ and $P_0(\mu)=0$. At $w=0$, joint continuity follows from the norm bound.
\end{proof}

\begin{corollary}\label{cp:h1}
If~\eqref{cp:geometry} holds, $X$ is separable, and $h(X)=1$, then for every contraction $S:X\to Y$ we have
\[
                   \chi(S)=\min\{c\ge0:\alpha(V_c)=1\}.
\]
If a canonical homogeneous selection attains $h(X)=1$, the linear data of $V_{\chi(S)}$ also admit a norm-one extension.
\end{corollary}
\begin{proof}
By Lemma~\ref{cp:sharp}, only the upper bound at $c=\chi(S)>0$ remains to be proved. In~\eqref{cp:height}, retain the notation $u,l$. For $j_X$ choose a homogeneous selection of uniform norm at most $1+\epsilon$, denoted by $\Phi$, and put $\lambda=\Phi(S^*\eta)$ and $\sigma=P_u(\lambda)$. Let $\iota(v)=(0,v)$ and take
\[
        \mu_{a,\eta}=l[(a,j_X^*\sigma)/l]+\iota_\#(\lambda-\sigma).
\]
Since $\|j_X^*\sigma\|\le u$, the support point of the first term lies in the required unit ball. Lemma~\ref{cp:split} gives continuity and real homogeneity, and the barycenter is $(a,S^*\eta)$. Moreover, $\|\lambda-\sigma\|=(\|\lambda\|-u)_+$, so
\[
       \|\mu_{a,\eta}\|\le l+(r-u)_++\epsilon b
                     \le G(A,b)+cb+\epsilon b .
\]
Since $G(A,b)\ge b$, letting $\epsilon\downarrow0$ gives the numerical identity. If an optimal selection exists, take $\epsilon=0$ directly.
\end{proof}

\subsection{Quotients by finite-dimensional subspaces and recovery of the original index}

When the domain is kept fixed, the operator norm in~\eqref{cp:chi} must in general be replaced by an extension norm. Put
\[
                     \kappa(S)=\inf_{\dim F<\infty}\alpha(\pi_F S).
\]
When $\alpha(S)$ is finite, the ideal inequality
$\alpha(BSA)\le\|B\|\alpha(S)\|A\|$ follows from $J_{Y'}B=\widehat B J_Y$ and composition on either side of a factorization, where $B:Y\to Y'$. For finite-dimensional subspaces $F_1\subseteq F_2$, the natural contraction $Y/F_1\to Y/F_2$ gives $\alpha(\pi_{F_2}S)\le\alpha(\pi_{F_1}S)$. Adding extensions proves the triangle inequality for $\alpha$. Replacing the two finite-dimensional subspaces by their sum gives the triangle inequality for $\kappa$ as well. Proposition~\ref{cp:identity} gives
\begin{equation}\label{cp:kbounds}
         \chi(S)\le \kappa(S)\le h(X)\chi(S)\qquad(h(X)<\infty).
\end{equation}
Even when $h(X)$ is infinite, every compact operator satisfies $\kappa(S)=\chi(S)=0$, since each induced operator into a quotient is compact. Thus $\kappa$ is invariant under compact perturbations.

We now take $D=G=\ell_2^2$. Allowing one more real parameter $b\ge1$, let $V_{b,c}(s,x)=(s,Sx)$ with the same domain $\R\oplus_2 X$ and equip the dual of the range space with the norm
\[
                 \sqrt{a^2+b^2\|\eta\|^2}+c\|\eta\|.
\]
Thus $V_{1,c}=V_c$, and every $V_{b,c}$ has norm one. We first show how to eliminate an additive error in a continuous selection.

\begin{lemma}\label{cp:error}
Let $Z$ be separable and $R:X\to Z$ a bounded linear operator. Suppose that $m:K_Z\to M(K_X)$ is weak-star continuous, $j_X^*m(\zeta)=R^*\zeta$, and $\|m(\zeta)\|\le C\|\zeta\|+\epsilon$, where $C,\epsilon\ge0$. Then for every $L>1$ we have
\[
        \alpha(R)\le C\left(1+\frac2{\log L}\right)
                             +\frac{2L\epsilon}{\log L}.
\]
\end{lemma}
\begin{proof}
From the proof of Theorem~\ref{thm:univ}, take the retraction $P:Z^*\to K_Z$. It is weak-star continuous on bounded balls and fixes $K_Z$. Put
\[
 A(z)=L\big(m(P(z/L))-m(P(z)/L)\big),\qquad
 N(\zeta)=\frac1{\log L}\int_0^\infty A(\zeta/s)\dd s .
\]
On the unit ball $A$ vanishes, and $\|A(z)\|\le C(\min\{\|z\|,L\}+1)+2L\epsilon$. For $d=\|\zeta\|>0$, splitting the integral at $d/L,d$ bounds $\|N(\zeta)\|$ by the right-hand side of the asserted inequality times $d$. The integral is evaluated against each continuous function separately. Separability and dominated convergence give weak-star continuity on each ball, and a change of variables gives positive homogeneity. For $0<r<d$ we have
\[
 \begin{aligned}
 \int_r^d\!\big(LP(\zeta/(Ls))-P(\zeta/s)\big)\dd s
 &=\int_d^{Ld}\!P(\zeta/u)\dd u-\int_r^{Lr}\!P(\zeta/u)\dd u\\
 &\longrightarrow (\log L)\zeta
 \end{aligned}
\]
as $r\downarrow0$. Applying $R^*$ to the left-hand side gives the corresponding integral of barycenters. Thus $j_X^*N(\zeta)=R^*\zeta$, also at zero. Taking the odd part in the parameter gives~\eqref{cp:measure}.
\end{proof}

\begin{theorem}\label{cp:kappa}
Suppose that $Y$ is separable and $\|S\|\le1$. Then
\[
 \begin{aligned}
 \kappa(S)
   &=\lim_{b\to\infty}\inf\{c\ge0:\alpha(V_{b,c})=1\}\\
   &=\inf\{c\ge0:\text{for some }b\ge1\text{, }V_{b,c}
                          \text{ admits a norm-one extension of its linear data}\}.
 \end{aligned}
\]
If $c>\kappa(S)$, such an extension exists for all sufficiently large finite $b$.
\end{theorem}
\begin{proof}
If $Y$ is finite-dimensional, all the operators $V_{b,c}$ are compact and $\kappa(S)=0$. Assume henceforth that $Y$ is infinite-dimensional. First suppose that for some finite $b$ we have $\alpha(V_{b,c})=1$. Fix an extension of norm at most $Q>1$ with associated family $\mu_{a,\eta}$. As in Lemma~\ref{cp:sharp}, use $g(s)=\sqrt{1-s^2}$ and $H$. Given $t,\delta>0$, the bound $H(\mu_{1,0})\ge Q-\sqrt{Q^2-1}$ and lower semicontinuity allow us to choose a finite-dimensional subspace $F\subset Y$ such that
\[
       H(\mu_{1,t\zeta})\ge Q-\sqrt{Q^2-1}-\delta
                  \qquad(\zeta\in K_Y\cap F^\perp).
\]
It suffices to take the span of the finitely many vectors defining a suitable basic weak-star neighborhood of zero. Define a contraction by
\[
    D_0:C(K_X)\to C(K_{\R\oplus_2 X}),\qquad
      (D_0 f)(s,v)=g(s)f(v/g(s)),
\]
with value zero when $g(s)=0$. Identify $F^\perp$ with $(Y/F)^*$. Then $m(\zeta)=t^{-1} D_0^*\mu_{1,t\zeta}$ is weak-star continuous with barycenter $(\pi_F S)^*\zeta$. Since $\|D_0^*\mu\|\le\|\mu\|-H(\mu)$, we have
\[
   \|m(\zeta)\|\le Qc\|\zeta\|
       +\frac{Q(\sqrt{1+b^2t^2}-1)+\sqrt{Q^2-1}+\delta}{t}.
\]
By taking $t$ sufficiently small and then $Q-1,\delta$ sufficiently small, we can make the sum of the last term and $(Q-1)c$ less than any prescribed $\epsilon>0$. Denote the corresponding finite-dimensional subspace by $F_\epsilon$. For each fixed $L>1$, Lemma~\ref{cp:error} gives
\[
 \kappa(S)\le\alpha(\pi_{F_\epsilon} S)
 \le c(1+2/\log L)+2L\epsilon/\log L .
\]
Letting $\epsilon\downarrow0$ and then $L\to\infty$ gives $\kappa(S)\le c$.

Conversely, let $c>\kappa(S)$. Choose a finite-dimensional subspace $F\subset Y$ and, for $\pi_F S$, an extension with associated family $\nu_\lambda$, $\lambda\in F^\perp$, satisfying $\|\nu_\lambda\|\le C\|\lambda\|$ for some $C<c$. Take a bounded projection $P:Y\to F$ and regard it as an operator on $Y$. Write $\lambda=(\id-P^*)\eta$ and $w=\|P^*\eta\|$. Since $P$ has finite rank, $w$ is weak-star continuous. As in the proof of Theorem~\ref{thm:univ}, apply the construction of $F_s$ to the separable space $Y/F$ and denote the resulting retraction by $R_s:F^\perp\to s B_{F^\perp}$. It fixes the ball of radius $s$. Set $R_0=0$. For $N>1$ define
\[
            \eta'=\lambda-\int_1^N R_{vw}(\lambda)\frac{\dd v}{2v^{3/2}}
                    \in F^\perp.
\]
The integral is taken in the weak-star sense. Joint continuity on the finite interval gives continuity on each ball, and simultaneous scaling and oddness of the retraction give real homogeneity. It follows directly that
$\|\eta-\eta'\|\le \sqrt N\, w$.

Write $r=\|\lambda\|$. If we first extend the upper limit of integration to infinity, the resulting difference has norm at most $(r-w)_+$. Indeed, the weight is a probability density. For $r\le w$ the difference vanishes, and for $w=0$ the estimate is immediate. For $0<w<r$ the upper bound is
\[
          \int_1^{r/w}(r+vw)\frac{\dd v}{2v^{3/2}}=r-w .
\]
Since $\|R_s(\lambda)\|\le r$, omitting the tail adds at most $r/\sqrt N$ to the bound. Hence
\[
       \|\eta'\|\le (r-w)_++r/\sqrt N
                \le (1+\|\id-P^*\|/\sqrt N)\|\eta\|.
\]
Choose $N$ so that the coefficient on the right times $C$ is at most $c$. Let $l=\sqrt{a^2+Nw^2}$ and take
\[
       \mu_{a,\eta}=l[(a,S^*(\eta-\eta'))/l]+\iota_\#\nu_{\eta'},
                          \qquad\iota(v)=(0,v).
\]
Before normalization, the second component in the first term has norm at most $\sqrt N\,w$, so the support point lies in the required ball. The barycenter is $(a,S^*\eta)$, and the variation is at most $l+c\|\eta\|$. This gives a norm-one extension for $b\ge\max\{1,\sqrt N\|P\|\}$. Finally, increasing $b$ only relaxes the norm bound on the measures. Thus the stated limit exists and both identities follow.
\end{proof}

\begin{corollary}\label{cp:recover}
Given a nonzero separable space $X$, put $W=c_0(X)$. For $S=\id_W$ use the Euclidean direct sum and take $b=1$. Then $\chi(S)=1$ and
\begin{equation}\label{cp:recovereq}
 \begin{aligned}
 h(X)&=\kappa(S)=\min\{c\ge0:\alpha(V_c)=1\}\\
     &=\inf\{c\ge0:V_c\text{ admits a norm-one extension of its linear data}\}.
 \end{aligned}
\end{equation}
If a canonical homogeneous selection attains $h(X)$, the last infimum is also a minimum.
\end{corollary}
\begin{proof}
Since $W$ is infinite-dimensional, $\chi(S)=1$. By Proposition~\ref{prop:sum}, $h(W)=h(X)$. For a finite-dimensional subspace $F\subset W$, take a projection $P:W\to F$ and let $i_n,p_n$ denote the embedding and projection for coordinate $n$. Since $p_n$ tends to zero uniformly on bounded subsets of $F$, we have $\|p_n P\|\to0$. Writing $A_n\pi_F=p_n(\id-P)$, we obtain $\|A_n\|\le1+\|p_n P\|$ and $A_n\pi_F i_n\to\id_X$ in norm. For all sufficiently large $n$, composing on the left with the inverse gives
\[
             h(X)\le \|(A_n\pi_F i_n)^{-1}\|\|A_n\|\alpha(\pi_F).
\]
Passing to the limit and taking the infimum, we obtain from~\eqref{cp:kbounds} that $\kappa(S)=h(X)$.

By the necessity argument in Theorem~\ref{cp:kappa}, $\alpha(V_c)=1$ implies $c\ge h(X)$. Conversely, if $\Phi$ is a canonical homogeneous selection for $W$ of norm at most $C$, take
\[
                  a[(1,0)]+\iota_\#\Phi(\eta).
\]
Its variation is at most $|a|+C\|\eta\|$, so for $c>h(X)$ it suffices to take $C<c$. When $c=h(X)$, let $C\downarrow c$. The inequality $|a|+C\|\eta\|\le \sqrt{a^2+\|\eta\|^2}+c\|\eta\|+(C-c)\|\eta\|$ shows that the infimum is one. If $X$ admits an optimal selection, the blockwise construction in Proposition~\ref{prop:sum} gives an optimal selection for $W$, and we may take $C=c$ directly.
\end{proof}

For example, when $X=\ell_2$, Theorem~\ref{thm:blocks} gives a threshold of $2$ for direct augmentation and $1$ after precomposition with a contractive quotient. By Corollary~\ref{cor:range}, with $\chi(S)=1$ fixed, the direct threshold in~\eqref{cp:recovereq} ranges over $[1,\Lambda]$.

\subsection{A finite direct sum criterion for extending only linear data}

We return to a general bounded operator $S:X\to Y$ and write $M=\|S\|$. Let $m\ge2$, let $N$ be an absolute normalized norm on $\R^m$, and put $D=N^*$. Write $X_N^m$ for the direct sum of $m$ copies of $X$ with norm $N((\|x_i\|)_i)$. Let
\[
           S_N:X_N^m\to Y_N^m,\qquad S_N(x_i)_i=(Sx_i)_i .
\]
Given $a\ge0$ with $D(a)=1$ and $a_j=0$, define
\[
  s_j(a)=\max\{u\ge0:D(a+u e_j)=1\},\qquad
  \sigma(D)=\inf_{j,a}\inf_{t>0}\frac{s_j(a)+D(a+t e_j)-1}{t}.
\]
Here $j,a$ range over the indices and vectors satisfying the preceding conditions, and $t$ ranges over all positive numbers. Clearly $0\le\sigma(D)\le1$, the upper bound following by letting $t\to\infty$.

\begin{theorem}\label{cp:linear}
A necessary and sufficient condition for all $X,Y,S$ to satisfy
\[
               \alpha(S_N)=M\iff S\text{ is compact}
\]
is $\sigma(D)=0$. More precisely, if $M>0$ and $\alpha(S_N)=M$, then $\chi(S)/M\le\sigma(D)$. If $\sigma(D)>0$, then for every $0<\rho\le\sigma(D)/m$ there is an example with $\chi(S)=\rho$ and $\|S\|=\alpha(S_N)=1$ in which a norm-one extension exists.
\end{theorem}
\begin{proof}
First normalize so that $M=1$ and suppose that an extension of norm at most $Q$ exists. Fix $a,j,t$ and choose $x\in B_X$ and $y^*\in K_Y$ so that $\lambda=y^*(Sx)>0$ is close to one. For each point $v\in K_{X_N^m}$ in the support of the measure, put
\[
   A_i(v)=|v_i(x)|\ (i\ne j),\qquad A_j(v)=0,\qquad
   g(v)=\max\{u\ge0:D(A(v)+u e_j)\le1\}.
\]
Then $\|v_j\|\le g(v)\le1$. The function $g$ is upper semicontinuous because the constraint in the maximization is closed and $0\le u\le1$. Thus $H(\mu)=\int(1-g)\dd|\mu|$ is again weak-star lower semicontinuous. More explicitly, on the compact metric space $A(K_{X_N^m})$ approximate $1-g$ by an increasing sequence of nonnegative continuous functions, for example by taking the infimum over a second point of the function value there plus $n$ times the distance to that point. After pullback, $H$ is the supremum of the corresponding weighted variation norms.

Take $\eta=(a_i y^*)_i$ and integrate against $\mu=\mu_\eta$. The barycenter identity and monotonicity give
\[
              D\big(\lambda a+(Q-H(\mu))e_j\big)\le Q.
\]
Here we first integrate $A+g e_j$ against $|\mu|$ and then add to coordinate $j$ the quantity $Q-\|\mu\|$. In~\eqref{cp:net}, choose a net $(\xi_\beta)$ and replace the coordinate of $\eta$ indexed by $j$ with $t\xi_\beta$, leaving the others unchanged. For the new measures, the norm of the barycenter in coordinate $j$ is bounded by the integral of $g$ against the total variation. Lower semicontinuity of $H$ now gives
\[
           H(\mu)+t\chi(S)\le Q D(a+t e_j).
\]
Combining the two inequalities gives
\[
       D\big(\lambda a+(t\chi(S)-Q(D(a+t e_j)-1))_+ e_j\big)\le Q .
\]
If $\alpha(S_N)=1$, letting $\lambda\uparrow1$ and $Q\downarrow1$ yields $t\chi(S)\le s_j(a)+D(a+t e_j)-1$. Taking the infimum and applying Proposition~\ref{cp:identity} to compact operators proves sufficiency.

For necessity, given $0<\rho\le\sigma(D)/m$, put $\beta=m\rho$ and take
\[
       S:\ell_1(\{0\}\cup\N)\to c_0(\{0\}\cup\N),\qquad
       Sx=(x_0,\rho x_1,\rho x_2,\ldots).
\]
Dropping the tail gives a rank-one approximation. The tail coordinate functionals are weak-star null and their images under the adjoint have norm $\rho$, so $\chi(S)=\rho$. For any $a\ge0$ put
\[
    g_j(a)=\sup_{v\ge0}\bigl(\beta v-D(a+v e_j)+D(a)\bigr).
\]
This function takes values between zero and $D(a)$ and is positively homogeneous. In the norm $D$ it is $2$-Lipschitz. We claim that $D(a\vee g_j(a)e_j)=D(a)$, where $\vee$ denotes the coordinatewise maximum. If $a_j=0$ and $a\ne0$, the inequality $\beta\le\sigma(D)$ gives $g_j(a)\le D(a)s_j(a/D(a))$. The zero vector case is immediate. Setting $a_j$ to zero gives $a'$. Since increments of fixed length of a convex function are nondecreasing in the starting point, $g_j(a)\le g_j(a')$. When $g_j(a)>a_j$, the vectors $a$ and $a\vee g_j(a)e_j$ both lie between $a'$ and $a'\vee g_j(a')e_j$, proving the claim.

Let $p_j(a)=g_j(a)/m$. Averaging the preceding $m$ coordinatewise maxima gives a vector that dominates $a\vee p(a)$. The definition of $g_j$ then gives, for $u\ge0$,
\begin{equation}\label{cp:linearcut}
  D(a\vee p(a))=D(a),\qquad
  \sum_j(\rho u_j-p_j(a))_+\le D(a+u)-D(a),
\end{equation}
since each summand is at most $(D(a+u_j e_j)-D(a))/m$.

Write $\eta_j=(b_j,w_{j1},w_{j2},\ldots)\in\ell_1$, $a_j=|b_j|$, and $u_j=\sum_k|w_{jk}|$. Let $h_{jk}$ be the truncation of $\rho w_{jk}$ to $[-p_j(a),p_j(a)]$. Write $v_{jk}$ for the remainder. Put $z=((b_j,h_{j1},h_{j2},\ldots))_j$. Then $\|z\|\le D(a)$ and $\sum_k|v_{jk}|\le(\rho u_j-p_j(a))_+$, since a nonzero remainder entails subtracting $p_j(a)$ at least once. Let $e_{jk}$ denote the coordinate functional in block $j$ at position $k$, and take
\[
          \mu_\eta=D(a)[z/D(a)]+\sum_{j,k}v_{jk}[e_{jk}].
\]
The barycenter is $S_N^*\eta$, and by~\eqref{cp:linearcut} the variation is at most $D(a+u)=\|\eta\|$. Coordinatewise continuity and the norm bound at zero give continuity of the first term. For each fixed $j$ we have $[e_{jk}]\wk0$, so the tails evaluated at each continuous function tend to zero uniformly on bounded balls. This family is real-homogeneous and hence gives a norm-one extension.
\end{proof}

When $m=2$ there are only two base points. If there is a flat segment of positive length in a coordinate direction, the corresponding infimum is strictly positive by the same two-case estimate used after Lemma~\ref{cp:sharp}. In the absence of a flat segment, the infimum is the right derivative in that direction. Thus $\sigma(D)=0$ if and only if at least one base point has no flat segment and has zero right derivative. For $N=\ell_p^m$ with $1<p<\infty$, it suffices to take $a=e_1$ and $j=2$. At the endpoints $p=1,\infty$ we have $D=\ell_\infty^m,\ell_1^m$, respectively, and direct substitution gives $\sigma(D)=1$ in both cases.

\subsection{Local estimates on the free AM-space}

In the definition of $\Gamma(S)$, the extension must also preserve the nonlinear positively homogeneous functions. The argument of Lemma~\ref{lem:clip} still applies. More precisely, let $U=\mathcal F(X)$ and take a tree in $K_Y$ with nodes $\eta_\sigma$ whose successors converge weak-star to $t_j\eta_\sigma$. Let $x_\omega,y_{\sigma_j}\in U$ satisfy the norm and approximation conditions of that lemma, replacing the condition at the leaves by
\[
                    |x_\omega(S^*\eta_\omega)|\ge L .
\]
Then
\begin{equation}\label{cp:tree}
          L\le \Gamma(S)\sum_{j=0}^d a_j(R_j-R_{j+1})
\end{equation}
whenever $\Gamma(S)$ is finite. Indeed, in~\eqref{cp:factor} take any extension $P$. Replace $\Phi(\xi_\sigma)$ in the lemma by $P^*\operatorname{ev}_{\eta_\sigma}$ and $j_X$ by $j_U$. The new functionals have norm at most $\|P\|$, converge weak-star along the successors to $t_j$ times the value at the parent, and give the prescribed leaf values on $j_U x_\omega$. The same level-by-level truncation therefore yields the norm bound, and taking the infimum gives~\eqref{cp:tree}. The successors may be indexed by nets.

\begin{lemma}\label{cp:local}
Let $\eta\in K_Y$, $0<t<1$, and $u=\|S^*\eta\|>0$. Suppose that $L>tu$ and that in every relative weak-star neighborhood of $t\eta$ in $K_Y$ we have $\|S^*\zeta\|>L$ for some $\zeta\in K_Y$. Then
\[
               \Gamma(S)\ge\frac{L(L+tu)}{L+(2t-1)tu}.
\]
In particular, for any $\eta\in K_Y$, if $\zeta_\lambda\wk\eta/2$ for a net $(\zeta_\lambda)\subset K_Y$, then even when $\|S^*\eta\|$ vanishes we have
\begin{equation}\label{cp:half}
       \Gamma(S)\ge\tfrac12\|S^*\eta\|+\limsup_\lambda\|S^*\zeta_\lambda\|.
\end{equation}
\end{lemma}
\begin{proof}
Choose $x\in B_X$ so that $a=\eta(Sx)>0$ is close to $u$. Put
\[
       r=\frac{L-ta}{L+ta},\qquad g(z)=(1+r)z(x).
\]
Directing the neighborhoods by reverse inclusion, take $\zeta\wk t\eta$ and for each $\zeta$ choose $x'\in B_X$ such that $|\zeta(Sx')|>L$. Put
\[
        p(z)=\max\{|z(x)|,|z(x')|\},\qquad f=\min\{p,g+r p\}.
\]
Since $|g|\le(1+r)p$, we have $|f|\le p$ and $|f-g|\le rp$. Moreover,
\[
       \liminf f(S^*\zeta)\ge\min\{L,(1+r)ta+rL\}=L .
\]
Use a tree of height one with the fixed approximating function $g$ at the root and the respective functions $f$ at the leaves, and take $R_0=1,R_1=r,R_2=0$. For any lower bound at the leaves strictly below $L$, we may apply~\eqref{cp:tree} on a tail of the net. Hence $L\le\Gamma(S)(t(1-r)+r)$. Letting $a\to u$ gives the first inequality. Taking $t=1/2$ and letting $L$ increase to the limit superior gives~\eqref{cp:half}. If $u=0$ or the limit superior is at most $u/2$, it suffices to use $\Gamma(S)\ge M$.
\end{proof}

\begin{proposition}\label{cp:single}
If $X^*$ is uniformly convex, then $\Gamma(S)=M$ if and only if $S$ is compact. If $X$ is a Hilbert space, then
\[
                  \Gamma(S)\ge\tfrac12(M+\sqrt{M^2+\chi(S)^2}).
\]
If $Y$ is also a Hilbert space, one can replace $\chi(S)^2$ under the square root by $3\chi(S)^2$.
\end{proposition}
\begin{proof}
Suppose $\chi(S)>0$, take the net in~\eqref{cp:net}, and for $\zeta_\lambda=(\eta\pm\xi_\lambda)/2$ apply~\eqref{cp:half}. Writing $v=S^*\eta$, we obtain
\[
      \limsup_\lambda\max_\pm\|v\pm S^*\xi_\lambda\|
                  \le2\Gamma(S)-\|v\|.
\]
If $\Gamma(S)=M$, choose $\|v\|>M-\epsilon$. Eventually the two vectors $v\pm S^*\xi_\lambda$, each divided by $M+2\epsilon$, lie in the unit ball with their distance bounded uniformly away from zero. The norm of their midpoint can approach one as $\epsilon\downarrow0$, contradicting uniform convexity. The converse follows from Proposition~\ref{cp:identity}.

If $X$ is a Hilbert space, then $\max_\pm\|v\pm S^*\xi_\lambda\|^2\ge\|v\|^2+\|S^*\xi_\lambda\|^2$. Letting $\|v\|\to M$ gives the stated estimate. If $Y$ is also a Hilbert space, we may require the finite-dimensional subspaces in~\eqref{cp:net} to contain the Riesz representative of $\eta$. Then $(\eta\pm\sqrt3\,\xi_\lambda)/2$ still belong to the unit ball, and using these two nets gives the stronger estimate.
\end{proof}

\subsection{A finite direct sum criterion for all positively homogeneous functions}

Retaining the notation $N,D,S_N$, put
\[
 \psi_D(t)=\max\{D(a+tb): a,b\ge0,\ D(a)=D(b)=1,\quad
                          a_i b_i=0\ (1\le i\le m)\}.
\]
The feasible set is nonempty and compact. We first give the continuous decomposition needed for the counterexample.

\begin{lemma}\label{cp:integral}
Suppose that $Y$ is separable. For $\eta\in K_Y$ let $A=A(\eta)\ge0$ be continuous and positively homogeneous and let $r=r(\eta)$ be a bounded nonnegative function. For $s\ge A$, $s>0$, suppose we are given $w_s(\eta)\in X^*$, jointly weak-star continuous in $(s,\eta)$ on every bounded interval of scales, satisfying
\[
  \|w_s(\eta)\|\le s,\quad w_{\lambda s}(\lambda\eta)=\lambda w_s(\eta)
       \ (\lambda>0),\quad w_s(\eta)=S^*\eta\ (s\ge r).
\]
The scaling identity is required only where defined. Then there exists $P:C(K_{\mathcal F(X)})\to\mathcal F(Y)$ such that $Pj_{\mathcal F(X)}=\widehat S$ and
\[
 \|P^*\operatorname{ev}_\eta\|\le
        \begin{cases} A,&r\le A,\\(1+\ee)r,&r>A.\end{cases}
\]
\end{lemma}
\begin{proof}
Put $J_s=\operatorname{ev}_{w_s(\eta)}$ and $u_s=\max\{A,s/\ee\}$. Integrating against each continuous function separately, take
\[
     \mu_\eta=A[J_A/A]+
     \int_A^\infty (s+u_s)
           \left[\frac{J_s-J_{u_s}}{s+u_s}\right]\frac{\dd s}{s}.
\]
When $A=0$ the first term is interpreted as zero. Since $\|J_s\|\le s$, all support points lie in the required ball. If $r\le A$, all differences vanish. If $r>A$, the integrand vanishes for $s\ge\ee r$, the variation over $[A,\ee A]$ is at most $\ee A$, and that over $[\ee A,\ee r]$ is at most $(1+\ee)(r-A)$. Adding the first term gives the required bound.

Evaluate on $j_{\mathcal F(X)} f$ and suppose first that $A>0$. The first term and the first part of the integral combine to give $\int_A^{\ee A}J_s(f)\dd s/s$. Integrate the second part from $\ee A$ to $R>\ee\max\{r,A\}$ and change variables in the term involving $J_{s/\ee}$. After cancellation only $\int_{R/\ee}^R J_s(f)\dd s/s=f(S^*\eta)$ remains. When $A=0$, start the integral at a positive lower limit $\epsilon$. The uncanceled term at the lower end has absolute value at most $\epsilon\|f\|$, so it suffices to let $\epsilon\downarrow0$.

Simultaneous scaling and a change of variables give positive homogeneity. For $F\in C(K_{\mathcal F(X)})$, write the integral over a fixed bounded interval by inserting the indicator of $s\ge A$. The integrand with respect to $\dd s$ has absolute value at most $2\|F\|$ and converges pointwise, except at the lower endpoint, along each convergent sequence of parameters. Metrizability of $K_Y$ and dominated convergence give continuity of the integral. The prefactor controls the first term as $A\to0$. Thus the operator defined by $(PF)(\eta)=\mu_\eta(F)$ has the required properties.
\end{proof}

\begin{theorem}\label{cp:finitefree}
Fix $N$. The equivalence $\Gamma(S_N)=M\iff S\text{ is compact}$ holds for all $X,Y,S$ if and only if
\[
                         \psi_D(t)>1\qquad(t>0).
\]
If $M>0$, then
\begin{equation}\label{cp:freebound}
               \Gamma(S_N)\ge\tfrac M2(1+\psi_D(\chi(S)/M)).
\end{equation}
In particular, for $1<p\le\infty$ and its conjugate exponent $q$,
\begin{equation}\label{cp:twocopy}
       \Gamma(S\oplus_p S)\ge
        \frac{M+(M^q+(2^q-1)\chi(S)^q)^{1/q}}{2}.
\end{equation}
\end{theorem}
\begin{proof}
In the definition of $\psi_D$, fix an admissible pair $a,b$. Choose $\eta_0\in K_Y$, put $u=\|S^*\eta_0\|$, and take a net as in~\eqref{cp:net}. Let
\[
  \eta=(a_i\eta_0)_i,\qquad \zeta_\lambda=(a_i\eta_0+b_i\xi_\lambda)_i/2 .
\]
Both lie in the dual unit ball, and $\zeta_\lambda\wk\eta/2$. Disjointness of the supports gives $\|S_N^*\eta\|=u$ and $2\|S_N^*\zeta_\lambda\|\to D(ua+\chi(S)b)$. Substituting into~\eqref{cp:half}, letting $u\to M$, and taking the maximum yields~\eqref{cp:freebound}. This proves sufficiency. For the $\ell_p$-sum of two copies, take $\eta=(\eta_0,0)$ and $\zeta_\lambda=(\eta_0,(2^q-1)^{1/q}\xi_\lambda)/2$ to obtain~\eqref{cp:twocopy}.

Conversely, suppose that $\psi_D(t_0)=1$ for some positive argument. Then $0<t_0\le1$. Put $d=t_0/m$. We have
\begin{equation}\label{cp:floor}
           a\ge0,\ D(a)\le1\quad\Longrightarrow\quad
                    D(a\vee d\mathbf1)\le1 .
\end{equation}
Indeed, retaining only the coordinates of $a$ that are at least $d$ gives a vector $a'$. Placing $d$ in all the remaining positions gives a complementary vector $b'$. Their supports are disjoint and $D(b')\le md=t_0$. If both vectors are nonzero, normalize them separately and apply $\psi_D(t_0)=1$ and monotonicity. If either is zero, the conclusion is immediate.

Take $X=Y=\R\oplus_1\ell_2$ and $S(s,x)=(s,dx/4)$. Then $\|S\|=1$ and $S$ is noncompact. In the dual unit ball of $Y_N^m$, for a point $\eta=((a_i,v_i))_i$, put
\[
 A=D((|a_i|)_i),\qquad z_i=v_i/4,\qquad r=\max_i\|z_i\|\le1/4 .
\]
As in the proof of Theorem~\ref{thm:univ}, apply the construction of $F_s$ to $\ell_2$ and denote the resulting retraction by $R_s$. For $s\ge A$, $s>0$, put $w_s=((a_i,d R_s z_i))_i$. For $(|a_i|/s)_i$, condition~\eqref{cp:floor} gives $\|w_s\|\le s$. When $s\ge r$, we have $w_s=S_N^*\eta$. Thus Lemma~\ref{cp:integral} gives a factorization of norm at most $\max\{1,(1+\ee)/4\}=1$, proving necessity.
\end{proof}

For $p=\infty$, the bound in~\eqref{cp:twocopy} is $M+\chi(S)/2$. Here the criterion for extending only linear data fails because $\sigma(\ell_1^2)=1$. The order of taking direct sums and lifting also matters. Indeed, $\gamma_C(\widehat S\oplus_\infty\widehat S)=\Gamma(S)$. The lower bound follows from the coordinate embeddings and projections. For the upper bound, take the disjoint union of the intermediate compact spaces in the two factorizations. If $N=\ell_1^m$, then~\eqref{cp:floor} holds with $d=1$, and the same noncompact operator $S(s,x)=(s,x/4)$ as above admits a norm-preserving factorization for any finite number of copies, even a single copy. This also shows that reflexivity of the domain alone does not suffice for the equivalence in Proposition~\ref{cp:single}.

\subsection{Local conditions and a uniform gap for the single-copy test}

For infinite-dimensional $X$, $x\in S_{X^*}$, and $t>0$, introduce the weak-star midpoint moduli
\[
 \begin{aligned}
 \Delta(x,v)&=\max\{\|x+v\|,\|x-v\|\}-1,\\
 m_*(x,t)&=\sup_{\substack{L\subset X\\\dim L<\infty}}
               \inf_{z\in S_{L^\perp}}\Delta(x,tz),\qquad
 m_*(t)=\inf_{x\in S_{X^*}}m_*(x,t).
 \end{aligned}
\]
These moduli are nondecreasing in $t$ and $1$-Lipschitz, since $\Delta(x,\cdot)$ is even, convex, and $1$-Lipschitz. Both moduli vanish at zero.

\begin{theorem}\label{cp:midpoint}
Suppose that $X$ is infinite-dimensional and $M=\|S\|>0$. Then
\[
              \Gamma(S)\ge M+\tfrac M2\,m_*(\chi(S)/M).
\]
If $S^*\eta=Mx$ with $\eta\in K_Y$ and $x\in S_{X^*}$, one can use $m_*(x,\chi(S)/M)$ on the right-hand side. If $K_X$ is weak-star sequentially compact, the following two characterizations also hold.
\begin{enumerate}
\item Fix $x\in S_{X^*}$. The condition that for every $t>0$ one has $m_*(x,t)>0$ is equivalent to the following property. For every $Y$ and $S:X\to Y$, the conditions $\Gamma(S)=\|S\|=1$ and $x\in S^*(K_Y)$ imply that $S$ is compact.
\item The condition that for every $t>0$ one has $m_*(t)>0$ is equivalent to the following uniform estimate. For every $0<\rho\le1$ there exists $\delta>0$ such that, for every $Y$ and every $S:X\to Y$, the conditions $\|S\|=1$ and $\chi(S)\ge\rho$ imply $\Gamma(S)\ge1+\delta$.
\end{enumerate}
To prove necessity in both characterizations, it suffices to test $Y=c_0$. The sequential compactness assumption holds automatically when $X$ is separable.
\end{theorem}
\begin{proof}
If $\chi(S)=0$, both lower bounds follow directly from $\Gamma(S)\ge M$. To prove the bounds, assume henceforth that $\chi(S)>0$. Fix $S^*\eta=ax$ with $a>0$, $\eta\in K_Y$, and $x\in S_{X^*}$. Given a finite-dimensional subspace $L\subset X$, require the subspaces annihilated in~\eqref{cp:net} to contain $SL$, so that $S^*\xi_\lambda\in L^\perp$. The estimate for both signs in the proof of Proposition~\ref{cp:single} and continuity of the modulus give
\[
  2\Gamma(S)-a\ge
             a\left(1+\inf_{z\in S_{L^\perp}}
                \Delta(x,(\chi(S)/a)z)\right).
\]
Taking the supremum over $L$ gives the local estimate. If the norm is not attained, take the infimum over $x$ and then let $a\to M$. This also proves sufficiency in both characterizations.

We describe the construction for the converses. Let $0<t\le1$. If $m_*(x,t)=0$, there is a weak-star null sequence $v_n\in K_X$ such that $\|v_n\|\ge t/4$ and $\Delta(x,v_n)\to0$. If $m_*(x,t)<d$, we can instead require $\Delta(x,v_n)<d$ for every index. Indeed, choose $z_j\in S_{X^*}$ successively so that $\Delta(x,tz_j)<1/j$ in the first case, or the same quantity is less than $d$ in the second, and so that $z_j$ annihilates the previously chosen $u_1,\ldots,u_{j-1}\in B_X$. Then choose $u_j$ such that $z_j(u_j)>1/2$. Each step is possible by definition, and the resulting sequence of functionals has pairwise distances greater than $1/2$. Pass to a weak-star convergent subsequence, take differences of successive pairs, and multiply by $t/2$. Evenness and convexity of $\Delta$ give the required $v_n$.

Let $\theta=1/8$ and put
\[
        S u=(x(u),(\theta v_n(u))_{n\ge1})
                       \in \R\oplus_\infty c_0=c_0 .
\]
This operator has norm one, $S^*$ maps the first coordinate functional to $x$, and the tail coordinate functionals give $\chi(S)\ge t/32$. Write $d_n=\Delta(x,v_n)\le1$. For any $a\in\R$ and $h\in\ell_1$ we have
\begin{equation}\label{cp:convex}
       \left\|a x+\sum_n h_n v_n\right\|
             \le\max\{|a|,\|h\|_1\}+\sum_n d_n |h_n|.
\end{equation}
After dividing the vector on the left by $B=\max\{|a|,\|h\|_1\}>0$, form a convex combination with weights $|h_n|/B$ on $(a/B)x+\operatorname{sgn}(h_n)v_n$ and the remaining weight on $(a/B)x$. Each vector involving $v_n$ has norm at most $1+d_n$, proving~\eqref{cp:convex}. The case $B=0$ is immediate.

For $(a,z)\in B_{\R\oplus_1\ell_1}$, if $d_n\to0$, take $D_0=\theta\sum_n d_n|z_n|$ and $Q=1$. If we use only $d_n<d$, take $D_0=0$ and $Q=1+d$. In both cases $D_0$ is continuous, in the first case by uniform smallness of the tails. Write $C_u h$ for the initial segment of the $\ell_1$ vector $h$ in its natural order, truncated at total variation $u$ as in the proof of Lemma~\ref{cp:sharp}. Take
\[
 \begin{aligned}
 A&=|a|+D_0,\qquad r=D_0+\theta\|z\|_1,\\
 w_s&=Q^{-1}\left(a x+\sum_n (C_{s-D_0}(\theta z))_n v_n\right)
                                \qquad(s\ge A,\ s>0).
 \end{aligned}
\]
By~\eqref{cp:convex}, in both cases $\|w_s\|\le s$, and for $s\ge r$ we have $w_s=(S/Q)^*(a,z)$. Continuity of finite initial segments and the fact that $(v_n(u))_n\in c_0$ ensure joint weak-star continuity. The scaling identity also holds. Since $A\le1$ and $r\le1/4$, applying Lemma~\ref{cp:integral} to $S/Q$ gives $\Gamma(S)\le Q$. Here the identity $\widehat{S/Q}=\widehat S/Q$ uses $Q>0$.

The first case gives a noncompact example with $\Gamma(S)=1$. If $m_*(t)=0$, then for any $d>0$ we can choose $x$ such that $m_*(x,t)<d$. The second case gives examples with $\chi(S)\ge t/32$ and $\Gamma(S)\le1+d$, ruling out a uniform positive gap. By monotonicity it suffices to consider $t\le1$, completing the proof of necessity.
\end{proof}

\subsection{The index of an infinite-dimensional free AM-space}

To apply all the finite tree bounds to one operator, we need only preserve finitely many strict inequalities at each level. This allows us to use a closure condition on a subset of the dual ball.

\begin{theorem}\label{cp:freeh}
Let $c>0$. If a nonempty set $C\subset K_Y$ satisfies
\begin{equation}\label{cp:cone}
 \|S^*\eta\|\ge c\quad(\eta\in C),
 \qquad tC\subset\overline C^{\,w^*}\quad(0<t<1),
\end{equation}
then $\Gamma(S)\ge\Lambda c$. In particular, this bound holds if $\|S^*\eta\|\ge c\|\eta\|$ on an infinite-dimensional linear subspace $W\subset Y^*$. Moreover,
\[
 \begin{cases}
 h(\mathcal F(X))=1,&0<\dim X<\infty,\\
 h(\mathcal F(X))\ge\Lambda,&\dim X=\infty .
 \end{cases}
\]
If $X$ is infinite-dimensional and separable, equality holds in the second line and an optimal canonical homogeneous selection exists.
\end{theorem}
\begin{proof}
Write $U=\mathcal F(X)$. Fix $P:C(K_U)\to\mathcal F(Y)$ with $Pj_U=\widehat S$ and put $M=\|P\|$. If no extension exists then $\Gamma(S)=+\infty$. Take $0<\delta<c$ and $\varepsilon>0$. For any scale $A=(a_0,\ldots,a_d)$ in Theorem~\ref{thm:finite}, fix optimal weights $\lambda$ and use the tails and recursion in~\eqref{eq:dyn}. Write $L_\eta f=f(S^*\eta)$. This linear functional preserves finite suprema and infima.

At level $n$ we choose $\eta\in C$, $\varphi\in C(K_U)$ and a finite set $B$ of pairs $(y,r)\in U\times[0,\infty)$. We require
\begin{align}
 \mathcal A(B)&=\{f\in U:\|f\|\le R_0,\ 
                    \|f-y\|\le r\ ((y,r)\in B)\}\ne\varnothing,\notag\\
 \|\varphi-j_U f\|&\le R_n\qquad (f\in\mathcal A(B)),\label{cp:control}\\
 \delta H_k&<a_nL_\eta y+a_k r\delta
                    \qquad ((y,r)\in B,\ n\le k\le d),\label{cp:slack}\\
 a_n(P\varphi)(\eta)&<M\sum_{j<n}a_j(R_j-R_{j+1})+\varepsilon .
 \label{cp:paid}
\end{align}
Start with $n=0$, $\varphi=0$, $B=\varnothing$ and any $\eta\in C$.

Choose $x\in B_X$ with $|\eta(Sx)|>\delta$ and put $g=|J_Xx|$. Then $\|g\|\le1$ and $L_\eta g>\delta$. Given $f\in\mathcal A(B)$, let
\[
 u=f\vee\left(R_0 g\wedge
                 \bigwedge_{(y,r)\in B}(y+rg)\right),
\]
using just $R_0g$ in parentheses if $B$ is empty. Pointwise we have $f\le u\le R_0$ and, for every old ball, $y-r\le f\le u\le y+r$. Thus $u\in\mathcal A(B)$. Since $H_n\le a_nR_0$ and $R_0>0$, condition~\eqref{cp:slack} at $k=n$ shows that $L_\eta$ takes each term in parentheses to a value strictly above $\delta H_n/a_n$. Hence $a_nL_\eta u>\delta H_n$.

Set $r_*=R_{n+1}$ and $y_*=u+r_*g$. Adjoin $(y_*,r_*)$ to $B$ to obtain $B'$. Then $u\in\mathcal A(B')$. For $k\ge n$, the recursion~\eqref{eq:dyn} gives $H_k-H_n\le(a_n+a_k)r_*$. Thus
\[
 a_nL_\eta y_*+a_k r_*\delta
 >\delta\big(H_n+(a_n+a_k)r_*\big)\ge\delta H_k .
\]
With $b=R_n-R_{n+1}$, clip $j_Uy_*$ pointwise to $[\varphi-b,\varphi+b]$ to obtain $\psi$. The clipping estimate in Lemma~\ref{lem:clip} gives $\|\psi-\varphi\|\le b$ and $\|\psi-j_U v\|\le R_{n+1}$ for $v\in\mathcal A(B')$. Extending the sum in~\eqref{cp:paid} through $j=n$ gives the corresponding bound for $\psi$.

If $n<d$, put $t=a_n/a_{n+1}$. Replacing $n,\eta$ by $n+1,t\eta$ preserves each $a_nL_\eta y$ and $a_n(P\psi)(\eta)$ by positive homogeneity. All the strict inequalities persist on a common weak-star neighborhood of $t\eta$. By~\eqref{cp:cone} we can choose the next point there in $C$ and continue with $B',\psi$. If $n=d$, then $R_{d+1}=0$ gives $\psi=j_Uu$ and
\[
 \delta H_d<a_dL_\eta u=a_d(P\psi)(\eta)
       <M\sum_{j=0}^d a_j(R_j-R_{j+1})+\varepsilon=M+\varepsilon .
\]
Let $\varepsilon\downarrow0$ and $\delta\uparrow c$. By~\eqref{eq:finite}, $\Gamma(S)\ge c h(X_A)$. For geometric scales let $d\to\infty$ and then $t\uparrow1$. Theorem~\ref{thm:geo} yields $\Gamma(S)\ge\Lambda c$.

For the specified subspace $W$, take $C=S_W$. Given $t\eta$ and finitely many test vectors, choose a nonzero functional in $W$ annihilating them all. Moving from $t\eta$ in this direction to the unit sphere preserves all the test values, proving~\eqref{cp:cone}.

Taking $S=\id_X$ and $W=X^*$ and applying Proposition~\ref{cp:identity} gives the infinite-dimensional case. If $X$ is separable, then $K_X$ is compact and metrizable, so $\mathcal F(X)$ is separable. Theorem~\ref{thm:univ} gives the upper bound with attainment. If $X$ is finite-dimensional, restriction to the unit sphere gives a surjective lattice isometry from $\mathcal F(X)$ onto $C(S_{X^*})$, whose inverse is radial extension by positive homogeneity. In this case the identity itself admits a norm-one factorization.
\end{proof}

\begin{corollary}\label{cp:hilbert}
If $X,Y$ are Hilbert spaces, put $r=\chi(S)$. Then
\[
       \Gamma(S)\ge
            \max\left\{\frac{M+\sqrt{M^2+3r^2}}2,\ \Lambda r\right\}.
\]
If either space is separable, then $\Gamma(S)\le \Lambda M$. In particular, under this hypothesis, if $r=M$ then $\Gamma(S)=\Lambda M$.
\end{corollary}
\begin{proof}
The first term comes from Proposition~\ref{cp:single}. For $0<c<r$, use the Riesz identification to choose orthogonal unit vectors $\eta_n\in Y$ recursively so that the vectors $S^*\eta_n$ are pairwise orthogonal and have norms greater than $c$. At each application of~\eqref{cp:chi}, it suffices to require $F$ to contain the previous $\eta_i$ and $SS^*\eta_i$. By orthogonality, on the closed linear span of the $\eta_n$ we have $\|S^*\eta\|\ge c\|\eta\|$. Apply Theorem~\ref{cp:freeh} and let $c\uparrow r$. The upper bound follows from $\Gamma(S)=\alpha(\widehat S)$ and Theorem~\ref{cp:freeh}. The zero operator case is immediate.
\end{proof}

For example, $\alpha(\id_{\ell_2})=2$, whereas $\Gamma(\id_{\ell_2})=\Lambda$. If $I$ is uncountable, Proposition~\ref{prop:nonsep} shows that $\alpha(\id_{\ell_2(I)})$ is already infinite, so $\Gamma(\id_{\ell_2(I)})$ is infinite as well.

%% file: ann-gauge.tex
\section{The optimal constant for preserving all homogeneous functions}\label{app:gauge}

Let $E\ne0$ be a real separable Banach space, equip $K=B_{E^*}$ with the weak-star topology, and give $C(K)$ the supremum norm. Put
\[
  W=C_h(K)=\{f\in C(K): f(t\eta)=t f(\eta)
                           \text{ whenever }\eta,t\eta\in K,\ t\in\R\}.
\]
Write $\lambda(W,C(K))$ for the infimum of the norms of bounded linear projections from $C(K)$ onto $W$.

\begin{theorem}\label{pr:all}
\[
 \lambda(W,C(K))=
       \begin{cases}1,&\dim E<\infty,\\ 2\ee,&\dim E=\infty.\end{cases}
\]
Both minima are attained.
\end{theorem}

Membership in $W$ requires real homogeneity. An operator fixing $j_E E$ need only fix the linear evaluations. A projection onto $W$ must also fix the nonlinear real-homogeneous functions.

\begin{proof}

In finite dimensions put $P f(\eta)=\|\eta\| f_o(\eta/\|\eta\|)$, where $f_o(v)=(f(v)-f(-v))/2$, and assign the value zero at the origin. Since norm continuity and weak-star continuity coincide, this gives a norm-one projection.

In the general case we use the retraction from the proof of Theorem~\ref{thm:univ}, denoted by $R$.
Put $G_r(\eta)=rR(\eta/r)$ for $r>0$. Then $\|G_r(\eta)\|\le r$, and for $r\ge\|\eta\|$ we have $G_r(\eta)=\eta$. Given $b>1$, define
\[
  P_b f(\eta)=\frac{b}{\log b}\int_0^\infty
        \left[f_o\left(\frac{G_{br}(\eta)}{br}\right)
              -f_o\left(\frac{G_r(\eta)}{br}\right)\right]\dd r.
\]
The bracketed expression vanishes for $r\ge\|\eta\|$. For positive radii it is continuous in each variable and has the common majorant $2\|f\|_\infty \unit_{(0,1]}$. Since $K$ is metrizable, dominated convergence gives $P_b f\in C(K)$. A change of scale and oddness give $P_b f\in W$. The operator is linear and $\|P_b\|\le2b/\log b$.

If $f\in W$, extend it by real homogeneity to $E^*$. Then
\[
   P_b f(\eta)=\frac1{\log b}\int_0^\infty
                  [f(G_{br}(\eta))-f(G_r(\eta))]\,\frac{\dd r}{r}
              = f(\eta).
\]
For the last equality, first integrate over $[\epsilon,T]$. After cancellation the upper endpoint contributes $f(\eta)\log b$ when $T\ge\|\eta\|$, and the contribution from the lower endpoint has absolute value at most $\|f\|_\infty (b-1)\epsilon$. Let $\epsilon\downarrow0$. Taking $b=\ee$ gives the upper bound. Replacing the two evaluations in brackets by a single evaluation at the difference of the vectors would presume additivity of $f$, which need not hold for general $f\in W$.

Now suppose that $E$ is infinite-dimensional, let $P:C(K)\to W$ be a projection, and put $M=\|P\|$. Define
\[
                    \mu_\theta=P^*(\delta_\theta|_W)\quad(\theta\in K).
\]
This is a weak-star continuous real-homogeneous family of signed measures with variation at most $M$, satisfying
$\int f\dd\mu_\theta=f(\theta)$ for every $f\in W$.

Fix $0<t<1$ and an integer $d\ge1$. Write $L_j=B_{\ell_1^{j+1}}$, index its coordinates by $0,\ldots,j$, and let $e_j\in L_j$ be the last unit vector. Let $D_j:L_{j+1}\to L_j$ combine the last two coordinates $x,y$ into $x+ty$. There are signed measures $\nu_j\in M(L_j)$ for $0\le j\le d$ satisfying the following conditions, where the pushforward identity is required only for $0\le j<d$
\begin{equation}\label{pr:chain}
 \begin{gathered}
     \|\nu_j\|\le M,\qquad
       (D_j)_\#\nu_{j+1}=t\nu_j,\\
      \int f\dd\nu_j=f(e_j)\qquad(f\in C_h(L_j)).
 \end{gathered}
\end{equation}

To construct these measures, at level $j$ we specify a finite-dimensional subspace $F\subset E$, a point $\theta\in S_{E^*}$, and a weak-star continuous real-homogeneous map $Q=(g_0,\ldots,g_j):K\to L_j$ depending only on $z|_F$ and satisfying
\[
                \sum |g_i(z)|\le\|z|_F\|,\qquad Q(\theta)=e_j .
\]
At the root take evaluation at a unit vector and a norm-one supporting functional at that vector. Choose increasing finite-dimensional subspaces $F_n\supset F$ with dense union. On $F_n$ prescribe the values of $t\theta$. Adjoin one new dimension and perturb the functional continuously in a nonzero direction annihilating $F_n$ until its norm reaches one. Hahn--Banach extension gives $\theta_n\in S_{E^*}$ already attaining norm one on the enlarged finite-dimensional space $F_n'$, with $\theta_n\to t\theta$ in the weak-star topology. Let
\[
 h(z)=\operatorname{sgn}(g_j(z))
       \min\left(\frac{|g_j(z)|}{t},
            \frac{\|z|_{F_n'}\|-\sum |g_i(z)|}{1-t}\right),\qquad
 Q_n=(g_0,\ldots,g_{j-1},g_j-th,h).
\]
Set the value to zero where $g_j=0$. The first entry in the minimum ensures continuity. The sum of the absolute values increases by $(1-t)|h|$ and is still bounded by the new restriction norm. We have $Q_n(\theta_n)=e_{j+1}$ and $D_j Q_n=Q$.

At each node the measure $Q_\#\mu_\theta$ satisfies the norm bound and all the integral identities in~\eqref{pr:chain}, since $f\circ Q\in W$. At the leaves these conditions suffice. Suppose that for each successor we have constructed a sequence starting with its node measure and satisfying all the constraints through level $d$. Take a subsequence of successors along which the measures converge simultaneously in the finitely many compact metrizable weak-star balls of measures. After merging the last two coordinates, the first terms converge to $Q_\#\mu_{t\theta}=t Q_\#\mu_\theta$. The remaining identities persist under weak-star limits. Backward induction gives~\eqref{pr:chain} without having to pass a discontinuous coordinate compression through a weak-star limit.

Put $\nu=t^{-d}\nu_d$ and let $P_j:L_d\to L_j$ be the map obtained by successively merging coordinates, with $P_d=I$. We have
\[
               (P_j)_\#\nu=t^{-j}\nu_j,\qquad\|(P_j)_\#\nu\|\le M t^{-j}.
\]
For $v\in L_d$ define
\[
        l(v)=\sum_{k=0}^d t^k v_k,\qquad
        B_j=\{v:v_0=\cdots=v_{j-1}=0\},\qquad B_0=L_d .
\]
Put $l_j(u)=\sum_{k=0}^jt^ku_k$, so that $l=l_j\circ P_j$. For $v\in B_j$ we have $|l(v)|\le t^j$. On $(0,1]$ define the real signed measure
\[
        S_j=(|l|)_\#\big(1_{B_j}\operatorname{sgn}(l)\,\nu\big).
\]
Set the contribution from $l=0$ equal to zero. Then
\begin{equation}\label{pr:mom}
 \begin{aligned}
        &\operatorname{supp} S_j\subset (0,t^j],\qquad
                 \int z\dd S_j(z)=1,\\
        &\|S_j\|+\sum_{i<j}\|S_i-S_{i+1}\|\le M t^{-j}.
 \end{aligned}
\end{equation}

The first moment equals $\int 1_{B_j}l\dd\nu$. Although the integrand need not be continuous, it is the pointwise limit of
\[
          l(v)\left(1-n\frac{\sum_{i<j}|v_i|}{\|v\|_1}\right)_+
\]
with value zero at the origin. These functions are continuous, real-homogeneous, and uniformly bounded, and at $e_d$ they take the value $t^d$. By~\eqref{pr:chain} and dominated convergence, the moment is one. Fixing only the linear evaluations would not justify this step.

For the second line, partition $L_j$ according to the first nonzero coordinate $i<j$, with a final class consisting of the points whose first $j$ coordinates all vanish. The preimages of these classes under $P_j$ are $B_i\setminus B_{i+1}$ and $B_j$, respectively. Since the linear functional factors through the merging map, we can multiply on each class by $\operatorname{sgn}(l)$ and push forward under $|l|$ to obtain $S_i-S_{i+1}$ and $S_j$, respectively. These operations do not increase variation, and the variations of the restrictions of the merged measure to the classes sum to its total variation. This proves~\eqref{pr:mom}.

Define the positive measures $A_0=|S_0|$ and $A_i=(|S_i|-|S_{i-1}|)^+\ (i\ge1)$. Put $a_i=\|A_i\|$. From
\[
  2a_i=\|S_i\|-\|S_{i-1}\|+\big\|\,|S_i|-|S_{i-1}|\,\big\|
       \le \|S_i\|-\|S_{i-1}\|+\|S_i-S_{i-1}\|
\]
and~\eqref{pr:mom} we obtain
\[
                      a_0+2\sum_{i=1}^j a_i\le Mt^{-j}.
\]
Assigning weights $t^j-t^{j+1}$ to the first $d$ inequalities and weight $t^d$ to the last one, and using $a_0\le M$, we obtain
\begin{equation}\label{pr:mass}
                   2\sum_{i=0}^d t^i a_i\le M(2+d(1-t)).
\end{equation}
We also have $|S_j|\le\sum_{i\le j}A_i$. Let $L(t)=\max_{m\ge1,\ m\in\N}m t^{m-1}$. By~\eqref{pr:mom},
\[
 \begin{aligned}
    d+1
    &\le\sum_{i=0}^d\int z\ \#\{j:i\le j\le d,\ z\le t^j\}\dd A_i(z)\\
    &\le L(t)\sum_{i=0}^d t^i a_i .
 \end{aligned}
\]
since if the set in braces has $m\ge1$ elements, then $z\le t^{i+m-1}$.

Combining this with~\eqref{pr:mass} gives $M\ge2(d+1)/(L(t)(2+d(1-t)))$. First let $d\to\infty$ and then let $t\uparrow1$. Writing $s=-\log t$, we have
\[
       (1-t)L(t)=\frac{1-t}{ts}\max_{m\ge1}(ms)\ee^{-ms}
                         \longrightarrow 1/\ee .
\]
For the upper bound maximize over the continuous variable. For the lower bound take $m$ to be an integer close to $1/s$. Thus $M\ge2\ee$, matching the upper bound.
\end{proof}

\subsection{Varying the target of the extension}

Let $H\ne0$ be a real separable Banach space, let $i:H\hookrightarrow X$ be a linear isometric embedding, equip $K_H=B_{H^*}$ with the weak-star topology, and put $q=i^*$. We allow the target
$F:K_H\to H^*$ to be any weak-star continuous real-homogeneous map. It is bounded because its image is weak-star compact. Write
\[
  z_i(F)=\inf_{qU=F}\|U\|_\infty,\qquad
  p_i(F)=\inf_{\substack{qU=F\\ U\text{ real-homogeneous}}}\|U\|_\infty ,
\]
where $U:K_H\to X^*$ must be weak-star continuous. Put
\[
       D(i)=\sup_{F\ne0,\ z_i(F)<\infty}
                              \frac{p_i(F)}{z_i(F)}.
\]
For $F=J,\ J(\eta)=\eta$ and $z(i)<\infty$, the ratio is $h(i)$. Even if $z(i)=\infty$, the set of admissible directions is nonempty. Indeed, take a nonzero rank-one target and use Hahn--Banach to extend the fixed functional spanning its range. As functions of $F$, the two infima are the Minkowski functionals of the respective feasible sets.

Write $W_H=C_h(K_H)$ and put
\[
             L_F:H\to W_H,\qquad (L_F x)(\eta)=F(\eta)(x).
\]
This operator is bounded and linear even when $F$ is not additive in $\eta$. The number $z_i(F)$ is the infimum of the norms of extensions of $L_F$ along $i$ to $X$ with values in $C(K_H)$. For $p_i(F)$ we also require the extension to take values in $W_H$. To see this, set $Tx(\eta)=U(\eta)(x)$. Conversely, put $U(\eta)=T^*\delta_\eta$. The norms agree exactly.

\begin{corollary}\label{pr:directions}
For every such embedding, $D(i)\le 2\ee$, and this constant is optimal among all pairs of separable spaces. If only linear targets are allowed, then for fixed $H$ the optimal factor over all ambient spaces is $h(H)$.
\end{corollary}
\begin{proof}
If $\dim H=\infty$, composing any ordinary extension $T$ with the projection of Theorem~\ref{pr:all} preserves $L_F$ and gives a homogeneous extension. Thus
\[
              p_i(F)\le 2\ee\, z_i(F),\qquad D(i)\le 2\ee .
\]
If $H$ is finite-dimensional, the same argument gives $D(i)=1$.

If $p(i)<\infty$, we also have $p_i(F)\le p(i)\|F\|_\infty$. Indeed, extend any homogeneous selection for $J$ to the whole dual and then compose with $F$. Together with $z_i(F)\ge\|F\|_\infty$ this gives
\[
        h(i)\le D(i)\le \min\{p(i),2\ee\}.
\]
In particular, if $z(i)=1$, then $D(i)=p(i)=h(i)$. For the canonical embedding, the identity direction already gives the largest ratio.

Take any infinite-dimensional real separable Banach space $E$. Write $K=B_{E^*}$ for its dual unit ball with the weak-star topology. Let
\[
           H=C_h(K),\qquad X=C(K),\qquad i:H\hookrightarrow X .
\]
The spaces $H,X$ are both separable. Write $j:E\to H$ for the canonical embedding by linear evaluations, and define $\rho:K\to K_H$ by
$\rho(v)(h)=h(v)$. Then $\rho$ is weak-star continuous and real-homogeneous, and $j^*\rho(v)=v$. Take
\[
                         F(\eta)=\rho(j^*\eta).
\]
This is a real-homogeneous retraction satisfying $F^2=F$. It fixes every $\rho(v)$ and satisfies $\|F\|_\infty=1$. The ordinary lifting $U(\eta)=\delta_{j^*\eta}$ is continuous and has norm one, so $z_i(F)=1$.

If $\widetilde U$ is a homogeneous lifting of $F$, then
\[
                  (Pg)(v)=\widetilde U(\rho(v))(g),\quad g\in C(K)
\]
defines a bounded linear operator from $C(K)$ to $H$. It fixes every $h\in H$, since
$F(\rho(v))=\rho(v)$. By Theorem~\ref{pr:all}, $\|\widetilde U\|_\infty\ge\|P\|\ge2\ee$. Together with the upper bound this gives
\[
                 \boxed{\quad z_i(F)=1,\quad p_i(F)=D(i)=2\ee.\quad}
\]
Explicitly, let $Tg(\eta)=g(j^*\eta)$ and denote the projection constructed above by $P_{\mathrm e,H}:C(K_H)\to C_h(K_H)$. Then $\widetilde U(\eta)(g)=(P_{\mathrm e,H}Tg)(\eta)$ gives an optimal homogeneous lifting of norm $2\ee$.

The same projection argument applies if $\widetilde U$ is replaced by a homogeneous lifting of the identity direction. Conversely, the adjoint of a projection gives a linear lifting of $J$. Thus $p(i)=2\ee$. Theorem~\ref{thm:univ} gives
\[
  h(i)\le\Lambda<2\ee,\qquad z(i)\ge2\ee/\Lambda>1 .
\]
Thus for a single embedding a general target can yield a strictly larger ratio than the identity direction.

We call the restriction of a linear map on $H^*$ to $K_H$ a linear target. For weak-star continuous linear targets, the sharp general upper bound is $h(H)$. Indeed, the range of $L_F$ lies in the space of canonical linear evaluations $j_H H$. Postcomposing an ordinary extension with any operator $C(K_H)\to C_h(K_H)$ fixing these evaluations and taking the infimum gives $p_i(F)\le h(H)z_i(F)$.

Here it suffices to assume that the linear map $F$ is weak-star continuous on the ball. For each $x\in H$, the functional $l(\eta)=F(\eta)(x)$ is continuous at zero on the ball. Hence for each $\epsilon>0$ its restriction to the annihilator of some finite-dimensional subspace $E\subset H$ has norm at most $\epsilon$. By Hahn--Banach, extend this restriction to $H^*$ with the same norm. The difference between $l$ and this extension belongs to $E^{\perp\perp}=E\subset H^{**}$. Thus $l$ has distance zero in $H^{**}$ from $H$, so it comes from $H$. For fixed $H$, the identity direction and the canonical embedding give the reverse inequality upon taking the supremum over all embeddings. Consequently, any example exceeding $\Lambda$ must rely on nonlinearity of the target.

\end{proof}

%% file: ann-boundary.tex
\section{The error in preserving values at extreme points and its joint range with the index}\label{app:boundary}

Throughout this section, $X$ is a nonzero separable real Banach space, $K=K_X$, $E=\operatorname{ext}K$ is the set of extreme points, $Z=\overline E^{\,w^*}$, and $j=j_X$. If $X^*$ is linearly isometric to a real $L_1$ space, we call $X$ a real $L_1$-predual.
Let $C_h(K)$ be the space of all continuous real-homogeneous functions. Real homogeneity means that $g(t\xi)=t g(\xi)$ for all real $t$ and all $\xi,t\xi\in K$. Compare the two quantities
\begin{equation}\label{bd:1}
\begin{aligned}
 h(X)&=\inf\{\|T\|:T:C(K)\to C_h(K)\text{ bounded linear},\ Tj=j\},\\
 d_\partial(X)&=\sup_{g\in B_{C_h(K)}}\inf_{x\in X}
                        \sup_{\xi\in E}|g(\xi)-\xi(x)|.
 \end{aligned}
\end{equation}
The first line follows by setting $Tf(\xi)=\Phi(\xi)(f)$. The condition $Tj=j$ fixes only the linear evaluation functions. In the second line we prescribe a homogeneous function and seek the best uniform approximation to all its extreme point values by evaluation at a single vector. This measures the difficulty of preserving the prescribed values.

Taking $x=0$ gives $0\le d_\partial\le1$.

We call $v\in Z$ a mixed limit if $v\ne0$ and $v/\|v\|\notin E$. Put
\[
 R(X)=\sup\big(\{0\}\cup\{\|v\|:v\text{ is a mixed limit}\}\big).
\]
This excludes limits obtained simply by shortening an extreme point along its ray.

\begin{theorem}\label{bd:error}
\begin{equation}\label{bd:2}
d_\partial(X)=
 \begin{cases}
  2R(X)/(1+R(X)),& X^*\text{ is linearly isometric to some real }L_1,\\
  1,&\text{otherwise}.
 \end{cases}
\end{equation}
\end{theorem}
By the classical extreme point characterization of real $G$-spaces \cite[p.~175]{LOU}, it follows that $d_\partial(X)=0$ if and only if $X$ is a real $G$-space. Here a $G$-space is an isometric copy of a closed subspace of some real $C(L)$ defined by a family of conditions of the form $u(s)=\lambda u(t)$.

\begin{theorem}\label{bd:range}
Among separable real $L_1$-preduals, fix $0\le d\le1$ and put
\[
 r=\frac{d}{2-d},\qquad H(r)=\frac{1+r}{1-r+2r^2},\qquad
 2r_c^3+r_c=1,\quad 0<r_c<1.
\]
Then, over all such spaces with $d_\partial(X)=d$,
\begin{equation}\label{bd:3}
\{h(X)\}=
 \begin{cases}
 [H(r),\Lambda],&0\le r\le r_c,\\
 (H(r),\Lambda],&r_c<r\le1 .
 \end{cases}
\end{equation}
Every admissible point is realized by a space whose dual is isometric to $\ell_1$. Enlarging the class to all separable real Banach spaces adds just one point at $d=1$, namely $(d,h)=(1,1)$.

Inclusion of the lower endpoint means that some space has that index.
\end{theorem}

\subsection{Boundary measures and the error formula}

\begin{proof}[Proof of Theorem~\ref{bd:error}]
Let $\sigma$ denote the antipodal map. A measure is odd if $\sigma_\#\mu=-\mu$. If a finite real regular odd measure $\mu$ is concentrated on $S_{X^*}$, then
\begin{equation}\label{bd:4}
\sup_{g\in B_{C_h(K)}}\int g\dd\mu=\|\mu\|.
\end{equation}

Fix $0<\epsilon<1$. By the Jordan decomposition and oddness, the positive and negative parts are antipodal images of each other. On the unit sphere we can choose a positive Borel set disjoint from its negative and carrying the entire positive part. Indeed, take a set of full measure for the positive part and zero measure for the negative part, then remove its negative. By inner regularity, choose a compact subset $F$ of this set with $\mu^+(K\setminus F)<\epsilon$. The assertion is immediate for the zero measure. Otherwise we may take $F\ne\varnothing$.

First choose finitely many $x_i\in B_X$ so that $p(v)=\max_i|v(x_i)|>1-\epsilon$ on $F$. Add finitely many evaluations so that $Qv=(v(x_i))_i$ satisfies, for all $v,w\in F,\ 0\le s\le1$, the condition $Q(v+sw)\ne0$. Indeed, since $v+sw\ne0$, some evaluation detects this for each triple. Take a finite subcover of $F\times F\times[0,1]$. Define $p=\|Q\cdot\|_\infty$ using the enlarged family. The normalized image $D=\{Qv/p(v):v\in F\}$ is compact and disjoint from $-D$, since otherwise interchanging the two points if necessary would put the ratio in $[0,1]$.

On the unit sphere of the finite-dimensional space with the supremum norm, take the continuous odd function
\[
 u(z)=\frac{\operatorname{dist}(z,-D)-\operatorname{dist}(z,D)}
            {\operatorname{dist}(z,-D)+\operatorname{dist}(z,D)} .
\]
Define $g(v)=p(v)u(Qv/p(v))$, extending by zero where $p=0$. This function is weak-star continuous and real-homogeneous, satisfies $|g(v)|\le\|v\|$, and on $F$ is at least $1-\epsilon$. By oddness,
$\int g\dd\mu=2\int g\dd\mu^+\ge2(1-\epsilon)\mu^+(F)-2\epsilon$.
Letting $\epsilon\downarrow0$ gives~\eqref{bd:4}. Total variation gives the reverse inequality.

Write $\beta\mu\in X^*$ for the barycenter of a measure, so $(\beta\mu)(x)=\int v(x)\dd\mu(v)$. On the compact metrizable convex set $K$, the extreme point set $E$ is Borel, and the boundary measures are precisely those concentrated on $E$. By the Choquet representation theorem and passage to the odd part, every $v\in K$ has an odd boundary measure of total variation at most one with barycenter $v$. The characterization of real $L_1$-preduals states that this representation is unique for each $v$. Here we use \cite[Fact~1.1 and the preceding discussion]{Spurny}.

Thus for an $L_1$-predual every finite odd boundary measure $\lambda$ satisfies
\begin{equation}\label{bd:5}
\|\lambda\|=\|\beta\lambda\|.
\end{equation}
Indeed, after normalization by total variation, uniqueness implies that an odd boundary measure with zero barycenter must vanish. Normalize $\beta\lambda$ by its norm, take a boundary representation and multiply back by that norm. The resulting measure must equal the original one. This gives one inequality, and the other follows from contractivity of the barycenter map.

For the lower bound, take a mixed limit $v$ and write $a=\|v\|$, $u=v/a$. Choose an odd boundary measure $\lambda$ representing $v$ with norm exactly $a$, by first representing $u$ and then multiplying by $a$. Since $\pm u\notin E$, the measure
$\omega=a(\delta_u-\delta_{-u})/2-\lambda$
is concentrated on the unit sphere, is odd and has norm $2a$. By~\eqref{bd:4},
\[
 2a=\sup_{g\in B_{C_h(K)}}\left|g(v)-\int g\dd\lambda\right|
       \le (1+a)d_\partial(X).
\]
For the last step, apply the same difference to $g-jx$, use $v\in Z$ and take the infimum over $x$. Taking the supremum over all $a$ proves the lower bound.

For the upper bound, the extreme points are norming, so $j_Z X=(jX)|_Z$ is closed in $C(Z)$. By the Hahn--Banach distance formula and the Riesz representation theorem, the distance for a fixed $g$ can be computed using only measures on $Z$ with $\|\nu\|\le1,\ \beta\nu=0$. Taking the odd part preserves the integral and the zero barycenter without increasing the norm. Restrict $\nu$ to the set of mixed limits and its complement, writing $\nu_m,\nu_a$ for the respective restrictions. Both sets are symmetric and Borel since the norm is weak-star lower semicontinuous and normalization is Borel measurable off zero. Put $w=\|\nu_m\|$ and $R=R(X)$.

Weight $\nu_a$ at each nonzero point $v$ by $\|v\|$ and push the resulting measure forward under $v\mapsto v/\|v\|$ to $E$, ignoring zero. The resulting odd boundary measure $\lambda$ has the same barycenter as $\nu_a$ and gives the same integrals on real-homogeneous functions. Thus by~\eqref{bd:5},
\[
 \|\lambda\|=\|\beta\nu_a\|=\|\beta\nu_m\|\le Rw,
 \qquad \|\lambda\|\le1-w .
\]
Also $|g(v)|\le\|v\|$. Hence
\[
 \left|\int g\dd\nu\right|
   \le Rw+\min\{Rw,1-w\}\le\frac{2R}{1+R}.
\]
Check the last step separately on either side of $w=1/(1+R)$. This includes $R=0,1$.

Finally, if $X$ is not an $L_1$-predual, the representations above always exist but uniqueness fails. Normalizing the difference of two distinct representations gives an odd boundary measure of norm one with zero barycenter. By~\eqref{bd:4} and the distance formula, $d_\partial\ge1$.
\end{proof}

\subsection{Alternating limits and hyperplanes in the space of convergent sequences}

We use the dual coordinates of the hyperplanes $X_\alpha$. For their classification as $\ell_1$-preduals, see \cite[Theorem~4.3 and Corollary~4.4]{CMP}. Here we compute the canonical homogeneous selection constants for this family.

\begin{proposition}\label{bd:altern}
Suppose that $X^*$ is linearly isometric to a real $L_1$ space, $f\in Z\setminus E$, and $a=\|f\|>0$. Restrict $f$ to a measurable subset to obtain $g$ and put $b=\|g\|,\ p=1+a,\ l=1-a,\ k=p-2b$. Then
\begin{equation}\label{ba:1}
h(X)\ge\max\{A(a,b),D(a,b)\},\qquad
 A(a,b)=\frac{p(p-b)}{pb+k^2},\qquad
 D(a,b)=\frac{ap+k}{ap+(1-2a)k+ak^2}.
\end{equation}
The second denominator also equals $2ab+k(ak+l)>0$. The first bound comes from a single weak-star limit and the second from arbitrarily many alternating limits.

Let $c$ denote the space of real convergent sequences with the supremum norm. Given $\alpha=(\alpha_1,\ldots,\alpha_m)$ with $0<a=\|\alpha\|_1\le1$, define
\[
 X_\alpha=\{x\in c:\lim_i x_i=\sum_{i=1}^m\alpha_i x_i\},\qquad
 B_\alpha=\{\sum_{i\in S}|\alpha_i|:S\subseteq\{1,\ldots,m\}\}.
\]
Then
\begin{equation}\label{ba:2}
h(X_\alpha)=\max_{b\in B_\alpha}\max\{A(a,b),D(a,b)\}.
\end{equation}
A continuous real-homogeneous selection attains this upper bound. If $\alpha$ has only one nonzero weight, the formula gives $H(a)=(1+a)/(1-a+2a^2)$.
\end{proposition}

Until we have proved~\eqref{ba:1}, we retain the hypotheses of the first part of Proposition~\ref{bd:altern}. Fix a surjective linear isometry identifying $X^*$ with a real $L_1$ space, and fix $f\in Z\setminus E$ with $0<\|f\|\le1$.

Take a canonical homogeneous selection of uniform norm $q$, denoted by $\Phi$. By homogeneity it extends to all of $X^*$, is weak-star continuous on bounded balls and satisfies
\[
       \operatorname{bar}\Phi(v)=v,\qquad
       \|\Phi(v)\|_{\rm TV}\le q\|v\| .
\]
Here $\Phi(v)$ is a real signed measure on $K$ with barycenter in $X^*$.

\begin{lemma}\label{bd:decomp}
Suppose that $\mu_n\to\mu$ weak-star and that the measures have uniformly bounded total variation. Given a finite decomposition $\mu=\sum_i\gamma_i,\ \sum_i\|\gamma_i\|=\|\mu\|$, we can pass to a subsequence and write
\[
    \mu_n=\sum_i\gamma_{i,n}+\eta_n,\qquad
    \|\mu_n\|=\sum_i\|\gamma_{i,n}\|+\|\eta_n\|,
\]
so that $\gamma_{i,n}\to\gamma_i,\ \|\gamma_{i,n}\|\to\|\gamma_i\|,\ \eta_n\to0$, with weak-star convergence of measures. The norm of the new term need not tend to zero.
\end{lemma}

\begin{proof}
The space $K$ is compact and metrizable. Pass to a subsequence along which the positive and negative parts $\mu_n^\pm$ converge to positive measures $\rho^\pm$, respectively. By minimality of the Jordan decomposition, $\rho^\pm\ge\mu^\pm$. Norm additivity in the original decomposition gives $\sum_i\gamma_i^\pm=\mu^\pm$, since otherwise the sum of the masses of the positive and negative parts would be too large. For each sign, the densities $d\gamma_i^\pm/d\rho^\pm$ form a nonnegative vector whose coordinates sum to at most one. Use zero for a vanishing measure. Approximate the vector by continuous vector-valued functions in $L_1(\rho^\pm)$ and project pointwise onto this closed simplex. Euclidean projection is nonexpansive, so the approximation persists. Multiply $\mu_n^\pm$ by these continuous weights and assign the remainder to the new term.

At approximation stage $j$, use a dense sequence in the unit ball of $C(K)$ and take its first $j$ functions together with the constant one. Choose $n_j>n_{j-1}$ so large that all integrals of these functions times the continuous weights differ from their integrals against $\rho^\pm$ by less than $1/j$. Let the density approximation error tend to zero as well. This gives weak-star convergence and convergence of total masses for the positive and negative parts of each piece. At every step these parts come from the original mutually singular positive and negative parts, so the norms add exactly. Subtraction completes the proof.
\end{proof}

The extreme points of the real $L_1$ unit ball are the unit vectors supported on atoms. If the mass of the absolute value splits into two parts of positive mass, a convex decomposition with these masses as weights rules out extremality. Otherwise, every integrable vector on the support is a scalar multiple of the unit vector, since their ratio is almost everywhere constant under the corresponding zero-one probability measure. Equality in the norm inequality then gives extremality. Thus for $e\in E$ we have a decomposition
\[
 u=u^\perp+c_e(u)e,\qquad \|u\|=\|u^\perp\|+|c_e(u)|.
\]
Since $f\in\overline E^{\,w^*}\setminus E$ and $K$ is metrizable, we can recursively avoid the finitely many antipodal pairs already chosen and obtain $e_n\in E$ converging weak-star to $f$ with pairwise disjoint atomic supports. Thus for every fixed $u$, $\sum_n|c_{e_n}(u)|\le\|u\|$. We do not need weak-star continuity of $c_{e_n}$.

Put $Y_j=X^*\oplus_1\R^j$ and define the contraction
\[
 L_j(u,s_1,\ldots,s_j)=(u+s_j f,s_1,\ldots,s_{j-1}).
\]
Fix $v\in X^*$ and a finite sequence $t_1,\ldots,t_N$. At level $j$ the required sum of the vectors is
\[
            y_j=(v-(t_1+\cdots+t_j)f,t_1,\ldots,t_j).
\]
\begin{lemma}\label{bd:alloc}
Start with any finite decomposition of $\Phi(v)$ into measures whose total variations add. Take their barycenters as the components at level zero and their respective total variations as fixed norm bounds. At each step we can add a new component with a nonnegative norm bound and update the old components so that the following hold.

\begin{enumerate}
\item At level $j$ the vectors sum to $y_j$, and each vector satisfies its own norm bound.
\item Under $L_j$ the old vectors return to their respective values at the preceding level and the new vector maps to zero.
\item The sum of all norm bounds through level $j$ is at most $q\|y_j\|$.

\end{enumerate}
\end{lemma}
\begin{proof}
We argue by induction on $N$. The case of zero steps follows from contractivity of the barycenter map. Put
$v_n=v+t_1(e_n-f)$, so $\Phi(v_n)\to\Phi(v)$. By the decomposition lemma, retain the original components and add a new term converging weak-star to zero. For each $n$, start from this decomposition and apply the induction hypothesis to the remaining $t_2,\ldots,t_N$.

In the resulting finite array, split the $X^*$ component of every vector isometrically by
\[
             U_n u=(u-c_{e_n}(u)e_n,\ c_{e_n}(u)).
\]
Place the new scalar before the existing real coordinates. Pass to a common subsequence for the whole array so that all norm bounds and real coordinates converge and all $X^*$ coordinates converge weak-star. All quantities are uniformly bounded since $N$ and the $t_j$ are fixed. Lower semicontinuity preserves the norm bound on each vector.

For every fixed vector $u$, we have $U_nu\to(u,0)$ in norm, while $U_ne_n=(0,1)$. At level $j\ge1$ the sum after splitting is $(U_n(v-\sum_{i=1}^j t_i f)+t_1(0,1),t_2,\ldots,t_j)$, which converges in norm to $y_j$. The splitting is isometric, so the bound on the sum in the third assertion also persists. In subsequent applications of the merging maps, $U_nf\to(f,0)$ preserves the merging formula. At the first level, if the splitting of a barycenter $u_n$ converges to $(w,c)$, then $u_n\to w+cf$ weak-star. By the decomposition lemma, this limit is the old barycenter or zero, and each old norm bound converges to the original total variation. We can therefore restore the original components at level zero. This completes the induction.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{bd:altern}]
Take $v=g,\ d_j=t_j=(-1)^{j-1}$ and in Lemma~\ref{bd:alloc} use just one piece $\Phi(g)$ at the root. Write $w_j$ for the norm bound on each component, with $j=0$ at the root, and denote the entry of component $j$ in tail coordinate $r$ at the final level by $z_{jr}$. By the merging condition, component $j\ge1$ has zero entries for $r<j$. Put $T_j=\|y_j\|=j+b$ for even $j$ and $T_j=j+a-b$ for odd indices. Successive increments alternate between $k,2-k$. Merging all the way to the root gives
\begin{equation}\label{ba:3}
\begin{aligned}
 &\sum_{j=0}^r z_{jr}=d_r,\qquad \sum_{j=0}^i w_j\le qT_i,\\
 &w_0\ge \left\|g-f\sum_{r=1}^N z_{0r}\right\|+\sum_{r=1}^N|z_{0r}|,\\
 &w_j\ge a\left|\sum_{r=j}^N z_{jr}\right|+\sum_{r=j}^N |z_{jr}|
                                                    \quad(j\ge1).
 \end{aligned}
\end{equation}
Since $g$ is a restriction to a measurable set,
$\|g-uf\|=b|1-u|+(a-b)|u|\ge b+(a-2b)u$.
Merging only down to the first level also gives $qb\ge w_0\ge b+kz_{01}$. If $k=0$, then $a=b=1$ and both lower bounds are one. Henceforth assume $k>0$ and put
\[
        x_*=(q-1)b/k,\qquad \lambda=l/p\in[0,1).
\]
Thus $z_{01}\le x_*$. We take zeroth powers to be one.

The coefficients $p(-\lambda)^{r-j}$ lie in $[a-1,a+1]$. Writing them as $a$ plus a number of absolute value at most one, we obtain from~\eqref{ba:3} for every nonroot row
\[
                w_j\ge d_j p\sum_{r=j}^N(-\lambda)^{r-j} z_{jr}.
\]
In the root row, for $r=2$ and beyond, $p(-\lambda)^{r-1}$ lies in $[a-2b-1,a-2b+1]$ since its range is contained in $[-l,l]$. The first coefficient $p$ exceeds the upper endpoint by $2b$. Thus
\[
                 w_0\ge b+p\sum_{r=1}^N(-\lambda)^{r-1} z_{0r}
                                   -2b z_{01}.
\]
Multiply the nonroot rows by $\lambda^{j-1}$ and sum. All coefficients in a given column equal $p(-\lambda)^{r-1}$, which multiplied by the column sum $d_r$ gives $p\lambda^{r-1}$. By the norm bounds on the initial segments and summation by parts, since the weights $1,1,\lambda,\ldots$ are nonincreasing, we have
\[
 b+p\sum_{j=1}^N\lambda^{j-1}-2b x_*
 \le w_0+\sum_{j=1}^N\lambda^{j-1}w_j
 \le qb+q\sum_{j=1}^N\lambda^{j-1}(T_j-T_{j-1}).
\]
Substituting $(q-1)b=kx_*$ and $k+2b=p$ gives
\begin{equation}\label{ba:4}
x_*\ge\sum_{j=1}^N\lambda^{j-1}
                           \left(1-q(T_j-T_{j-1})/p\right).
\end{equation}
Taking $N=1$ gives $q\ge A(a,b)$. Letting $N\to\infty$ yields
\[
 \frac{(q-1)b}{k}\ge
 \frac{1-qk/p+\lambda(1-q(2-k)/p)}{1-\lambda^2}.
\]
Expanding and using $p^2-l^2=4a$ gives $q[2ab+k(ak+l)]\ge2ab+pk=ap+k$, that is, $q\ge D(a,b)$. We may use a different decomposition array for each $N$, since only the scalar inequality passes to the limit. Taking the infimum over admissible $q$ proves~\eqref{ba:1}.

The coordinate functionals on $X_\alpha$ form a basis isometrically equivalent to the unit vector basis for the one-norm. Given finitely many coordinates and prescribed values in $[-1,1]$, set the unspecified root coordinates to zero and fill the remaining tail coordinates with $\sum_{i=1}^m\alpha_i x_i$. Since $\|\alpha\|_1\le1$, the resulting vector belongs to $B_{X_\alpha}$. Taking the corresponding signs for finitely many coefficients shows that the norm of each finite linear combination of coordinate functionals is exactly the one-norm of its coefficients. Restrict any functional to the copy of $c_0$ with zero root coordinates. Subtracting the corresponding summable series of tail coordinate functionals leaves only a linear combination of root coordinates, so the coordinate functionals have dense span. The tail coordinate functionals converge weak-star to $\alpha$. If $\alpha$ is extreme, then $a=1$ and there is only one nonzero weight. The right side of~\eqref{ba:2} is one and the lower bound is immediate. Otherwise the lower bound follows from~\eqref{ba:1}.

Let $q$ be the right side of~\eqref{ba:2}. Again put $p=1+a$ and $l=1-a$. For $j\ge0$, write $K_j=B_{\ell_1^{m+j}}$. The map merging the last coordinate into the preceding level is
\[
 L_j(u,t_1,\ldots,t_j)=(u+\alpha t_j,t_1,\ldots,t_{j-1})\quad(j\ge1).
\]
We now construct homogeneous measure-valued selections compatible across finite levels.

First construct selections for alternating inputs. Fix $S\subseteq\{1,\ldots,m\}$ and put $g=\alpha 1_S,\ b=\|g\|_1$, $k=p-2b$. At step $j$ the input for the selection is
$(g-\alpha 1_{\{j\text{ odd}\}},d_1,\ldots,d_j)$. Put
\[
\begin{gathered}
 \lambda=l/p,\qquad U=1-qk/p,\qquad V=1-q(2-k)/p,\\
 x=\max\{0,U,(U+\lambda V)/(1-\lambda^2)\},\quad
 y=\max\{0,V,(V+\lambda U)/(1-\lambda^2)\}.
\end{gathered}
\]
Direct substitution gives $x=\max\{0,U+\lambda y\},\ y=\max\{0,V+\lambda x\}$. If both are positive, then $x+y=(p-q)/a\le1$. If only one is positive, $U,V\le1$ again give $x+y\le1$. Since $q\ge A,D$ and these bounds are algebraically equivalent to the one-step and infinite-step versions of~\eqref{ba:4}, we have
\begin{equation}\label{ba:5}
b+kx\le qb,\qquad
 p(1-x)+ly\le qk,\qquad p(1-y)+lx\le q(2-k).
\end{equation}
The first inequality is automatic for $k=0$, and the other two follow directly from the equations for $x,y$.

Put $c_j=x$ for odd $j$ and $c_j=y$ for even $j$. Assign the fixed norm bound $w_0=b+kx$ to the root component. Its vector at step zero is $g$. After the first step, its root part becomes $g-x\alpha$ and its first tail coordinate is $x$. These remain unchanged thereafter. Its one-norm is $b+kx$, and merging recovers $g$.

The component introduced at step $j$ has norm bound $w_j=p(1-c_j)+lc_{j+1}$. At this step it contributes $d_j(1-c_j)$ to the current tail coordinate, and at the next step it contributes $d_{j+1}c_{j+1}$ to the next coordinate, with zeros elsewhere in the tail. At every stage its root part is the sum of the tail coefficients entered so far times $-\alpha$. Thus it merges to zero at the level before its introduction and is compatible across all subsequent levels. Its one-norm is first $p(1-c_j)$ and then
\[
       1-c_j+c_{j+1}+a(1-c_j-c_{j+1})=w_j .
\]
The two contributions to each tail position sum to exactly $d_j$, and the root parts also have the required sum. Adding the inequalities in~\eqref{ba:5} term by term shows that the norm bounds sum to at most $qT_j$. For each component vector $z$ with norm bound $w>0$, use the measure $w(\delta_{z/w}-\delta_{-z/w})/2$, omitting components with zero bound. The denominators remain fixed in all subsequent steps, and the two point masses of each new component cancel exactly under merging. Hence the measures at successive levels are exactly compatible under $L_j$. At level $j$, including level zero, denote the resulting measure by $\Psi_{S,j}$. Thus $(L_j)_\#\Psi_{S,j}=\Psi_{S,j-1}$ for every $j\ge1$.

Next decompose an arbitrary input by level sets. For $z=(u,t_1,\ldots,t_n)$, write $s_0=0,\ s_j=\sum_{i\le j}t_i,\ r=u+\alpha s_n$. For a sign $\varepsilon=\pm1$ and a height $v>0$, put
\[
 I_j=1_{\{\varepsilon s_j>v\}},\qquad
 S=\{i:\alpha_i\ne0,\ \varepsilon r_i/\alpha_i>v\}.
\]
Let $i_1<\cdots<i_J$ be all positions at which $I_i\ne I_{i-1}$. Since $I_0=0$, we have $I_{i_k}-I_{i_k-1}=(-1)^{k-1}$. Let $\iota:K_J\to K_n$ be the embedding that retains the root coordinates, places tail coordinate $k$ at position $i_k$ and fills the remaining positions with zeros. Take $\varepsilon\,\iota_\#\Psi_{S,J}$, allowing $J=0$. Its barycenter is
\[
 z_{\varepsilon,v}=\varepsilon(\alpha 1_S-\alpha I_n,
                                    I_1-I_0,\ldots,I_n-I_{n-1}).
\]
Sum over both signs and integrate over $v>0$. For each position with $\alpha_i=0$, also add $u_i(\delta_{e_i}-\delta_{-e_i})/2$. The barycenter is the original $z$, since every real number $z'$ equals $\sum_{\varepsilon=\pm1}\varepsilon\int_0^\infty1_{\{\varepsilon z'>v\}}\dd v$. The one-norms also add exactly. Indeed, apply the identity
\[
 |u'-v'|=\sum_{\varepsilon=\pm1}\int_0^\infty
 |1_{\{\varepsilon u'>s\}}-1_{\{\varepsilon v'>s\}}|\dd s
\]
coordinatewise, using $r_i/\alpha_i,s_n$ and multiplying by $|\alpha_i|$ for the root coordinates, and using $s_j,s_{j-1}$ for the tail coordinates. Thus the resulting measure $\Phi_n(z)$ has total variation at most $q\|z\|_1$.

At any fixed level there are only finitely many binary paths and sets $S$. Each choice corresponds to a fixed measure. As the input varies, the length of the set of heights where the choice changes is bounded by the sum of the absolute changes in the thresholds. Thus $\Phi_n$ is continuous in the total variation norm. Positive scaling multiplies lengths by the same factor, and negation interchanges the two signs, giving real homogeneity. Merging the last term under $L_n$ leaves $r$ and the first $n-1$ partial sums unchanged, so $S$ is unchanged. If $I_n=I_{n-1}$, the deleted coordinate is an inserted zero. Otherwise the final increment of the compressed path is deleted, and we use $(L_J)_\#\Psi_{S,J}=\Psi_{S,J-1}$. The extra root terms for $\alpha_i=0$ are also preserved under merging. Thus
\begin{equation}\label{ba:6}
(L_n)_\#\Phi_n(z)=\Phi_{n-1}(L_n z).
\end{equation}

Now put $K=K_{X_\alpha}$. Let $P_n:K\to K_n$ retain the root and the first $n$ tail positions and add the sum of all remaining tail coefficients times $\alpha$ back to the root. It is the adjoint of the isometric embedding that fills the tail with the prescribed limit, hence a weak-star continuous surjective contraction. We have $L_nP_n=P_{n-1}$. The union of the spaces of vectors with tails filled in this way is dense in $X_\alpha$, so these coordinates separate points. For $\xi\in K$ and $F\in C(K_n)$, set
\[
 \Phi(\xi)(F\circ P_n)=\Phi_n(P_n\xi)(F).
\]
By~\eqref{ba:6} and surjectivity, this is well defined on all cylinder functions and has norm at most $q\|\xi\|$. The cylinder functions form an algebra containing the constants and separating points, so they are uniformly dense by the real Stone--Weierstrass theorem. This gives a measure in $C(K)^*$. Density of the vectors with prescribed tails gives barycenter $\xi$, and uniform boundedness and approximation by cylinder functions extend real homogeneity and continuity from each level to all of $C(K)$. This proves~\eqref{ba:2}.
\end{proof}

For $b=0$ we have $A=1,\ D=(1+a)/(1+a^2)\le H(a)$. For $b=a$ we have $A=H(a)$ and
\[
 1-1/D=\frac{a(1-a^2)}{1+a^2}
       \le\frac{2a(1-a)}{1+a}=1-1/H(a).
\]
For $0<a<1$, all these comparisons are strict except $A(a,a)=H(a)$.

For example, take $\alpha=(2/5,2/5)$. At $b=0,2/5,4/5$, the values of $A$ are $1,63/43,45/37$, respectively, and those of $D$ are $45/41,61/41,205/169$, respectively. The largest one-step lower bound is $63/43$, but the actual value is $61/41$. This strict difference shows that alternating limits can change the optimal norm bound.

\subsection{Optimal bounds for a fixed boundary error}

\begin{proof}[Proof of Theorem~\ref{bd:range}]
Let $X$ be a real $L_1$-predual and write $R=R(X)=d/(2-d)$. For $f\in Z\setminus E$ with $a=\|f\|>0$, follow Proposition~\ref{bd:altern} in denoting the norm of a measurable restriction by $b$ and put $k=1+a-2b$. In~\eqref{ba:1}, taking $b=a$ gives $A=H(a)$, so $h(X)\ge H(R)$. This uses only continuity and a sequence of mixed limits whose norms approach the supremum. If $R=0$, the bound is $h\ge1$.

Suppose now that $R>r_c$. If $R$ is not attained, take a mixed limit with norm $a\in(r_c,R)$. Since the sign of $H'$ is determined by $1-2a-a^2$, we have $H(a)>H(R)$ on this interval. If $R$ is attained, put $a=R$. The mixed limit condition ensures that $f/a$ is not extreme, so in $L_1$ the original vector splits into two measurable parts of positive mass. Take the larger part, so $a/2\le b<a$ and $1-a<k\le1$.

Direct subtraction gives
\[
 \begin{aligned}
 A>H(a)&\iff -(k-1+a)(k-a(1+a))>0,\\
 D>H(a)&\iff F_a(k):=-(1+a) k^2+4ak-2a(1-a)(1+a)>0.
 \end{aligned}
\]
If $k<a(1+a)$, the first line gives strictness. It remains to consider $a(1+a)\le k\le1$. When this interval is nonempty, $a<1$ and
\[
 F_a(1)=2a^3+a-1>0,\qquad
 F_a(a(1+a))=a(1+a)(1-a)(a^2+3a-2)>0 .
\]
The last factor is positive since $r_c>0.58$ and $0.58^2+3(0.58)-2>0$. By concavity, the quadratic is strictly positive on the whole interval. Thus for $R>r_c$ the lower endpoint cannot be attained.

For $0<r\le1,\ 0<\epsilon<r$, take
\[
       X_{r,\epsilon}=\{x\in c:\lim_j x_j=(r-\epsilon)x_1+\epsilon x_2\}.
\]
By Proposition~\ref{bd:altern}, its dual is isometric to $\ell_1$, and the tail of the sequence of coordinate functionals converges to $v=(r-\epsilon,\epsilon,0,\ldots)$. The closure of the extreme points adds only $\pm v$, so $R=r$. The same proposition gives $h(X_{r,\epsilon})$ as the maximum of the right side of~\eqref{ba:1} over $b\in\{0,\epsilon,r-\epsilon,r\}$.

Take $\epsilon=r/2$. The maximum over $b=0,r$ is $H(r)$. At the midpoint $k=1$ we have $D\ge A$, by
$2(1+r+r^2)\le(1+r)(2+r)$. Hence
\[
      h(X_{r,r/2})=\max\left\{H(r),\frac{1+r+r^2}{1+r^2}\right\}.
\]
The second term minus the first has the sign of $r(2r^3+r-1)$. Thus for $0<r\le r_c$ the lower bound is attained. For $r=0$ take $c_0$. For $r>r_c$, let $\epsilon\downarrow0$. The maximum of the four terms tends to $H(r)$ while $d_\partial=2r/(1+r)$ remains fixed.

Denote the example in Corollary~\ref{cor:range} realizing $h=s$ by $G_s$. Each $G_s$ satisfies $R(G_s)=0$ and has dual isometric to $\ell_1$. Indeed, the dual of each finite-height tree space has already been identified by coordinates with $\ell_1$, and the extreme points are the signed unit coordinates. By the compact tree representation in the proof of Proposition~\ref{prop:power-tree}, for any convergent subsequence of coordinate evaluations at a fixed depth $j$, the limit must be the evaluation at an ancestor of depth $k\le j$ multiplied by $t^{j-k}$. For a $c_0$-sum, the dual is the $\ell_1$-sum of the duals of the summands, and each extreme point lies in a single summand. Extreme points from distinct summands converge weak-star to zero. Thus both properties persist under the two successive $c_0$-sums used here.

For a finite direct sum with the supremum norm, $h$ is the maximum of the individual indices by Proposition~\ref{prop:sum}. If the summands are $L_1$-preduals, each extreme point lies in a single summand, and the closure of the extreme points is the union of the corresponding closures in the summands. Thus $R$ also takes the maximum. For any $s>H(r)$, first choose one of the spaces $X_{r,\epsilon}$ above such that $h(X_{r,\epsilon})<s$, then take $X_{r,\epsilon}\oplus_\infty G_s$. For $r=0$ use $G_s$ directly. No direct sum is needed for lower endpoints already known to be attained. This proves~\eqref{bd:3}.

For arbitrary separable real spaces, Theorem~\ref{bd:error} shows that $d_\partial<1$ already forces $X$ to be an $L_1$-predual. For $d_\partial=1$, the only remaining value $h=1$ is realized by the real Euclidean plane. Its dual ball is not a polytope, so the dual is not a finite-dimensional $L_1$ space. Every finite-dimensional space has $h=1$, since for $\xi\ne0$ we may take $\|\xi\|(\delta_{\xi/\|\xi\|}-\delta_{-\xi/\|\xi\|})/2$ and at zero take zero.
\end{proof}

%% file: ann-g.tex
\section{Extreme points and a finite tree formula for real \texorpdfstring{$G$}{G}-spaces}\label{app:g}

For a real $G$-space, Proposition~\ref{g:extension} turns the problem of finding a homogeneous selection into one of finding a linear left inverse. We first identify the functionals at which all homogeneous functions can be evaluated pointwise. We then use a finite-dimensional program to record the simultaneous changes of norm among such functionals. Scalars are real throughout this section.

\subsection{Rays through extreme points and index one}

For a nonzero space $X$, put
\[
 E_X=\operatorname{ext}K_X,\quad Z_X=\overline{E_X}^{\,w^*},\quad
 D_X=\{t\theta:\theta\in E_X,\ 0\le t\le1\},\quad
 \mathcal D_X=\bigcup_{n\ge1}nD_X .
\]
Since $E_X=-E_X$, the set $\mathcal D_X$ is the union of the lines through extreme points. A continuous real homogeneous function on $D_X$ extends by homogeneity to $\mathcal D_X$ and is continuous on each bounded ball there.

\begin{lemma}\label{ray:rep}
Let $X$ be a nonzero real $G$-space and let $P:\mathcal H(X)\to X$ be a contractive left inverse of $j_X^h$. Then
\begin{equation}\label{ray:test}
 D_X=\{\xi\in K_X:\ \xi(Pf)=f(\xi)\quad(f\in\mathcal H(X))\}.
\end{equation}
Consequently $D_X$ is weak-star compact and $Z_X\subset D_X$. Evaluation maps $X$ isometrically onto the continuous real homogeneous functions on $D_X$.
\end{lemma}
\begin{proof}
Write $J=j_X^h$. For $\theta\in E_X$, the functional $P^*\theta$ extends $\theta$ from $JX$ without increasing its norm. The extreme point argument for~\eqref{g:point} in Theorem~\ref{g:inverse} gives $\theta(Pf)=f(\theta)$. Homogeneity gives one inclusion.

Conversely, normalizing a nonzero point on the right preserves all the equalities. Take such a unit functional $\theta$ and suppose $\theta=a\alpha+b\beta$, where $\alpha,\beta\in K_X$, $a,b>0$ and $a+b=1$. For $y\in B_X\cap\ker\theta$ and $u\in B_X$ put
\[
 f(\xi)=\operatorname{sgn}(\xi(u))\big(|\xi(u)|-|\xi(y)|\big)_+ .
\]
This continuous real homogeneous function satisfies $f(\theta)=\theta(u)$ and $\|f\pm Jy\|\le1$. Thus
\[
 \alpha(Pf)+|\alpha(y)|\le1,\qquad
 \beta(Pf)+|\beta(y)|\le1,\qquad
 a|\alpha(y)|+b|\beta(y)|\le1-\theta(u).
\]
Letting $\theta(u)\to1$ shows that both $\alpha$ and $\beta$ vanish on $\ker\theta$. They are scalar multiples of $\theta$. The coefficients have modulus at most one and weighted mean one, so both equal one. This proves $\theta\in E_X$. Both sets contain zero.

The right side of~\eqref{ray:test} is weak-star closed. Extreme points are norming, so evaluation is isometric. Restrict a continuous real homogeneous function on $D_X$ to $Z_X$. The last step in the proof of Theorem~\ref{g:inverse} identifies this restriction with evaluation at some $x\in X$. Homogeneity gives the same identity throughout $D_X$.
\end{proof}

In particular, for any continuous real homogeneous function $\psi:\R^k\to\R$ and $x_1,\ldots,x_k\in X$, there is a unique $x\in X$ with
\begin{equation}\label{ray:calc}
          \xi(x)=\psi(\xi(x_1),\ldots,\xi(x_k))\qquad(\xi\in\mathcal D_X).
\end{equation}
Negative proportionality coefficients require $\psi$ to be odd.

\begin{theorem}\label{ray:one}
For a nonzero real $G$-space $X$ the following conditions are equivalent.
\begin{enumerate}
\item $h(X)=1$.
\item $E_X\cup\{0\}$ is weak-star closed.
\item The norm is weak-star continuous on $D_X\setminus\{0\}$.
\end{enumerate}
Under any of these conditions $j_X$ has a norm-one linear left inverse. If $\xi\in Z_X$ and $0<t=\|\xi\|<1$, then
\begin{equation}\label{ray:lower}
                       h(X)\ge\frac{1+t}{1-t+2t^2}.
\end{equation}
The bound is sharp for every $t$.
\end{theorem}
\begin{proof}
We first prove~\eqref{ray:lower}. Put $R=(1-t)/(1+t)$ and $c=1+R$, so $ct+R=1$. Fix $x\in B_X$ and let $F$ be $j_X(cx)$ clipped to $[-1+R,1-R]$. Given $y\in B_X$, define $z\in X$ by~\eqref{ray:calc} as follows. For $\eta\in D_X$, clip $c\eta(x)+R\eta(y)$ to $[-w,w]$, where $w=\max\{|\eta(x)|,|\eta(y)|\}$. This operation on the two arguments is continuous and real homogeneous. Its value has modulus at most one and differs from $c\eta(x)$ by at most $R$. Indeed, the value before clipping lies in $[c\eta(x)-R,c\eta(x)+R]$, which intersects $[-w,w]$ at $\eta(x)$. Since $D_X$ is norming, $\|z\|\le1$ and $\|z-cx\|\le R$. The one-step estimate in Lemma~\ref{lem:clip} now gives $\|j_Xz-F\|\le R$.

Let $\Phi$ be a homogeneous selection with bound $M$. Fix $\eta\in E_X$ and let $\eta(y)\to1$. From $\eta(z)=\Phi(\eta)(j_Xz)$ we get
\[
           \min\{c\eta(x)+R,1\}\le MR+|\Phi(\eta)(F)|.
\]
The function $F$ is independent of $y$ and $\eta$. Both sides are continuous, so the inequality holds at $\xi\in Z_X$. Use $\|\Phi(\xi)\|\le tM$ and let $\xi(x)\to t$. This gives $1\le M(R+t(1-R))$, proving~\eqref{ray:lower}. The space $E_t$ of Example~\ref{g:ambient} attains equality.

By Lemma~\ref{ray:rep} every unit functional in $Z_X$ is extreme. The right side of~\eqref{ray:lower} is strictly greater than one, so (i) implies (ii). Under (ii), let $t_i\theta_i\wk\xi\ne0$, where $0\le t_i\le1$ and $\theta_i\in E_X$. Every cluster point $(s,\theta)$ in the compact set $[0,1]\times(E_X\cup\{0\})$ satisfies $s\theta=\xi$. Hence $\theta\ne0$ and $s=\|\xi\|$, giving $t_i\to\|\xi\|$. This proves (iii). Conversely, (iii) implies that each nonzero point in $Z_X$ has norm one, which gives (ii).

Finally, under (ii) every continuous odd function on $Z_X$ respects all proportionality relations there. Restrict the odd part of $F\in C(K_X)$ to $Z_X$. The boundary representation in Theorem~\ref{g:inverse} gives a unique $x\in X$ satisfying
\[
                 \theta(x)=\tfrac12\big(F(\theta)-F(-\theta)\big)
                                      \qquad(\theta\in Z_X).
\]
Since the extreme points are norming, $F\mapsto x$ is a contractive linear left inverse of $j_X$. Equation~\eqref{g:proj} gives (i).
\end{proof}

\subsection{Common constraints on a finite tree}

Let $X,Y$ be nonzero real $G$-spaces, $T:X\to Y$ a bounded linear operator, and $r(\eta)=\|T^*\eta\|$. We impose the condition
\begin{equation}\label{ray:direction}
                     T^*\mathcal D_Y\subset\mathcal D_X .
\end{equation}
In a finite rooted tree $\mathcal T$, write $o$ for the root, $p(v)$ for the parent of a nonroot vertex, and $k(v)$ for depth, starting at zero. Write $u\preceq v$ if $u$ lies on the path to $v$, allowing $u=v$. Each vertex has positive labels $x_v,b_v$, with $x_{p(v)}<x_v$ along every edge. Working up from the leaves, define
\begin{equation}\label{ray:real}
 A_v=\{\eta\in\mathcal D_Y:\|\eta\|\le b_v,\ r(\eta)>x_v\}
        \cap\bigcap_{p(w)=v}\overline{A_w}^{\,w^*}.
\end{equation}
Omit the final intersection at a leaf. Call the tree realizable if $A_o\ne\varnothing$. The closures are in $Y^*$. Since the tree is finite, they can be computed in a single bounded ball.

Put $F_v=\ell_1^{k(v)+1}$, with coordinates starting at zero. At a nonroot vertex let the contraction $L_v:F_v\to F_{p(v)}$ retain the first $k(v)-1$ coordinates and combine the last two entries $s,t$ into $s+(x_{p(v)}/x_v)t$. Introduce a variable $c_v\ge0$ at each vertex and a vector $z_{v,u}\in F_v$ for each $u\preceq v$. Let $q(\mathcal T)$ be the minimum of $Q$ in the following linear program.
\begin{equation}\label{ray:lp}
 \begin{aligned}
 &\sum_{u\preceq v}c_u\le Q b_v,\qquad
   \|z_{v,u}\|_1\le c_u,\qquad
   \sum_{u\preceq v}z_{v,u}=x_v e_{k(v)},\\
 &L_v z_{v,u}=z_{p(v),u}\quad(u\prec v),\qquad
   L_v z_{v,v}=0\quad(v\ne o).
 \end{aligned}
\end{equation}
Each norm constraint amounts to finitely many linear inequalities. At the root take $z_{o,o}=x_o e_0$. At each subsequent vertex append a zero to every old vector and take $x_v e_{k(v)}-x_{p(v)}e_{k(v)-1}$ as the new vector. With $c_v=\|z_{v,v}\|_1$ this gives a feasible solution for sufficiently large $Q$. Restricting $Q$ to a feasible upper bound makes all variables bounded, so the minimum exists. All children share their parent's vectors and all the previous $c_u$. Optimizing each path separately would lose this constraint. Put
\[
           B_D(T)=\sup\{q(\mathcal T):\mathcal T\text{  is realizable}\},
                   \qquad\sup\varnothing=0 .
\]

\begin{theorem}\label{ray:tree}
Under~\eqref{ray:direction},
\[
       \|T\|\le B_D(T)\le\min\{\gamma_C(T),\,\Lambda\|T\|\}.
\]
If $\overline{T X}$ is separable, then $\gamma_C(T)=B_D(T)$. In particular, every nonzero separable real $G$-space satisfies
\begin{equation}\label{ray:space}
                         h(X)=B_D(\id_X).
\end{equation}
\end{theorem}

\begin{proof}[Necessary conditions on finite trees]
The value of a one-vertex tree is $x_o/b_o$. Taking the supremum using the norming set $E_Y$ gives the lower bound $\|T\|$.

We first prove $B_D(T)\le\Lambda\|T\|$. Realizability gives $x_v\le\|T\|b_v$. Fix $a>1$. With the same $s\in[0,1)$ at all vertices, round each $x_v$ up to the nearest member $d_v$ of $a^{\mathbb Z+s}$. At the root set $c_o=d_o$ and $z_{o,o}=x_o e_0$. If $d_v>d_{p(v)}$, append a zero to the old vectors and put
\[
 c_v=d_v+d_{p(v)},\qquad z_{v,v}=x_v e_{k(v)}-x_{p(v)}e_{k(v)-1}.
\]
If $d_v=d_{p(v)}$, put $c_v=0$ and $z_{v,v}=0$. Append a zero to the old vectors and move the unique positive final term $x_{p(v)} e_{k(v)-1}$ to $x_v e_{k(v)}$. This term belongs to the last ancestor $w$ given a positive allocation. Its allowance is still $d_w=d_v$ and its negative term, if any, is unchanged. Induction gives all the norm and merging constraints.

The sum of the allocations along the path is at most $d_v(1+2\sum_{j\ge1}a^{-j})$. For uniform $s$, the random variable $\log_a(d_v/x_v)$ is uniform on $[0,1)$, so $\mathbb E d_v=x_v(a-1)/\log a$. Average the $c$ and $z$ variables over $s$. Linearity and convexity preserve the equations and norm bounds. The expected cumulative allocation through $v$ is at most $x_v(a+1)/\log a$. With $\bar c_u=\mathbb E c_u$, take $Q=\max_v b_v^{-1}\sum_{u\preceq v}\bar c_u$ and set $a=\Lambda$.

Next we prove $B_D(T)\le\gamma_C(T)$. By~\eqref{cp:factor}, fix $P:C(K_X)\to Y$ with $Pj_X=T$ and let $Q=\|P\|$. If no such operator exists, the inequality is automatic. For each realizable tree we first construct signed measures $\nu_v$ on $B_{F_v}$ satisfying
\begin{equation}\label{ray:coherent}
 \|\nu_v\|\le Qb_v,\qquad
 \operatorname{bar}\nu_v=x_v e_{k(v)},\qquad
 (L_v)_\#\nu_v=\nu_{p(v)}\quad(v\ne o).
\end{equation}
Here $\operatorname{bar}$ denotes integration of the coordinate vector.

Fix a positive integer $N$. Choose $\eta_v\in A_v$ and tuples $g_0,\ldots,g_k\in X$ level by level, where $k=k(v)$ and the tuple depends on the vertex. We require $\|\sum_i a_i g_i\|\le1$ whenever $|a_i|\le1$. Then the map
\[
  U_v:K_X\longrightarrow B_{F_v},\qquad
              U_v(\xi)=(\xi(g_i))_{i=0}^k
\]
is continuous. Put $\nu_{v,N}=(U_v)_\#P^*\eta_v$. Its variation is at most $Q b_v$ and its barycenter is $((T^*\eta_v)(g_i))_{i=0}^k$. At the root choose any $\eta_o\in A_o$. Since $r(\eta_o)>x_o$, there is $g_0\in B_X$ with the required value $x_o$.

Suppose the vertex $v$ and its tuple are fixed, and let $w$ be a child. Require each old value at $T^*\eta_w$ to differ from its value at $T^*\eta_v$ by less than $1/N$. Also require $(U_v)_\#P^*\eta_w$ to be within weak-star distance $1/N$ of $\nu_{v,N}$. Use a fixed compatible metric on the measure ball of radius $1+Q\max_u b_u$. Such a metric exists since $B_{F_v}$ is compact metrizable. Both requirements concern weak-star continuous maps, so~\eqref{ray:real} supplies $\eta_w\in A_w$.

Set $t=x_v/x_w$ and choose $g\in B_X$ with $|(T^*\eta_w)(g)|>x_w$. In the pointwise sense of~\eqref{ray:calc} put
\[
 B=\max\left\{\sum_{i=0}^k|g_i|,|g|\right\},\qquad
 h=\operatorname{sgn}(g_k)
       \min\left\{\frac{|g_k|}{t},\frac{B-\sum_i|g_i|}{1-t}\right\}.
\]
The intermediate expression $B$ serves only to define the scalar function. The entire operation defining $h$ is continuous and real homogeneous, so it gives an element of $X$. Replace the last entry $g_k$ by $g_k-th,h$. On $D_X$ the sum of absolute values of the new entries is $\sum_i|g_i|+(1-t)|h|\le B\le1$, which gives the required norm condition. Moreover $L_wU_w=U_v$, so the pushforward of the new measure meets the distance requirement. The same parent tuple works for every child.

Let $N\to\infty$. Inductively the parent barycenter tends to $x_v e_k$. At the child the old entries tend to the same vector. By~\eqref{ray:direction} the scalar formula applies at $T^*\eta_w$. The sign of the last entry is eventually positive. The first term in the minimum tends to $x_v/t=x_w$, while the second has lower limit at least $(x_w-x_v)/(1-t)=x_w$. The new barycenter therefore tends to $x_w e_{k+1}$. A common convergent subsequence in the finite product of measure balls gives~\eqref{ray:coherent}.

Finally, split each measure into portions indexed by its ancestors. Start with one portion at the root. Suppose the positive and negative parts of the portions at the parent sum separately to the corresponding parts of its measure. At a child $v$ we have
\[
                    \nu_{p(v)}^\pm\le (L_v)_\#\nu_v^\pm .
\]
For each portion take the Radon--Nikodym derivatives of its two parts with respect to the corresponding measures on the right. Pull the derivatives back along $L_v$ and multiply by $\nu_v^\pm$. For each sign the densities sum to at most one. Every portion pushes forward to its previous value, preserving its positive and negative masses. The remainder forms the new portion with zero signed pushforward. All the positive and negative parts are still dominated by $\nu_v^\pm$, respectively, so variations add. Take $c_v$ to be the variation of the new portion, and $z_{v,u}$ the barycenter of the portion assigned to $u$ at $v$. This gives~\eqref{ray:lp}. Taking the infimum over $P$ proves necessity.
\end{proof}

\begin{proof}[Construction of a global extension from finite trees]
The result is immediate for $T=0$. Multiplying $T$ by a positive scalar scales the output labels $x_v$, the vectors $z_{v,u}$ and the allocations $c_v$ by the same scalar. The reverse scaling also works. We may thus take $\|T\|=1$. Assume $\overline{TX}$ is separable and write $P_0=B_D(T)$.

\emph{Continuous truncations.}
Let $L=T^*K_Y$. Choose $x_i\in B_X$ with $(Tx_i)$ dense in $T B_X$. The coordinates $z\mapsto(z(x_i))_i$ separate the points of $T^*Y^*$, so every weak-star compact set $nL$ is metrizable and $r(\eta)=\sup_i|\eta(Tx_i)|$. We construct an odd map $F$ on $\bigcup_n nL$ whose restriction to $nL$ is a continuous retraction onto $C_n=nL\cap K_X$.

Start with the identity on $L$. At stage $n$ use the previous map on $(n-1)L$ and the identity on $C_n$. They agree on the intersection. Give $nL$ a compatible metric, write $A$ for the union of these two closed sets and $f$ for the resulting map on $A$. Take a dense sequence $(z_i)_{i\ge1}$ in $A$. For $z\notin A$ average the values $f(z_i)$ with weights
$2^{-i}(2\operatorname{dist}(z,A)-\operatorname{dist}(z,z_i))_+$
divided by their sum. The denominator is positive, the numerator converges uniformly in each scalar evaluation, and closed convexity keeps the value in $C_n$. As $z$ approaches a point of $A$, the points $z_i$ of positive weight approach that point uniformly. This gives continuity across $A$. Taking the odd part completes the induction. For $s>0$ put
\[
           J_s(\eta)=s F(T^*\eta/s).
\]
This is jointly weak-star continuous on bounded balls and compact intervals of positive scales, since a single $nL$ suffices there. Its norm is at most $s$, and it equals $T^*\eta$ when $r(\eta)\le s$. The positive real subscript distinguishes these maps from the evaluation embeddings of Appendix~\ref{app:compact}.

\emph{Finite classification.}
Fix $q>1$ and a positive integer $m$. Let $R=q^m$ and $A=R D_Y$. For each point of $A$ with $r(\eta)>1$ choose the unique $1\le i,j\le m$ with
\[
             q^{i-1}<r(\eta)\le q^i,\qquad
             q^{j-1}<\|\eta\|\le q^j.
\]
Starting at $i=m$ and proceeding downwards, assign the type $\tau=(i,j,\mathcal C)$. If $X_\sigma$ denotes the set of points of a previously defined type $\sigma$, let $\mathcal C$ consist of all types with first index greater than $i$ and $\eta\in\overline{X_\sigma}^{\,w^*}$. At the top level use the empty set. Each level has finitely many types. Retain only nonempty ones.

Start a finite tree at each type by taking all the types in $\mathcal C$ as children and repeating the construction. Use distinct vertices for occurrences of the same type along different paths. At a vertex $v$ of type $(i,j,\mathcal C)$ put $x_v=q^{i-1}$ and $b_v=q^j$. Reverse induction gives $X_\tau\subset A_v$, so each tree is realizable. Choose a solution of~\eqref{ray:lp} with $Q=P_0$ for each tree. From now on multiply the $z_{v,u},c_u$ by $q$ and write $s_v=q x_v=q^i$. The merging maps stay unchanged, the vector sum becomes $s_v e_{k(v)}$, and the cumulative allocation is at most $qP_0 b_v$.

\emph{Compatibility of the measures.}
On $\Omega=\mathcal D_Y$, along the path $v_0=o,\ldots,v_k=v$, use the contraction
\[
      B_v(\eta):F_v\longrightarrow X^*,\qquad
            B_v(\eta)e_l=J_{s_{v_l}}(\eta)/s_{v_l}.
\]
Suppress $\eta$ and denote by $[z]=(\delta_z-\delta_{-z})/2$ the odd part of a point mass on $K_X$. Set
\begin{equation}\label{ray:local}
 \mu_v=(c_o+1)\left[\frac{B_v z_{v,o}-J_1}{c_o+1}\right]
       +\sum_{o\prec u\preceq v}c_u\left[\frac{B_v z_{v,u}}{c_u}\right],
\end{equation}
omitting terms of zero coefficient. All bracketed points belong to $K_X$. With $\operatorname{bar}\mu=j_X^*\mu$ we have
\[
       \operatorname{bar}\mu_v=J_{s_v}-J_1,\qquad
                    \|\mu_v\|\le qP_0 b_v+1 .
\]
If $w$ is a child of $v$ and $r\le s_v$, then $B_w=B_vL_w$. All old terms agree and the new term vanishes, giving $\mu_w=\mu_v$. Add a common root $*$ with $s_*=1$ and $\mu_*=0$, taking the original roots as children. For $r\le1$ all original roots also give zero, so compatibility holds at this step as well.

\emph{Gluing at all scales.}
At each vertex, including $*$, also form
\[
  \mu_v^\infty=\mu_v+2R\left[\frac{J_R-J_{s_v}}{2R}\right].
\]
It has barycenter $J_R-J_1$ and agrees with $\mu_v$ where $r\le s_v$. All formulas are weak-star continuous on bounded balls and have variation at most $C_R=qP_0R+1+2R$.

Use the relative weak-star topology on $\Omega$. Set $V_*=\Omega$. For a vertex $v$ of type $(i,j,\mathcal C)$, start with the open set $\{r>x_v,\ \|\eta\|>b_v/q\}$ and remove the closures of all type sets whose first index exceeds $i$ and whose type is absent from $\mathcal C$. The resulting open set $V_v$ contains $X_\tau$. For every vertex,
\[
 A\cap V_v\cap\{r>s_v\}
                    \subset\bigcup_{p(w)=v}V_w .
\]
Indeed, a point on the left has a larger first index and its type must belong to $\mathcal C$. For $*$ every type is already a child.

A cozero set is the strict positivity set of a bounded continuous nonnegative function. Given a cozero set $U\subset V_v$, we construct, by induction from the leaves, a family of measures continuous on the intersection of $U$ with each bounded ball. Its barycenter is $J_R-J_1$ and at each point it belongs to the convex hull of the two formulas at $v$ and its descendants. Put $O=U\cap\{r>s_v\}$. On $U\setminus O$ take $\mu_v$. Cover $O$ by $O\setminus A$ and the sets $O\cap V_w$ for the children $w$. Use $\mu_v^\infty$ on the first open set and the inductive construction on cozero subsets of the others. At a leaf only the first set is needed.

Indeed, $\{r>s_v\}$ is a cozero set since $r$ is a countable supremum of continuous functions. Take the positive excess of each function over $s_v$, truncate it at one and sum with weights $2^{-i}$. Since $\Omega=\bigcup_n n D_Y$, each cozero set is a countable union of compact sets. The relative weak-star topology is completely regular, so the cover can be refined pointwise by cozero neighborhoods. Extract a countable subcover $\{\phi_l>0\}$ of $O$, with $\phi_l:\Omega\to[0,1]$ continuous. Average the local solutions with weights
\[
                       \frac{2^{-l}\phi_l}{\sum_{k\ge1}2^{-k}\phi_k}
\]
Extend each product in the numerator by zero outside its neighborhood. The common variation bound ensures continuity on every bounded ball. Against any fixed continuous test function the numerator series converges uniformly, and the denominator is positive on $O$. The convex hull of the finitely many candidate values is compact, so the countable average still belongs to it. At a point with $r\le s_v$ both formulas at all descendants agree with $\mu_v$. There are only finitely many formulas, hence every pointwise convex combination tends to that common value on approach to the point. This proves continuity across the boundary.

Take $v=*$ and $U=\Omega$. The resulting family $\mu$ vanishes for $r\le1$ and satisfies on $A$ the bound
\[
                        \|\mu(\eta)\|\le q^2P_0\|\eta\|+1 .
\]
Indeed, on $A$ each nonzero terminal term used by the construction is a $\mu_v$ on $V_v$, where $b_v<q\|\eta\|$. On all of $\Omega$ we have $\|\mu(\eta)\|\le C_R$.

\emph{Restoring homogeneity.}
For $\eta\in\Omega$ put
\[
              \nu_\eta=\frac1{\log R}\int_0^\infty\mu(\eta/t)\,\dd t .
\]
Define the integral against each continuous test function. Write $d=\|\eta\|$. The integrand vanishes for $t\ge d$. Using $C_R$ for $0<t<d/R$ and $q^2P_0d/t+1$ for $d/R\le t\le d$ gives
\begin{equation}\label{ray:cost}
    \|\nu_\eta\|\le d\left(q^2P_0+\frac{qP_0+3}{\log R}\right).
\end{equation}
On $n D_Y$ the integral stops at $n$. Omitting $t<\epsilon$ costs at most $\epsilon C_R/\log R$ on the unit ball of test functions. Each remaining scalar integrand is jointly continuous on the compact set $nD_Y\times[\epsilon,n]$, hence the integral is continuous. This argument also applies when $D_Y$ is nonmetrizable.

By definition $J_s(\eta/t)=J_{st}(\eta)/t$. For $0<\epsilon<n/R$ and $\eta\in nD_Y$, evaluation at each $x\in X$ and a change of variables give
\[
  \int_\epsilon^n (J_{Rt}(\eta)-J_t(\eta))\frac{\dd t}{t}
       =(\log R)T^*\eta-\int_\epsilon^{R\epsilon}J_t(\eta)\frac{\dd t}{t}.
\]
The last term has norm at most $(R-1)\epsilon$, so $\operatorname{bar}\nu_\eta=T^*\eta$. A change of variables gives positive homogeneity. Replacing $\nu_\eta$ by $(\nu_\eta-\nu_{-\eta})/2$ gives real homogeneity while preserving the barycenter and the bound~\eqref{ray:cost}.

By Lemma~\ref{ray:rep}, each $f\in C(K_X)$ determines a unique $Pf\in Y$ satisfying $\eta(Pf)=\nu_\eta(f)$ for $\eta\in D_Y$. Since $D_Y$ is norming, $P$ is bounded and linear. The barycenter identity gives $Pj_X=T$. Apply~\eqref{cp:factor}, let $m\to\infty$ for fixed $q$ and then let $q\downarrow1$. This gives $\gamma_C(T)\le P_0$. Taking $T=\id_X$ and using~\eqref{g:proj} gives~\eqref{ray:space}.
\end{proof}

\subsection{Free AM-spaces and iterated lifts}

For a bounded operator $S:E\to Y$, replace $\mathcal D_Y$ in~\eqref{ray:real} by $Y^*$ and put $r(\eta)=\|S^*\eta\|$. Keep the other constraints and denote the resulting supremum by $B(S)$.

\begin{corollary}\label{ray:free}
If $\overline{SE}$ is separable, then $\Gamma(S)=B(S)$. In general,
$\|S\|\le B(S)\le\min\{\Gamma(S),\Lambda\|S\|\}$.
\end{corollary}
\begin{proof}
The zero case is immediate. Otherwise $\mathcal F(Y)$ is a real $G$-space defined by nonnegative proportionality relations. Put $e_\eta(f)=f(\eta)$ for $\eta\in Y^*$. Then $\|e_\eta\|=\|\eta\|$, with the lower bound obtained by testing on $J_Y Y$. The assignment $(Pg)(\eta)=g(e_\eta)$ for $\eta\in K_Y$ defines a contractive left inverse on $\mathcal H(\mathcal F(Y))$. By~\eqref{ray:test}, $e_\eta$ belongs to $D_{\mathcal F(Y)}$ whenever $\|\eta\|\le1$.

Conversely, for $\theta\in E_{\mathcal F(Y)}$ a norm-preserving extension to $C(K_Y)$ gives a measure of variation one. Push the positive part forward by $\eta\mapsto e_\eta$ and the negative part by $\eta\mapsto-e_\eta$, then add the results. This gives a probability measure with barycenter $\theta$. By the extreme point argument for~\eqref{g:point}, the measure is $\delta_\theta$. The union of the two images is compact, so it contains $\theta$. Thus
\[
 \mathcal D_{\mathcal F(Y)}=\{\pm e_\eta:\eta\in Y^*\},\qquad
             \widehat S^* e_\eta=e_{S^*\eta}.
\]
Both maps $\eta\mapsto e_\eta$ and $\omega\mapsto J_Y^*\omega$ are weak-star continuous on bounded balls and preserve the input norm and the norm of the adjoint image on the respective sets. They need not be inverses. In either direction, induction from the leaves carries each realization set into the corresponding set on the other side, since continuity preserves the closure requirements in~\eqref{ray:real}. The realizable trees are therefore the same. Thus $B(S)=B_D(\widehat S)$ and $\Gamma(S)=\gamma_C(\widehat S)$.

If $\overline{SE}$ is separable, then $S^*K_Y$ is compact metrizable. The function $\widehat S f$ is determined by $f|_{S^*K_Y}$ with the same supremum norm, so $\widehat S$ has separable range. Apply Theorem~\ref{ray:tree} to $\widehat S$.
\end{proof}

\begin{corollary}\label{ray:iterate}
If $S:E\to Y$ has separable range, then
\[
        \Gamma(\widehat S)=
        \begin{cases}
           \|S\|,&\operatorname{rank}S\le1,\\
           \Lambda\|S\|,&\operatorname{rank}S\ge2.
        \end{cases}
\]
In both cases a factorization attains the stated bound. For rank at least two the second value persists under all subsequent lifts. For rank one, $\widehat S$ has rank two, so the second value applies from the next step onwards.
\end{corollary}
\begin{proof}
If $Sx=a(x)y$ is nonzero, $\widehat S f$ depends only on $f(a)$ and $f(-a)$. Take $a(x_0)=1$. The positive and negative parts of $J_E x_0$ prescribe the two values independently, so the rank is exactly two. Now $\widehat S$ is compact and Proposition~\ref{cp:identity} gives the first line. The zero case is immediate.

Suppose $\operatorname{rank}S\ge2$ and take $0<c<\|S\|$. Choose $\eta_0,\eta'\in K_Y$ such that $\|S^*\eta_0\|>c$ and $S^*\eta_0,S^*\eta'$ are linearly independent. On the segment from $\eta_0$ to $\eta'$ choose infinitely many distinct points $\eta_i$ close enough to $\eta_0$ for the norms of their images to exceed $c$. The images lie on pairwise distinct positive rays.

For a finite family of nonzero $z_i\in E^*$ on pairwise distinct positive rays,
\[
                     \left\|\sum_i a_i e_{z_i}\right\|
                              =\sum_i |a_i|\,\|z_i\|.
\]
The upper bound follows by the triangle inequality. Given $\epsilon>0$, choose a finite-dimensional subspace $V\subset E$ such that $\|z_i|_V\|>\|z_i\|-\epsilon$ and the restrictions remain nonzero and on distinct positive rays. Include a nearly norming vector for each functional and two vectors giving an invertible evaluation matrix for each linearly independent pair. Negative multiples remain negative multiples under nonzero restriction. The normalized restrictions are distinct points on the unit sphere of $V^*$. Use continuous peak functions with disjoint supports to prescribe the signs of the coefficients, with modulus at most one. Extend radially by positive homogeneity and pull back by restriction. The result belongs to the unit ball of $\mathcal F(E)$. Let $\epsilon\downarrow0$.

For finite sums we obtain
\[
  \left\|\widehat S^*\sum_i a_i e_{\eta_i}\right\|
   =\sum_i |a_i|\,\|S^*\eta_i\|
   \ge c\sum_i |a_i|
   \ge c\left\|\sum_i a_i e_{\eta_i}\right\|.
\]
Continuity extends this bound to the infinite-dimensional closed linear span of the $e_{\eta_i}$. Theorem~\ref{cp:freeh} gives $\Gamma(\widehat S)\ge\Lambda c$. Let $c\uparrow\|S\|$. For the reverse inequality and attainment, let $A:U\to V$ have separable range with $V$ a real $G$-space. Extend the inclusion of $\overline{AU}$ into $V$ along $j_{\overline{AU}}$. Theorem~\ref{thm:univ} and Proposition~\ref{g:extension} give such an extension of norm at most $\Lambda$. Precomposing with $j_{\overline{AU}}A$ gives a factorization of cost at most $\Lambda\|A\|$. Apply this to $A=\widehat{\widehat S}$, using separability as in Corollary~\ref{ray:free} and preservation of the norm under lifting. This proves equality and attainment. Finally, $\widehat S J_E=J_Y S$ shows that lifting cannot decrease rank, so induction applies.
\end{proof}